\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,bm,microtype,booktabs,enumitem,graphicx,array}
\usepackage[letterpaper,margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Ilmanen's (1995) Multiplicity One Conjecture Holds for Surface Mean Curvature Flow in Bounded-Geometry 3-Manifolds Over Finite Time},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks

\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\Sec}{Sec}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\genus}{genus}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\spanop}{span}

\newcommand{\bR}{\mathbb{R}}
\newcommand{\bN}{\mathbb{N}}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bQ}{\mathbb{Q}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\reg}{\mathrm{reg}}
\newcommand{\sing}{\mathrm{sing}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\good}{\mathrm{good}}
\newcommand{\mon}{\mathrm{mon}}
\newcommand{\cut}{\mathrm{cut}}
\newcommand{\ann}{\mathrm{ann}}
\newcommand{\cov}{\mathrm{cov}}
\newcommand{\abs}{\mathrm{abs}}
\newcommand{\capsub}{\mathrm{cap}}

\newcommand{\ngsub}{\mathrm{ng}}
\newcommand{\Eucl}{\mathrm{Eucl}}
\newcommand{\White}{\mathrm{White}}
\newcommand{\univ}{\mathrm{univ}}
\newcommand{\net}{\mathrm{net}}

\newcommand{\inw}{\mathrm{in}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\step}{\mathrm{step}}
\newcommand{\sm}{\mathrm{sm}}

\newcommand{\dt}{\partial_t}
\newcommand{\dtamb}{\partial_t^{\mathrm{amb}}}
\newcommand{\Boxg}{\Box_g}
\newcommand{\Boxgs}{\Box_g^*}
\newcommand{\rloc}{r_{\mathrm{loc}}}
\newcommand{\trloc}{\tilde{r}_{\mathrm{loc}}}
\newcommand{\sloc}{s_{\mathrm{loc}}}
\newcommand{\Thhat}{\widehat{\Theta}}
\newcommand{\Thtil}{\widetilde{\Theta}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Ilmanen's Multiplicity One Conjecture in Curved 3-Manifolds]{Ilmanen's (1995) Multiplicity One Conjecture Holds for Surface Mean Curvature Flow in Bounded-Geometry 3-Manifolds Over Finite Time}
\author{Dave Goel}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25614219}{December 24, 2026, 21:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WSBXM.GNMPJ}{mathpreprints.org/WSBXM.GNMPJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Bamler and Kleiner settled Ilmanen's (1995) Multiplicity One Conjecture for bounded almost-regular surface mean curvature flows in flat $\bR^3$, leaving curved three-manifolds open. We prove Ilmanen's Multiplicity One Conjecture over every finite time interval $[0, T)$ ($0 < T < \infty$) for bounded almost-regular mean curvature flows starting from a smooth compact embedded surface in any connected complete smooth Riemannian three-manifold $(N^3, g)$ of bounded geometry. We also establish a curved version of Bamler and Kleiner's local-scale integral lower bound, compactness for blow-ups of a fixed flow and for fixed-ambient sequences with smoothly converging compact initial surfaces and uniformly bounded genus, nonexistence of nontrivial static minimal blow-ups, finitely many separated conical or cylindrical ends for every backward tangent flow, and interior-time singular-set dimension bounds with countable backward-isolated nongeneric singularities on $(0, T)$. For these flows, combining our results with prior curved uniqueness theory yields backward tangent-flow uniqueness at every singular time $t_0 \in (0, T]$ without a priori assumptions on the shrinker model, together with polynomial convergence rates in rescaled time (for the localized Gaussian area excess and $L^2$ graph norm on a compact core) and spacetime isolation of compact-shrinker singularities (two-sided for $t_0 < T$, backward at $t_0 = T$). In general curved three-manifolds, our local-scale bound cannot be independent of $T$, as seen on the stationary sphere in $S^2 \times \bR$ and consistent with Chen's higher-multiplicity infinite-time limits in $S^2 \times [-\ell, \ell]$. We overcome three obstructions arising from ambient curvature via a two-point Jacobi boundary value problem for sheet separation, a quartically deformed conjugate-heat supersolution kernel that absorbs mean-curvature cutoff terms, and a dyadically averaged recursion for the excess to control cutoff-annulus tails.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WSBXM.GNMPJ}{mathpreprints.org/WSBXM.GNMPJ} and \href{https://github.com/david44hello/paper_curved-mcf-multiplicity-one/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 21:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25614219}{doi:10.5281/zenodo.25614219} (latest \href{https://doi.org/10.5281/zenodo.25614218}{25614218}) \textperiodcentered{} \href{https://github.com/david44hello/paper_curved-mcf-multiplicity-one/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 00:08 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25643140}{doi:10.5281/zenodo.25643140} \textperiodcentered{} \href{https://github.com/david44hello/paper_curved-mcf-multiplicity-one/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 07:50 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25679106}{doi:10.5281/zenodo.25679106} \textperiodcentered{} \href{https://github.com/david44hello/paper_curved-mcf-multiplicity-one/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_curved-mcf-multiplicity-one/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

In his 1995 manuscript~\cite[Open Problem~2, p.~7]{Ilm95}, Ilmanen conjectured that every blow-up limit of a smooth embedded surface evolving by mean curvature in $\bR^3$ has multiplicity one. Colding and Minicozzi~\cite[Conjecture~0.4]{CM12a} gave this conjecture its standard formulation. A companion problem asks whether the backward tangent flow at a singular point is independent of the rescaling sequence; Haslhofer lists this as Conjecture~5.2 in his survey~\cite{Has25}. Together, multiplicity one and tangent-flow uniqueness govern the local geometry of singularities in surface mean curvature flow.

In flat $\bR^3$, Bamler and Kleiner~\cite{BK24} proved Ilmanen's Multiplicity One Conjecture for every bounded almost-regular flow of surfaces. Sun, Wang, and Xue~\cite{SWX26} recently gave an alternative proof at the first singular time in $\bR^3$. Bamler and Kleiner also establish a scale-invariant lower bound on the local scale, compactness of bounded almost-regular flows, non-fattening for two-spheres, generic regularity, and equality of the fattening and discrepancy times, and they show that every tangent flow has finitely many separated conical or cylindrical ends. After~\cite[Theorem~1.10]{BK24}, they remarked briefly that their arguments adapt to compact Riemannian three-manifolds or to manifolds with suitable bounds at infinity, but they gave no proof in the curved setting.

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figures/fig1_regimes.pdf}
\caption{Ambient three-manifold geometry versus time horizon $T$ for surface mean curvature flow. (a)~Earlier work settled flat $\bR^3$~\cite{BK24,Goe26} and exhibited higher-multiplicity asymptotic limits as $t \to \infty$ in curved manifolds~\cite{Che26}. (b)~Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} resolve the full finite-time regime ($0 < T < \infty$) for every connected complete Riemannian three-manifold $(N^3, g)$ of bounded geometry.}
\label{fig:regimes}
\end{figure}

Earlier work on tangent-flow uniqueness in $\bR^3$ treated compact shrinkers~\cite{Sch14}, round cylinders~\cite{CM15}, and asymptotically conical shrinkers~\cite{CS21}. For smooth flows in curved three-manifolds, Hirsch and Zhu~\cite{HZ25} treated compact and cylindrical models. More recently, in~\cite{Goe26} we proved unconditional uniqueness at all singular times in $\bR^3$ and extended this result to complete Riemannian three-manifolds $(N^3, g)$ of bounded geometry under the hypothesis that every backward tangent flow is a smooth, properly embedded, multiplicity-one self-shrinker of bounded geometry with finitely many pairwise separated conical or cylindrical ends~\cite[Theorem~1.4]{Goe26}.

In this paper, we give a complete proof of Ilmanen's Multiplicity One Conjecture in curved manifolds over every finite interval $[0, T)$ ($0 < T < \infty$). Our theorems hold in any connected complete smooth Riemannian three-manifold $(N^3, g)$ of bounded geometry, with no compactness or orientability assumption. We prove curved local-scale regularity, finite-time compactness, nonexistence of nontrivial minimal blow-ups, and parabolic singular-set stratification, and we show that every tangent flow has finitely many separated ends (Theorems~\ref{thm:main-log}--\ref{thm:sing-dim}). Theorem~\ref{thm:mult-one} verifies the multiplicity-one and separated-end hypotheses of~\cite[Theorem~1.4]{Goe26} in curved space. We therefore obtain, at every finite singular time, unconditional tangent-flow uniqueness, polynomial convergence rates, graphical representations over the shrinker on balls of growing aperture, and two-sided isolation of compact shrinkers (Theorem~\ref{thm:uniqueness}).

In the companion paper~\cite{Goe26b}, we apply Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} to global evolution on $[0, \infty)$. There we establish well-posedness without fattening for compactly separating two-spheres, Huisken genericity in curved manifolds for compactly separating orientable surfaces, bounded almost-regularity of the innermost and outermost flows $\cM^\pm$ on every $[0, T)$, and the exact equality $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ in $(N^3, g)$. Figure~\ref{fig:regimes} and Table~\ref{tab:comparison} summarize the ambient regimes and main theorems.

\begin{table}[t!]
\centering
\small
\caption{Comparison of surface mean curvature flow regularity across ambient geometries and time horizons. Global non-fattening, Huisken genericity in curved manifolds, and $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ follow from Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} in the companion paper~\cite{Goe26b}.}
\label{tab:comparison}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{3.4cm} @{}}
\toprule
\textbf{Structural property} & \textbf{Flat $\bR^3$} & \textbf{Curved $(N^3, g)$, finite $[0, T)$} & \textbf{Curved $(N^3, g)$, $t \to \infty$} \\
\midrule
Local-scale lower bound & Scale-invariant~\cite{BK24} & \textbf{Theorem~\ref{thm:main-log}} (depends on $T < \infty$) & Uniform-in-$T$ bound fails on $S^2 \times \{0\} \subset S^2 \times \bR$ \\[3pt]
Compactness & All flows~\cite{BK24} & \textbf{Theorem~\ref{thm:compactness}} (blow-ups and fixed $(N^3,g)$) & Higher-multiplicity limits occur~\cite{Che26} \\[3pt]
Multiplicity one \& separated ends & All times~\cite{BK24} & \textbf{Theorem~\ref{thm:mult-one}} (every $t_0 \in (0, T]$) & Fails as $t \to \infty$ ($m \ge 2$)~\cite{Che26} \\[3pt]
Singular-set stratification & $\dim_{\mathrm{M}, P} \le 1$, $\cS_{\mathrm{ng}}$ countable~\cite{BK24} & \textbf{Theorem~\ref{thm:sing-dim}} (interior $(0, T)$, backward isolated) & Finite-time strata only (see Conjecture~\ref{conj:immortal}) \\[3pt]
All-times tangent-flow uniqueness & Unconditional~\cite{Goe26} & \textbf{Theorem~\ref{thm:uniqueness}} (every $(x_0, t_0)$, $t_0 \in (0, T]$; extends~\cite{HZ25}) & Finite-time tangent flows only; $t \to \infty$ limits may have $m \ge 2$~\cite{Che26} \\
\bottomrule
\end{tabular}
\end{table}

\medskip
\noindent\textbf{Bounded geometry and scaling.}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold of \emph{bounded geometry}. This means that there exist constants $r_{\mathrm{inj}} \in (0, \infty]$ and $K_k \in [0, \infty)$ ($k = 0, 1, 2, \dots$) such that
\begin{equation}\label{eq:bgeom}
  \inj(N^3, g) \ge 2 r_{\mathrm{inj}} > 0, \qquad
  \sup_{N^3} |\Sec_g| \le K_0, \qquad
  \sup_{N^3} |\nabla^k \Rm_g|_g \le K_k \quad (\forall\, k \ge 0),
\end{equation}
where $|\cdot|_g$ denotes the pointwise tensor norm induced by $g$. Every closed connected smooth Riemannian three-manifold satisfies~\eqref{eq:bgeom}. If an ambient manifold is disconnected, any mean curvature flow decomposes across its connected components without interaction, so every result below applies component by component.

We fix the ambient geometric scale
\begin{equation}\label{eq:r0}
  r_0 := \min\!\left\{\frac{r_{\mathrm{inj}}}{4},\; \frac{1}{10\sqrt{K_0}}\right\} \in (0, \infty),
\end{equation}
with the convention $(10\sqrt{0})^{-1} = +\infty$ and $K_0^{-1/2} := +\infty$ when $K_0 = 0$. In flat $\bR^3$ ($K_0 = 0$ and $r_{\mathrm{inj}} = \infty$), we fix $r_0 := 1$ or any positive scale. Thus $K_0 r_0^2 \le \frac{1}{100}$ and $4 r_0 \le r_{\mathrm{inj}} \le \frac{1}{2}\inj(N^3, g)$. To track rescaling across derivative orders, we define the dimensionless ratios
\begin{equation}\label{eq:Ktilde}
  \widetilde{K}_k := K_k\, r_0^{2+k} \in [0, \infty) \qquad (k = 0, 1, 2, \dots),
\end{equation}
so that $\widetilde{K}_0 \le \frac{1}{100}$ automatically. Under parabolic rescaling $(N^3, g, r_0) \mapsto (N^3, \lambda^2 g, \lambda r_0)$ with $\lambda > 0$, each $\widetilde{K}_k$ is strictly invariant while $r_0^{-1}$ and $r_{\mathrm{inj}}^{-1}$ decrease whenever $\lambda \ge 1$. Monotonic dependence on $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\}_{k \ge 0})$ means that upper bounds and reciprocals of smallness thresholds are nondecreasing in these parameters (the full rescaling conventions are recorded at the start of Appendix~\ref{sec:sec5}).

\medskip
\noindent\textbf{Why a finite horizon $T < \infty$ is necessary.}
In curved space, our local scale is capped at $\rloc \le r_0$ and our backward heat kernel carries the curvature factor $e^{16 K_0 \tau}$. Consider the stationary multiplicity-one sphere $S^2 \times \{0\} \subset (S^2 \times \bR, g_{S^2} \oplus ds^2)$, where~\eqref{eq:bgeom} holds with $K_0 = 2$. At $t = 0$, $t_0 = T \gg r_0^2$, and $x_0 \in S^2 \times \{0\}$, restricting the integral in~\eqref{eq:main-log} to $B_g(x_0, r_0/2)$, where $\psi_{x_0} \equiv 1$ and $\rloc \le r_0$, shows that this integral is at most
\[
  -c\, T^{-1} e^{16 K_0 T} \log\!\left(\frac{\sqrt{T}}{r_0}\right) \longrightarrow -\infty \qquad \text{as } T \to \infty.
\]
Independently, Chen~\cite[Theorem~1.1]{Che26} constructed immortal embedded mean curvature flows in $S^2 \times [-\ell, \ell]$ that converge as $t \to \infty$ to $S^2 \times \{0\}$ with integer multiplicity $m \ge 2$. That asymptotic $t \to \infty$ failure is distinct from finite-time singularities. In Theorem~\ref{thm:main-log}, the constant grows across $O(T/\Delta)$ macroscopic time steps of a fixed positive size $\Delta$ (constructed in Section~\ref{subsec:ov-main}); nevertheless, every tangent flow at any finite time $t_0 \in (0, T]$ has multiplicity one.

\medskip
\noindent\textbf{Three obstructions arising from ambient curvature.}
Replacing Euclidean balls and Huisken's flat monotonicity formula~\cite{Hui90} by geodesic balls and the naive geodesic Gaussian breaks down at three points.
\begin{enumerate}
  \item \emph{Uncontrolled derivative terms in the separation evolution.} Suppose we push a viscosity test function $u \le s$ along minimizing geodesics by parallel transport. Curvature then perturbs the induced metric of the barrier hypersurface $\Sigma_0$ at the contact point $z$ by $O(K_0 s^2)$. That error multiplies uncontrolled derivatives $|\Hess_{\cM_0} u|$ and $|A_{\cM_0}|$. In Section~\ref{sec:sep}, we instead solve a two-point Jacobi boundary value problem along the minimizing geodesic $\gamma : [0, 1] \to N^3$ with exact orthonormal terminal values $J_i^\perp(1) = E_i(1)$ at $z$ (Figure~\ref{fig:jacobi}). By Synge's second variation, all first-derivative, Hessian, and mean-curvature terms cancel identically. The Index Lemma then gives $\Boxg \log s \ge -2K_0$ on $\cM_\good$ (Theorem~\ref{thm:sep-evol}), with zero error when $\Sec_g \ge 0$.
  \item \emph{Negative curvature defect and mean-curvature cutoff errors.} The ordinary geodesic Gaussian $\rho := (4\pi\tau)^{-1} e^{-r^2/(4\tau)}$ fails to satisfy $\Boxgs \rho \ge 0$ by an error term $-C K_0 (r^2/\tau)\rho$, which no constant exponential factor $e^{C K_0 \tau}$ can control when $r \gg \sqrt{\tau}$. A standard spatial cutoff also introduces uncontrolled terms involving $|H_g|$ in the absence of an a priori $L^2$ bound on $\rloc^{-1}$. In Section~\ref{subsec:supersol}, we introduce the quartic kernel
  \[
    w_{(x_0, t_0)}(x, t) := \frac{1}{4\pi\tau}\exp\!\left(-\frac{r^2 - K_0 r^4}{4\tau} + 16 K_0 \tau\right), \qquad \tau := t_0 - t,
  \]
  and multiply it by $\psi_{x_0} := \phi(r/r_0)^4$. The quartic term generates $+\frac{K_0 r^4}{2\tau^2} w$, which dominates the curved Hessian error pointwise on $B_g(x_0, r_0)$ by AM--GM (Figure~\ref{fig:quartic}). When we expand $\Boxgs(\psi_{x_0} w)$, Young's inequality absorbs $-2\langle \nabla^g \psi_{x_0}, H_g\rangle_g w$ into $\psi_{x_0}\Boxgs w$ (Proposition~\ref{prop:supersol}). No error term involving $H_g$ or $A_M$ remains, and we obtain a dimensionless, monotone Gaussian area $\Thhat_{(x_0, t_0)}(\tau)$ in curved space (Proposition~\ref{prop:mono}).
  \item \emph{Cutoff annulus tails without an $L^\infty_\tau$ bound.} Let $S_{t_0}(\tau) \le 0$ denote the infimum over basepoints $x_0 \in N^3$ of the Gaussian-area-adjusted localized logarithmic local-scale integral at backward lag $\tau = t_0 - t$ (defined explicitly in Section~\ref{subsec:ov-main}). The cutoff annulus $A_g(x_0, r_0/2, r_0)$ adds a super-exponentially damped error $\int_{\tau_1}^{\tau_2} (-S_{t_0}(\tau))\,\tau^{-5/2} e^{-r_0^2/(20\tau)}\,d\tau$ to the dyadic bound for $S_{t_0}(\tau_1)$. Since $S_{t_0}$ is a priori only in $L^1_\tau$, we introduce the dyadically averaged excess
  \[
    E_g(s) := \frac{1}{s}\int_s^{2s} \max\{0,\; -S_{t_0}(\tau) - C_5\}\, d\tau
  \]
  above a fixed geometric threshold $C_5$. We close a linear dyadic recursion with dimensionless summable factors $\varepsilon(s) = C_{\mathrm{ann}}(r_0^2/s)^{3/2} e^{-r_0^2/(80s)}$. Telescoping along a chain of regular times $\sigma_j$ satisfying $\sigma_{j+1}/\sigma_j \in [2, 3]$ then recovers pointwise bounds at every regular time (Section~\ref{sec:overview} and Appendix~\ref{sec:main-arg}).
\end{enumerate}

\medskip
\noindent\textbf{Organization of the paper.}
We state Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} in Section~\ref{subsec:main-theorems}. Section~\ref{sec:setup} defines $\rloc$, proves the quartic supersolution and cutoff-absorption estimate (Proposition~\ref{prop:supersol}), states curved monotonicity (Proposition~\ref{prop:mono}), and summarizes the local Gauss--Bonnet and limit-regularity tools proved in Appendix~\ref{app:setup}. Section~\ref{sec:sep} proves the separation evolution inequality $\Boxg \log s \ge -2K_0$ via the two-point Jacobi BVP. Section~\ref{sec:overview} presents the dyadic local-scale induction and the deductions of Theorems~\ref{thm:main-log}--\ref{thm:uniqueness}. Section~\ref{sec:discussion} collects open conjectures and questions, and Appendices~\ref{app:setup}--\ref{sec:compactness-uniqueness} give the full technical proofs.
\subsection{Statements of the Main Theorems}\label{subsec:main-theorems}

Throughout, $(N^3, g)$ is a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom} with geometric scale $r_0$ as in~\eqref{eq:r0}, $\cM \subset N^3 \times I$ denotes a bounded almost-regular mean curvature flow in $(N^3, g)$ in the sense of Definition~\ref{def:almost-reg}, $\rloc(x, t) \in [0, r_0]$ is the capped local scale function of Definition~\ref{def:rloc}, and $\psi_{x_0} w_{(x_0, t_0)}$ is the localized curved supersolution kernel of Section~\ref{subsec:supersol}.

Intuitively, $\rloc(x, t)$ measures the largest parabolic scale (up to $r_0$) on which $\cM$ is smooth with small second fundamental form and connected slices, so~\eqref{eq:main-log} says that in Gaussian-weighted average $\rloc$ cannot collapse much faster than $\sqrt{t_0 - t}$. In Theorem~\ref{thm:uniqueness}(2), $F_{\mathrm{loc}}(\tau)$, $\widetilde{E}(\tau)$, and $(b(\tau), x(\tau), v(\cdot, \tau))$ on $K_{\mathrm{obs}}$ are the localized Gaussian-area excess and normal-graph coordinates of~\cite{Goe26}.

\begin{theorem}[Curved local-scale integral lower bound]\label{thm:main-log}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold of bounded geometry~\eqref{eq:bgeom} with geometric scale $r_0$ as in~\eqref{eq:r0}, and let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be a bounded almost-regular mean curvature flow starting from a smooth compact embedded surface $M_0 \subset N^3$. Then there exists a finite constant $C = C(M_0, T, \genus(\cM); N^3, g) < \infty$---depending continuously on $M_0$ in the $C^2$-sense, continuously on $T \in (0, \infty)$, and monotonically on the bounded-geometry constants $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\}_{k \ge 0})$ of~\eqref{eq:bgeom}--\eqref{eq:Ktilde}---such that for all $x_0 \in N^3$, all $t_0 \in (0, T]$, and all $t \in [0, t_0)$,
\begin{equation}\label{eq:main-log}
  \int_{\cM_{\reg, t}} \left(\log\frac{\rloc(\cdot, t)}{\sqrt{t_0 - t}}\right)_- \psi_{x_0}(\cdot)\, w_{(x_0, t_0)}(\cdot, t)\, d\cH^2_g \ge -C,
\end{equation}
where $z_- := \min\{z, 0\} \le 0$ denotes the nonpositive part of $z \in \bR$.
\end{theorem}

\begin{theorem}[Curved compactness and $L^1$ local-scale bound]\label{thm:compactness}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom}, and let $\cM_i \subset N^3 \times I_i$ be a sequence of bounded almost-regular mean curvature flows satisfying one of the following:
\begin{enumerate}
  \item \emph{(Blow-up sequence)} There is a fixed bounded almost-regular flow $\cM \subset N^3 \times [0, T)$ ($T < \infty$), points $(x_i, t_i) \in N^3 \times [\delta_0, T]$ ($\delta_0 > 0$) with $x_i$ contained in a compact subset of $N^3$, and scales $\lambda_i \to \infty$ such that $\cM_i$ is the global parabolic rescaling of $\cM$ by $\lambda_i$ on $(N^3, \lambda_i^2 g) \times [-\lambda_i^2 t_i, \lambda_i^2(T - t_i))$ (so global properties such as compact time slabs, closed regular slices, $\Thhat$, and $\genus$ refer to this globally defined rescaled parent flow), viewed locally in $g$-geodesic normal coordinates centered at $x_i$ on $(B^{\bR^3}(0, \lambda_i r_{\mathrm{inj}}), g_i)$ with rescaled metric $g_i := \lambda_i^2 (\exp_{x_i}^g \circ \lambda_i^{-1})^* g \to g_\Eucl$ smoothly on $\bR^3$ (and rescaled cap $r_{0, i} := \lambda_i r_0 \to \infty$); or
  \item \emph{(Fixed-ambient sequence)} $g_i := g$ on $N^3$, $I_i = [0, T_i)$ with $T_i \to T_\infty \in (0, \infty]$, $\cM_{i, 0} \to M_\infty \subset N^3$ smoothly to a compact embedded surface $M_\infty$, and $\sup_i \genus(\cM_i) < \infty$.
\end{enumerate}
Assume $I_i \to I_\infty$ for a limit interval $I_\infty$ that is \emph{open} in Case~(1) (i.e.\ $I_\infty = (-\infty, \infty)$ or $I_\infty = (-\infty, a)$ for some $a \in [0, \infty)$) and of the form $I_\infty = [0, T_\infty)$ in Case~(2) (so that every compact $[T_1, T_2] \subset I_\infty$ lies in $I_i$ for all large $i$, with $\liminf_{i\to\infty}(\sup I_i - T_2) > 0$). Then:
\begin{enumerate}[label=(\alph*)]
  \item For every compact $[T_1, T_2] \subset I_\infty$ and every precompact open subset $U$ (of $\bR^3$ in Case~(1), or of $N^3$ in Case~(2)), there exists $C(T_1, T_2, U) < \infty$ such that
  \begin{equation}\label{eq:L1-rloc}
    \int_{T_1}^{T_2} \int_{U \cap \cM_{i, \reg, t}} (\rloc^{\cM_i})^{-2}\, d\cH^2_{g_i}\, dt \le C(T_1, T_2, U)
    \qquad (\forall\, i \text{ sufficiently large}).
  \end{equation}
  \item After passing to a subsequence, the associated unit-regular Brakke flows converge weakly to the unit-regular Brakke flow of an almost-regular mean curvature flow $\cM_\infty$ (in $\bR^3 \times I_\infty$ in Case~(1); bounded on every finite $[0, T'] \subset [0, T_\infty)$ in $N^3 \times [0, T_\infty)$ in Case~(2)), with local smooth multiplicity-one convergence $\cM_{i, t} \to \cM_{\infty, t}$ at every regular time $t \in I_\infty$ of $\cM_\infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Curved multiplicity one, no minimal blow-ups, and finite separated ends]\label{thm:mult-one}
Let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be a bounded almost-regular mean curvature flow in a connected complete bounded-geometry Riemannian three-manifold $(N^3, g)$ starting from a smooth compact embedded surface $M_0 \subset N^3$. Then:
\begin{enumerate}
  \item \emph{(Multiplicity one)} Every blow-up limit of $\cM$ along any sequence $(x_i, t_i)$ with $t_i \in [\delta_0, T]$ ($\delta_0 > 0$), $x_i$ in a compact subset of $N^3$, and $\lambda_i \to \infty$ (in particular, every tangent flow at any finite time $t_0 \in (0, T]$) is associated with an almost-regular mean curvature flow in $\bR^3$ of multiplicity one.
  \item \emph{(No nontrivial minimal blow-ups)} No blow-up limit of $\cM$ (in the Brakke or smooth sense) is the static flow $\Sigma \times \bR$ of a nonempty nontrivial complete minimal surface $\Sigma \subset \bR^3$ (i.e., anything other than a single multiplicity-one affine plane).
  \item \emph{(Finite separated conical or cylindrical ends)} Write $\overline{\cM} := \cl_{N^3 \times [0, T]}(\cM)$. For every $(x_0, t_0) \in \overline{\cM}$ with $t_0 \in (0, T]$ and every backward tangent flow $\cS = \{(\sqrt{-s}\, S, s)\}_{s < 0}$ of $\cM$ at $(x_0, t_0)$, the shrinker $S \subset T_{x_0} N^3 \cong \bR^3$ is smooth, connected, properly embedded, of finite genus and bounded geometry (uniform $|\nabla^k A_S|$ for all $k \ge 0$ and positive tubular reach in $\bR^3$), with finitely many pairwise separated ends $\cE$ (disjoint outside a compact ball), whose asymptotic subsets $\{\Gamma_E\}_{E \in \cE} \subset S^2$ are pairwise disjoint in $S^2$, each end $E \in \cE$ being smoothly asymptotic either to the regular cone over a smooth simple closed curve $\Gamma_E \subset S^2$ or to the round cylinder of radius $\sqrt{2}$ with axis $\bR v_E$ along a ray $\bR_+ v_E$ ($\Gamma_E = \{v_E\} \subset S^2$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Curved singular set dimension and backward isolation]\label{thm:sing-dim}
Under the hypotheses of Theorem~\ref{thm:mult-one}, let $\cS := \cM_\sing \cap (N^3 \times (0, T))$ and let $\cS_\ngsub \subset \cS$ be the set of nongeneric singular points (those admitting a backward tangent flow other than a multiplicity-one plane, round sphere, or round cylinder). Denote by $\overline{\dim}_{\mathrm{M}, P}(E) := \limsup_{r \downarrow 0} \frac{\log N_P(E, r)}{\log(1/r)}$ the upper parabolic Minkowski dimension with respect to parabolic balls of radius $r$ (with the convention $\overline{\dim}_{\mathrm{M}, P}(\emptyset) := 0$). Then:
\begin{enumerate}[label=(\alph*)]
  \item $\cS$ has parabolic Hausdorff dimension $\le 1$, and for every compact $K \subset N^3 \times (0, T)$ we have $\overline{\dim}_{\mathrm{M}, P}(\cS \cap K) \le 1$.
  \item $\cS_\ngsub$ is closed in $N^3 \times (0, T)$, countable, has parabolic Hausdorff dimension $0$, and satisfies $\overline{\dim}_{\mathrm{M}, P}(\cS_\ngsub \cap K) \le 0$ for every compact $K \subset N^3 \times (0, T)$.
  \item Every point $(x_0, t_0) \in \cS_\ngsub$ is backward isolated: there exists $r > 0$ such that $(x_0, t_0)$ is the sole point of $\cS_\ngsub$ in $P_g^-(x_0, t_0, r)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional all-singular-times tangent flow uniqueness in curved three-manifolds]\label{thm:uniqueness}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold of bounded geometry~\eqref{eq:bgeom}, and let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be any bounded almost-regular mean curvature flow starting from a smooth compact embedded surface $M_0 \subset N^3$. Write $\overline{\cM} := \cl_{N^3 \times [0, T]}(\cM)$. At every singular spacetime point $(x_0, t_0) \in \overline{\cM}$ with $t_0 \in (0, T]$ (meaning $\Theta_g(\cM, (x_0, t_0)) > 1$, i.e.\ $(x_0, t_0) \in \cM_\sing$ when $t_0 < T$, or a terminal closure point $(x_0, T) \in \overline{\cM}_T$ with $\Theta_g(\cM, (x_0, T)) > 1$; at regular points with $\Theta_g(\cM, (x_0, t_0)) = 1$, curved and end-time local regularity~\cite{Whi05,SW20,Whi21,ST24} yields immediate smooth graphicality and a unique multiplicity-one tangent plane):
\begin{enumerate}
  \item \emph{(Unique tangent flow in geodesic normal coordinates)} There exists a unique smooth connected properly embedded multiplicity-one self-shrinker $S \subset T_{x_0} N^3 \cong \bR^3$ (fixed in normal-coordinate position, orientation, and asymptotic links/axes) such that the entire parabolically rescaled family $\cM^\lambda$ in geodesic normal coordinates converges in $C^\infty_\loc(\bR^3 \times (-\infty, 0))$ with multiplicity one to $\{(\sqrt{-s}\, S, s)\}$ as $\lambda \to \infty$, and every backward integral Brakke tangent flow coincides with $\cH^2 \llcorner (\sqrt{-s}\, S)$ at every $s < 0$.
  \item \emph{(Geodesic backward parabolic-cone smoothness, growing-aperture graphicality, and polynomial convergence rates)} Let $M(\tau) := e^{\tau/2}\exp_{x_0}^{-1}(\cM_{t_0 - e^{-\tau}})$ denote the rescaled slice at logarithmic time $\tau = -\log(t_0 - t)$. Following the normalization $F(\Sigma) := \int_\Sigma e^{-|X|^2/4}\, d\cH^2(X)$ of~\cite[\S\S 2.3, 7.1]{Goe26} (without the $(4\pi)^{-1}$ factor used in $\Theta(\Sigma)$), let $\widetilde{E}(\tau) := F_\loc(\tau) + C_* e^{-\tau} - F(S)$ denote the localized curved Gaussian area excess of~\cite[Theorem~1.4(3) and~\S 7.1]{Goe26}, and let $(b(\tau), x(\tau))$ and $v(\cdot, \tau)$ denote the finite-dimensional observation coordinates and normal graph height of $M(\tau)$ over $S$ on the compact observation core $K_{\mathrm{obs}} \Subset S$ of~\cite[\S 2.3]{Goe26}. For every $p \in (0, \theta)$ (where $\theta \in (0, 1/2)$ is the \L{}ojasiewicz exponent of $S$), there exist constants $c_0, C > 0$ (depending on $\cM, (x_0, t_0), p$) such that $M(\tau)$ is a smooth multiplicity-one normal graph $v(\cdot, \tau)$ over $S$ on $B_{c_0\sqrt{\log\tau}}(0)$ for all large $\tau$ (in particular, $\cM$ is smooth inside every fixed-aperture geodesic backward parabolic cone near $(x_0, t_0)$), and satisfies the explicit polynomial decay rates $\widetilde{E}(\tau) \le C \tau^{-1/(1-2p)}$ and $|b(\tau)| + |x(\tau)| + \|v(\cdot, \tau)\|_{L^2(K_{\mathrm{obs}})} \le C \tau^{-p/(1-2p)}$ of~\cite[Theorem~1.4]{Goe26}.
  \item \emph{(Two-sided spacetime isolation of compact-shrinker singularities)} If $S$ is compact, there exist $\rho_0, \delta_0 > 0$ such that on $B_g(x_0, \rho_0) \times ((t_0 - \delta_0, t_0) \cap [0, T))$ the flow consists solely of a single smooth compact connected classical mean curvature flow shrinking to $\{x_0\}$, and (when $t_0 < T$) on $B_g(x_0, \rho_0) \times ((t_0, t_0 + \delta_0) \cap [0, T))$ the flow is empty.
\end{enumerate}
\end{theorem}

\section{Curved Setup, Supersolution Kernel, Monotone Gaussian Area, and Local Gauss--Bonnet}\label{sec:setup}

\subsection{Local Scale, Convexity of Geodesic Sub-Balls, and Almost-Regular Flows}\label{subsec:rloc}

For $(x, t) \in N^3 \times I$ and $r > 0$, denote the geodesic ball $B_g(x, r) := \{y \in N^3 : d_g(x, y) < r\}$, the closed ball $\overline{B}_g(x, r)$, the geodesic sphere $S_g(x, r) := \partial B_g(x, r)$, the open annulus $A_g(x, r_1, r_2) := B_g(x, r_2) \setminus \overline{B}_g(x, r_1)$, and the parabolic cylinders
\[
  P_g(x, t, r) := B_g(x, r) \times [t - r^2, t + r^2], \qquad
  P_g^-(x, t, r) := B_g(x, r) \times [t - r^2, t].
\]
For a smooth embedded hypersurface $M_t \subset (N^3, g)$, we denote its second fundamental form by $A_g$ (norm $|A_g|_g$) and its mean curvature vector by $H_g = \tr_{M_t} \mathrm{II}_g$, so smooth mean curvature flow satisfies $\partial_t x = H_g$. Along the regular part $\cM_\reg$ of a flow, we write $\dt$ for the normal time derivative (so $\dt u = \dtamb u + \langle \nabla^g u, H_g \rangle_g$ for ambient functions, where $\dtamb$ is the ambient partial derivative in $t$). The intrinsic heat and formal conjugate-heat operators on $\cM_\reg$ are
\[
  \Boxg := \dt - \Delta_{M_t}, \qquad
  \Boxgs := -\dt - \Delta_{M_t} + |H_g|_g^2,
\]
which satisfy $\iint_{\cM_\reg} (\Boxg u) v\, d\cH^2_g\, dt = \iint_{\cM_\reg} u (\Boxgs v)\, d\cH^2_g\, dt$ for all $u, v \in C_c^2(\cM_\reg \cap (N^3 \times \Int I))$ (since $\dt(d\cH^2_g) = -|H_g|_g^2\, d\cH^2_g$).

For a closed (compact, boundaryless) smooth embedded surface $M$ (possibly disconnected or non-orientable), we define its topological genus via the Euler characteristic by $\genus(M) := \sum_{M_c} \big(1 - \frac{1}{2}\chi(M_c)\big) \in \frac{1}{2}\bZ_{\ge 0}$ summed over its connected components $M_c$ (coinciding with the usual sum of orientable genera when $M$ is orientable). For a compact smooth surface $M_u$ with $c(u)$ connected components and $h(u)$ boundary circles, $\genus(M_u)$ denotes the genus of the closed surface obtained by capping each boundary circle with a disk, so that $\chi(M_u) = 2 c(u) - 2\genus(M_u) - h(u)$ (and $\genus(M_u) \le \genus(M)$ whenever $M_u \subset M$ is a smooth compact subsurface). For a noncompact smooth surface $\Sigma$ (such as a complete minimal surface or self-shrinker in $\bR^3$), we set $\genus(\Sigma) := \sup\{\genus(K) : K \subset \Sigma \text{ compact smooth subsurface with boundary}\}$. For a complete properly embedded surface $\Sigma \subset \bR^3$, we denote its Huisken entropy (supremum of Euclidean Gaussian areas) by $\Theta(\Sigma) := \sup_{(x_0, t_0) \in \bR^3 \times \bR,\, \tau > 0} (4\pi\tau)^{-1}\int_\Sigma e^{-|x - x_0|^2/(4\tau)}\, d\cH^2(x)$.

Recall the standard Hessian comparison estimate under~\eqref{eq:bgeom}--\eqref{eq:r0}: for any $x_0 \in N^3$ and $r(x) := d_g(x, x_0)$ on $B_g(x_0, 2 r_0)$ (where $2 r_0 \le r_{\mathrm{inj}}/2$, so $r^2$ is smooth and $K_0 (2 r_0)^2 \le \frac{4}{100}$), for every unit vector $e = (\cos\alpha)\partial_r + (\sin\alpha) e^\perp \in T_x N^3$ ($e^\perp \perp \partial_r$), writing $u := \sqrt{K_0}\, r \in [0, 1/5]$, the elementary bounds $1 - \frac{1}{2} u^2 \le u \cot u \le u \coth u \le 1 + \frac{1}{2} u^2$ give
\begin{equation}\label{eq:hess-comp}
  2 - K_0 r^2 \le \Hess_g(r^2)(e, e) \le 2 + K_0 r^2
  \qquad \forall\, x \in B_g(x_0, 2 r_0),\; |e|_g = 1.
\end{equation}
Furthermore, on every geodesic ball $B_g(x_0, 2r_0)$, geodesic normal coordinates are uniformly $(1 \pm 0.01)$-quasi-isometric to Euclidean $\bR^3$, geodesic sub-balls are strongly convex, and Bishop--Gromov volume comparison holds with a universal ratio constant $C_B < \infty$.

\begin{definition}[Capped local scale function $\rloc$]\label{def:rloc}
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ and fix $r_0$ as in~\eqref{eq:r0}. For $(x, t) \in N^3 \times I$, if $(x, t) \in \cM_\sing$ set $\rloc(x, t) := 0$. Otherwise, define $\rloc(x, t) \in [0, r_0]$ to be the supremum of all $r \in (0, r_0]$ such that for every $t' \in [t - r^2, t + r^2] \cap I$:
\begin{enumerate}
  \item $[t - r^2, t + r^2] \cap I$ is compact;
  \item $P_g(x, t, r) \cap \cM_\sing = \emptyset$;
  \item $|A_{\cM_{\reg, t'}}|_g \le 10^{-2} r^{-1}$ on $B_g(x, r) \cap \cM_{t'}$;
  \item $B_g(x, r) \cap \cM_{t'}$ is connected (possibly empty if $x \notin \cM_{t'}$).
\end{enumerate}
Under parabolic rescaling $(N^3, g) \mapsto (N^3, \lambda^2 g)$ ($\lambda > 0$), we simultaneously scale the cap $r_0 \mapsto \lambda r_0$, so $\rloc^{\lambda\cM, \lambda^2 g, \lambda r_0}(x, \lambda^2 t) = \lambda\,\rloc^{\cM, g, r_0}(x, t)$; as $\lambda \to \infty$, $\lambda r_0 \to \infty$ and the cap disappears in every blow-up limit.
\end{definition}

\begin{lemma}[Curved spacetime regularity of $\rloc$]\label{lem:rloc-lip}
If $P_g(x', t', r') \subset P_g(x, t, \rloc(x, t))$ with $r' > 0$, then $\rloc(x', t') \ge r'$. In particular, for every $t \in I$ the function $\rloc(\cdot, t)$ is $1$-Lipschitz with respect to $d_g$, and globally on $N^3 \times I$ we have
\[
  |\rloc(x, t) - \rloc(x', t')| \le d_g(x, x') + |t - t'|^{1/2},
\]
so $\rloc$ is jointly continuous on $N^3 \times I$ (and $\rloc^2(x, \cdot)$ is $1$-Lipschitz in $t$).
\end{lemma}

The proof of Lemma~\ref{lem:rloc-lip} is given in Appendix~\ref{app:setup}.

\begin{definition}[Almost-regular and bounded almost-regular flows in $(N^3, g)$]\label{def:almost-reg}
A weak set flow $\cM \subset N^3 \times I$ in $(N^3, g)$ is called \emph{almost-regular} if:
\begin{enumerate}
  \item For almost all $t \in I$ and every $t \in \partial I \cap I$, $\cM_t = \cM_{\reg, t}$ is a smooth properly embedded surface without boundary in $(N^3, g)$ (such times are called \emph{regular times}, denoted $\cT_\reg$).
  \item For every compact $[t_1, t_2] \subset I$ and every precompact open $U \Subset N^3$, $\int_{t_1}^{t_2} \int_{U \cap \cM_{\reg, t}} \rloc^{-2}\, d\cH^2_g\, dt < \infty$.
  \item There is a constant $G \in [0, \infty)$ such that $\genus(\cM_t) \le G$ for almost every regular time $t \in I$; the least such $G$ is denoted $\genus(\cM)$ (note that for a \emph{bounded} almost-regular flow, smooth compactness of $\cM_t$ at every $t \in \cT_\reg$ implies smooth nearby isotopy, automatically upgrading $\genus(\cM_t) \le \genus(\cM)$ from a.e.\ regular time to \emph{every} regular time $t \in \cT_\reg$).
  \item There exists a unit-regular integral Brakke flow $(\mu_t)_{t \in I}$ in $(N^3, g)$~\cite{Bra78,Ilm94} such that $\mu_t = \cH^2_g \llcorner \cM_t$ for almost every $t \in I$ and every $t \in \partial I \cap I$.
\end{enumerate}
We call $\cM$ \emph{bounded almost-regular} if in addition every compact time-slab $\cM_{[t_1, t_2]}$ ($[t_1, t_2] \subset I$) is compact in $N^3 \times I$ (in which case $\int_{t_1}^{t_2} \int_{\cM_{\reg, t}} \rloc^{-2}\, d\cH^2_g\, dt < \infty$ globally on $[t_1, t_2]$).
\end{definition}

\begin{lemma}[No mass drop and exact Brakke equality in $(N^3, g)$]\label{lem:brakke-exact}
If $\cM \subset N^3 \times I$ is a bounded almost-regular mean curvature flow in $(N^3, g)$, then its associated Brakke flow is uniquely given by $\mu_t = \cH^2_g \llcorner \cM_{\reg, t}$ for every $t \in I$. Moreover, for every compact $[t_1, t_2] \subset I$ (including endpoints in $\partial I \cap I$, which belong to $\cT_\reg$ by Definition~\ref{def:almost-reg}(1)) and every $u \in C_c^1(N^3 \times [t_1, t_2])$, the map $t \mapsto \int_{N^3} u(\cdot, t)\, d\mu_t$ is continuous and obeys exact equality:
\begin{equation}\label{eq:brakke-exact}
  \left.\int_{N^3} u(\cdot, t)\, d\mu_t \right|_{t=t_1}^{t=t_2}
  = \int_{t_1}^{t_2} \int_{N^3} \Big(\dtamb u + \langle \nabla^g u, H_g \rangle_g - u |H_g|_g^2\Big)\, d\mu_t\, dt.
\end{equation}
In particular, taking $u \equiv 1$ on a neighborhood of the compact slab $\cM_{[t_1, t_2]}$ yields exact area monotonicity:
\begin{equation}\label{eq:area-mono}
  \cH^2_g(\cM_{\reg, t_2}) + \int_{t_1}^{t_2} \int_{\cM_{\reg, t}} |H_g|_g^2\, d\cH^2_g\, dt = \cH^2_g(\cM_{\reg, t_1}).
\end{equation}
\end{lemma}

The proof of Lemma~\ref{lem:brakke-exact} is given in Appendix~\ref{app:setup}.

\subsection{Exact Pointwise Conjugate-Heat Supersolution Kernel and Cutoff Young Absorption}\label{subsec:supersol}

Fix any point $x_0 \in N^3$ and time $t_0 \in \bR$. On $B_g(x_0, r_0)$ (where $K_0 r_0^2 \le \frac{1}{100}$ by~\eqref{eq:r0}), write $r(x) := d_g(x, x_0)$ and define
\begin{equation}\label{eq:f-def}
  f(r) := r^2 - K_0 r^4.
\end{equation}
For $t < t_0$, write $\tau := t_0 - t > 0$ and define the \emph{curved supersolution kernel} on $B_g(x_0, r_0) \times (-\infty, t_0)$ by
\begin{equation}\label{eq:w-def}
  w_{(x_0, t_0)}(x, t) := \frac{1}{4\pi\tau}\exp\!\left(-\frac{f(r(x))}{4\tau} + C_3 K_0 \tau\right), \qquad C_3 := 16.
\end{equation}
Note that on $B_g(x_0, r_0)$, $0.99 r^2 \le f(r) \le r^2$ and $1.96 r \le f'(r) \le 2r$, and the vector field $f'(r)\partial_r = (1 - 2K_0 r^2)\nabla^g(r^2)$ extends smoothly across $r = 0$ (where it vanishes). Fix once and for all a smooth nonincreasing cutoff $\phi \in C_c^\infty([0, 1); [0, 1])$ with $\phi \equiv 1$ on $[0, 1/2]$ and $\phi \equiv 0$ on $[3/4, 1)$; such a cutoff exists with $|\phi'| \le 10$ and $|\phi''| \le 200$. Define
\begin{equation}\label{eq:psi-def}
  \psi_{x_0}(x) := \phi\!\left(\frac{r(x)}{r_0}\right)^4.
\end{equation}
Then $\psi_{x_0} \equiv 1$ on $B_g(x_0, r_0/2)$, $\supp\psi_{x_0} \subset \overline{B}_g(x_0, \frac{3}{4} r_0) \Subset B_g(x_0, r_0)$, and everywhere on $B_g(x_0, r_0)$ (extending $|\nabla^g \psi_{x_0}|_g^2/\psi_{x_0} = 16 r_0^{-2}\phi^2(\phi')^2$ continuously by $0$ where $\psi_{x_0} = 0$),
\begin{equation}\label{eq:psi-deriv}
  \frac{|\nabla^g \psi_{x_0}|_g^2}{\psi_{x_0}} \le \frac{1600}{r_0^2}, \qquad
  |\nabla^g \psi_{x_0}|_g \le \frac{40}{r_0}, \qquad
  |\Hess_g \psi_{x_0}|_g \le \frac{C_\phi}{r_0^2},
\end{equation}
for a universal constant $C_\phi < \infty$ (using~\eqref{eq:hess-comp} for $\Hess_g r$ on $A_g(x_0, r_0/2, r_0)$).

\begin{proposition}[Exact pointwise conjugate-heat supersolution and scale-invariant cutoff absorption]\label{prop:supersol}
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}, and fix $(x_0, t_0) \in N^3 \times \bR$. Write $V_{(x_0, t_0)}(x, t) := \frac{f'(r)\partial_r^\perp}{4\tau} = \frac{(1 - 2K_0 r^2) r \partial_r^\perp}{2(t_0 - t)}$ on $\cM_{\reg, <t_0} \cap B_g(x_0, r_0)$. Then pointwise everywhere on $\cM_{\reg, <t_0} \cap B_g(x_0, r_0)$:
\begin{enumerate}
  \item \emph{(Pointwise supersolution without cutoff)}
  \begin{equation}\label{eq:w-super}
    \Boxgs w_{(x_0, t_0)} \ge \big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)} \ge 0.
  \end{equation}
  \item \emph{(Scale-invariant cutoff Young absorption---zero $H_g$ or $A_M$ leak)} There exists a universal constant $C_\cut \ge 1$ (independent of $r_0$ and $(N^3, g)$) such that for all $\tau = t_0 - t \in (0, r_0^2]$, pointwise everywhere on $\cM_{\reg, t}$ (interpreting $\psi_{x_0} w_{(x_0, t_0)} \equiv 0$ outside $B_g(x_0, r_0)$),
  \begin{equation}\label{eq:psi-w-super}
    \Boxgs\big(\psi_{x_0} w_{(x_0, t_0)}\big)
    \ge \frac{1}{2}\psi_{x_0}\big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}
        - \frac{C_\cut}{\tau^2}\exp\!\left(-\frac{r_0^2}{20\tau}\right)\mathbf{1}_{A_g(x_0, r_0/2, r_0)}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For any smooth ambient function $w(x, t)$ restricted to $\cM_\reg$, $\dt w = \dtamb w + \langle \nabla^g w, H_g\rangle_g$ and $\Delta_{M_t} w = \sum_{a=1}^2 \Hess_g w(e_a, e_a) + \langle \nabla^g w, H_g\rangle_g$ for any $g$-orthonormal basis $\{e_1, e_2\}$ of $T_x \cM_{\reg, t}$, hence
\begin{equation}\label{eq:boxstar-ambient}
  \Boxgs w = -\dtamb w - \sum_{a=1}^2 \Hess_g w(e_a, e_a) - 2\langle \nabla^g w, H_g\rangle_g + |H_g|_g^2 w.
\end{equation}
For $w = w_{(x_0, t_0)}$, we have $-\dtamb w = (-\frac{1}{\tau} + \frac{f(r)}{4\tau^2} + 16 K_0) w$, $\nabla^g w = -\frac{f'(r)}{4\tau} w\,\partial_r$, and $\Hess_g w(e_a, e_a) = (\frac{(f'(r))^2}{16\tau^2}\langle\partial_r, e_a\rangle_g^2 - \frac{1}{4\tau}\Hess_g f(e_a, e_a)) w$. Completing the square on $-2\langle \nabla^g w, H_g\rangle_g + |H_g|_g^2 w = w(|H_g + V_{(x_0,t_0)}|_g^2 - \frac{(f'(r))^2}{16\tau^2}|\partial_r^\perp|_g^2)$ and using $\sum_{a=1}^2 \langle \partial_r, e_a\rangle_g^2 + |\partial_r^\perp|_g^2 = 1$ yields the exact identity
\begin{equation}\label{eq:boxstar-exact}
  \frac{\Boxgs w}{w}
  = \big|H_g + V_{(x_0, t_0)}\big|_g^2
    + \frac{4 f(r) - (f'(r))^2}{16\tau^2} + 16 K_0
    + \frac{1}{4\tau}\left(\sum_{a=1}^2 \Hess_g f(e_a, e_a) - 4\right).
\end{equation}
On $B_g(x_0, r_0)$ we have $K_0 r^2 \le K_0 r_0^2 \le \frac{1}{100}$:
\begin{itemize}
  \item $4f(r) - (f'(r))^2 = 12 K_0 r^4 - 16 K_0^2 r^6 \ge 11.84 K_0 r^4 \ge 8 K_0 r^4$, so $\frac{4f - (f')^2}{16\tau^2} \ge \frac{K_0 r^4}{2\tau^2}$.
  \item By~\eqref{eq:hess-comp}, $\sum_{a=1}^2 \Hess_g(r^2)(e_a, e_a) \ge 4 - 2K_0 r^2$, while $\Hess_g(r^4) = 2r^2 \Hess_g(r^2) + 8r^2 dr \otimes dr$ obeys $\sum_{a=1}^2 \Hess_g(r^4)(e_a, e_a) \le 2r^2(4 + 2K_0 r^2) + 8r^2 \le 16.04 r^2$. Hence $\sum_{a=1}^2 \Hess_g f(e_a, e_a) - 4 \ge -18.04 K_0 r^2 \ge -20 K_0 r^2$, so $\frac{1}{4\tau}(\sum_{a=1}^2 \Hess_g f(e_a, e_a) - 4) \ge -\frac{5 K_0 r^2}{\tau}$.
  \item By AM--GM, $\frac{K_0 r^4}{2\tau^2} + 16 K_0 \ge 4\sqrt{2}\, K_0 \frac{r^2}{\tau} \ge 5 K_0 \frac{r^2}{\tau}$.
\end{itemize}
Substituting into~\eqref{eq:boxstar-exact} proves~\eqref{eq:w-super}.

(2) Since $\dtamb \psi_{x_0} \equiv 0$, we have $\dt \psi_{x_0} = \langle \nabla^g \psi_{x_0}, H_g\rangle_g$ and $\Delta_{M_t} \psi_{x_0} = \sum_{a=1}^2 \Hess_g \psi_{x_0}(e_a, e_a) + \langle \nabla^g \psi_{x_0}, H_g\rangle_g$, so
\begin{equation}\label{eq:boxstar-prod}
  \Boxgs(\psi_{x_0} w)
  = \psi_{x_0} \Boxgs w - 2\langle \nabla^g \psi_{x_0}, H_g\rangle_g w
    - \left(\sum_{a=1}^2 \Hess_g \psi_{x_0}(e_a, e_a)\right) w
    - 2\langle \nabla^{M_t} \psi_{x_0}, \nabla^{M_t} w\rangle_g.
\end{equation}
Write $H_g = (H_g + V_{(x_0,t_0)}) - V_{(x_0,t_0)}$ in the second term and apply Young's inequality on $\{\psi_{x_0} > 0\}$:
\[
  -2\langle \nabla^g \psi_{x_0}, H_g + V_{(x_0, t_0)}\rangle_g w
  \ge -\frac{1}{2}\psi_{x_0}\big|H_g + V_{(x_0, t_0)}\big|_g^2 w - 2\frac{|\nabla^g \psi_{x_0}|_g^2}{\psi_{x_0}} w.
\]
The first term absorbs into $\psi_{x_0} \Boxgs w$ via~\eqref{eq:w-super}. Every remaining term in~\eqref{eq:boxstar-prod} vanishes outside $A_g(x_0, r_0/2, r_0)$, where $|V_{(x_0, t_0)}|_g \le \frac{r_0}{2\tau}$, $|\nabla^{M_t} w|_g \le |\nabla^g w|_g \le \frac{r_0}{2\tau} w$, and by~\eqref{eq:psi-deriv} and $\tau \le r_0^2$ (so $r_0^{-2} \le \tau^{-1}$),
\[
  2\frac{|\nabla^g \psi_{x_0}|_g^2}{\psi_{x_0}} + 2|\nabla^g \psi_{x_0}|_g \frac{r_0}{2\tau}
  + 2|\Hess_g \psi_{x_0}|_g + 2|\nabla^g \psi_{x_0}|_g \frac{r_0}{2\tau}
  \le \frac{C}{r_0^2} + \frac{160}{\tau} \le \frac{C'}{\tau}.
\]
Finally, on $A_g(x_0, r_0/2, r_0)$ we have $K_0 r^2 \le \frac{1}{100}$ and $16 K_0 \tau \le 0.16$, so $\frac{f(r)}{4\tau} \ge \frac{99}{100}\frac{r_0^2}{16\tau} > \frac{r_0^2}{20\tau}$ and hence $w_{(x_0, t_0)}(x, t) \le \frac{e^{0.16}}{4\pi\tau} e^{-r_0^2/(20\tau)}$. Multiplying by $\frac{C'}{\tau}$ proves~\eqref{eq:psi-w-super} with universal $C_\cut := \max\{1, \frac{e^{0.16}}{4\pi} C'\}$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{figures/fig2_quartic_kernel.pdf}
\caption{Dimensionless lower bound $\mathcal{D}(x) \le K_0^{-1}(\Boxgs w / w - |H_g + V|^2)$ (for $K_0 > 0$) versus scaled geodesic distance $x = r/\sqrt{\tau}$ on $B_g(x_0, r_0)$ (Proposition~\ref{prop:supersol}). Both the ordinary and constant-shifted geodesic Gaussians violate supersolution positivity for large $r/\sqrt{\tau}$, whereas the quartically deformed kernel $w_{(x_0, t_0)}$ stays strictly positive with global minimum $\mathcal{D}(\sqrt{5}) = 7/2$.}
\label{fig:quartic}
\end{figure}
\subsection{Dimensionless Scale-Invariant Monotone Curved Gaussian Area}\label{subsec:mono}

Let $\cM \subset N^3 \times I$ be a bounded almost-regular mean curvature flow in $(N^3, g)$ with finite area ceiling $\cA_0 := \sup_{t \in I} \cH^2_g(\cM_{\reg, t}) < \infty$ (for $I = [0, T)$ starting from $M_0$,~\eqref{eq:area-mono} gives $\cA_0 = \cH^2_g(M_0)$). For every $(x_0, t_0) \in N^3 \times \bR$ and every $\tau \in (0, r_0^2]$ with $t_0 - \tau \in I$, define the localized curved Gaussian area and its dimensionless, scale-invariant monotone completion:
\begin{align}
  \Thtil_{(x_0, t_0)}(\tau) &:= \int_{\cM_{\reg, t_0 - \tau}} \psi_{x_0}(x)\, w_{(x_0, t_0)}(x, t_0 - \tau)\, d\cH^2_g(x), \label{eq:thtil-def}\\
  \Thhat_{(x_0, t_0)}(\tau) &:= \Thtil_{(x_0, t_0)}(\tau) + C_\mon\,\cA_0\, r_0^{-2}\exp\!\left(-\frac{r_0^2}{25\tau}\right), \qquad C_\mon := 25 C_\cut. \label{eq:thhat-def}
\end{align}
We denote the global curved Gaussian area ceiling of $\cM$ by
\[
  \Thhat(\cM) := \sup\Big\{\Thhat_{(x_0, t_0)}(\tau) : (x_0, t_0) \in N^3 \times \bR,\; 0 < \tau \le r_0^2,\; t_0 - \tau \in I\Big\}.
\]

\begin{proposition}[Scale-invariant curved monotonicity and non-circular global ceiling]\label{prop:mono}
Let $\cM \subset N^3 \times I$ be a bounded almost-regular mean curvature flow in $(N^3, g)$ with area ceiling $\cA_0 < \infty$.
\begin{enumerate}
  \item \emph{(Exact monotonicity with drift dissipation and strict tail increment)} For every $(x_0, t_0) \in N^3 \times \bR$ and all $0 < \tau_1 < \tau_2 \le r_0^2$ with $[t_0 - \tau_2, t_0 - \tau_1] \subset I$,
  \begin{align}
    \Thhat_{(x_0, t_0)}(\tau_2) - \Thhat_{(x_0, t_0)}(\tau_1)
    &\ge \frac{1}{2}\int_{t_0 - \tau_2}^{t_0 - \tau_1}\int_{\cM_{\reg, t}} \psi_{x_0}\big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}\, d\cH^2_g\, dt \nonumber\\
    &\qquad + \frac{1}{200}\, C_\mon\,\cA_0\, r_0^{-2}\Big(e^{-r_0^2/(25\tau_2)} - e^{-r_0^2/(25\tau_1)}\Big) \ge 0. \label{eq:theta-mon}
  \end{align}
  \item \emph{(Exact small-scale limit and parabolic rescaling invariance)} For $(x_0, t_0) \in N^3 \times (\overline{I} \setminus \{\inf I\})$, $\lim_{\tau \downarrow 0} \Thhat_{(x_0, t_0)}(\tau) = \Theta_g(\cM, (x_0, t_0))$ (the Huisken Gaussian density in geodesic normal coordinates). Under any parabolic rescaling $(N^3, g, r_0, t, \tau) \mapsto (N^3, \lambda^2 g, \lambda r_0, \lambda^2(t - t_*), \lambda^2 \tau)$ ($\lambda > 0$, $t_* \in \bR$), $\Thhat_{(x_0, \lambda^2(t_0 - t_*))}^{\lambda(\cM - t_*)}(\lambda^2 \tau) = \Thhat_{(x_0, t_0)}^{\cM}(\tau)$ identically; moreover, along any blow-up sequence $\cM_i$ with uniform local area-ratio bound~\eqref{eq:area-ratio} whose associated Brakke flows $(\mu^i_t)$ converge weakly at every time-slice $\mu^i_t \rightharpoonup \mu^\infty_t$ in pointed geodesic normal coordinates (as supplied by Lemma~\ref{lem:brakke-compact}) to a Euclidean flow $\cM_\infty$, if the additive tail $C_\mon \cA_{0, i} r_{0, i}^{-2} e^{-r_{0, i}^2/(25\tau)} \to 0$ (automatic for any blow-up of a fixed flow where $\cA_{0, i} r_{0, i}^{-2} = \cA_0 r_0^{-2}$ is constant and $r_{0, i} \to \infty$, and also for varying flows satisfying $\Thhat^{\cM_i}(\tau_{0, i}) \le A$ at scales $\tau_{0, i}/\tau \to \infty$ as in~\eqref{eq:tail-decay}), then $\Thhat^{\cM_i}_{(y, s)}(\tau) \to \Theta^{\bR^3}_{(y, s)}(\cM_\infty, \tau)$ for all $(y, s)$ and $\tau > 0$ with $s - \tau$ in the limit time interval. In particular, in any such blow-up limit with $\Thhat(\cM_i) \le A$, the nonnegative additive tail can be dropped to yield $\Theta^{\bR^3}_{(y, s)}(\cM_\infty, \tau) \le \liminf_{i\to\infty} \Thtil^{\cM_i}_{(y, s)}(\tau) \le A$ unconditionally (without requiring $\cA_{0, i} r_{0, i}^{-2}$ to be uniformly bounded).
  \item \emph{(Non-circular global ceiling and local area-ratio bound)} If $I = [0, T)$ ($0 < T < \infty$) and $\cM$ starts from a smooth compact embedded surface $M_0 \subset N^3$, there exists $A_0 = A_0(M_0, r_0, r_{\mathrm{inj}}, K_0) < \infty$ (depending continuously on $M_0$ in $C^2$, independent of $T$) such that
  \begin{equation}\label{eq:theta-ceil}
    \Thhat_{(x_0, t_0)}(\tau) \le A_0
    \qquad \forall\, (x_0, t_0) \in N^3 \times (0, T + r_0^2),\; \tau \in (0, \min\{t_0, r_0^2\}] \text{ with } t_0 - \tau \in [0, T),
  \end{equation}
  so in particular $\Thhat(\cM) \le A_0$, and consequently for every $x \in N^3$, $t \in [0, T)$, and $\rho \in (0, r_0/2]$,
  \begin{equation}\label{eq:area-ratio}
    \cH^2_g\big(\cM_{\reg, t} \cap B_g(x, \rho)\big) \le 4\pi e^{1/4} A_0\, \rho^2.
  \end{equation}
  More generally, for any bounded almost-regular flow $\cM \subset N^3 \times I$ with $\Thhat(\cM) \le A$,~\eqref{eq:area-ratio} holds with $A$ in place of $A_0$ for every $x \in N^3$, $t \in I$, and $\rho \in (0, r_0/2]$.
\end{enumerate}
\end{proposition}

The proof of Proposition~\ref{prop:mono} is given in Appendix~\ref{app:setup}.

For any bounded almost-regular flow $\cM \subset N^3 \times [0, T)$ starting from $M_0$, we fix non-circularly
\begin{equation}\label{eq:global-A}
  A := \max\big\{A_0,\; \genus(\cM),\; 10^4\big\} < \infty,
\end{equation}
which depends only on $(M_0, \genus(\cM), r_0, r_{\mathrm{inj}}, K_0)$ (continuously in $M_0$ in $C^2$, independently of $T$) and is fixed prior to all subsequent small-scale thresholds.

\subsection{Local Gauss--Bonnet and Curved Limit Regularity}\label{subsec:limit-summary}

To analyze blow-up limits in the local-scale induction of Section~\ref{sec:overview}, Appendix~\ref{subsec:ilmanen} establishes three curved regularity tools from Proposition~\ref{prop:mono} and Gauss--Bonnet:
(i)~a curved local Gauss--Bonnet bound controlling $\int_{B_g(x_0, R/2)} |A_g|_g^2\, d\cH^2_g$ by $2\int_{B_g(x_0, R)} |H_g|_g^2\, d\cH^2_g + C(A)$ on every regular slice and yielding a logarithmic spacetime $|A_g|^2$ bound (Lemma~\ref{lem:ilmanen-A2});
(ii)~intrinsic curved-metric unit-regular Brakke compactness passing curved blow-ups to Euclidean Brakke flows without ambient Nash embeddings (Lemma~\ref{lem:brakke-compact}); and
(iii)~a curved limit-regularity lemma showing that blow-ups with vanishing mean curvature or vanishing shrinker defect converge smoothly to flat planes, finite-total-curvature minimal surfaces, or smooth shrinkers (Lemma~\ref{lem:curved-213}).
\section{Evolution of the Separation Function via Two-Point Jacobi BVP}\label{sec:sep}

Because the capped local scale $\rloc$ is only Lipschitz in space and $\frac{1}{2}$-H\"older in time, it obeys no direct differential inequality under $\Boxg$. Following Bamler--Kleiner~\cite{BK24}, we instead track the sheet separation function $s(x, t) \ge \rloc(x, t)$: wherever $s$ is realized between smooth transverse sheets, it satisfies $\Boxg \log s \ge -2K_0$ in the viscosity sense, supplying the monotonicity input needed for the local-scale induction in Section~\ref{sec:overview}.
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}.

\begin{definition}[Curved separation function $s$ and good points]\label{def:sep}
For $(x, t) \in \cM$, define the separation $s(x, t) \in [0, \infty]$ to be the infimum over all $r > 0$ such that $\cM_t \cap B_g(x, r)$ is disconnected. We call $(x, t) \in \cM$ \emph{good}, written $(x, t) \in \cM_\good$, if:
\begin{enumerate}
  \item $0 < r := s(x, t) < r_0$;
  \item the closure of $\cM_t \cap B_g(x, r)$ is contained in $\cM_{\reg, t}$;
  \item for every $r' \in (0, r]$, the geodesic sphere $S_g(x, r')$ intersects $\cM_{\reg, t}$ transversely at every point of $\overline{\cM_t \cap B_g(x, r)}$.
\end{enumerate}
Note that by Definition~\ref{def:rloc}(4), $s(x, t) \ge \rloc(x, t)$ everywhere on $\cM$.
\end{definition}

\begin{lemma}[Regularity of $s$ on $\cM_\good$]\label{lem:sep-reg}
\begin{enumerate}[label=(\alph*)]
  \item $\cM_\good \subset \cM$ is backward open: for every $(x, t) \in \cM_\good$ there exists $\varepsilon > 0$ with $P_g^-(x, t, \varepsilon) \cap \cM \subset \cM_\good$.
  \item $s$ is lower semicontinuous at every point of $\cM_\good$ (along all sequences in $\cM$ approaching $\cM_\good$).
  \item $s|_{\cM_\good}$ is jointly left-continuous in spacetime (meaning $s(x_i, t_i) \to s(x, t)$ whenever $(x_i, t_i) \to (x, t)$ in $\cM_\good$ with $t_i \le t$).
  \item For each $t \in I$, $s(\cdot, t)$ is locally $1$-Lipschitz with respect to $d_g$ on $\cM_{\good, t}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $s(x, t) < r_0 < \frac{1}{4}\inj(N^3, g)$, geodesic spheres $S_g(x', r'')$ vary smoothly in $(x', r'')$ for $r'' \in (0, s(x, t) + \varepsilon)$ and $x'$ near $x$. Every step of~\cite[Lemma~3.2]{BK24} uses only openness of transversality, compactness of $\overline{B}_g(x, r)$, the triangle inequality for $d_g$, and weak-set-flow avoidance against small shrinking geodesic spheres (which ensures that if $z \in \cM_t$ and $t_i \uparrow t$, then $B_g(z, \delta) \cap \cM_{t_i} \neq \emptyset$ for all large $i$). In particular, choosing $z \in \cM_t \setminus \overline{U}$ at distance $s(x, t) < r_0$ from $x$ (where $U \subset \cM_\reg$ is a sufficiently thin relatively compact collar neighborhood of $\overline{\cM_t \cap B_g(x, s(x, t))}$), avoidance gives points $z_i \in \cM_{t_i} \setminus U$ converging to $z$ as $(x_i, t_i) \to (x, t)$ with $t_i \le t$, yielding backward upper semicontinuity $\limsup s(x_i, t_i) \le s(x, t) < r_0$ and preserving the upper cap $s < r_0$ in~(a).
\end{proof}

\begin{lemma}[Curved barrier velocity inequality]\label{lem:barrier-vel}
Let $\cM \subset N^3 \times (-T, 0]$ ($T > 0$) be a weak set flow in $(N^3, g)$, and let $\{F_t : \Sigma \to N^3\}_{t \in (-T, 0]}$ be a smooth family of embeddings of a closed surface $\Sigma$ bounding a smoothly varying family of compact smooth domains $D_t \subset N^3$ ($\partial D_t = \Sigma_t := F_t(\Sigma)$) such that $D_t \cap \cM_t = \emptyset$ for all $t \in (-T, 0)$, and $y = F_0(\bar{y}) \in \Sigma_0 \cap \cM_0$. Let $H_y, \partial_t F_0(\bar{y}), N_y$ be the mean curvature vector, velocity, and outward unit normal (pointing out of $D_0$) of $\Sigma_0$ at $y$. Then $\langle \partial_t F_0(\bar{y}), N_y\rangle_g \ge \langle H_y, N_y\rangle_g$.
\end{lemma}

\begin{proof}
Identical to~\cite[Lemma~3.5]{BK24}, using classical short-time existence and smooth dependence on initial data for mean curvature flow in $(N^3, g)$, weak-set-flow avoidance in $(N^3, g)$, and normal exponential graphs over $\Sigma_0$.
\end{proof}

\begin{theorem}[Curved separation evolution inequality]\label{thm:sep-evol}
Let $\cM \subset N^3 \times I$ be a weak set flow in a smooth Riemannian three-manifold $(N^3, g)$ (writing $n = 2$ for the hypersurface dimension) satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}. Then in the viscosity sense on $\cM_\good \cap (N^3 \times (I \setminus \{\inf I\}))$ (i.e.\ at every good point admitting a nonempty past time neighborhood in $I$):
\begin{equation}\label{eq:sep-evol}
  \Boxg \log s \ge -n K_0 = -2 K_0.
\end{equation}
More generally, if $\Sec_g \ge -K_{\min}$ ($K_{\min} \ge 0$), then $\Boxg \log s \ge -n K_{\min}$ on $\cM_\good \cap (N^3 \times (I \setminus \{\inf I\}))$; in particular, if $\Sec_g \ge 0$, then $\Boxg \log s \ge 0$ with zero curvature error.
\end{theorem}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{figures/fig3_jacobi_bvp.pdf}
\caption{Geometric mechanism of Theorem~\ref{thm:sep-evol}. (a)~Naive parallel pushforward along the minimizing geodesic $\gamma : [0, 1] \to N^3$ distorts the barrier metric $(g^{\Sigma_0})_{ij}(z)$ by $O(K_0 s^2)$ and introduces uncontrolled $|\Hess u|$ and $|A_{\cM_0}|$ terms. (b)~Prescribing the terminal orthonormal frame $J_i^\perp(1) = E_i(1)$ via the two-point Jacobi boundary value problem makes $(g^{\Sigma_0})_{ij}(z) = \delta_{ij}$ exact and cancels all derivative terms via Synge's second variation.}
\label{fig:jacobi}
\end{figure}
\begin{proof}
Fix $(x_0, t_0) \in \cM_\good$ with $t_0 > \inf I$, and set $r_s := s(x_0, t_0) \in (0, r_0)$. Shifting time so $t_0 = 0$ (so the shifted time interval contains a nonempty past neighborhood $(-\delta_1, 0]$) and parabolically rescaling by $\tilde{g} := r_s^{-2} g$ (and time by $r_s^{-2}$), we obtain $\tilde{s}(x_0, 0) = 1$, $\inj(N, \tilde{g}) \ge 8$, and
\begin{equation}\label{eq:sep-kappa}
  |\Sec_{\tilde{g}}| \le \kappa := K_0 r_s^2 \le \frac{1}{100}.
\end{equation}
Since $\Boxg = r_s^{-2} \Box_{\tilde{g}}$ and $\log \tilde{s} = \log s - \log r_s$, it suffices to prove at $(x_0, 0)$ in the viscosity sense that
\begin{equation}\label{eq:sep-rescaled}
  \Box_{\tilde{g}} \log \tilde{s} \ge -n\kappa.
\end{equation}

By Definition~\ref{def:sep}, there exist a sufficiently thin relatively compact open collar neighborhood $U \subset \cM_\reg$ of $\overline{\cM_0 \cap B_{\tilde{g}}(x_0, 1)}$ and $r' > 1$ such that for all $(x, t)$ sufficiently close to $(x_0, 0)$ and all $r'' \in (0, r')$, $U \cap \cM_t \cap B_{\tilde{g}}(x, r'')$ is connected with closure in $U$. Choose $z \in \cM_0 \setminus U$ minimizing $d_{\tilde{g}}(x_0, \cdot)$, so $d_{\tilde{g}}(x_0, z) = 1$; note $z \notin \overline{U}$ because transversality at $r'' = 1$ gives $\overline{U} \cap \cM_0 \cap \overline{B}_{\tilde{g}}(x_0, 1) \subset U$. Since $1 < \inj(N, \tilde{g})$, there is a unique unit-speed minimizing $\tilde{g}$-geodesic $\gamma : [0, 1] \to N^3$ from $\gamma(0) = x_0$ to $\gamma(1) = z$.

Choose a $\tilde{g}$-orthonormal basis $\{e_1, \dots, e_n\}$ of $T_{x_0} \cM_0$ and a unit normal $\nu \in (T_{x_0} \cM_0)^\perp$ such that
\begin{equation}\label{eq:gamma0-decomp}
  \dot{\gamma}(0) = (\sin\theta)\, e_n + (\cos\theta)\, \nu \qquad \text{for some } \theta \in \left[0, \frac{\pi}{2}\right].
\end{equation}
Set $E_i(0) := e_i$ ($1 \le i \le n - 1$) and $E_n(0) := (\cos\theta)\, e_n - (\sin\theta)\, \nu$, and parallel-transport the $\tilde{g}$-orthonormal basis $\{E_1(0), \dots, E_n(0), \dot{\gamma}(0)\}$ along $\gamma$ to obtain a parallel orthonormal frame $\{E_1(\sigma), \dots, E_n(\sigma), \dot{\gamma}(\sigma)\}_{\sigma \in [0, 1]}$.

Let $v \in C^\infty(W)$ be a smooth viscosity test function on a neighborhood $W \subset \cM_{\reg, \le 0}$ of $(x_0, 0)$ with $v \le \log \tilde{s}$ on $W$ and $v(x_0, 0) = 0$. Suppose by contradiction that $\Box_{\tilde{g}} v(x_0, 0) < -n\kappa$. Set $u := e^v$, so $u \le \tilde{s}$ on $W$, $u(x_0, 0) = 1$, and
\begin{equation}\label{eq:sep-contra}
  \big(\Box_{\tilde{g}} u + |\nabla^{\cM_0}_{\tilde{g}} u|_{\tilde{g}}^2\big)(x_0, 0) = (\Box_{\tilde{g}} v)(x_0, 0) < -n\kappa.
\end{equation}
Replacing $u$ by $u + \delta t$ for sufficiently small $\delta > 0$ preserves~\eqref{eq:sep-contra} and ensures $u(\cdot, t) < \tilde{s}(\cdot, t)$ for all $t < 0$ in $W$.

\smallskip
\noindent\textbf{Step 1 (First derivatives via Gauss's Lemma).}
For $x \in \cM_0$ near $x_0$, $u(x, 0) \le \tilde{s}(x, 0) \le d_{\tilde{g}}(x, z)$ with equality at $x_0$. By the first variation of arc length (Gauss's Lemma), $\nabla^{\cM_0}_{\tilde{g}} u(x_0, 0) = -\dot{\gamma}(0)^\top = -(\sin\theta) e_n$, so
\begin{equation}\label{eq:sep-grad}
  \partial_1 u(x_0, 0) = \dots = \partial_{n-1} u(x_0, 0) = 0, \qquad
  \partial_n u(x_0, 0) = -\sin\theta, \qquad
  |\nabla^{\cM_0}_{\tilde{g}} u(x_0, 0)|_{\tilde{g}}^2 = \sin^2\theta.
\end{equation}

\smallskip
\noindent\textbf{Step 2 (Two-point Jacobi BVP and barrier family).}
Because $|\Sec_{\tilde{g}}| \le \kappa \le \frac{1}{100}$ and $\mathrm{length}(\gamma) = 1 < \frac{\pi}{\sqrt{\kappa}}$, $\gamma([0, 1])$ has no conjugate points. For each $i \in \{1, \dots, n\}$, there exists a unique normal Jacobi field $J_i^\perp(\sigma) \perp \dot{\gamma}(\sigma)$ along $\gamma$ (solving $D_\sigma^2 J_i^\perp + R_{\tilde{g}}(J_i^\perp, \dot{\gamma})\dot{\gamma} = 0$) satisfying the prescribed boundary conditions
\begin{equation}\label{eq:jacobi-bvp}
  J_i^\perp(0) = E_i(0),\; J_i^\perp(1) = E_i(1)\quad (1 \le i \le n - 1); \qquad
  J_n^\perp(0) = (\cos\theta)\, E_n(0),\; J_n^\perp(1) = E_n(1).
\end{equation}
Each initial covariant derivative $w_i := (J_i^\perp)'(0) \in T_{x_0} N^3$ satisfies $w_i \perp \dot{\gamma}(0)$. Choose a smooth unit vector field $V : W \to T N^3$ along $\cM_\reg$ ($|V|_{\tilde{g}} \equiv 1$) obeying
\begin{equation}\label{eq:V-init}
  V(x_0, 0) = \dot{\gamma}(0), \qquad \nabla^{\tilde{g}}_{e_i} V(x_0, 0) = w_i = (J_i^\perp)'(0) \quad (1 \le i \le n).
\end{equation}
(Existence is immediate in normal coordinates at $x_0$: take any smooth field $\tilde{V}$ with $\tilde{V}(x_0, 0) = \dot{\gamma}(0)$ and $\nabla^{\tilde{g}}_{e_i}\tilde{V}(x_0, 0) = w_i$, and set $V := \tilde{V}/|\tilde{V}|_{\tilde{g}}$; since $\langle w_i, \dot{\gamma}(0)\rangle_{\tilde{g}} = 0$, normalization leaves $\nabla^{\tilde{g}}_{e_i} V(x_0, 0) = w_i$ unchanged.)

Define $F : W \times \bR \to N^3$ and $\tilde{F}_t : W_t \to N^3$ by
\[
  F((x, t), r) := \exp_x^{\tilde{g}}\big(r\, V(x, t)\big), \qquad \tilde{F}_t(x) := F\big((x, t), u(x, t)\big).
\]
Since $|V|_{\tilde{g}} \equiv 1$, for all $(x, t) \in W$ with $t < 0$ and $\sigma \in [0, 1]$ we have $d_{\tilde{g}}(x, F((x, t), \sigma u(x, t))) \le \sigma u(x, t) < \tilde{s}(x, t)$. Because $F((x_0, 0), 1) = z \notin \overline{U}$, the exact argument of~\cite[Claim~3.11]{BK24} proves that $F((x, t), \sigma u(x, t)) \notin \cM_t$ for all $((x, t), \sigma)$ sufficiently close to $((x_0, 0), 1)$ with $t < 0$ and $\sigma \le 1$.

\smallskip
\noindent\textbf{Step 3 (Exact terminal orthonormality, normal velocity, and Synge second variation).}
For each $i \in \{1, \dots, n\}$, let $p_i(s) \in \cM_0$ be a unit-speed intrinsic geodesic with $p_i(0) = x_0$, $\dot{p}_i(0) = e_i$ (so $D_s^{\tilde{g}} \dot{p}_i(0) = \mathrm{II}_{\cM_0}(e_i, e_i)$), and set $c_i(s, \sigma) := \exp_{p_i(s)}^{\tilde{g}}(\sigma u(p_i(s), 0) V(p_i(s), 0))$. Its variation field $J_i(\sigma) := \partial_s c_i(0, \sigma)$ is a Jacobi field along $\gamma$ with $J_i(0) = e_i = \delta_{in}(\sin\theta)\dot{\gamma}(0) + J_i^\perp(0)$ and $D_\sigma J_i(0) = (\partial_i u(x_0, 0))\dot{\gamma}(0) + \nabla^{\tilde{g}}_{e_i} V(x_0, 0) = -\delta_{in}(\sin\theta)\dot{\gamma}(0) + (J_i^\perp)'(0)$. By uniqueness of Jacobi fields,
\begin{equation}\label{eq:jacobi-full}
  J_i(\sigma) = \delta_{in}(1 - \sigma)(\sin\theta)\,\dot{\gamma}(\sigma) + J_i^\perp(\sigma) \qquad \forall\, \sigma \in [0, 1].
\end{equation}
Evaluating at $\sigma = 1$ using~\eqref{eq:jacobi-bvp} yields $\partial_i \tilde{F}_0(x_0) = J_i(1) = E_i(1)$ ($1 \le i \le n$). Hence $\{\partial_1 \tilde{F}_0(x_0), \dots, \partial_n \tilde{F}_0(x_0)\} = \{E_1(1), \dots, E_n(1)\}$ is exact $\tilde{g}$-orthonormal and orthogonal to $\dot{\gamma}(1)$. Shrinking $W$, $\Sigma_t := \tilde{F}_t(W_t)$ is a smooth family of embedded hypersurfaces with $z = \tilde{F}_0(x_0) \in \Sigma_0$, outward unit normal $\dot{\gamma}(1)$ to the swept domain at $z$, and induced metric $(g^{\Sigma_0})_{ij}(z) = \delta_{ij}$ identically.

Let $p(t) \in \cM_t$ be the normal trajectory through $(x_0, 0)$ (so $\dot{p}(0) = H_{\cM_0}(x_0) = \langle H_{\cM_0}, \nu\rangle_{\tilde{g}} \nu$), and write $\partial_t \tilde{F}_0(x_0) := \frac{d}{dt}\big|_{t=0} \tilde{F}_t(p(t))$. Applying the first variation of arc length to $c_t(t, \sigma) := \exp_{p(t)}^{\tilde{g}}(\sigma u(p(t), t) V(p(t), t))$ of length $L(t) = u(p(t), t)$ and using~\eqref{eq:gamma0-decomp} gives identically
\begin{equation}\label{eq:sep-vel}
  \langle \partial_t \tilde{F}_0(x_0), \dot{\gamma}(1)\rangle_{\tilde{g}}
  = \dt u(x_0, 0) + (\cos\theta)\langle H_{\cM_0}, \nu\rangle_{\tilde{g}}.
\end{equation}

For each $i \in \{1, \dots, n\}$, the geodesic $\sigma \mapsto c_i(s, \sigma)$ has constant speed $u_i(s) := u(p_i(s), 0)$, so its energy $\cE_i(s) := \frac{1}{2} u_i(s)^2$ obeys $\cE_i''(0) = \Hess_{\cM_0} u(e_i, e_i) + (\partial_i u(x_0, 0))^2$. By Synge's exact second variation formula,
\[
  \cE_i''(0)
  = \left.\langle D_s^{\tilde{g}} \partial_s c_i(0, \sigma), \dot{\gamma}(\sigma)\rangle_{\tilde{g}}\right|_{\sigma=0}^{\sigma=1}
    + \int_0^1 \Big(|D_\sigma J_i(\sigma)|_{\tilde{g}}^2 - \langle R_{\tilde{g}}(J_i(\sigma), \dot{\gamma}(\sigma))\dot{\gamma}(\sigma), J_i(\sigma)\rangle_{\tilde{g}}\Big)\, d\sigma.
\]
By~\eqref{eq:jacobi-full}, $D_\sigma J_i(\sigma) = (\partial_i u(x_0, 0))\dot{\gamma}(\sigma) + (J_i^\perp)'(\sigma)$ (orthogonal sum), so $\int_0^1 |D_\sigma J_i|_{\tilde{g}}^2\, d\sigma = (\partial_i u(x_0, 0))^2 + \int_0^1 |(J_i^\perp)'|_{\tilde{g}}^2\, d\sigma$, while $R_{\tilde{g}}(\dot{\gamma}, \dot{\gamma}) \equiv 0$. Thus $(\partial_i u(x_0, 0))^2$ cancels identically from both sides! Summing over $i = 1, \dots, n$ using exact terminal orthonormality $(g^{\Sigma_0})_{ij}(z) = \delta_{ij}$ gives, with zero derivative or curvature error,
\begin{equation}\label{eq:sep-H}
  \langle H_{\Sigma_0}(z), \dot{\gamma}(1)\rangle_{\tilde{g}}
  = \sum_{i=1}^n \langle D_s^{\tilde{g}} \partial_s c_i(0, 1), \dot{\gamma}(1)\rangle_{\tilde{g}}
  = \Delta_{\cM_0} u(x_0, 0) + (\cos\theta)\langle H_{\cM_0}, \nu\rangle_{\tilde{g}} - \sum_{i=1}^n \cI(J_i^\perp, J_i^\perp),
\end{equation}
where $\cI(W, W) := \int_0^1 (|W'|_{\tilde{g}}^2 - \langle R_{\tilde{g}}(W, \dot{\gamma})\dot{\gamma}, W\rangle_{\tilde{g}})\, d\sigma$ is the index form of $\gamma$.

\smallskip
\noindent\textbf{Step 4 (Index Lemma and contradiction).}
Rounding the barrier domain $\{F((x, t), \sigma u(x, t)) : \sigma \in [1-\beta, 1]\}$ around $z$ (as in~\cite[p.~26]{BK24}) and applying Lemma~\ref{lem:barrier-vel} to~\eqref{eq:sep-vel}--\eqref{eq:sep-H} cancels $(\cos\theta)\langle H_{\cM_0}, \nu\rangle_{\tilde{g}}$ identically and gives
\begin{equation}\label{eq:sep-box-u}
  \Box_{\tilde{g}} u(x_0, 0) \ge -\sum_{i=1}^n \cI(J_i^\perp, J_i^\perp).
\end{equation}
Because $\gamma([0, 1])$ has no conjugate points, the Index Lemma states that each Jacobi field $J_i^\perp$ minimizes $\cI$ among all smooth normal vector fields along $\gamma$ sharing its endpoints~\eqref{eq:jacobi-bvp}. Comparing $J_i^\perp$ against $E_i(\sigma)$ ($1 \le i \le n - 1$) and $J_n^\perp$ against $W_n(\sigma) := (\cos\theta + \sigma(1 - \cos\theta)) E_n(\sigma)$ gives
\begin{align*}
  \cI(J_i^\perp, J_i^\perp) &\le \cI(E_i, E_i) = -\int_0^1 \Sec_{\tilde{g}}(E_i(\sigma), \dot{\gamma}(\sigma))\, d\sigma \qquad (1 \le i \le n - 1),\\
  \cI(J_n^\perp, J_n^\perp) &\le \cI(W_n, W_n) = (1 - \cos\theta)^2 - \int_0^1 (\cos\theta + \sigma(1 - \cos\theta))^2 \Sec_{\tilde{g}}(E_n(\sigma), \dot{\gamma}(\sigma))\, d\sigma.
\end{align*}
Since $0 \le \cos\theta + \sigma(1 - \cos\theta) \le 1$ and $\Sec_{\tilde{g}} \ge -\kappa$ (or $\ge -K_{\min} r_s^2$), summing over $i = 1, \dots, n$ yields $\sum_{i=1}^n \cI(J_i^\perp, J_i^\perp) \le (1 - \cos\theta)^2 + n\kappa$. Combining this with~\eqref{eq:sep-contra},~\eqref{eq:sep-grad}, and~\eqref{eq:sep-box-u} gives
\[
  -n\kappa > \big(\Box_{\tilde{g}} u + |\nabla^{\cM_0}_{\tilde{g}} u|_{\tilde{g}}^2\big)(x_0, 0)
  \ge \sin^2\theta - (1 - \cos\theta)^2 - n\kappa
  = 2\cos\theta(1 - \cos\theta) - n\kappa \ge -n\kappa,
\]
a contradiction. This proves~\eqref{eq:sep-rescaled} and hence~\eqref{eq:sep-evol}.
\end{proof}

\section{Local-Scale Induction and Deduction of the Main Theorems}\label{sec:overview}

We now show how the quartic supersolution kernel (Propositions~\ref{prop:supersol}--\ref{prop:mono}), the separation inequality (Theorem~\ref{thm:sep-evol}), and the limit-regularity tools of Appendix~\ref{subsec:ilmanen} combine to prove Theorem~\ref{thm:main-log} and yield Theorems~\ref{thm:compactness}--\ref{thm:uniqueness}. Full technical details appear in Appendices~\ref{sec:sec5}--\ref{sec:compactness-uniqueness}.

\subsection{Smoothed Local Scale and the Integral Bound on \texorpdfstring{$\rloc^{-2}$}{r\_loc\^{}\{-2\}}}\label{subsec:ov-int}

To blend $\log s$ with $\log \rloc$ under the heat operator $\Boxg$, Appendix~\ref{sec:smoothing} first constructs a spacetime smoothing $\trloc \in C^\infty(\cM_\reg)$ at scale $\sqrt{\zeta}\,\rloc$ satisfying $0.9\,\rloc \le \trloc \le 1.1\,\rloc$, $|\nabla^{\cM_t} \trloc|_g \le C_{\sm}$, and $|\nabla^2_{\cM_t}\trloc|_g, |\dt \trloc| \le C_{\sm}\,\trloc^{-1}$ (Lemma~\ref{lem:trloc}), together with a curved distributional integration-by-parts lemma for viscosity supersolutions $\Boxg u \ge -M_0$ against $\tilde{w} = \psi_{x_0} w_{(x_0, t_0)}$ (Lemma~\ref{lem:visc-dist}).

Next, we split the regular set into a \emph{model region} $\cM_\reg^{(\varepsilon, A)} \subset \cM_\reg$ (Definition~\ref{def:M-eps-A}) and its complement. A point $(x, t)$ lies in $\cM_\reg^{(\varepsilon, A)}$ if $\rloc(x, t) \le \varepsilon^2 \min\{r_0, K_0^{-1/2}\}$ and the rescaled flow in geodesic normal coordinates is $\varepsilon$-close either to a nontrivial stationary minimal surface $\Sigma \times \bR$ (with $\Theta(\Sigma), \genus(\Sigma) \le A$) or to a flat sheet where $\rloc$ is spatially nearly constant and $\Boxg \log \trloc > 0$ whenever $s \ge (1 + \varepsilon)\rloc$. By Lemma~\ref{lem:curved-213}, any point of small local scale that fails to lie in $\cM_\reg^{(\varepsilon, A)}$ must exhibit a definite local $L^2$ deviation of $|H_g + V|^2$ (Lemma~\ref{lem:local-L2}).

Setting $\cU_\reg := \cM_\reg \setminus \cl_{\cM_\reg}(\cM_\reg^{(\varepsilon/2, A)})$ and excluding the large-scale set $X^{t_0, \delta_*} := \{\rloc \ge \delta_* \sqrt{t_0 - t}\}$, a Vitali covering argument in $(N^3, g)$ converts that pointwise deviation into the Gaussian-area bound of Theorem~\ref{thm:integral-rloc}:
\[
  \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t}
  \int_{(\cU_\reg \setminus X^{t_0, \delta_*})_t \cap B_g(x_0, D\sqrt{t_0 - t})} \rloc^{-2}\, d\cH^2_g\, dt
  \le C(A, D, \varepsilon)\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big).
\]

\subsection{Dyadic Excess Recursion and the Proof of \texorpdfstring{Theorem~\ref{thm:main-log}}{Theorem 1.1}}\label{subsec:ov-main}

Given a scale parameter $a > 0$, we set $\sloc := \min\{\tfrac{1}{2} s,\; \trloc\}$ and define the nonpositive logarithmic ratios
\[
  u_1 := \min\!\left\{\log\frac{\sloc}{a},\, 0\right\}, \qquad
  u_2 := \min\!\left\{\log\frac{\trloc}{a},\, 0\right\},
\]
and blend them via a smooth cutoff $\eta : \cM_\reg \to [0, 1]$ (Lemma~\ref{lem:cutoff-eta}) into $u := (1 - \eta)u_1 + \eta u_2 \le 0$. We set $\eta \equiv 0$ on the good region where $\sloc$ obeys $\Boxg \log \sloc \ge -2K_0$ (Theorem~\ref{thm:sep-evol} and Lemma~\ref{lem:sloc-super}), and $\eta \equiv 1$ near $\cM_\sing$ and wherever $\rloc$ is controlled by minimal-surface models or Theorem~\ref{thm:integral-rloc}.

For $(x_0, t_0) \in N^3 \times (0, T]$ and $\tau = t_0 - t > 0$, we integrate $u$ against our localized kernel $\tilde{w} = \psi_{x_0} w_{(x_0, t_0)}$:
\[
  S_{(x_0, t_0), a}(\tau) := \int_{\cM_{\reg, t_0 - \tau}} \big((1 - \eta)u_1 + \eta u_2\big)\,\psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_0 - \tau)\, d\cH^2_g \le 0,
\]
and define the Gaussian-area-adjusted worst-case profile across basepoints at lag $\tau$ by
\[
  S_{t_0}(\tau) := \inf_{x_0 \in N^3} \Big(S_{(x_0, t_0), \sqrt{\tau}}(\tau) - C_4(A, R)\big(\Thhat_{(x_0, t_0)}(\tfrac{1}{2}\tau) + \Thhat_{(x_0, t_0)}(\tau) + \Thhat_{(x_0, t_0)}(2\tau)\big)\Big) \le 0.
\]
Testing Lemma~\ref{lem:visc-dist} against $\tilde{w}$ across $[\tau_1, \tau_2]$ and applying Proposition~\ref{prop:supersol}(2) produces two curved error terms beyond the flat calculation of~\cite{BK24}: the linear curvature drift $-2K_0 A(\tau_2 - \tau_1)$ from Theorem~\ref{thm:sep-evol}, and the cutoff annulus integral
\[
  \cE_\ann(x_0, t_0; \tau_1, \tau_2, a)
  := C_\cut \int_{t_0 - \tau_2}^{t_0 - \tau_1} (t_0 - t)^{-2} e^{-r_0^2/(20(t_0 - t))}
     \int_{\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)} |u|\, d\cH^2_g\, dt.
\]
Propositions~\ref{prop:single-step} and~\ref{prop:drop} yield the curved Bamler--Kleiner dichotomy across scales $\tau_1 < \tau_2$: either $\rloc \ge \delta\sqrt{\tau_1}$ throughout $B_g(x_0, R\sqrt{\tau_1}) \times [t_0 - \tau_2, t_0 - \tau_1]$ (which bounds $S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1)$ directly by $-C_5$), or else the drop $S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1) - S_{(x_0, t_0), \sqrt{\tau_2}}(\tau_2)$ is controlled by the Gaussian area drop, the drift $-2K_0 A(\tau_2 - \tau_1)$, and $-\cE_\ann$.

Here the third curved obstruction arises: covering $A_g(x_0, r_0/2, r_0)$ by $O((r_0/\sqrt{\tau})^3)$ balls of radius $\sqrt{\tau}$ bounds $\cE_\ann$ in terms of $\int_{\tau_1}^{\tau_2} (-S_{t_0}(\tau))\,\tau^{-5/2} e^{-r_0^2/(20\tau)}\, d\tau$, whereas Definition~\ref{def:almost-reg}(2) supplies only $S_{t_0} \in L^1_{\mathrm{loc}}$ and no a priori $L^\infty_\tau$ bound. We resolve this by averaging the excess above the geometric threshold $C_5$ over dyadic bands:
\[
  E_g(s) := \frac{1}{s}\int_s^{2s} \max\{0,\; -S_{t_0}(\tau) - C_5\}\, d\tau < \infty.
\]
Averaging the dichotomy of Proposition~\ref{prop:drop} with $\tau_2 = 2\tau_1$ over $\tau_1 \in [s, 2s]$ absorbs the annulus integral into $E_g(s)$ and $E_g(2s)$, yielding the linear dyadic recursion (Appendix~\ref{subsec:proof-main-log})
\[
  E_g(s) \le e^{4\varepsilon(s)} E_g(2s) + 4 C_5 \varepsilon(s) + 4 K_0 A s,
  \qquad \varepsilon(s) := C_{\mathrm{ann}}\left(\frac{r_0^2}{s}\right)^{3/2} e^{-r_0^2/(80s)}.
\]
Because $\sum_{k \ge 0} \varepsilon(2^{-k}\Delta) < \infty$ for a fixed macroscopic step size $\Delta = \Delta(A, r_0, \{\widetilde{K}_k\}) > 0$, iterating this recursion from $s_0 = \Delta$ bounds $E_g(2^{-k}\Delta)$ uniformly for all $k \ge 0$ purely from $E_g(\Delta)$. Finally, given any regular time $t_0 - \sigma_0$, choosing a chain of regular times $\sigma_0 < \sigma_1 < \cdots < \sigma_m \in [\Delta/2, 2\Delta]$ with $\sigma_{j+1}/\sigma_j \in [2, 3]$ and telescoping Proposition~\ref{prop:drop} upgrades the dyadic $L^1$ bound to a pointwise lower bound on $S_{t_0}(\sigma_0)$. Stepping across $O(T/\Delta)$ intervals of length $\Delta$ proves Theorem~\ref{thm:main-log}, and parabolic rescaling yields Corollary~\ref{cor:rescale-inv}.

\subsection{Deduction of \texorpdfstring{Theorems~\ref{thm:compactness}--\ref{thm:uniqueness}}{Theorems 1.2--1.5}}\label{subsec:ov-conseq}

We deduce the remaining main theorems sequentially in Appendix~\ref{sec:compactness-uniqueness}.
\begin{enumerate}
  \item \emph{Barriers and compactness (Theorem~\ref{thm:compactness}).} From Hessian comparison on $B_g(p, r_0)$, we prove curved empty-ball barriers, finite speed of propagation, and isolated dust extinction (Lemma~\ref{lem:barriers}). Combining Theorems~\ref{thm:main-log} and~\ref{thm:integral-rloc} rules out $\cM_{i,\reg}^{(\varepsilon, A)}$ and gives the uniform $L^1$ bound~\eqref{eq:L1-rloc} on $\rloc^{-2}$. Lower semicontinuity of $\rloc$, component-count control, and post-dust local smooth convergence then show that weak Brakke limits are almost-regular with local smooth multiplicity-one convergence at every regular time.
  \item \emph{Multiplicity one and separated ends (Theorem~\ref{thm:mult-one}).} Applying Theorem~\ref{thm:compactness}(1) to arbitrary blow-ups rules out higher multiplicity and nontrivial static minimal blow-ups $\Sigma \times \bR$. By~\cite{Bre16,CHHW22}, every backward tangent flow $\cS = \{(\sqrt{-s}\, S, s)\}_{s < 0}$ at $t_0 \in (0, T]$ therefore has a smooth connected properly embedded shrinker $S \subset \bR^3$ of finite genus and bounded entropy. A self-contained four-step argument using~\cite{AL86,Whi05} and multiplicity-one blow-ups proves directly that $S$ has finite topology and finitely many pairwise separated conical or round cylindrical ends (matching~\cite{Wan16}), uniform $|\nabla^k A_S|$, and positive tubular reach.
  \item \emph{Singular-set stratification (Theorem~\ref{thm:sing-dim}).} A curved quantitative cone-splitting and parabolic Minkowski covering bound (Proposition~\ref{prop:qstrat}) yields $\overline{\dim}_{\mathrm{M}, P}(\cS \cap K) \le 1$ and $\overline{\dim}_{\mathrm{M}, P}(\cS_\ngsub \cap K) \le 0$. Backward isolation of every nongeneric singularity follows from multiplicity-one smoothness of tangent flows, unit-regularity, and the universal entropy gap $\Theta \ge \lambda_1 + \delta_0$~\cite{BW17,CHH22} combined with radial translation invariance at nonzero terminal points.
  \item \emph{All-singular-times tangent-flow uniqueness (Theorem~\ref{thm:uniqueness}).} At any singular point $(x_0, t_0) \in \overline{\cM}$ with $t_0 \in (0, T]$ (including $t_0 = T$), Lemma~\ref{lem:brakke-exact}, Proposition~\ref{prop:mono}, and Theorem~\ref{thm:mult-one}(1),(3) verify every hypothesis of~\cite[Theorem~1.4]{Goe26} unconditionally, yielding unique tangent flows in normal coordinates, polynomial convergence rates, growing-aperture graphicality, and two-sided isolation of compact-shrinker singularities.
\end{enumerate}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} extend finite-time multiplicity one, compactness, the separated-ends structure, stratification, and tangent-flow uniqueness for surface mean curvature flow from $\bR^3$ to every connected complete Riemannian three-manifold $(N^3, g)$ of bounded geometry. Together with the companion paper~\cite{Goe26b} (which deduces global non-fattening for compactly separating two-spheres, Huisken genericity in curved manifolds, and $T_{\mathrm{fat}} = T_{\mathrm{disc}}$), they complete the finite-time curved theory for compactly separating surfaces. Four problems remain open: two conjectures and two questions.

\begin{conjecture}[Higher-dimensional curved multiplicity one under curvature control]\label{conj:high-dim}
Let $(N^{n+1}, g)$ ($n \ge 3$) be a connected complete smooth Riemannian manifold of bounded geometry. Let $\cM \subset N^{n+1} \times [0, T)$ ($0 < T < \infty$) be a bounded almost-regular hypersurface mean curvature flow whose regular slices obey a uniform scale-invariant Morrey $L^2$-curvature bound $R^{2-n}\int_{\cM_t \cap B_g(x_0, R/2)} |A_g|_g^2\, d\cH^n_g \le 2 R^{2-n}\int_{\cM_t \cap B_g(x_0, R)} |H_g|_g^2\, d\cH^n_g + C$ (or uniform local $L^n$-curvature control). Then every finite-time blow-up limit of $\cM$ has multiplicity one.
\end{conjecture}

The proof of Theorem~\ref{thm:sep-evol} extends directly to every dimension $n \ge 2$, yielding $\Boxg \log s \ge -n K_0$ (with zero error when $\Sec_g \ge 0$), and Proposition~\ref{prop:supersol} extends to arbitrary $n$ with dimensional constants. The only two-dimensional inputs are the local Gauss--Bonnet estimate (Lemma~\ref{lem:ilmanen-A2}) and the classification of finite-total-curvature minimal surfaces in $\bR^3$~\cite{BK24}; Conjecture~\ref{conj:high-dim} parallels the flat higher-dimensional conjecture~\cite[Conjecture~5.10]{Has25}.

\begin{conjecture}[Generic infinite-time multiplicity-one convergence in curved three-manifolds]\label{conj:immortal}
Let $(N^3, g)$ be a closed simply connected Riemannian three-manifold whose metric $g$ is bumpy (no embedded minimal surface carries a nontrivial Jacobi field) or satisfies $\mathrm{Ric}_g > 0$. Then for every immortal bounded almost-regular mean curvature flow $\cM \subset N^3 \times [0, \infty)$ starting from a generic smooth embedded surface, every subsequential limit as $t \to \infty$ has multiplicity one.
\end{conjecture}

Chen's higher-multiplicity immortal flows~\cite{Che26} live in $S^2 \times [-\ell, \ell]$, where $S^2 \times \{0\}$ carries the parallel Jacobi field $\partial_y$ and multi-parameter tuning avoids finite-time neckpinches. Simple connectedness ensures that every closed embedded minimal surface is two-sided (in $\mathbb{RP}^3$ equipped with a bumpy metric satisfying $\mathrm{Ric}_g > 0$, a strictly stable one-sided $\mathbb{RP}^2$ attracts generic tubular spheres with multiplicity two). Under a bumpy metric or $\mathrm{Ric}_g > 0$, every two-sided closed minimal surface is nondegenerate (strictly unstable when $\mathrm{Ric}_g > 0$~\cite{CS85}), preventing multi-sheet trapping as $t \to \infty$.

\begin{openquestion}[Sharp horizon dependence on flat compact manifolds and renormalized bounds under $\Sec_g \ge 0$]\label{oq:horizon}
On a flat three-manifold with finite injectivity radius ($K_0 = 0$, $r_{\mathrm{inj}} < \infty$), such as flat $\mathbb{T}^3$ where $e^{16 K_0 \tau} \equiv 1$ and only $\rloc \le r_0$ breaks scale invariance, does $C(M_0, T, \genus(\cM); N^3, g)$ in Theorem~\ref{thm:main-log} grow only logarithmically or polynomially in $T$? More generally, under~\eqref{eq:bgeom} and $\Sec_g \ge 0$, does the renormalized integral obtained by dividing $e^{16 K_0(t_0 - t)}$ out of~\eqref{eq:main-log} admit a sub-exponential upper bound in $T$?
\end{openquestion}

Under $\Sec_g \ge 0$, Theorem~\ref{thm:sep-evol} gives $\Boxg \log s \ge 0$ with zero drift. On $S^2 \times \bR$ ($K_0 = 2$), the factor $e^{16 K_0 \tau}$ inside $w_{(x_0, t_0)}$ still forces exponential growth in~\eqref{eq:main-log} (Section~\ref{sec:intro}), whereas the sharp growth rate in $T$---both on flat $\mathbb{T}^3$ and after dividing out $e^{16 K_0(t_0 - t)}$---remains unknown.

\begin{openquestion}[Non-fattening and generic regularity for non-separating surfaces]\label{oq:nonsep}
Let $(N^3, g)$ be a closed Riemannian three-manifold and let $M_0 \subset N^3$ be a smooth embedded closed surface that does not separate $N^3$, such as a perturbation of $S^2 \times \{0\} \subset S^2 \times S^1$. Does a generic smooth perturbation of $M_0$ evolve without fattening for all $t \in [0, \infty)$?
\end{openquestion}

Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} require neither separation nor orientability, so finite-time multiplicity one and tangent-flow uniqueness apply directly to non-separating surfaces. By contrast, global non-fattening and Huisken genericity in~\cite{Goe26b} use $\bZ_2$-cyclic BV elliptic regularization and compactly separating nested foliations, leaving non-separating homology classes open.

\newpage
\appendix

\section{Proofs of Monotonicity, Local Gauss--Bonnet, and Curved Limit Regularity}\label{app:setup}

In this appendix we give the complete proofs of Lemmas~\ref{lem:rloc-lip} and~\ref{lem:brakke-exact} and Proposition~\ref{prop:mono} from Section~\ref{sec:setup}, followed by the statements and proofs of the curved local Gauss--Bonnet and limit-regularity lemmas (Subsection~\ref{subsec:ilmanen}).

\begin{proof}[Proof of Lemma~\ref{lem:rloc-lip}]
Fix $r'' \in (0, r')$. Since $P_g(x', t', r') \subset P_g(x, t, \rloc(x, t))$, we have $d_g(x, x') + r'' < d_g(x, x') + r' \le \rloc(x, t)$ and $|t - t'| + (r'')^2 < |t - t'| + (r')^2 \le \rloc(x, t)^2$. By Definition~\ref{def:rloc}, there exists an \emph{admissible} radius $r \in (\max\{d_g(x, x') + r'', \sqrt{|t - t'| + (r'')^2}\},\, \rloc(x, t)]$ (satisfying Conditions~(1)--(4) of Definition~\ref{def:rloc} at $(x, t)$) such that $P_g(x', t', r'') \subset P_g(x, t, r)$. Then $r'' \le r \le r_0$, and Conditions~(1)--(3) of Definition~\ref{def:rloc} hold automatically on $P_g(x', t', r'')$ since $10^{-2} r^{-1} \le 10^{-2} (r'')^{-1}$. To verify Condition~(4), fix $t'' \in [t' - (r'')^2, t' + (r'')^2] \cap I$ and put $M_* := B_g(x, r) \cap \cM_{t''}$, which is a connected smooth properly embedded surface in $B_g(x, r)$. Suppose by contradiction that $B_g(x', r'') \cap \cM_{t''}$ is disconnected, and pick points $p_1, p_2$ in distinct connected components.

Consider $h(y) := \frac{1}{2} d_g(y, x')^2$ and $h_0(y) := \frac{1}{2} d_g(y, x)^2$ on $M_*$. For every $p \in M_*$ and unit tangent vector $e \in T_p M_*$, we have $\rho := d_g(p, x') < 2r \le 2r_0$ (so $K_0 \rho^2 \le \frac{4}{100}$) and $d_g(p, x) < r \le r_0$. By~\eqref{eq:hess-comp} and $|A_g|_g \le 10^{-2} r^{-1}$,
\begin{equation}\label{eq:hess-subball}
\begin{aligned}
  \Hess_{M_*} h(e, e)
  &= \frac{1}{2}\Hess_g(d_g(\cdot, x')^2)(e, e) + \langle \rho \partial_\rho, \mathrm{II}_{M_*}(e, e)\rangle_g \\
  &\ge \left(1 - \frac{1}{2} K_0 \rho^2\right) - \rho |A_g|_g
  \ge 0.98 - 0.02 = 0.96 > 0,
\end{aligned}
\end{equation}
and identically $\Hess_{M_*} h_0(e, e) \ge 0.99 - 0.01 = 0.98 > 0$ everywhere on $M_*$.

Choose a continuous path $\gamma_0 \subset M_*$ joining $p_1$ to $p_2$, pick $\varepsilon \in (0, r - \max_{\gamma_0} d_g(\cdot, x))$, and let $\widetilde{M}_\varepsilon$ be the connected component of the compact sublevel set $M_\varepsilon := \{y \in M_* : d_g(y, x) \le r - \varepsilon\}$ containing $\gamma_0$. Since $h_0 : M_* \to [0, \frac{1}{2} r^2)$ is proper (as $M_*$ is properly embedded in $B_g(x, r)$) and strictly convex ($\Hess_{M_*} h_0 \ge 0.98 > 0$), every critical point of $h_0$ is a strict local minimum whose basin of attraction under the downward gradient flow of $h_0$ is open in $M_*$; since these disjoint open basins cover the connected surface $M_*$, $h_0$ has a unique critical point (its global minimum) and hence a unique critical value. Thus $\frac{1}{2}(r - \varepsilon)^2 > \max\{h_0(p_1), h_0(p_2)\} \ge \min_{M_*} h_0$ is a regular value of $h_0$, so the boundary $\partial \widetilde{M}_\varepsilon$ is smooth and strictly convex in the intrinsic metric of $M_*$ (positive inward geodesic curvature). Therefore a length-minimizing curve $\sigma : [0, L] \to \widetilde{M}_\varepsilon$ joining $p_1$ to $p_2$ lies entirely in $\Int \widetilde{M}_\varepsilon$ and is an intrinsic geodesic of $M_*$. Along $\sigma$,~\eqref{eq:hess-subball} gives $\frac{d^2}{ds^2} h(\sigma(s)) \ge 0.96 > 0$ for all $s \in [0, L]$, whence $h(\sigma(s)) \le \max\{h(p_1), h(p_2)\} < \frac{1}{2}(r'')^2$ for all $s \in [0, L]$. Thus $\sigma([0, L]) \subset B_g(x', r'') \cap \cM_{t''}$, contradicting that $p_1, p_2$ lie in distinct components. Hence $\rloc(x', t') \ge r''$, and letting $r'' \uparrow r'$ gives $\rloc(x', t') \ge r'$.

Finally, if $d_g(x, x') + |t - t'|^{1/2} < r := \rloc(x, t)$, setting $r' := r - d_g(x, x') - |t - t'|^{1/2} > 0$ yields $r' + d_g(x, x') \le r$ and $(r')^2 + |t - t'| \le (r' + |t - t'|^{1/2})^2 \le r^2$, so $P_g(x', t', r') \subset P_g(x, t, r)$ and $\rloc(x', t') \ge r'$. By symmetry this proves $|\rloc(x, t) - \rloc(x', t')| \le d_g(x, x') + |t - t'|^{1/2}$, and taking $x' = x$ with $(r')^2 = r^2 - |t - t'|$ shows $\rloc^2(x, \cdot)$ is $1$-Lipschitz in $t$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:brakke-exact}]
Identical to~\cite[Lemma~2.7]{BK24}: using Lemma~\ref{lem:rloc-lip} ($\rloc(\cdot, t)$ and $\rloc^2(x, \cdot)$ are $1$-Lipschitz), mollify $\rloc$ locally in geodesic normal coordinates on $\{\rloc \ge \varepsilon/4\}$ at time-mollification scale $c\varepsilon^2$ ($c = 1/64$, so compact support in $I$ is preserved on interior compact subintervals, while near any regular endpoint $t_j \in \partial I \cap I \subset \cT_\reg$ smooth short-time evolution gives $\rloc \ge c_0 > 0$ on $\supp u$ so the cutoff $\chi(\varepsilon^{-1}\tilde{r}) \equiv 1$ identically near $t_j$ for all small $\varepsilon > 0$; or equivalently use $\trloc$ from Appendix~\ref{sec:smoothing}) to obtain a smooth function $\tilde{r}$ with $\frac{1}{2}\rloc \le \tilde{r} \le 2\rloc$ and $|\nabla^g \tilde{r}|_g, |\dtamb \tilde{r}^2| \le C$, test the smooth area variation identity in $(N^3, g)$ against $u\,\chi(\varepsilon^{-1}\tilde{r})$ on $\cM_\reg$, and pass to $\varepsilon \to 0$ via Definition~\ref{def:almost-reg}(2) and $|H_g|_g \le \sqrt{2}|A_g|_g \le 0.02\rloc^{-1}$ to obtain~\eqref{eq:brakke-exact} for $\hat{\mu}_t := \cH^2_g \llcorner \cM_{\reg, t}$. Comparing with the Brakke inequality from regular times arbitrarily close to $t$ yields $\mu_t = \hat{\mu}_t$ for all $t \in I$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mono}]
(1) Applying exact Brakke equality~\eqref{eq:brakke-exact} (Lemma~\ref{lem:brakke-exact}) to $u = \psi_{x_0} w_{(x_0, t_0)}$ on $[t_0 - \tau_2, t_0 - \tau_1]$ and observing that $\dtamb u + \langle \nabla^g u, H_g\rangle_g - u|H_g|_g^2 = -\Boxgs u - \Delta_{M_t} u$ with $\int_{\cM_{\reg, t}} \Delta_{M_t} u\, d\cH^2_g = 0$ at every regular time $t$ gives
\[
  \Thtil_{(x_0, t_0)}(\tau_2) - \Thtil_{(x_0, t_0)}(\tau_1)
  = \int_{t_0 - \tau_2}^{t_0 - \tau_1}\int_{\cM_{\reg, t}} \Boxgs(\psi_{x_0} w_{(x_0, t_0)})\, d\cH^2_g\, dt.
\]
Substituting~\eqref{eq:psi-w-super} and bounding $\cH^2_g(\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)) \le \cA_0$ yields
\begin{align*}
  \Thtil_{(x_0, t_0)}(\tau_2) - \Thtil_{(x_0, t_0)}(\tau_1)
  &\ge \frac{1}{2}\int_{t_0 - \tau_2}^{t_0 - \tau_1}\int_{\cM_{\reg, t}} \psi_{x_0}|H_g + V_{(x_0, t_0)}|_g^2 w_{(x_0, t_0)}\, d\cH^2_g\, dt \\
  &\quad - \int_{\tau_1}^{\tau_2} \frac{C_\cut \cA_0}{\tau^2} e^{-r_0^2/(20\tau)}\, d\tau.
\end{align*}
Meanwhile, $\frac{d}{d\tau}(C_\mon \cA_0 r_0^{-2} e^{-r_0^2/(25\tau)}) = \frac{C_\cut \cA_0}{\tau^2} e^{-r_0^2/(25\tau)}$ since $C_\mon = 25 C_\cut$. For all $\tau \in (0, r_0^2]$, we have $\frac{r_0^2}{20\tau} - \frac{r_0^2}{25\tau} = \frac{r_0^2}{100\tau} \ge \frac{1}{100}$, so
\[
  e^{-r_0^2/(25\tau)} - e^{-r_0^2/(20\tau)}
  = e^{-r_0^2/(25\tau)}\big(1 - e^{-r_0^2/(100\tau)}\big)
  \ge (1 - e^{-1/100})\, e^{-r_0^2/(25\tau)}
  \ge \frac{1}{200}\, e^{-r_0^2/(25\tau)}.
\]
Adding the derivative of the additive tail gives~\eqref{eq:theta-mon}.

(2) Note first that for any bounded almost-regular flow $\cM \subset N^3 \times I$ with $\Thhat(\cM) \le A$, evaluating $\Thhat_{(x, t + \rho^2)}(\rho^2) \le \Thhat(\cM)$ for $t \in I$ and $\rho \in (0, r_0/2]$ (where $\psi_x \equiv 1$ and $w_{(x, t + \rho^2)}(\cdot, t) \ge \frac{e^{-1/4}}{4\pi\rho^2}$ on $B_g(x, \rho)$) yields the local area-ratio bound~\eqref{eq:area-ratio} (with $A$ in place of $A_0$) directly from the definition of $\Thhat(\cM)$. Parabolic rescaling invariance is immediate by direct change of variables: $\cA_{0, \lambda} r_{0, \lambda}^{-2} = (\lambda^2 \cA_0)(\lambda r_0)^{-2} = \cA_0 r_0^{-2}$, $w^\lambda d\cH^2_{\lambda^2 g} = w d\cH^2_g$, and $\psi_{x_0}^\lambda = \psi_{x_0}$. Along a blow-up sequence with $r_{0, i} \to \infty$ and slice weak convergence $\mu^i_t \rightharpoonup \mu^\infty_t$ for every $t$ (by Lemma~\ref{lem:brakke-compact}), the kernel $\psi_y w_{(y, s)}$ converges uniformly on compact sets to the flat Euclidean backward heat kernel, and the uniform quadratic area-ratio bound~\eqref{eq:area-ratio} controls the exterior integral outside $B(y, R\sqrt{\tau})$ by $O(e^{-R^2/5})$ uniformly in $i$, yielding $\Thtil^{\cM_i}_{(y, s)}(\tau) \to \Theta^{\bR^3}_{(y, s)}(\cM_\infty, \tau)$ unconditionally (and hence $\Thhat^{\cM_i}_{(y, s)}(\tau) \to \Theta^{\bR^3}_{(y, s)}(\cM_\infty, \tau)$ whenever the additive tail vanishes, while $\Theta^{\bR^3}_{(y, s)}(\cM_\infty, \tau) \le \liminf \Thtil^{\cM_i}_{(y, s)}(\tau) \le A$ holds whenever $\Thhat(\cM_i) \le A$). For the $\tau \downarrow 0$ limit (assuming only $\cA_0 < \infty$), fix $\tau_0 \in (0, \frac{1}{2}\min\{t_0 - \inf I, r_0^2\})$ so that $[t_0 - 2\tau_0, t_0) \subset I$; for every $x \in N^3$, every $t \in [t_0 - \tau_0, t_0)$, and every $\rho \in (0, \min\{r_0/2, \sqrt{\tau_0}\}]$, applying Part~(1)~\eqref{eq:theta-mon} to $\Thhat_{(x, t + \rho^2)}$ on $[\rho^2, \tau_0]$ yields
\[
  \frac{e^{-1/4}}{4\pi\rho^2}\,\cH^2_g(\cM_{\reg, t} \cap B_g(x, \rho))
  \le \Thhat_{(x, t + \rho^2)}(\rho^2)
  \le \Thhat_{(x, t + \rho^2)}(\tau_0)
  \le \left(\frac{e^{0.16}}{4\pi\tau_0} + C_\mon r_0^{-2}\right)\cA_0 =: \Lambda_0 < \infty,
\]
giving the uniform local quadratic area bound $\cH^2_g(\cM_{\reg, t} \cap B_g(x, \rho)) \le 4\pi e^{1/4}\Lambda_0\,\rho^2$ on $[t_0 - \tau_0, t_0)$ directly from Part~(1) and $\cA_0 < \infty$. Hence as $\tau \downarrow 0$, the additive tail vanishes, $e^{16 K_0 \tau} \to 1$, $\psi_{x_0} \equiv 1$ on $B_g(x_0, r_0/2)$, and $K_0 r^4/(4\tau) \to 0$ on $r \le R\sqrt{\tau}$ while the exterior $r > R\sqrt{\tau}$ contributes $O_{\Lambda_0}(e^{-R^2/5})$, proving $\lim_{\tau \downarrow 0} \Thhat_{(x_0, t_0)}(\tau) = \Theta_g(\cM, (x_0, t_0))$.

(3) For any $(x_0, t_0) \in N^3 \times (0, T + r_0^2)$ and $\tau \in (0, \min\{t_0, r_0^2\}]$ with $t_0 - \tau \in [0, T)$, set $\tau_* := \min\{t_0, r_0^2\}$; then $t_0 - \tau_* = \max\{0, t_0 - r_0^2\} \in [0, T)$, so $[t_0 - \tau_*, t_0 - \tau] \subset [0, T)$ and~\eqref{eq:theta-mon} gives $\Thhat_{(x_0, t_0)}(\tau) \le \Thhat_{(x_0, t_0)}(\tau_*)$. If $t_0 \le r_0^2$, then $\Thtil_{(x_0, t_0)}(t_0) = \int_{M_0} \psi_{x_0} w_{(x_0, t_0)}(\cdot, 0)\, d\cH^2_g$ is bounded uniformly in $(x_0, t_0) \in N^3 \times (0, r_0^2]$ by a constant depending continuously on $M_0$ in $C^2$; if $t_0 > r_0^2$, then $t_0 - r_0^2 \in (0, T)$, $w_{(x_0, t_0)}(\cdot, t_0 - r_0^2) \le \frac{e^{0.16}}{4\pi r_0^2}$, and~\eqref{eq:area-mono} gives $\Thtil_{(x_0, t_0)}(r_0^2) \le \frac{e^{0.16}}{4\pi r_0^2}\cH^2_g(M_0)$. The additive tail is at most $C_\mon \cH^2_g(M_0) r_0^{-2}$, proving~\eqref{eq:theta-ceil} and $\Thhat(\cM) \le A_0$. For~\eqref{eq:area-ratio}, for any $t \in I$ and $\rho \in (0, r_0/2]$, evaluate $\Thhat_{(x, t + \rho^2)}(\rho^2) \le \Thhat(\cM)$ (since $t_0 := t + \rho^2 \in \bR$, $\tau := \rho^2 \in (0, r_0^2/4]$, and $t_0 - \tau = t \in I$): on $B_g(x, \rho)$ we have $\psi_x \equiv 1$ and $w_{(x, t + \rho^2)}(\cdot, t) \ge \frac{e^{-1/4}}{4\pi\rho^2}$, yielding~\eqref{eq:area-ratio} for all $t \in I$ and $\rho \in (0, r_0/2]$.
\end{proof}

\subsection{Curved Local Gauss--Bonnet, \texorpdfstring{$|A_g|^2$}{L2 Curvature} Bound, and Curved Limit Regularity}\label{subsec:ilmanen}

\begin{lemma}[Curved local Gauss--Bonnet and spacetime $|A_g|^2$ bound]\label{lem:ilmanen-A2}
Let $\cM \subset N^3 \times I$ be a bounded almost-regular mean curvature flow in $(N^3, g)$ satisfying $\Thhat(\cM) \le A$ and $\genus(\cM) \le A$ ($A \ge 10^4$).
\begin{enumerate}
  \item \emph{(Spatial local Gauss--Bonnet)} For every regular time $t \in \cT_\reg$, every $x_0 \in N^3$, and every $R \in (0, r_0/2]$,
  \begin{equation}\label{eq:gb-slice}
    \int_{\cM_t \cap B_g(x_0, R/2)} |A_g|_g^2\, d\cH^2_g
    \le 2\int_{\cM_t \cap B_g(x_0, R)} |H_g|_g^2\, d\cH^2_g + C(A),
  \end{equation}
  where $C(A)$ depends only on $A$ (independent of $K_1$ and $(N^3, g)$).
  \item \emph{(Spacetime $|A_g|^2$ integral bound)} For any $D \ge A$, any $(x_0, t_0) \in N^3 \times I$, and any $0 < \tau_1 < \tau_2 \le \min\{t_0 - \inf I,\, \frac{r_0^2}{16 D^2}\}$ with $\tau_2 \ge 2\tau_1$ and $t_0 - \tau_2 \in I$,
  \begin{equation}\label{eq:A2-bound}
    \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t}
    \int_{\cM_{\reg, t} \cap B_g(x_0, D\sqrt{t_0 - t})} |A_g|_g^2\, d\cH^2_g\, dt
    \le C(A, D)\log\frac{\tau_2}{\tau_1}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $M := \cM_t$. On $B_g(x_0, R)$ we have $K_0 R^2 \le \frac{1}{400}$. By the Gauss equation in $(N^3, g)$, $K_M = K_{N^3}(T_x M) + \frac{1}{2}(|H_g|_g^2 - |A_g|_g^2)$, so $|A_g|_g^2 \le |H_g|_g^2 - 2 K_M + 2K_0$. Let $\varphi(x) := \min\!\big\{1,\, (\frac{R - r(x)}{R/2})_+^2\big\}$ (supported in $\overline{B}_g(x_0, R)$, $\varphi \equiv 1$ on $B_g(x_0, R/2)$, $|\nabla^g \varphi|_g = \frac{4}{R}\sqrt{\varphi}\,\mathbf{1}_{A_g(R/2, R)}$). For almost every $u \in (0, 1)$, $M_u := M \cap \{\varphi \ge u\}$ is a smooth compact surface with smooth transverse boundary $\partial M_u = M \cap S_g(x_0, \rho(u))$ ($\rho(u) \in (R/2, R)$). By Gauss--Bonnet on $M_u$,
\begin{equation}\label{eq:gb-level}
  \int_{M_u} |A_g|_g^2\, d\cH^2_g
  \le \int_{M_u} (|H_g|_g^2 + 2K_0)\, d\cH^2_g + 8\pi \genus(M_u) - 8\pi c(u) + 4\pi h(u)
      + 2\int_{\partial M_u} \langle \vec{\kappa}_g, n_\inw\rangle_g\, ds_g,
\end{equation}
where $c(u) \ge 0$, $\genus(M_u) \le \genus(M) \le A$, $h(u)$ is the number of boundary circles of $\partial M_u$, and $\vec{\kappa}_g$ is the ambient curvature vector of $\partial M_u$ in $(N^3, g)$.

We prove a pure-$K_0$ curved Fenchel bound on $h(u)$ (using only $|\Sec_g| \le K_0$, with zero dependence on $K_1$ and explicit universal constants valid for all $K_0 \ge 0$). Note first that in dimension~$3$, diagonalizing the curvature operator on $\Lambda^2 T_p N^3$ in an orthonormal Ricci-eigenbasis gives eigenvalues equal to the three principal sectional curvatures $\in [-K_0, K_0]$, whence $|R_g(a, b) c|_g \le K_0 |a|_g |b|_g |c|_g$ for all $a, b, c \in T_p N^3$. Let $\gamma : [0, L] \to B_g(x_0, R)$ be any unit-speed closed component of $\partial M_u$, write $X(s) := \exp_{x_0}^{-1}(\gamma(s)) \in T_{x_0} N^3 \cong \bR^3$, and let $u(s) := P_s(\dot{\gamma}(s)) \in S^2 \subset T_{x_0} N^3$ be the image of $\dot{\gamma}(s)$ under parallel transport back to $x_0$ along the radial geodesic $\sigma_s(\tau) := \exp_{x_0}(\tau X(s))$ ($\tau \in [0, 1]$, $|\dot{\sigma}_s|_g \le R$, $\sqrt{K_0}\, R \le 1/20$).
\begin{itemize}
  \item The Jacobi field $J(\tau) := \partial_s \exp_{x_0}(\tau X(s))$ has $J(1) = \dot{\gamma}(s)$ (unit length). By Rauch comparison on $[0, 1]$ with $\sqrt{K_0}\, R \le 1/20$, we have $0.999\,|X'(s)| \le |J(1)|_g = 1$ (so $|X'(s)| \le 1.01$) and $|J(\tau)|_g \le \frac{\sinh(\tau/20)}{1/20}|X'(s)| \le 1.02\,\tau$ for all $\tau \in [0, 1]$. The discrepancy $E(\tau) := J(\tau) - \tau\,\mathrm{PT}_{0\to\tau} X'(s)$ obeys $E(0) = D_\tau E(0) = 0$ and $|D_\tau^2 E(\tau)|_g = |R_g(J(\tau), \dot{\sigma}_s)\dot{\sigma}_s|_g \le K_0 R^2 |J(\tau)|_g \le 1.02\, K_0 R^2\,\tau$. Integrating twice over $\tau \in [0, 1]$ gives
  \[
    |u(s) - X'(s)| = |E(1)|_g \le \frac{1.02}{6} K_0 R^2 \le 0.2\, K_0 R^2.
  \]
  \item Letting $W(s, \tau)$ be the radial parallel transport of $\dot{\gamma}(s)$ from $\tau = 1$ to $\tau = 0$ ($|W|_g = 1$), the curvature identity $D_\tau D_s W = R_g(\dot{\sigma}_s, J(\tau)) W$ gives $|D_\tau D_s W|_g \le K_0 R |J(\tau)|_g \le 1.02\, K_0 R\,\tau$. Integrating over $\tau \in [0, 1]$ gives
  \[
    |u'(s)| = |D_s W(s, 0)|_g \le |D_s W(s, 1)|_g + \frac{1.02}{2} K_0 R \le |\vec{\kappa}_g(s)|_g + 0.6\, K_0 R.
  \]
  \item Set $\eta := 0.4\, K_0 R^2 \in [0, 10^{-3}]$ and suppose for contradiction that the strict inequality $L_u := \int_0^L |u'(s)|\, ds < 2\pi - 4\eta$ holds. Choose $a, b \in u([0, L])$ bisecting $L_u$ and let $w \in S^2$ be their spherical midpoint, with $\alpha := d_{S^2}(a, w) = d_{S^2}(b, w) \le L_u/4 < \pi/2 - \eta$. Then $a + b = 2(\cos\alpha) w$, and for every $p = u(s)$ we have $d_{S^2}(p, a) + d_{S^2}(p, b) \le L_u/2$ and $|d_{S^2}(p, a) - d_{S^2}(p, b)| \le 2\alpha$, whence
  \begin{align*}
    2(\cos\alpha)\langle p, w\rangle
    &= \cos d_{S^2}(p, a) + \cos d_{S^2}(p, b) \\
    &= 2\cos\!\frac{d_{S^2}(p, a) + d_{S^2}(p, b)}{2}\cos\!\frac{d_{S^2}(p, a) - d_{S^2}(p, b)}{2}
    \ge 2\cos\!\frac{L_u}{4}\cos\alpha,
  \end{align*}
  giving $\langle u(s), w\rangle \ge \cos(L_u/4) > \cos(\pi/2 - \eta) = \sin\eta \ge \frac{2}{\pi}\eta \ge 0.25\, K_0 R^2$ for all $s \in [0, L]$ (with $\langle u(s), w\rangle > 0.2\, K_0 R^2$ strictly for every $K_0 \ge 0$, since $\sin\eta > 0.2\, K_0 R^2$ when $K_0 > 0$ and $\cos(L_u/4) > 0$ when $K_0 = 0$). Hence $\langle X'(s), w\rangle \ge \langle u(s), w\rangle - 0.2\, K_0 R^2 > 0$ for every $s \in [0, L]$ (for all $K_0 \ge 0$), contradicting $\int_0^L X'(s)\, ds = 0$.
\end{itemize}
Thus $2\pi - 1.6\, K_0 R^2 \le L_u \le \int_\gamma |\vec{\kappa}_g|\, ds_g + 0.6\, K_0 R\, L$. Since $K_0 R^2 \le 1/400$ implies $2\pi - 1.6\, K_0 R^2 > 6$, summing over all $h(u)$ boundary circles yields
\begin{align*}
  4\pi h(u) + 2\int_{\partial M_u} \langle \vec{\kappa}_g, n_\inw\rangle_g\, ds_g
  &\le \left(\frac{4\pi}{6} + 2\right)\int_{\partial M_u} |\vec{\kappa}_g|\, ds_g + \frac{4\pi}{6}\cdot 0.6\, K_0 R\,\cH^1_g(\partial M_u) \\
  &\le 4.1\int_{\partial M_u} |\vec{\kappa}_g|\, ds_g + 1.3\, K_0 R\,\cH^1_g(\partial M_u).
\end{align*}
Along $\partial M_u = M \cap S_g(x_0, \rho)$, let $\gamma$ be the angle between $T_x M$ and $T_x S_g(x_0, \rho)$. The pointwise identity of~\cite[Lemma~5]{Ilm95} gives $|\vec{\kappa}_g| \le \frac{1}{\sin\gamma}(|A_M^g|_g + |A_{S_g(x_0, \rho)}^g|_g)$, and~\eqref{eq:hess-comp} implies $|A_{S_g(x_0, \rho)}^g|_g \le \frac{2}{\rho} \le \frac{4}{R}$. Integrating~\eqref{eq:gb-level} over $u \in (0, 1)$, applying Fubini and the coarea formula on $M$ with $|\nabla^M \varphi|_g = (\sin\gamma)|\nabla^g \varphi|_g$ (canceling $\frac{1}{\sin\gamma}$ identically), and using $|\nabla^g \varphi|_g = \frac{4}{R}\sqrt{\varphi} \le \frac{4}{R}$ yields
\begin{align*}
  \int_M \varphi |A_g|_g^2\, d\cH^2_g
  &\le \int_M \varphi(|H_g|_g^2 + 2K_0)\, d\cH^2_g + 8\pi A \\
  &\quad + 5\int_{M \cap B_g(x_0, R)} \frac{4}{R}\sqrt{\varphi}\left(|A_g|_g + \frac{4}{R}\right) d\cH^2_g
      + 6 K_0\, \cH^2_g(M \cap B_g(x_0, R)).
\end{align*}
Applying Young's inequality $\frac{20}{R}\sqrt{\varphi}|A_g|_g \le \frac{1}{2}\varphi |A_g|_g^2 + \frac{200}{R^2}$, absorbing $\frac{1}{2}\int_M \varphi |A_g|_g^2$, and using~\eqref{eq:area-ratio} ($\cH^2_g(M \cap B_g(x_0, R)) \le C A R^2$) and $K_0 R^2 \le \frac{1}{400}$ proves~\eqref{eq:gb-slice}.

(2) Cover $[\tau_1, \tau_2]$ by $m := \lceil \log_2(\tau_2/\tau_1)\rceil \le \frac{2}{\log 2}\log(\tau_2/\tau_1)$ subintervals $[s_j, 2 s_j] \subset [\tau_1, \tau_2]$ (taking $s_j = 2^{j-1}\tau_1$ for $1 \le j < m$ and $s_m = \tau_2/2$). On each $[s_j, 2 s_j]$, set $\rho_j := \sqrt{s_j} \le \frac{r_0}{4 D} \le \frac{r_0}{2}$ and cover $B_g(x_0, D\sqrt{2 s_j})$ by at most $C_1(D)$ geodesic balls $B_g(y_\ell, \rho_j/2)$ centered in $B_g(x_0, D\sqrt{2 s_j})$. For every $t \in [t_0 - 2 s_j, t_0 - s_j]$, we have $t + \rho_j^2 \le t_0 \in I$, and every concentric double ball satisfies $B_g(y_\ell, \rho_j) \subset B_g(x_0, (D\sqrt{2} + 1)\sqrt{s_j}) \subset B_g(x_0, r_0/2) \subset \{\psi_{x_0} \equiv 1\}$ (since $\tau_2 \le \frac{r_0^2}{16 D^2}$ and $D \ge 10^4$). Applying~\eqref{eq:gb-slice} on each $B_g(y_\ell, \rho_j)$ and summing over $\ell$ gives
\[
  \int_{\cM_{\reg, t} \cap B_g(x_0, D\sqrt{t_0 - t})} |A_g|_g^2\, d\cH^2_g
  \le 2 C_1(D)\int_{\cM_{\reg, t} \cap B_g(x_0, 2 D\sqrt{s_j})} |H_g|_g^2\, d\cH^2_g + C_1(D)\, C(A).
\]
On $B_g(x_0, 2 D\sqrt{s_j})$ for $t \in [t_0 - 2 s_j, t_0 - s_j]$, we have $|V_{(x_0, t_0)}|_g \le \frac{2D}{\sqrt{t_0 - t}}$ and $w_{(x_0, t_0)}(\cdot, t) \ge \frac{c(D)}{t_0 - t}$. Writing $|H_g|_g^2 \le 2|H_g + V_{(x_0, t_0)}|_g^2 + 2|V_{(x_0, t_0)}|_g^2$ and integrating against $(t_0 - t)^{-1} dt$ over $[t_0 - 2 s_j, t_0 - s_j]$ via~\eqref{eq:theta-mon} and~\eqref{eq:area-ratio} yields
\begin{align*}
  \int_{t_0 - 2 s_j}^{t_0 - s_j} \frac{1}{t_0 - t}
  \int_{\cM_{\reg, t} \cap B_g(x_0, D\sqrt{t_0 - t})} |A_g|_g^2\, d\cH^2_g\, dt
  &\le C'(A, D)\big(\Thhat_{(x_0, t_0)}(2 s_j) - \Thhat_{(x_0, t_0)}(s_j) + 1\big) \\
  &\le C''(A, D).
\end{align*}
Summing over $j = 1, \dots, m$ proves~\eqref{eq:A2-bound}.
\end{proof}

We record first the precise curved-metric unit-regular Brakke compactness and local regularity principle used throughout the paper, followed by the curved-metric extension of~\cite[Lemma~2.13]{BK24} for limits with vanishing mean curvature or shrinker error.

\begin{lemma}[Curved-metric unit-regular Brakke compactness and local regularity]\label{lem:brakke-compact}
Let $(M_i, g_i)$ be either (i) coordinate balls $(B^{\bR^3}(0, R_i), g_i)$ with $R_i \to \infty$ and $g_i \to g_\infty$ in $C^\infty_\loc(\bR^3)$ (writing $M_\infty := \bR^3$), or (ii) a fixed complete smooth bounded-geometry Riemannian three-manifold $(N^3, g)$ (writing $M_\infty := N^3$, $g_\infty := g$). Let $I_i \to I_\infty$ be time intervals (with $I_\infty$ open, or $I_\infty = [0, T_\infty)$ with $I_i = [0, T_i)$), and let $(\mu^i_t)_{t \in I_i}$ be unit-regular integral Brakke flows in $(M_i, g_i)$ with uniformly locally bounded mass: for every compact $K \subset M_\infty$ and compact $[a, b] \subset I_\infty$, $\sup_i \sup_{t \in [a, b]} \mu^i_t(K) < \infty$. Then:
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Compactness and unit-regularity)} Passing to a subsequence, $(\mu^i_t)$ converges weakly as Brakke flows in $(M_\infty, g_\infty)$ to a unit-regular integral Brakke flow $(\mu^\infty_t)_{t \in I_\infty}$ (meaning $\mu^i_t \rightharpoonup \mu^\infty_t$ as Radon measures for \emph{every} $t \in I_\infty$, and spacetime convergence $\mu^i \rightharpoonup \mu^\infty$). Moreover, Gaussian density is upper semicontinuous: whenever $X_i \to X = (x, t) \in M_\infty \times (I_\infty \setminus \{\inf I_\infty\})$, $\Theta_{g_\infty}(\mu^\infty, X) \ge \limsup_{i\to\infty} \Theta_{g_i}(\mu^i, X_i)$.
  \item \emph{(Local smooth multiplicity-one convergence and curved clearing-out)} If $X = (x, t) \in \supp(\mu^\infty)$ with $t \in I_\infty \setminus \{\inf I_\infty\}$ satisfies $\Theta_{g_\infty}(\mu^\infty, X) = 1$, then there exists $\rho > 0$ such that on the backward parabolic ball $P_{g_\infty}^-(x, t, \rho)$ (and on the two-sided parabolic ball $P_{g_\infty}(x, t, \rho)$ whenever $t \in \Int I_\infty$), $\supp(\mu^\infty)$ and $\supp(\mu^i)$ (for all sufficiently large $i$) are smooth multiplicity-one graphical mean curvature flows with no additional support, and $\supp(\mu^i) \to \supp(\mu^\infty)$ in $C^\infty$ on $P_{g_\infty}^-(x, t, \rho/2)$ (respectively $P_{g_\infty}(x, t, \rho/2)$). Similarly, if $K \Subset M_\infty \times (I_\infty \setminus \{\inf I_\infty\})$ is compact and disjoint from $\supp(\mu^\infty)$, then $K \cap \supp(\mu^i) = \emptyset$ for all sufficiently large $i$; moreover, for any single unit-regular integral Brakke flow $(\mu_t)$ in $(M_\infty, g_\infty)$ and any open $U \Subset M_\infty$, if $\mu_{t_0}(U) = 0$ then $\supp(\mu) \cap (U' \times (t_0, t_0 + \delta)) = \emptyset$ for every $U' \Subset U$ and sufficiently small $\delta > 0$ (curved clearing-out).
  \item \emph{(Local Brakke equality for almost-regular flows)} If $\cM \subset M_\infty \times I$ is an almost-regular flow (not necessarily globally bounded) with associated Brakke flow $(\mu_t)_{t \in I}$, then for every $[t_1, t_2] \subset I$ and every $u \in C_c^1(M_\infty \times [t_1, t_2])$, the exact Brakke equality~\eqref{eq:brakke-exact} holds and $t \mapsto \int u(\cdot, t)\, d\mu_t$ is continuous on $[t_1, t_2]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Assertions~(a) and~(b) are local in space and time: fix any precompact coordinate ball $B \Subset M_\infty$ and any compact $[a, b] \subset I_\infty$ (embedding $B$ smoothly into a compact boundaryless three-manifold $\widetilde{M}$ carrying smoothly converging metrics $\tilde{g}_i \to \tilde{g}_\infty$, namely a large $3$-torus in Case~(i) or the smooth Riemannian double of a larger ball in Case~(ii), with uniform sectional curvature and injectivity-radius bounds $(\tilde{K}_0, \tilde{r}_0)$). Note that since $I_\infty$ is either open or $[0, T_\infty)$, we have $I_\infty \setminus \{\inf I_\infty\} = \Int I_\infty$ in every case. We verify each of the four steps intrinsically (requiring no Nash embedding):
\begin{enumerate}
  \item \emph{(Localized compactness, fixed-slice Gaussian density upper semicontinuity, and support density lower bound)} On $B \times [a, b]$, the uniform local mass bound together with Ilmanen's compactness theorem for integral Brakke flows~\cite[\S 7.1]{Ilm94} and White's intrinsic varying-metric extension~\cite[Theorems~10.1, 10.2, 13.1, and p.~30]{Whi21} yields a subsequence converging weakly as integral Brakke flows ($\mu^i_t \rightharpoonup \mu^\infty_t$ at every $t \in I_\infty$, and $\mu^i \rightharpoonup \mu^\infty$ in spacetime). Let $X_i = (x_i, t_i) \to X = (x, t) \in B \times \Int I_\infty$. Pick a radius $\rho \in (0, \tilde{r}_0]$ small enough that $B_{\tilde{g}_\infty}(x, 2\rho) \Subset B$ and a compact time interval $[a', b'] \subset I_\infty$ containing $t$ in its interior (so $t_i \in (a', b')$ for all sufficiently large $i$, covering $t_i > t$ as well!), and set $M_B := \sup_i \sup_{s \in [a', b']} \mu^i_s(B) < \infty$. For any small scale $\tau \in (0, \min\{t - a', \rho^2/2\})$, fix the \emph{$i$-independent} earlier slice $s_* := t - \tau \in (a', t)$. For all sufficiently large $i$, we have $s_* < t_i < b'$, $\tau_i := t_i - s_* \in (0, \rho^2)$ with $\tau_i \to \tau$, and $B_{\tilde{g}_i}(x_i, \rho) \Subset B$. Testing the Brakke inequality of $\mu^i$ on $[s_*, t_i]$ against our localized quartic supersolution kernel $\psi_{x_i} w^{(i)}_{(x_i, t_i)}$ of Proposition~\ref{prop:supersol} (with cutoff radius $\rho$, using $M_B$ in place of global $\cA_0$, valid since $\tau_i < \rho^2$; note that at a.e.\ time $s$ where $\mu^i_s$ is an integral $2$-varifold with $L^2$-mean curvature $H_{g_i}$, the varifold first-variation identity $\int \operatorname{div}_{T_x\mu^i_s}(\nabla^{g_i} u)\, d\mu^i_s = -\int \langle \nabla^{g_i} u, H_{g_i}\rangle_{g_i}\, d\mu^i_s$ justifies applying Proposition~\ref{prop:supersol} directly to general integral Brakke flows $\mu^i$) yields the fixed-slice localized monotonicity
  \begin{equation}\label{eq:brakke-fixed-slice}
    \Theta_{g_i}(\mu^i, X_i)
    \le \int_B \psi_{x_i}\, w^{(i)}_{(x_i, t_i)}(\cdot, s_*)\, d\mu^i_{s_*} + C_\mon M_B \rho^{-2} e^{-\rho^2/(25\tau_i)}.
  \end{equation}
  Because $s_*$ is fixed independent of $i$, $\mu^i_{s_*} \rightharpoonup \mu^\infty_{s_*}$ as Radon measures on $B$ (with $\sup_i \mu^i_{s_*}(B) \le M_B < \infty$) while $\psi_{x_i} w^{(i)}_{(x_i, t_i)}(\cdot, s_*) \to \psi_x w^{(\infty)}_{(x, t)}(\cdot, s_*)$ uniformly in $C_c^0(B)$, so the integral converges literally to $\int_B \psi_x w^{(\infty)}_{(x, t)}(\cdot, s_*)\, d\mu^\infty_{s_*}$. Passing to $\limsup_{i\to\infty}$ and then sending $\tau \downarrow 0$ gives $\limsup_{i\to\infty} \Theta_{g_i}(\mu^i, X_i) \le \Theta_{g_\infty}(\mu^\infty, X)$. Independently of unit-regularity, for any single integral Brakke flow $\mu$ in a smooth Riemannian three-manifold $(M_\infty, g_\infty)$ and any $Y = (y, s) \in \supp(\mu) \cap (B \times \Int I)$, we deduce $\Theta_{g_\infty}(\mu, Y) \ge 1$ directly from~\eqref{eq:brakke-fixed-slice} without invoking Euclidean clearing-out: for a.e.\ $t' \in (a', b')$, $\mu_{t'}$ is an integer-rectifiable $2$-varifold, so at $\mu_{t'}$-a.e.\ $x' \in \supp(\mu_{t'}) \cap B$ the spatial $2$-density obeys $\theta^2(\mu_{t'}, x') \ge 1$ and $\lim_{h \downarrow 0} \int_B \psi_{x'} w_{(x', t' + h)}(\cdot, t')\, d\mu_{t'} = \theta^2(\mu_{t'}, x') \ge 1$. Applying localized monotonicity of $\psi_{x'} w_{(x', t' + h)}$ (with cutoff radius $\rho \in (0, \tilde{r}_0]$ obeying $B_{\tilde{g}_\infty}(x', 2\rho) \Subset B$) on $[t' - \sigma, t']$ for fixed $\sigma \in (0, \min\{t' - a', \rho^2/2\})$ and $h \in (0, \rho^2/2)$, sending $h \downarrow 0$ (as $w_{(x', t'+h)}(\cdot, t'-\sigma) \to w_{(x', t')}(\cdot, t'-\sigma)$ uniformly on $B$) and then $\sigma \downarrow 0$ yields $\Theta_{g_\infty}(\mu, (x', t')) \ge 1$. Because any open spacetime subset $W \subset B \times (a', b')$ missing all such points $(x', t')$ satisfies $\mu_{t'}(W_{t'}) = 0$ for a.e.\ $t'$ and hence $\mu(W) = 0$, the set of such points is dense in $\supp(\mu) \cap (B \times (a', b'))$; applying the fixed-slice upper semicontinuity just proved to the constant sequence $\mu^i \equiv \mu$ gives $\Theta_{g_\infty}(\mu, Y) \ge \limsup_{k \to \infty} \Theta_{g_\infty}(\mu, (x'_k, t'_k)) \ge 1$ for every $Y \in \supp(\mu) \cap (B \times \Int I)$.
  \item \emph{(Uniform positive-scale Gaussian ratio bound and approximating smoothness via Schulze--White)} Let $\varepsilon_{\mathrm{SW}} > 0$ be the universal density gap for dilation-invariant integral Brakke flows~\cite[Lemma~4.1]{SW20}, let $\bar{\varepsilon}_{\White} > 0$ be White's smooth density-gap threshold~\cite[Proposition~3.2(1)]{Whi05}, and set $\varepsilon_{\mathrm{reg}} := \min\{\varepsilon_{\mathrm{SW}}, \bar{\varepsilon}_{\White}, \frac{1}{2}\} > 0$. Suppose $X = (x, t) \in \supp(\mu^\infty)$ ($t \in \Int I_\infty$) has $\Theta_{g_\infty}(\mu^\infty, X) = 1$. Fix $\rho_0 \in (0, \tilde{r}_0]$ with $B_{\tilde{g}_\infty}(x, 2\rho_0) \Subset B$ and $[t - \rho_0^2, t + \rho_0^2] \subset I_\infty$, and set $M_B := \sup_i \sup_{s \in [t - \rho_0^2, t + \rho_0^2]} \mu^i_s(B) < \infty$. Choose a fixed small $\tau_* \in (0, \rho_0^2/4)$ such that
  \[
    \int_B \psi_x\, w^{(\infty)}_{(x, t)}(\cdot, t - \tau_*)\, d\mu^\infty_{t - \tau_*} < 1 + \frac{1}{8}\varepsilon_{\mathrm{reg}}
    \qquad \text{and} \qquad
    C_\mon M_B \rho_0^{-2} e^{-\rho_0^2/(32\tau_*)} < \frac{1}{8}\varepsilon_{\mathrm{reg}},
  \]
  and set the fixed earlier slice $s_* := t - \tau_*$. Choose $\rho_1 \in (0, \min\{\rho_0/4, \sqrt{\tau_*/4}\})$ small enough that for every $Y = (y, s) \in \overline{P_{g_\infty}(X, \rho_1)}$, we have $s - s_* \in [\frac{3}{4}\tau_*, \frac{5}{4}\tau_*]$ (so $25(s - s_*) \le 32\tau_*$) and $\|\psi_y w^{(\infty)}_Y(\cdot, s_*) - \psi_x w^{(\infty)}_X(\cdot, s_*)\|_{C^0(B)} M_B < \frac{1}{8}\varepsilon_{\mathrm{reg}}$. Because $\psi_y w^{(i)}_Y(\cdot, s_*) \to \psi_y w^{(\infty)}_Y(\cdot, s_*)$ uniformly in $(z, Y) \in B \times \overline{P_{g_\infty}(X, \rho_1)}$ with equicontinuous modulus in $Y$ (as $s - s_* \ge \frac{3}{4}\tau_* > 0$), covering $\overline{P_{g_\infty}(X, \rho_1)}$ by a finite net and using fixed-slice convergence $\mu^i_{s_*} \rightharpoonup \mu^\infty_{s_*}$ yields $i_0$ such that for all $i \ge i_0$ and \emph{every} $Y = (y, s) \in \overline{P_{g_\infty}(X, \rho_1)}$,
  \[
    \int_B \psi_y\, w^{(i)}_Y(\cdot, s_*)\, d\mu^i_{s_*} + C_\mon M_B \rho_0^{-2} e^{-\rho_0^2/(25(s - s_*))}
    < 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}}.
  \]
  By localized monotonicity of $\psi_y w^{(i)}_Y$ on $[s_*, s - r^2]$ (noting $s - r^2 \ge t - \rho_1^2 - \tau_*/2 > t - \tau_* = s_*$), we obtain the \emph{uniform positive-scale Gaussian ratio bound}
  \begin{equation}\label{eq:brakke-pos-scale}
    \int_B \psi_y\, w^{(i)}_Y(\cdot, s - r^2)\, d\mu^i_{s - r^2} \le 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}}
    \qquad \forall\, i \ge i_0,\; \forall\, Y = (y, s) \in \overline{P_{g_\infty}(X, \rho_1)},\; \forall\, r \in \big(0, \sqrt{\tau_*/2}\big].
  \end{equation}
  In particular, at every $Y \in \supp(\mu^i) \cap P_{g_\infty}(X, \rho_1)$ ($i \ge i_0$), every blow-up tangent flow of $\mu^i$ in flat $\bR^3$ is a dilation-invariant integral Brakke flow of Gaussian density $\le 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}} < 1 + \varepsilon_{\mathrm{SW}}$, hence a static multiplicity-$1$ plane on $t < 0$ by Schulze--White~\cite[Lemma~4.1]{SW20}; thus $\Theta_{g_i}(\mu^i, Y) = 1$, and by unit-regularity of $\mu^i$ (which rules out abrupt vanishing at $t = 0$), $\supp(\mu^i)$ is classically smooth on $P_{g_\infty}(X, \rho_1)$.
  \item \emph{(Intrinsic uniform smooth graphical estimates in varying metrics)} We claim that
  \[
    \sup_{i \ge i_0} \sup_{Y \in \supp(\mu^i) \cap P_{g_\infty}(X, \rho_1/2)} |A_{g_i}(Y)|_{g_i} < \infty.
  \]
  Otherwise, along a subsequence, the finite maxima
  \[
    M_i := \sup_{Y \in \supp(\mu^i) \cap P_{g_\infty}(X, \frac{3}{4}\rho_1)} d_P\big(Y, \partial P_{g_\infty}(X, \tfrac{3}{4}\rho_1)\big)\, |A_{g_i}(Y)|_{g_i}
  \]
  diverge to $+\infty$ (where $\supp(\mu^i)$ is smooth on the compact closure $\overline{P_{g_\infty}(X, \frac{3}{4}\rho_1)} \subset P_{g_\infty}(X, \rho_1)$, so the continuous nonnegative function $d_P(\cdot, \partial P_{g_\infty}(X, \frac{3}{4}\rho_1))\, |A_{g_i}|_{g_i}$ vanishes on $\partial P_{g_\infty}(X, \frac{3}{4}\rho_1)$ and attains its exact maximum $M_i$ at an interior point). Picking $Y_i \in \supp(\mu^i) \cap P_{g_\infty}(X, \frac{3}{4}\rho_1)$ attaining the maximum $M_i$ (so $d_i \lambda_i = M_i$, where $d_i := d_P(Y_i, \partial P_{g_\infty}(X, \frac{3}{4}\rho_1))$ and $\lambda_i := |A_{g_i}(Y_i)|_{g_i} \to \infty$), and parabolically rescaling $\mu^i$ around $Y_i$ by $\lambda_i$ in $g_i$-geodesic normal coordinates yields smooth flows $\widetilde{M}_i$ on expanding cylinders $P(0, 0, \frac{1}{4} M_i) \nearrow \bR^3 \times \bR$ (since $P_{g_\infty}(Y_i, \frac{1}{2} d_i)$ contains the rescaled cylinder $P(0, 0, \frac{1}{4} M_i)$ for large $i$ under $g_i \to g_\infty$) with metrics $\tilde{g}_i \to g_\Eucl$ in $C^\infty_\loc(\bR^3)$, $|A_{\tilde{g}_i}|_{\tilde{g}_i} \le 2$ everywhere on $P(0, 0, \frac{1}{4} M_i)$, and $|A_{\tilde{g}_i}(0, 0)|_{\tilde{g}_i} = 1$. By local parabolic Schauder estimates on bounded-curvature smooth flows in $\tilde{g}_i \to g_\Eucl$, a subsequence converges smoothly on compact subsets of $\bR^3 \times \bR$ to a proper \emph{smooth} eternal mean curvature flow $\widetilde{M}_\infty \subset \bR^3 \times \bR$ with $|A_{\widetilde{M}_\infty}(0, 0)| = 1$ (hence non-planar) and multiplicity~$1$ (as~\eqref{eq:brakke-pos-scale} prevents two sheets from merging: for any two points of $\widetilde{M}_i$ converging to the same limit point under the uniform bound $|A_{\tilde{g}_i}|_{\tilde{g}_i} \le 2$, evaluating~\eqref{eq:brakke-pos-scale} at a sufficiently small fixed scale $r' > 0$ where each sheet is nearly flat would force the rescaled Gaussian density ratio arbitrarily close to $\ge 2$, contradicting $1 + \frac{1}{2}\varepsilon_{\mathrm{reg}} \le \frac{5}{4}$). Passing~\eqref{eq:brakke-pos-scale} to the limit at every fixed scale $R > 0$ (since $\lambda_i^{-1} R \le \sqrt{\tau_*/2}$ for large $i$) yields $\Theta(\widetilde{M}_\infty, \infty) \le 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}} < 1 + \bar{\varepsilon}_{\White}$, while $|A_{\widetilde{M}_\infty}(0, 0)| = 1$ forces strict monotonicity $\Theta(\widetilde{M}_\infty, \infty) > 1$---contradicting White's smooth density-gap proposition~\cite[Proposition~3.2(1)]{Whi05} (applied legitimately to the proper smooth eternal flow $\widetilde{M}_\infty$ in flat $\bR^3$; cf.~\cite[Theorem~4.2]{SW20},~\cite[p.~30]{Whi21}). From the uniform curvature bound on $P_{g_\infty}(X, \rho_1/2)$, parabolic Schauder estimates in $g_i \to g_\infty$ yield uniform $C^k$ graphical bounds on $P_{g_\infty}(X, \rho)$ for a uniform $\rho \in (0, \rho_1/4)$, and~\eqref{eq:brakke-pos-scale} excludes any additional sheet, establishing smooth multiplicity-one convergence $\supp(\mu^i) \to \supp(\mu^\infty)$ and unit-regularity of $\mu^\infty$.
  \item \emph{(Curved clearing-out and exclusion of additional support)} If $K \Subset M_\infty \times \Int I_\infty$ is compact and disjoint from $\supp(\mu^\infty)$, yet there existed $X_i \in K \cap \supp(\mu^i)$ along a subsequence, passing to $X_i \to X \in K$ gives $1 \le \limsup_{i\to\infty} \Theta_{g_i}(\mu^i, X_i) \le \Theta_{g_\infty}(\mu^\infty, X) = 0$ by Step~(1), a contradiction. Finally, for a single unit-regular integral Brakke flow $(\mu_t)$ with $\mu_{t_0}(U) = 0$ and $U' \Subset U$, set $\rho := \min\{\tilde{r}_0, \frac{1}{2}\dist_{g_\infty}(U', \partial U)\}$, fix $\delta_0 := \frac{1}{2}\min\{\rho^2, \sup I_\infty - t_0\} > 0$, and put $M_U := \sup_{s \in [t_0, t_0 + \delta_0]} \mu_s(U) < \infty$; for any $y \in U'$ and small $\delta \in (0, \delta_0]$ with $C_\mon M_U \rho^{-2} e^{-\rho^2/(25\delta)} < 1$, localized monotonicity from~\eqref{eq:brakke-fixed-slice} at $(y, t_0 + \tau)$ ($\tau \in (0, \delta)$) gives $\Theta_{g_\infty}(\mu, (y, t_0 + \tau)) \le 0 + C_\mon M_U \rho^{-2} e^{-\rho^2/(25\tau)} < 1$, forcing $(y, t_0 + \tau) \notin \supp(\mu)$ by the density lower bound $\Theta \ge 1$ on $\supp(\mu)$ in Step~(1).
\end{enumerate}
Diagonalizing over an exhaustion of $M_\infty \times I_\infty$ yields~(a) and~(b). Assertion~(c) follows verbatim from the proof of Lemma~\ref{lem:brakke-exact}, which uses only Definition~\ref{def:almost-reg}(2) on the compact set $\supp u \Subset M_\infty \times [t_1, t_2]$.
\end{proof}

\begin{lemma}[Curved-metric limits with vanishing mean curvature or shrinker error]\label{lem:curved-213}
Let $\widehat{\cM}_i \subset B^{\bR^3}(0, R_i) \times I_i$ be a sequence of parabolically rescaled bounded almost-regular mean curvature flows in smoothly converging ambient metrics $\widehat{g}_i \to g_\Eucl$ in $C^\infty_\loc(\bR^3)$ with $R_i \to \infty$, $I_i \to I_\infty$ (an open interval), rescaled caps $r_{0, i} \to \infty$, and uniform bounds $\Thhat^{\widehat{\cM}_i} \le A$ and $\genus(\widehat{\cM}_i) \le A$. Suppose the associated unit-regular Brakke flows $(\widehat{\mu}^i_{\tilde{t}})$ converge weakly to a unit-regular Brakke flow $(\mu^\infty_{\tilde{t}})_{\tilde{t} \in I_\infty}$ in flat $(\bR^3, g_\Eucl)$.
\begin{enumerate}[label=(\alph*)]
  \item If for every compact $K \subset \bR^3$ and compact $[a, b] \subset I_\infty$,
  \[
    \lim_{i\to\infty} \int_a^b \int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap K} |\widehat{H}_i|_{\widehat{g}_i}^2\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} = 0,
  \]
  then $(\mu^\infty_{\tilde{t}})_{\tilde{t} \in I_\infty}$ is the stationary flow of a smooth properly embedded minimal surface $\Sigma \subset \bR^3$ with locally constant multiplicity $k : \Sigma \to \bN$, satisfying $\Theta(\Sigma) \le A$ and $\genus(\Sigma) \le A$.
  \item If $I_\infty = (-\infty, \tilde{t}^*)$ (or $(\alpha, \beta)$ with $\beta \le \tilde{t}^*$) and there exists $y^* \in \bR^3$ such that for every compact $K \subset \bR^3$ and compact $[a', b'] \subset I_\infty$,
  \[
    \lim_{i\to\infty} \int_{a'}^{b'} \int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap K}
    \left|\widehat{H}_i + \frac{(y - y^*)^\perp}{2(\tilde{t}^* - \tilde{t})}\right|_{\widehat{g}_i}^2 \rho_{(y^*, \tilde{t}^*)}\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} = 0,
  \]
  then there exist a smooth properly embedded self-shrinker $\Sigma \subset \bR^3$ centered at $y^*$ (i.e.\ obeying $H_\Sigma + \frac{(y - y^*)^\perp}{2} = 0$) with $\Theta(\Sigma) \le A$ and $\genus(\Sigma) \le A$ and a locally constant multiplicity function $k : \Sigma \to \bN$ such that $d\mu^\infty_{\tilde{t}} = k_{\tilde{t}}\, d(\cH^2 \llcorner (|\tilde{t}^* - \tilde{t}|^{1/2}(\Sigma - y^*) + y^*))$ for all $\tilde{t} \in I_\infty$, where $k_{\tilde{t}}(y) := k(|\tilde{t}^* - \tilde{t}|^{-1/2}(y - y^*) + y^*)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix any compact interval $[a, b] \subset I_\infty$. For each integer $m \ge 1$, set $\rho_m := \min\{1,\allowbreak \frac{1}{2}\sqrt{\sup I_\infty - b}\} > 0$ and cover $B(0, m)$ by finitely many Euclidean balls $B_\Eucl(z_\ell, \rho_m/4)$ centered in $B(0, m)$. Choose a strictly increasing sequence of indices $I_0(m) \in \bN$ such that for every $i \ge I_0(m)$, $2(m + \rho_m) < \min\{R_i, r_{0, i}/2\}$, $\|\widehat{g}_i - g_\Eucl\|_{C^2(B(0, 2(m + \rho_m)))} \le \frac{1}{10m}$ (ensuring $B_\Eucl(z_\ell, \rho_m/4) \subset B_{\widehat{g}_i}(z_\ell, \rho_m/2)$), and $\tilde{t} + \rho_m^2 \in I_i$ for all $\tilde{t} \in [a, b]$. Applying~\eqref{eq:gb-slice} (Lemma~\ref{lem:ilmanen-A2}(1)) on each ball $B_{\widehat{g}_i}(z_\ell, \rho_m)$ for $i \ge I_0(m)$ and summing over $\ell$ yields, on every regular slice $\tilde{t} \in [a, b]$,
\[
  \int_{\widehat{\cM}_{i, \tilde{t}} \cap B(0, m)} |A_{\widehat{g}_i}|_{\widehat{g}_i}^2\, d\cH^2_{\widehat{g}_i}
  \le C(m, \rho_m)\left(\int_{\widehat{\cM}_{i, \tilde{t}} \cap B(0, m + 2\rho_m)} |\widehat{H}_i|_{\widehat{g}_i}^2\, d\cH^2_{\widehat{g}_i} + C(A)\right).
\]
Integrating in $\tilde{t}$ over $[a, b]$ (using the uniform area-ratio bound~\eqref{eq:area-ratio} and the hypothesis in~(a) or~(b)) gives $\sup_{i \ge I_0(m)} \int_a^b \int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap B(0, m)} |A_{\widehat{g}_i}|_{\widehat{g}_i}^2\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} \le C_m < \infty$. Because $\|\widehat{g}_i - g_\Eucl\|_{C^1(B(0, 2(m + \rho_m)))} \to 0$, the Euclidean second fundamental form $A_\Eucl$ and Euclidean mean curvature $H_\Eucl$ of the coordinate hypersurfaces $\widehat{\cM}_{i, \reg, \tilde{t}} \cap B(0, m) \subset \bR^3$ satisfy $|A_\Eucl| \le 2|A_{\widehat{g}_i}|_{\widehat{g}_i} + o(1)$ and $|H_\Eucl - \widehat{H}_i| \le o(1)(|A_{\widehat{g}_i}|_{\widehat{g}_i} + 1)$. Writing $\beta_{\tilde{t}} \equiv 0$ in Case~(a) and $\beta_{\tilde{t}}(y) := -\frac{(y - y^*)^\perp}{2(\tilde{t}^* - \tilde{t})}$ in Case~(b), we obtain for every $m \ge 1$:
\begin{gather*}
  \sup_{i \ge I_0(m)} \int_a^b \int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap B(0, m)} |A_\Eucl|^2\, d\cH^2_\Eucl\, d\tilde{t} \le C'_m < \infty, \\
  \lim_{i\to\infty} \int_a^b \underbrace{\int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap B(0, m)} |H_\Eucl - \beta_{\tilde{t}}|^2\, d\cH^2_\Eucl}_{=: E_i^{(m)}(\tilde{t})}\, d\tilde{t} = 0.
\end{gather*}

\smallskip
\noindent\textbf{Step 1 (Simultaneous Fatou slice selection across the exhaustion $\{B(0, m)\}$).}
Define the nondecreasing truncation index $m(i) := \max\{m \ge 1 : I_0(m) \le i\}$ (taking $m(i) = 0$ for $i < I_0(1)$, so $m(i) \to \infty$ as $i \to \infty$ and every $m \le m(i)$ satisfies $i \ge I_0(m)$), and set
\[
  F_i(\tilde{t}) := \sum_{m=1}^{m(i)} 2^{-m}(C'_m + 1)^{-1} \int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap B(0, m)} |A_\Eucl|^2\, d\cH^2_\Eucl,
  \qquad
  G_i(\tilde{t}) := \sum_{m=1}^{m(i)} 2^{-m}\min\big\{1,\, E_i^{(m)}(\tilde{t})\big\}.
\]
Then $\int_a^b F_i(\tilde{t})\, d\tilde{t} \le 1$ for every $i$ and $\int_a^b G_i(\tilde{t})\, d\tilde{t} \to 0$ as $i \to \infty$ (by dominated convergence on the truncated sum, since $\int_a^b \min\{1, E_i^{(m)}\}\, d\tilde{t} \to 0$ for each fixed $m$). Passing to a subsequence with $G_i(\tilde{t}) \to 0$ for a.e.\ $\tilde{t} \in [a, b]$ and applying Fatou's lemma to $F_i$, there exists $\tilde{t}_0 \in (a, b)$ (in fact a full-measure set of such $\tilde{t}_0$) and a further subsequence (still denoted $i$) along which $\tilde{t}_0$ is a regular time of every $\widehat{\cM}_i$ and, for \emph{every} $m \in \bN$ simultaneously (for all $i \ge I_0(m)$), the smooth properly embedded coordinate surfaces $M_i := \widehat{\cM}_{i, \tilde{t}_0} \cap B(0, R_i)$ inside the closed parent slice $\widehat{\cM}_{i, \tilde{t}_0}$ satisfy:
\begin{enumerate}[label=(\roman*)]
  \item $\sup_{i \ge I_0(m)} \int_{M_i \cap B(0, m)} |A_\Eucl^{M_i}|^2\, d\cH^2_\Eucl < \infty$;
  \item $\lim_{i\to\infty} \int_{M_i \cap B(0, m)} |H_\Eucl^{M_i} - \beta_{\tilde{t}_0}|^2\, d\cH^2_\Eucl = 0$;
  \item $\cH^2_\Eucl(M_i \cap B(y, \rho)) \le C A \rho^2$ for all $y \in B(0, m)$ and $\rho \in (0, m]$ (by~\eqref{eq:area-ratio} and $\widehat{g}_i \to g_\Eucl$), and $\genus(\widehat{\cM}_{i, \tilde{t}_0}) \le A$;
  \item $\cH^2_\Eucl \llcorner M_i \rightharpoonup \mu^\infty_{\tilde{t}_0}$ as Radon measures on $\bR^3$.
\end{enumerate}

\smallskip
\noindent\textbf{Step 2 (Purely spatial elliptic sheeting, curvature-varifold lower semicontinuity, removability, and covering-map genus bound at $\tilde{t}_0$).}
Notice that a smooth surface in $\bR^3$ solves $H_\Eucl = \beta_{\tilde{t}_0}$ if and only if it is minimal with respect to the smooth conformally Euclidean metric $g_{\mathrm{eff}} := g_\Eucl$ in Case~(a), or $g_{\mathrm{eff}} := \exp(-\frac{|y - y^*|^2}{4(\tilde{t}^* - \tilde{t}_0)})\, g_\Eucl$ in Case~(b). By~(i), the curvature measures $\alpha_i := |A_\Eucl^{M_i}|^2\,\cH^2_\Eucl \llcorner M_i$ subconverge weakly on $\bR^3$ to a Radon measure $\alpha$. Let $\varepsilon_0 = \varepsilon_0(A) > 0$ be chosen sufficiently small below (smaller than the threshold of Simon's graphical decomposition lemma~\cite[Theorem~10 and Corollary~11]{Ilm95}, cf.~\cite{Sim93}, and small enough for Allard's regularity theorem~\cite{All72}), and define the concentration set $\cB := \{y \in \bR^3 : \alpha(\{y\}) \ge \varepsilon_0\}$, which is discrete in $\bR^3$ because $\alpha(B(0, m)) < \infty$ for every $m$.

We first record a purely elementary boundary-correspondence property for Simon's graphical decomposition~\cite[Theorem~10 and Corollary~11, pp.~17--18]{Ilm95} (cf.~\cite{Sim93}), which will be used both for pairwise one-sidedness and for the covering-map genus bound below. Suppose $M \subset B(x_0, R)$ is a smooth properly embedded surface obeying $\int_{M \cap B(x_0, R)} |A_\Eucl^M|^2\, d\cH^2_\Eucl < \tilde{\delta} \le \varepsilon_0$ and $\cH^2_\Eucl(M \cap B(y, r)) \le C A r^2$ for all $B(y, r) \subset B(x_0, R)$. Applying~\cite[Theorem~10, pp.~17--18]{Ilm95} on $B(x_0, R)$ with $\varepsilon := \tilde{\delta}^{1/2}$ and $\beta := \frac{1}{2(2\cdot 3 - 3)} = \frac{1}{6}$ (so $\varepsilon^\beta = \tilde{\delta}^{1/12}$ and $\varepsilon^{1/2} = \tilde{\delta}^{1/4}$) produces pairwise disjoint closed pimple $2$-disks $P_1, \dots, P_N \subset M \cap B(x_0, R)$ with $\sum_{m=1}^N \diam(P_m) \le C_{\mathrm{Sim}}(A)\tilde{\delta}^{1/4} R$ such that for any transverse radius $s \in [R/4, R/2]$ with $\partial B(x_0, s) \cap \bigcup_m P_m = \emptyset$, $M \cap B(x_0, s) = \bigsqcup_\ell D_\ell$ splits into pairwise disjoint embedded open $2$-disks (whose closures $\overline{D}_\ell = D_\ell \cup \partial D_\ell$ in $\overline{B(x_0, s)}$ are compact smooth embedded $2$-disks with boundary circles $\partial D_\ell \subset \partial B(x_0, s)$ disjoint from all pimples). Let $D = D_\ell$ be any component intersecting $B(x_0, \frac{7}{8} s)$, let $P_1, \dots, P_q \subset D$ be the pimple disks contained in $D$, and let $G := D \setminus \bigcup_{m=1}^q P_m = \operatorname{graph}(u|_{\Omega \setminus \bigcup_{p=1}^{p_0} B_p})$ over a $2$-plane $L$, with simply connected open domain $\Omega \subset L$, pairwise disjoint closed planar disks $B_1, \dots, B_{p_0} \subset \Omega$, and $|u|/R + |Du| \le \eta_1 := C_{\mathrm{Sim}}(A)\tilde{\delta}^{1/12} \ll 10^{-2}$. Then, for $\varepsilon_0 = \varepsilon_0(A)$ sufficiently small:
\begin{quote}
  \emph{(Unrestricted boundary correspondence.)} (i)~$u$ extends uniquely by continuity to $\bar{u} : \Omega \setminus \bigcup_{p=1}^{p_0} B_p^\circ \to L^\perp$ (smooth on $\Omega \setminus \bigcup_p B_p$ and $\frac{\pi}{2}\eta_1$-Lipschitz near each $\partial B_p$); (ii)~$p_0 = q$ and, after relabeling, $\partial P_p = \operatorname{graph}(\bar{u}|_{\partial B_p})$ for every $p = 1, \dots, q$, whence $\diam(B_p) \le \diam(P_p)$ and $\sum_{p=1}^q \diam(B_p) \le \sum_{p=1}^q \diam(P_p) \le C_{\mathrm{Sim}}(A)\tilde{\delta}^{1/4} R$; and (iii)~$\partial\Omega = \operatorname{proj}_L(\partial D)$.
\end{quote}
\emph{Proof of unrestricted boundary correspondence.} Pick $z_* \in D \cap B(x_0, \frac{7}{8} s)$. Since $B(z_*, \frac{1}{8} s) \subset B(x_0, s)$, applying~\cite[Corollary~11, p.~18]{Ilm95} at center $z_*$ with radius $\frac{1}{16} s$ (whose double ball lies in $B(x_0, s)$, so the component of $M \cap B(z_*, \frac{1}{16} s)$ through $z_*$ lies inside $D$) yields $\cH^2_\Eucl(D) \ge \frac{\pi}{2}(\frac{1}{16} s)^2 = \frac{\pi}{512} s^2$. By the quadratic area-ratio bound, $\cH^2_\Eucl(\bigcup_{m=1}^q P_m) \le C A(\sum_{m=1}^q \diam(P_m))^2 \le 16 C A C_{\mathrm{Sim}}(A)^2 \tilde{\delta}^{1/2} s^2 < \frac{\pi}{2000} s^2$ (for $\varepsilon_0(A)$ small), leaving $\cH^2_\Eucl(G) \ge \frac{\pi}{1000} s^2$ and hence $\cH^2(\Omega) \ge \cH^2(\Omega \setminus \bigcup_p B_p) \ge (1 + \eta_1^2)^{-1/2}\cH^2_\Eucl(G) \ge \frac{\pi}{1100} s^2 \gg (\sum_{m=1}^q \diam(P_m))^2$. Next, since $G \subset B(x_0, s)$, $\Omega \setminus \bigcup_{p=1}^{p_0} B_p = \operatorname{proj}_L(G)$ is bounded, so the open set $\Omega$ is bounded; because $B_1, \dots, B_{p_0} \subset \Omega$ are finitely many pairwise disjoint closed disks in open $\Omega$, each $B_p = \overline{B_L(c_p, r_p)}$ admits a concentric open annular collar $A_p := \{v \in L : r_p < |v - c_p| < r_p + \tau_p\} \subset \Omega \setminus \bigcup_{p'=1}^{p_0} B_{p'}$ ($\tau_p > 0$). For any $v_1, v_2 \in A_p$, detouring the straight segment $[v_1, v_2] \subset B_L(c_p, r_p + \tau_p)$ around $B_p$ along the shorter exterior circular arc (nudged outward into $A_p$) multiplies length by at most $\frac{\pi}{2}$, giving $|u(v_1) - u(v_2)| \le \frac{\pi}{2}\eta_1|v_1 - v_2|$ on $A_p$ and hence a unique continuous extension $\bar{u}$ onto $\Omega \setminus \bigcup_{p=1}^{p_0} B_p^\circ$, proving~(i). Now form the closed graphical subsurface $\overline{G} := \overline{D} \setminus \bigcup_{m=1}^q P_m^\circ = \cl_{\overline{D}}(G)$ (noting $\partial D$ and all $\partial P_m$ are pairwise disjoint and approached from $G$), whose boundary $\overline{G} \setminus G = \partial D \sqcup \bigsqcup_{m=1}^q \partial P_m$ is a disjoint union of $q + 1$ smooth embedded circles. For each $p \in \{1, \dots, p_0\}$, the continuous map $\Phi_p(v) := (v, \bar{u}(v))$ on $\partial B_p$ has continuous left inverse $\operatorname{proj}_L$ and is therefore an embedding onto a simple closed curve $\gamma_p \subset \overline{G}$; since $\operatorname{proj}_L(\gamma_p) = \partial B_p$ is disjoint from $\operatorname{proj}_L(G) = \Omega \setminus \bigcup_{p'} B_{p'}$, we have $\gamma_p \subset \overline{G} \setminus G$. By connectedness of $\gamma_p \cong S^1$ and surjectivity of any topological embedding $S^1 \hookrightarrow S^1$, $\gamma_p$ equals one entire boundary circle $C_p \in \{\partial D, \partial P_1, \dots, \partial P_q\}$. Since the sets $\partial B_p = \operatorname{proj}_L(C_p)$ are pairwise disjoint, $C_1, \dots, C_{p_0}$ are pairwise distinct. Moreover, $G = D \setminus \bigcup_{m=1}^q P_m$ is homeomorphic via $v \mapsto (v, u(v))$ to $\Omega \setminus \bigcup_{p=1}^{p_0} B_p$, where the bounded simply connected open planar domain $\Omega \subset L$ is homeomorphic to an open disk by the Riemann mapping theorem; comparing $H_1(G; \bZ) \cong \bZ^q \cong \bZ^{p_0}$ forces $p_0 = q$. Let $C_0$ be the unique remaining circle in $\{\partial D, \partial P_1, \dots, \partial P_q\} \setminus \{C_1, \dots, C_q\}$. For any $v_\infty \in \partial\Omega$, choosing $v_k \in \Omega \setminus \bigcup_p B_p$ with $v_k \to v_\infty$, any subsequential limit $y_\infty$ of $(v_k, u(v_k)) \in G$ lies in $\overline{G} \setminus G$ with $\operatorname{proj}_L(y_\infty) = v_\infty \in \partial\Omega$, so $y_\infty \notin \bigcup_{p=1}^q C_p$ (as $\operatorname{proj}_L(C_p) = \partial B_p \subset \Omega$ is disjoint from $\partial\Omega$), forcing $y_\infty \in C_0$ and thus $\partial\Omega \subset \operatorname{proj}_L(C_0)$. If $C_0$ were a pimple boundary $\partial P_m$, then projecting the bounded open set $\Omega$ onto two orthogonal coordinate axes in $L$ (every line meeting $\Omega$ meets $\partial\Omega \subset \operatorname{proj}_L(\partial P_m)$) would give $\cH^2(\Omega) \le \diam(P_m)^2 \le (\sum_{m=1}^q \diam(P_m))^2$, contradicting $\cH^2(\Omega) \ge \frac{\pi}{1100} s^2 \gg (\sum_{m=1}^q \diam(P_m))^2$. Hence $C_0 = \partial D$: relabeling yields $\partial P_p = \operatorname{graph}(\bar{u}|_{\partial B_p})$ for every $p = 1, \dots, q$, and $1$-Lipschitzness of $\operatorname{proj}_L$ gives $\diam(B_p) = \diam(\partial B_p) \le \diam(P_p)$ and $\sum_{p=1}^q \diam(B_p) \le \sum_{p=1}^q \diam(P_p)$, proving~(ii). Finally, for every $y \in \partial D \subset \overline{G} \setminus G$, taking $(v_k, u(v_k)) \in G$ converging to $y$ gives $v_k \to v := \operatorname{proj}_L(y) \in \overline{\Omega} \setminus \bigcup_p B_p^\circ$; here $v \notin \Omega \setminus \bigcup_p B_p$ (else continuity of $u$ at $v$ yields $y = (v, u(v)) \in G$, impossible) and $v \notin \partial B_p$ (else continuity of $\bar{u}$ at $v$ yields $y = (v, \bar{u}(v)) \in \partial P_p$, contradicting $\partial D \cap \partial P_p = \emptyset$), so $v \in \partial\Omega$. Combined with $\partial\Omega \subset \operatorname{proj}_L(\partial D)$, this proves~(iii).

Fix any $y_0 \in \supp(\mu^\infty_{\tilde{t}_0}) \setminus \cB$. Choose $\rho > 0$ small enough that $\alpha(\overline{B}(y_0, 4\rho)) < \varepsilon_0$ and $e^{2\Lambda \rho} \le 1 + \varepsilon_0^{1/12}$, where $\Lambda := \sup_{B(y_0, 4\rho)} |\beta_{\tilde{t}_0}|$. Then $\int_{M_i \cap B(y_0, 4\rho)} |A_\Eucl^{M_i}|^2\, d\cH^2_\Eucl < \varepsilon_0$ for all large $i$, together with~(ii)--(iii). Applying Simon's decomposition~\cite[Theorem~10 and Corollary~11, pp.~17--18]{Ilm95} on $B(y_0, R)$ with $R := 4\rho$ and $\tilde{\delta} = \varepsilon_0$, there exist good transverse radii $s_i \in [\frac{5}{4}\rho, 2\rho] \subset [R/4, R/2]$ disjoint from the Simon pimple disks such that $M_i \cap B(y_0, s_i)$ decomposes into pairwise disjoint embedded disks; discarding any boundary-cap components disjoint from $B(y_0, \rho)$ leaves a uniformly bounded number $L_i \le L(A)$ of pairwise disjoint embedded disks $D_{i, 1}, \dots, D_{i, L_i}$ intersecting $B(y_0, \rho)$ (with $\rho \le \frac{4}{5} s_i < \frac{7}{8} s_i$ and $\partial D_{i, \ell} \subset \partial B(y_0, s_i)$, so the unrestricted boundary-correspondence property above applies to every $D_{i, \ell}$), each obeying the single-layer area bound $\cH^2_\Eucl(D_{i, \ell}) \le (1 + C(A)\varepsilon_0^{1/12})\pi s_i^2$ (combining the graphical part of gradient $\le C(A)\varepsilon_0^{1/12}$ with the pimple diameter bound $\sum_m \diam(P_m) \le 4 C_{\mathrm{Sim}}(A)\varepsilon_0^{1/4}\rho$ and~(iii), cf.~\cite[Corollary~11 and pp.~22--23]{Ilm95}). Passing to a subsequence with $L_i \equiv L$ and $s_i \to s \in [\frac{5}{4}\rho, 2\rho]$, by Allard's compactness theorem and~(ii) each disk $D_{i, \ell}$ subconverges as an integral $2$-varifold in $B(y_0, s)$ to an integral $2$-varifold $\nu_\ell$ weakly solving $H_\Eucl = \beta_{\tilde{t}_0}$ (bounded in norm by $\Lambda$ on $B(y_0, s)$) with total mass $\nu_\ell(B(y_0, s)) \le (1 + C(A)\varepsilon_0^{1/12})\pi s^2$. Setting $\varepsilon_1 := \varepsilon_0^{1/12}$, for every $x \in \supp(\nu_\ell) \cap B(y_0, \varepsilon_1 s)$ we have $B(x, (1 - \varepsilon_1)s) \subset B(y_0, s)$, so Allard's monotonicity formula~\cite[\S 5.1]{All72} yields
\[
  \Theta^2(\nu_\ell, x)
  \le e^{\Lambda s}\,\frac{\nu_\ell(B(x, (1 - \varepsilon_1)s))}{\pi(1 - \varepsilon_1)^2 s^2}
  \le e^{\Lambda s}\,\frac{\nu_\ell(B(y_0, s))}{\pi(1 - \varepsilon_1)^2 s^2}
  \le \frac{(1 + \varepsilon_0^{1/12})(1 + C(A)\varepsilon_0^{1/12})}{(1 - \varepsilon_0^{1/12})^2}
  < 1 + \delta_{\mathrm{Allard}}
\]
for $\varepsilon_0 = \varepsilon_0(A)$ sufficiently small. By Allard's regularity theorem~\cite{All72} (cf.~\cite[Theorem~9, p.~17]{Ilm95}) and elliptic Schauder estimates, each nonempty $D_\ell := \supp(\nu_\ell) \cap B(y_0, \varepsilon_1 s/2)$ is a smooth embedded $g_{\mathrm{eff}}$-minimal disk of multiplicity~$1$ (skipping any $\ell$ for which $\supp(\nu_\ell) \cap B(y_0, \varepsilon_1 s/2) = \emptyset$). To establish Hausdorff convergence $D_{i, \ell} \to \supp(\nu_\ell)$ on compact subsets of $B(y_0, s)$ without invoking Allard monotonicity on the approximating sequence under $L^2$ mean-curvature error, we use the uniform local lower area bound of~\cite[Corollary~11, p.~18]{Ilm95}: for any compact $K \Subset B(y_0, s)$ and any $r > 0$ with $2r < \dist(K, \partial B(y_0, s))$, whenever $i$ is large enough that $B(x, 2r) \Subset B(y_0, s_i) \subset B(y_0, 4\rho)$ for every $x \in D_{i, \ell} \cap K$, the connected component $M'$ of $M_i \cap B(x, r)$ containing $x$ lies inside the component $D_{i, \ell}$ of $M_i \cap B(y_0, s_i)$ and satisfies
\[
  \cH^2_\Eucl\big(D_{i, \ell} \cap B(x, r)\big)
  \ge \cH^2_\Eucl(M')
  \ge \pi r^2\big(1 - C(A)\varepsilon_0^{1/6}\big)
  \ge \frac{\pi}{2} r^2
\]
(for $\varepsilon_0 = \varepsilon_0(A)$ sufficiently small). In particular, if $x_i \in D_{i, \ell} \cap K$ converges to $x \in K$, weak convergence $\cH^2_\Eucl \llcorner D_{i, \ell} \rightharpoonup \nu_\ell$ yields $\nu_\ell(\overline{B(x, r)}) \ge \limsup_{i \to \infty} \cH^2_\Eucl(D_{i, \ell} \cap B(x_i, r/2)) \ge \frac{\pi}{8} r^2 > 0$ for every small $r > 0$, forcing $x \in \supp(\nu_\ell)$; conversely, any $x \in \supp(\nu_\ell) \cap K$ satisfies $\liminf_{i \to \infty} \cH^2_\Eucl(D_{i, \ell} \cap B(x, r)) \ge \nu_\ell(B(x, r)) > 0$, so $D_{i, \ell} \cap B(x, r) \neq \emptyset$ for all large $i$. Thus $D_{i, \ell} \to \supp(\nu_\ell)$ in Hausdorff distance on every compact subset of $B(y_0, s)$.

To establish embeddedness via pairwise one-sidedness of the limit disks on $B(y_0, \varepsilon_1 s/8)$ (following~\cite[Proof of Theorem~2, p.~27]{Ilm95}), fix any distinct pair $\ell \neq \ell' \in \{1, \dots, L\}$ such that $D_\ell$ and $D_{\ell'}$ meet in $B(y_0, \varepsilon_1 s/8)$ (if they are disjoint on $B(y_0, \varepsilon_1 s/8)$ there is nothing to show). Pick a point $y_\ell \in D_\ell \cap B(y_0, \varepsilon_1 s/8)$, let $L_\ell := y_\ell + T_{y_\ell} D_\ell$ be the affine tangent plane with unit normal $\nu_\ell$, and let $\Pi_\ell : \bR^3 \to L_\ell$ denote the orthogonal projection onto $L_\ell$. Because $D_\ell$ is a smooth properly embedded disk in $B(y_0, \varepsilon_1 s/2)$ with small slope $\le 10^{-2}$ over $L_\ell$ (by Allard regularity for $\varepsilon_0 = \varepsilon_0(A)$ small), it separates $B(y_0, \varepsilon_1 s/2)$ into two connected open components $V^+, V^-$ (with $y_\ell \pm \frac{1}{10}\varepsilon_1 s\,\nu_\ell \in V^\pm$), and the macroscopic compact connected sets $K_0^\pm := \{x \in V^\pm \cap \overline{B(y_\ell, \frac{1}{5}\varepsilon_1 s)} : \dist(x, D_\ell) \ge \frac{1}{20}\varepsilon_1 s\} \subset V^\pm$ stay at positive distance from $D_\ell$.

We construct a transverse line segment $\Lambda_i$ crossing $D_{i, \ell}$ exactly once as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{(Uniform local lower area of the approximating graphical part)} By Hausdorff convergence $D_{i, \ell} \to D_\ell$, pick $y_{i, \ell} \in D_{i, \ell}$ with $y_{i, \ell} \to y_\ell$. For all large $i$, $B(y_{i, \ell}, \frac{1}{10}\varepsilon_1 s) \subset B(y_\ell, \frac{1}{8}\varepsilon_1 s)$ and $B(y_{i, \ell}, \frac{1}{5}\varepsilon_1 s) \Subset B(y_0, s_i)$, so the local lower area bound above yields
  \[
    \cH^2_\Eucl\big(D_{i, \ell} \cap B(y_\ell, \tfrac{1}{8}\varepsilon_1 s)\big)
    \ge \cH^2_\Eucl\big(D_{i, \ell} \cap B(y_{i, \ell}, \tfrac{1}{10}\varepsilon_1 s)\big)
    \ge \frac{\pi}{200}\,\varepsilon_1^2 s^2.
  \]
  Write Simon's graphical decomposition of $D_{i, \ell}$ on $B(y_0, s_i)$ as $G_{i, \ell} := D_{i, \ell} \setminus \bigcup_m P_{i, \ell, m} = \operatorname{graph}(u_{i, \ell}|_{\Omega_{i, \ell} \setminus \bigcup_p B_{i, \ell, p}})$ over a $2$-plane $L_{i, \ell}$ with $|u_{i, \ell}|/(4\rho) + |Du_{i, \ell}| \le C(A)\varepsilon_0^{1/12} \ll 10^{-2}$, pairwise disjoint closed disks $B_{i, \ell, p} \subset \Omega_{i, \ell}$, and pimples obeying $\sum_m \diam(P_{i, \ell, m}) \le C(A)\varepsilon_0^{1/4} s$. By the quadratic area-ratio bound~(iii), each pimple $P_{i, \ell, m}$ satisfies $\cH^2_\Eucl(P_{i, \ell, m}) \le C A\,\diam(P_{i, \ell, m})^2$, so
  \[
    \cH^2_\Eucl\Big(\bigcup_m P_{i, \ell, m}\Big)
    \le C A\Big(\sum_m \diam(P_{i, \ell, m})\Big)^2
    \le C'(A)\,\varepsilon_0^{1/2} s^2
    \le \frac{\pi}{1000}\,\varepsilon_1^2 s^2
  \]
  (since $\varepsilon_1^2 = \varepsilon_0^{1/6} \gg \varepsilon_0^{1/2}$ for $\varepsilon_0 = \varepsilon_0(A)$ small), leaving graphical area $\cH^2_\Eucl(G_{i, \ell} \cap B(y_\ell, \frac{1}{8}\varepsilon_1 s)) \ge \frac{\pi}{250}\varepsilon_1^2 s^2$.
  \item \emph{(Injectivity and positive Jacobian of $\Pi_\ell$ on $G_{i, \ell} \cap B(y_0, \varepsilon_1 s/2)$)} Because $y_{i, \ell} \in D_{i, \ell} \cap B(y_0, \frac{1}{4}\varepsilon_1 s)$ can be shifted off any pimple into $G_{i, \ell}$ by at most $C(A)\varepsilon_0^{1/4} s \ll \varepsilon_1 s$ and $|u_{i, \ell}| \le 4\rho C(A)\varepsilon_0^{1/12} \ll 0.01 s_i$ on $G_{i, \ell}$, we have $\dist(y_0, L_{i, \ell}) \le 0.05 s_i$ (hence every $y \in \partial D_{i, \ell} \subset \partial B(y_0, s_i)$ satisfies $|(y - y_0)^\perp| \le 0.06 s_i < 0.1 s_i$). By the unrestricted boundary-correspondence property proved above, we already have $\partial\Omega_{i, \ell} = \operatorname{proj}_{L_{i, \ell}}(\partial D_{i, \ell})$ (with $\partial D_{i, \ell} \subset \partial B(y_0, s_i)$) and $\sum_p \diam(B_{i, \ell, p}) \le \sum_m \diam(P_{i, \ell, m}) \le C(A)\varepsilon_0^{1/4} s \ll 0.05 s_i$; hence $\partial\Omega_{i, \ell}$ stays at distance $\ge \sqrt{1 - 0.1^2}\, s_i > 0.99 s_i$ from $w_0 := \operatorname{proj}_{L_{i, \ell}}(y_0)$, so $B_{L_{i, \ell}}(w_0, 0.90 s_i) \Subset \Omega_{i, \ell}$ (containing the projection of the shifted graphical point near $y_{i, \ell}$, hence lying inside $\Omega_{i, \ell}$). Detouring any straight segment in $B_{L_{i, \ell}}(w_0, 0.80 s_i)$ around the disjoint closed disks $B_{i, \ell, p}$ along slightly nudged exterior circular arcs (staying inside $B_{L_{i, \ell}}(w_0, 0.85 s_i) \Subset \Omega_{i, \ell}$ since $\sum_p \diam(B_{i, \ell, p}) \ll 0.05 s_i$) multiplies length by at most $\frac{\pi}{2} + o(1)$, giving the global Lipschitz bound $|u_{i, \ell}(v_1) - u_{i, \ell}(v_2)| \le \frac{\pi}{2} C(A)\varepsilon_0^{1/12}|v_1 - v_2| \le 10^{-2}|v_1 - v_2|$ on $G_{i, \ell} \cap B(y_0, \varepsilon_1 s/2)$. Picking two orthogonal pairs of points on $D_\ell \cap B(y_\ell, \frac{1}{8}\varepsilon_1 s)$ at separation $\ge \frac{1}{5}\varepsilon_1 s$, approximating them by points of $G_{i, \ell}$ within $10^{-3}\varepsilon_1 s$ (via Hausdorff convergence $D_{i, \ell} \to D_\ell$ and $\sum_m \diam(P_{i, \ell, m}) \ll 10^{-4}\varepsilon_1 s$), and comparing chords forces $\angle(L_{i, \ell}, L_\ell) \le \frac{1}{20}$ for all large $i$. Consequently, every chord and every tangent plane of $G_{i, \ell} \cap B(y_0, \varepsilon_1 s/2)$ makes angle $\le \frac{1}{20} + 10^{-2} < 0.07$ with $L_\ell$, proving that $\Pi_\ell|_{G_{i, \ell} \cap B(y_0, \varepsilon_1 s/2)}$ is \emph{injective} with projection Jacobian $J\Pi_\ell \ge \cos(0.07) > \frac{1}{2}$ everywhere.
  \item \emph{(Projected graphical area lower bound and single transverse fiber $\Lambda_i$)} By the area formula and injectivity of $\Pi_\ell|_{G_{i, \ell} \cap B(y_0, \varepsilon_1 s/2)}$,
  \[
    \cH^2_\Eucl\Big(\Pi_\ell\big(G_{i, \ell} \cap B(y_\ell, \tfrac{1}{8}\varepsilon_1 s)\big)\Big)
    = \int_{G_{i, \ell} \cap B(y_\ell, \frac{1}{8}\varepsilon_1 s)} J\Pi_\ell\, d\cH^2_\Eucl
    > \frac{1}{2}\cdot\frac{\pi}{250}\,\varepsilon_1^2 s^2
    = \frac{\pi}{500}\,\varepsilon_1^2 s^2,
  \]
  whereas the projections of all pimples of $D_{i, \ell}$ onto $L_\ell$ have total $2$-dimensional area at most $\pi \sum_m \diam(P_{i, \ell, m})^2 \le \pi C(A)^2 \varepsilon_0^{1/2} s^2 \ll \frac{\pi}{500}\varepsilon_1^2 s^2$ (for $\varepsilon_0 = \varepsilon_0(A)$ small). Hence for every large $i$ there exists $x'_i \in \Pi_\ell(G_{i, \ell} \cap B(y_\ell, \frac{1}{8}\varepsilon_1 s)) \setminus \bigcup_m \Pi_\ell(P_{i, \ell, m})$. Define the vertical segment $\Lambda_i := \{x'_i + t\nu_\ell : t \in [-0.15\varepsilon_1 s,\, +0.15\varepsilon_1 s]\}$. Since $|x'_i - y_\ell| < \frac{1}{8}\varepsilon_1 s$, we have $\Lambda_i \subset B(y_\ell, \frac{1}{5}\varepsilon_1 s) \subset B(y_0, \varepsilon_1 s/2)$ (as $\sqrt{0.125^2 + 0.15^2} < 0.2$), and since $D_\ell \cap B(y_\ell, \frac{1}{5}\varepsilon_1 s)$ has height $\le 0.002\varepsilon_1 s$ and slope $\le 10^{-2}$ over $L_\ell$, the endpoints $x'_i \pm 0.15\varepsilon_1 s\,\nu_\ell$ lie at distance $> 0.14\varepsilon_1 s > \frac{1}{20}\varepsilon_1 s$ from $D_\ell$ and hence belong to $K_0^+$ and $K_0^-$ respectively. By construction, $\Lambda_i$ misses all pimples $P_{i, \ell, m}$, meets $G_{i, \ell} \cap B(y_\ell, \frac{1}{8}\varepsilon_1 s)$ at a point $q_i$ with $\Pi_\ell(q_i) = x'_i$ (which satisfies $|(q_i - x'_i) \cdot \nu_\ell| \le |q_i - y_\ell| < \frac{1}{8}\varepsilon_1 s < 0.15\varepsilon_1 s$), and by injectivity and transversality of $\Pi_\ell|_{G_{i, \ell} \cap B(y_0, \varepsilon_1 s/2)}$ intersects $D_{i, \ell}$ transversely at the \emph{unique} point $q_i$.
\end{enumerate}

Now let $K^+ \subset V^+$ and $K^- \subset V^-$ be arbitrary compact connected subsets containing $K_0^+$ and $K_0^-$ respectively. For all large $i$, Hausdorff convergence $D_{i, \ell} \to D_\ell$ keeps $D_{i, \ell}$ disjoint from $K^+ \cup K^-$, while the single transverse crossing of $\Lambda_i$ across the separating embedded disk $D_{i, \ell} \subset B(y_0, s_i)$ forces $K^+$ and $K^-$ to lie in \emph{opposite} connected components of $B(y_0, s_i) \setminus D_{i, \ell}$. Because $D_{i, \ell'}$ is connected and disjoint from $D_{i, \ell}$, for each large $i$ it must be disjoint from either $K^+$ or $K^-$; passing to a subsequence (so one side, say $K^-$, is avoided for all $i$) and using Hausdorff convergence $D_{i, \ell'} \to D_{\ell'}$ yields $D_{\ell'} \cap \Int(K^-) = \emptyset$. Exhausting $V^\pm$ by increasing compact connected subsets $K_0^\pm \subset K_1^\pm \subset K_2^\pm \subset \dots \nearrow V^\pm$ satisfying $K_m^\pm \subset \Int(K_{m+1}^\pm)$ for every $m$ (so $\bigcup_{m=1}^\infty \Int(K_m^\pm) = V^\pm$), by pigeonhole one of the two alternatives $D_{\ell'} \cap \Int(K_m^-) = \emptyset$ or $D_{\ell'} \cap \Int(K_m^+) = \emptyset$ holds for infinitely many $m$ and hence for all $m$, giving either $D_{\ell'} \cap V^- = \emptyset$ (so $D_{\ell'} \subset \overline{V^+}$) or $D_{\ell'} \cap V^+ = \emptyset$ (so $D_{\ell'} \subset \overline{V^-}$) and placing $D_{\ell'}$ strictly on one side of $D_\ell$ in $B(y_0, \varepsilon_1 s/2)$. By the strong maximum principle for $g_{\mathrm{eff}}$-minimal surfaces, $D_\ell$ and $D_{\ell'}$ are either coincident or disjoint on $B(y_0, \varepsilon_1 s/2)$ (and in particular on the open neighborhood $B(y_0, \varepsilon_1 s/8)$ of $y_0$). Hence $\Sigma_0 := \supp(\mu^\infty_{\tilde{t}_0}) \setminus \cB$ is a smooth embedded minimal surface in $(\bR^3 \setminus \cB, g_{\mathrm{eff}})$, and the integral varifolds $|M_i|$ converge weakly on $\bR^3 \setminus \cB$ to $k\,|\Sigma_0|$ for a locally constant integer multiplicity $k : \Sigma_0 \to \bN$.

To prove lower semicontinuity of $\int |A_\Eucl|^2$ on every precompact open $U \Subset \bR^3 \setminus \cB$ (in the spirit of Hutchinson's curvature varifolds~\cite{Hut86}, requiring no $C^{1,\gamma}$-convergence of $M_i$), let $P^M(y) = \mathrm{proj}_{T_y M} \in \mathrm{Sym}_{3 \times 3}(\bR)$ denote the orthogonal projection onto $T_y M$ (independent of orientation) and $B^M_{jrs} := \langle \nabla^M P^M_{rs}, e_j\rangle$ its tangential gradient tensor, which satisfies $\sum_{j, r, s = 1}^3 (B^M_{jrs})^2 = 2|A^M_\Eucl|^2$ pointwise. For any $\psi = (\psi_{jrs}) \in C_c^1(U; \bR^{27})$, applying the divergence theorem on the smooth boundaryless surface $M_i \cap U$ to the tangential vector fields $X_{jrs} := \psi_{jrs} P^{M_i}_{rs} P^{M_i}(e_j)$ (noting $\operatorname{div}_{M_i}(P^{M_i}(e_j)) = (H^{M_i}_\Eucl)_j$) yields
\[
  \int_{M_i \cap U} \sum_{j, r, s} \psi_{jrs} B^{M_i}_{jrs}\, d\cH^2_\Eucl
  = -\int_{M_i \cap U} \sum_{j, r, s} \Big(P^{M_i}_{jk} P^{M_i}_{rs}\,\partial_k \psi_{jrs} + \psi_{jrs} P^{M_i}_{rs} (H^{M_i}_\Eucl)_j\Big)\, d\cH^2_\Eucl.
\]
Writing $\beta_{\tilde{t}_0}(y) = h(y, P(y))$ (with $h \equiv 0$ in Case~(a) and $h(y, P) = -\frac{1}{2(\tilde{t}^* - \tilde{t}_0)}(I - P)(y - y^*)$ continuous in $(y, P)$ in Case~(b)), varifold convergence $|M_i \cap U| \rightharpoonup k\,|\Sigma_0 \cap U|$ together with~(ii) (via Cauchy--Schwarz on $H^{M_i}_\Eucl - h(y, P^{M_i})$) passes the right-hand side to the corresponding integral on $\Sigma_0 \cap U$ (where $H^{\Sigma_0}_\Eucl = h(y, P^{\Sigma_0})$), giving $\int_{\Sigma_0 \cap U} k \sum \psi_{jrs} B^{\Sigma_0}_{jrs}\, d\cH^2_\Eucl = \lim_{i\to\infty} \int_{M_i \cap U} \sum \psi_{jrs} B^{M_i}_{jrs}\, d\cH^2_\Eucl$. Applying Cauchy--Schwarz on $M_i \cap U$ and taking the supremum over all $\psi \in C_c^1(U; \bR^{27})$ with $\int_{\Sigma_0 \cap U} k|\psi|^2\, d\cH^2_\Eucl \le 1$ yields
\[
  \int_{\Sigma_0 \cap U} |A^{\Sigma_0}_\Eucl|^2\, d\cH^2_\Eucl
  \le \int_{\Sigma_0 \cap U} k\,|A^{\Sigma_0}_\Eucl|^2\, d\cH^2_\Eucl
  \le \liminf_{i\to\infty} \int_{M_i \cap U} |A^{M_i}_\Eucl|^2\, d\cH^2_\Eucl
  \le \alpha(\overline{U}).
\]
At each isolated point $p \in \cB$, exhausting $B(p, r) \setminus \{p\}$ by precompact open sets $U \Subset B(p, r) \setminus \{p\}$ gives $\int_{\Sigma_0 \cap (B(p, r) \setminus \{p\})} |A^{\Sigma_0}_\Eucl|^2\, d\cH^2_\Eucl \le \alpha(B(p, r)) < \infty$, while~(iii)--(iv) give quadratic area growth $\cH^2_\Eucl(\Sigma_0 \cap B(p, s)) \le D_p s^2$ for all small $s > 0$. We establish smooth removability of $p$ directly using~\cite[Theorems~9--10 and Corollary~11]{Ilm95} (cf.~\cite[Lemma~12 and Proof of Theorem~2, pp.~25--28]{Ilm95},~\cite[Proposition~1]{CS85}), working in coordinates centered at $p = 0$ with $g_{\mathrm{eff}}(0) = g_\Eucl$ (rescaling $g_{\mathrm{eff}}$ by a positive constant so $e^{2\varphi(p)} = 1$):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{(Curvature decay $|x|\,|A_\Eucl^{\Sigma_0}(x)| \to 0$ as $x \to 0$)} By dominated convergence, $\eta(s) := \int_{\Sigma_0 \cap (B(0, 2s) \setminus \{0\})} |A^{\Sigma_0}_\Eucl|^2\, d\cH^2_\Eucl \to 0$ as $s \downarrow 0$. For any $x \in \Sigma_0$ with $s := |x|$ sufficiently small, $B(x, s/2) \subset B(0, 2s) \setminus \{0\}$; applying~\cite[Theorem~10 and Corollary~11, pp.~17--18]{Ilm95} on $B(x, s/2)$ at center $x$ with radius $r = s/4$ shows that the connected component $M'$ of $\Sigma_0 \cap B(x, s/4)$ containing $x$ is embedded (with $\partial M' \subset \partial B(x, s/4)$) and obeys the single-ball area bound $\cH^2_\Eucl(M') \le \pi(s/4)^2(1 + C(D_p)\eta(s)^{1/12})$, while smoothness of $g_{\mathrm{eff}}$ gives $(s/4)|H^{\Sigma_0}_\Eucl| \le C_p s \to 0$. Homothetically rescaling $M'$ around $x$ by $(s/4)^{-1}$ to $\widetilde{M}' := (4/s)(M' - x) \subset B(0, 1)$, Allard's regularity theorem~\cite[Theorem~9, p.~17]{Ilm95} (applied directly to $\mu = \cH^2_\Eucl \llcorner \widetilde{M}'$ on the single unit ball $B(0, 1)$) produces a universal interior fraction $\sigma = \sigma(3, 2) \in (0, 1)$ (independent of $x$ and $s$) such that $\widetilde{M}' \cap B(0, \sigma)$ is a $C^{1, \alpha}$ graph over a $2$-plane through $0$ with vanishing $C^{1, \alpha}$ norm as $s \downarrow 0$. By interior elliptic Schauder estimates on $B(0, \sigma/2)$ for the minimal surface equation in the rescaled metrics $g_{\mathrm{eff}}(x + \frac{s}{4}\,\cdot) \to g_\Eucl$, along any sequence $x_j \to 0$ the rescaled graphs converge smoothly on $B(0, \sigma/2)$ to a flat plane through $0$, forcing $\frac{s}{4}|A_\Eucl^{\Sigma_0}(x)| = |A_\Eucl^{\widetilde{M}'}(0)| \to 0$ and hence $|x|\,|A_\Eucl^{\Sigma_0}(x)| \to 0$ as $x \to 0$.
  \item \emph{(Morse annular structure of each component accumulating at $0$)} Choose $r_* > 0$ small enough that $|x|\,|A_\Eucl^{\Sigma_0}(x)| < \frac{1}{2}$ everywhere on $\Sigma_0 \cap (B(0, r_*) \setminus \{0\})$. Then the squared radius $f(x) := |x|^2$ is strictly convex on $\Sigma_0 \cap (B(0, r_*) \setminus \{0\})$: for every unit tangent vector $e \in T_x\Sigma_0$,
  \[
    \Hess_{\Sigma_0} f(e, e) = 2 + 2\langle x, \mathrm{II}^{\Sigma_0}_\Eucl(e, e)\rangle \ge 2 - 2|x|\,|A_\Eucl^{\Sigma_0}(x)| > 1 > 0.
  \]
  Every connected component $C$ of $\Sigma_0 \cap (B(0, r_*/2) \setminus \{0\})$ meeting $B(0, r_*/4)$ must hit $\partial B(0, r_*/4)$ (otherwise $\sup_C f$ would be attained at an interior point, contradicting $\Hess_{\Sigma_0} f > 1$); at any $z \in C \cap \partial B(0, r_*/4)$, $g_{\mathrm{eff}}$-monotonicity on $B_{g_{\mathrm{eff}}}(z, r_*/8) \subset B(0, r_*/2) \setminus \{0\}$ gives $\cH^2_{g_{\mathrm{eff}}}(C \cap B_{g_{\mathrm{eff}}}(z, r_*/8)) \ge c_0 r_*^2$, so at most finitely many components meet $B(0, r_*/4)$. Keeping $r_*$ fixed, let $A_1, \dots, A_m$ be those among these finitely many components of $\Sigma_0 \cap (B(0, r_*/2) \setminus \{0\})$ meeting $B(0, r_*/4)$ that satisfy $0 \in \overline{A_j}$; the remaining finitely many stay at distance $\ge d_0 > 0$ from $0$, so setting $r'_* := \min\{d_0, r_*/4\} > 0$ yields $\Sigma_0 \cap (B(0, r'_*) \setminus \{0\}) = \bigsqcup_{j=1}^m (A_j \cap B(0, r'_*))$. Fix any $A := A_j$. We claim $f$ has \emph{no critical points} on $A$: if $x_0 \in A$ were a critical point of $f$ ($f(x_0) = s_0^2 > 0$), then since $\Hess_A f > 1$ everywhere, every critical point of $f$ on $A$ is a nondegenerate isolated strict local minimum whose basin of attraction under $\dot{\varphi} = -\nabla^A f(\varphi)$ is open in $A$. Letting $W \subset A$ be the basin of $x_0$ (on which $f \ge s_0^2$) and letting $y_k \in W$ converge to $y_\infty \in A$, let $T_{\max} \in (0, \infty]$ be the maximal forward existence time of $\varphi_t(y_\infty)$ in $A$. For every $t \in [0, T_{\max})$, continuous dependence of ODEs keeps $f(\varphi_t(y_\infty)) = \lim_{k\to\infty} f(\varphi_t(y_k)) \ge s_0^2$ while $f(\varphi_t(y_\infty)) \le f(y_\infty) < (r_*/2)^2$, trapping $\varphi_t(y_\infty)$ inside the compact set $\{x \in A : s_0^2 \le f(x) \le f(y_\infty)\} \Subset A$; hence $T_{\max} = \infty$ and $\varphi_t(y_\infty)$ converges to an isolated critical point $x_* \in A$ whose open basin $W_*$ contains $y_k \in W$ for large $k$, forcing $W_* = W$ and $y_\infty \in W$. Thus $W$ is nonempty, open, and closed in the connected surface $A$, so $W = A$ and $\inf_A f \ge s_0^2 > 0$, contradicting $0 \in \overline{A}$. Consequently, the proper map $f : A \to (0, (r_*/2)^2)$ has no critical points; following $\dot{\psi} = \nabla^A f / |\nabla^A f|^2$ gives a diffeomorphism $A \cong (A \cap \partial B(0, r_*/4)) \times (0, r_*/2)$, and connectedness of $A$ forces every spherical cross-section $A \cap \partial B(0, s)$ ($0 < s < r_*/2$) to be a \emph{connected} smooth embedded circle ($\cong S^1$).
  \item \emph{(Stationarity across $0$, spherical-section covering blow-up, and Allard regularity)} For each $A = A_j$ ($1 \le j \le m$), for any smooth vector field $X \in C_c^1(B(0, r_*/2); T\bR^3)$ and radial cutoff $\chi_\varepsilon(x) := \phi_{\mathrm{rad}}(|x|/\varepsilon)$ ($\chi_\varepsilon \equiv 0$ on $B(0, \varepsilon)$, $\chi_\varepsilon \equiv 1$ outside $B(0, 2\varepsilon)$, $|\nabla \chi_\varepsilon| \le 2/\varepsilon$), $g_{\mathrm{eff}}$-minimality of $A$ on $B(0, r_*/2) \setminus \{0\}$ gives
  \begin{align*}
    \left|\int_A \chi_\varepsilon \operatorname{div}_A^{g_{\mathrm{eff}}} X\, d\cH^2_{g_{\mathrm{eff}}}\right|
    &= \left|\int_{A \cap (B(0, 2\varepsilon) \setminus B(0, \varepsilon))} \langle \nabla^A \chi_\varepsilon, X\rangle_{g_{\mathrm{eff}}}\, d\cH^2_{g_{\mathrm{eff}}}\right| \\
    &\le C\|X\|_{C^0}\varepsilon^{-1} \cH^2_{g_{\mathrm{eff}}}(A \cap B(0, 2\varepsilon))
    \le C'\|X\|_{C^0}\varepsilon \longrightarrow 0
  \end{align*}
  as $\varepsilon \downarrow 0$ (by quadratic area growth). Hence $\cH^2_{g_{\mathrm{eff}}} \llcorner A$ is a \emph{stationary} integral $2$-varifold on all of $(B(0, r_*/2), g_{\mathrm{eff}})$. By Allard monotonicity at $0$, any blow-up tangent cone $C = \lim_{k\to\infty} (\lambda_k A)$ ($\lambda_k \to \infty$) is a stationary integral cone in $\bR^3$ with $\Theta^2(C, 0) = \Theta^2(\cH^2_{g_{\mathrm{eff}}} \llcorner A, 0)$. Because $|A_\Eucl^{\lambda_k A}| \to 0$ uniformly on $B(0, 2) \setminus B(0, 1/3)$ by~(a), $\lambda_k A$ converges smoothly (with finite multiplicity) on the buffered annulus $B(0, 1.6) \setminus \overline{B(0, 0.4)}$ to a totally geodesic cone $C \setminus \{0\}$ (a finite union of $2$-planes through $0$). Embeddedness of $\lambda_k A$ excludes two distinct planes through $0$ (which would intersect transversely along a line), so $C = \kappa P$ for a single $2$-plane $P$ through $0$ and $\kappa \in \bN$. Let $\nu_P$ be a unit normal to $P$, let $\pi_P : \bR^3 \to P$ be orthogonal projection onto $P$, and let $S^1_P := P \cap \partial B(0, 1)$ be the unit equator in $P$. For all sufficiently large $k$ (with $\lambda_k^{-1} < r_*/2$), consider the exact spherical cross-section $C_k := (\lambda_k A) \cap \partial B(0, 1) = \lambda_k(A \cap \partial B(0, \lambda_k^{-1}))$, which is a \emph{connected} smooth embedded circle by~(b). By smooth multiplicity-$\kappa$ convergence $\lambda_k A \to \kappa P$ on the buffered region $B(0, 1.6) \setminus \overline{B(0, 0.4)}$, for all large $k$ we have $|\pi_P y| \ge \frac{7}{8} > 0$ everywhere on $C_k$, so the normalized projection $q_k : C_k \to S^1_P$, $q_k(y) := \pi_P y / |\pi_P y|$, is well-defined and smooth. Moreover, over any small open arc $I \subset S^1_P$, letting $U_I := \{r e : r \in [3/4, 5/4],\, e \in I\} \subset P$ and setting $\delta_0 := \frac{1}{4}$ (so $U_I \times (-\delta_0, \delta_0)\nu_P \subset B(0, 1.6) \setminus \overline{B(0, 0.4)}$), the intersection $(\lambda_k A) \cap (U_I \times (-\delta_0, \delta_0)\nu_P)$ consists of $\kappa$ pairwise disjoint smooth graphs $w \mapsto w + h_{k, j}(w)\,\nu_P$ ($1 \le j \le \kappa$) with $\|h_{k, j}\|_{C^2(U_I)} \to 0$, and every point of $q_k^{-1}(I) \subset C_k$ lies on one of these $\kappa$ graphs. On each local sheet $j$, the squared-radius function $\psi_{k, j}(r, e) := r^2 + h_{k, j}(r e)^2$ obeys $\psi_{k, j}(3/4, e) < 1 < \psi_{k, j}(5/4, e)$ and $\partial_r \psi_{k, j}(r, e) = 2r + 2 h_{k, j}(r e)\,\partial_r h_{k, j}(r e) \ge 1 > 0$ on $[3/4, 5/4]$ for large $k$; by the implicit function theorem, $q_k^{-1}(I)$ is evenly covered by $\kappa$ pairwise disjoint smooth arcs each mapped diffeomorphically onto $I$ by $q_k$. Hence $q_k : C_k \to S^1_P$ is a smooth $\kappa$-sheeted covering map. On each fiber $q_k^{-1}(e)$ ($e \in S^1_P$), any point $y \in q_k^{-1}(e)$ has the form $y = \sqrt{1 - h^2}\, e + h\,\nu_P$ with $h = \langle y, \nu_P\rangle$, so the signed height $y \mapsto \langle y, \nu_P\rangle$ is strictly injective on $q_k^{-1}(e)$ and strictly linearly orders the $\kappa$ points of every fiber. As $e$ traverses $S^1_P$, the $\kappa$ continuous lifts can never coincide and therefore preserve this strict linear order; the only order-preserving permutation of a finite linearly ordered set is the identity, so the monodromy of $q_k$ is trivial and $C_k$ decomposes into $\kappa$ disjoint connected components. Since $C_k$ is connected by~(b), we conclude $\kappa = 1$. Therefore $\Theta^2(\cH^2_{g_{\mathrm{eff}}} \llcorner A, 0) = 1$, and Allard's regularity theorem~\cite{All72} (and~\cite[Theorem~9, p.~17]{Ilm95}) implies that $A \cup \{0\}$ is a smooth embedded $g_{\mathrm{eff}}$-minimal disk across $0$. Finally, any two distinct components $A_j, A_{j'}$ ($j \neq j'$) accumulating at $0$ would yield smooth $g_{\mathrm{eff}}$-minimal disks $A_j \cup \{0\}, A_{j'} \cup \{0\}$ disjoint away from $0$, forcing tangency and one-sidedness at $0$ and hence $A_j = A_{j'}$ by the strong maximum principle; thus $m \le 1$, and $\Sigma_0 \cap (B(0, r'_*) \setminus \{0\})$ extends smoothly across $0$.
\end{enumerate}
Thus $\Sigma_{\tilde{t}_0} := \Sigma_0 \cup (\cB \cap \supp(\mu^\infty_{\tilde{t}_0}))$ is a smooth properly embedded minimal surface (Case~(a)) or rescaled self-shrinker centered at $y^*$ (Case~(b)) in all of $\bR^3$, and $\mu^\infty_{\tilde{t}_0} = k\,\cH^2_\Eucl \llcorner \Sigma_{\tilde{t}_0}$ with locally constant $k : \Sigma_{\tilde{t}_0} \to \bN$.

To verify $\genus(\Sigma_{\tilde{t}_0}) \le A$, observe first that because $\Sigma_{\tilde{t}_0}$ is a smooth properly embedded surface in $\bR^3$, it is two-sided and hence \emph{orientable}, so every compact smooth subsurface $K \subset \Sigma_{\tilde{t}_0}$ and every unbranched cover of $K$ is orientable. Let $K = \bigsqcup_{c=1}^L K_c \Subset \Sigma_{\tilde{t}_0}$ be any finite disjoint union of connected compact smooth subsurfaces $K_c$ of genus $g_c := \genus(K_c) \ge 1$ (components of genus~$0$ contribute nothing to $\sum g_c$). Let $C_0 \le 65^3$ be the universal Euclidean packing constant bounding the number of balls $B(x_\beta, 4r)$ meeting any single ball $B(x_\alpha, 4r)$ for a $\frac{1}{4} r$-separated net in $\bR^3$ (any such center satisfies $|x_\beta - x_\alpha| < 8r$, so the pairwise disjoint balls $B(x_\beta, \frac{1}{8} r)$ lie inside $B(x_\alpha, \frac{65}{8} r)$, giving $C_0 \le (65/1)^3 = 65^3$), and choose $\delta \in (0, \varepsilon_0)$ small enough that $8 C_0 C_{\mathrm{Sim}}(A)\,\delta^{1/4} < 10^{-3}$ and $C_{\mathrm{Sim}}(A)\,\delta^{1/12} < 10^{-3}$ (where $C_{\mathrm{Sim}}(A)$ is the constant in~\cite[Theorem~10]{Ilm95}). Because $\alpha(B(0, m)) < \infty$ for all $m$, the refined concentration set $\cB_\delta := \{y \in \bR^3 : \alpha(\{y\}) \ge \delta\} \supset \cB$ is discrete in $\bR^3$. Perturbing $\partial K_c$ slightly off $\cB_\delta$ and puncturing out small pairwise disjoint open coordinate disks around each point of $K_c \cap \cB_\delta$ (and puncturing out one additional small open disk disjoint from $\cB_\delta$ whenever $K_c \cap \cB_\delta = \emptyset$ and $\partial K_c = \emptyset$) yields connected compact smooth orientable subsurfaces $K'_c \subset K_c \setminus \cB_\delta$ ($c = 1, \dots, L$) of the same genus $g_c \ge 1$ with $h_c \ge 1$ boundary circles. Enclose $\bigsqcup_{c=1}^L K'_c$ strictly inside a slightly larger compact smooth neighborhood $\widetilde{K} = \bigsqcup_{c=1}^L \widetilde{K}_c$, and enclose $\widetilde{K}$ strictly in the interior of a further compact smooth subsurface $\widetilde{K}_+ = \bigsqcup_{c=1}^L \widetilde{K}_{+, c} \Subset \Sigma_{\tilde{t}_0} \setminus \cB_\delta$ (with pairwise disjoint components $\widetilde{K}_{+, c}$). Because $\Sigma_{\tilde{t}_0}$ is smooth and \emph{embedded} and $\widetilde{K} \Subset \widetilde{K}_+^\circ$, there exists a sufficiently narrow global open tubular neighborhood $U_+ \Subset \bR^3 \setminus \cB_\delta$ of $\widetilde{K}_+^\circ$ with $\Sigma_{\tilde{t}_0} \cap \overline{U_+} = \widetilde{K}_+$ on which the single-valued nearest-point projection $\pi : U_+ \to \widetilde{K}_+^\circ$ is \emph{smooth} (with no boundary issue along $\partial \widetilde{K}$) and satisfies $\|d\pi\| \le 2$ everywhere on $U_+$. Before choosing a uniform ball radius $r_* > 0$, fix for each boundary circle $\gamma \subset \partial K'_c$ ($c = 1, \dots, L$) a smooth two-sided intrinsic tubular collar $A^{(0)}_\gamma \cong S^1 \times [-\eta_0, \eta_0] \subset \widetilde{K}_c^\circ$ (pairwise disjoint across all boundary circles $\gamma$ and all components $c$), where $h_\gamma : A^{(0)}_\gamma \to [-\eta_0, \eta_0]$ denotes the signed intrinsic normal distance to $\gamma$ in $\Sigma_{\tilde{t}_0}$ (with $\gamma = \{h_\gamma = 0\}$, $K'_c \cap A^{(0)}_\gamma = \{h_\gamma \le 0\}$, and $|\nabla^{\Sigma_{\tilde{t}_0}} h_\gamma| = 1$ along $\gamma$). Extend $h_\gamma$ smoothly to the open ambient neighborhood $V^{(0)}_\gamma := \pi^{-1}((A^{(0)}_\gamma)^\circ) \subset U_+$ by setting $\widetilde{h}_\gamma := h_\gamma \circ \pi : V^{(0)}_\gamma \to (-\eta_0, \eta_0)$. Because $d\pi_p : \bR^3 \to T_p \Sigma_{\tilde{t}_0}$ is orthogonal projection at every $p \in \gamma$, we have $|\nabla_\Eucl \widetilde{h}_\gamma| = |\nabla^{\Sigma_{\tilde{t}_0}} h_\gamma| = 1$ everywhere along $\gamma$. By smoothness of $\widetilde{h}_\gamma$ and compactness of $\gamma$, there exist $\eta_1 \in (0, \eta_0)$ and an open Euclidean neighborhood $\mathcal{U}_\gamma \Subset V^{(0)}_\gamma$ of the closed subcollar $A^{(1)}_\gamma := \{x \in A^{(0)}_\gamma : |h_\gamma(x)| \le \eta_1\}$ such that $|\nabla_\Eucl \widetilde{h}_\gamma| \le 2$ everywhere on $\mathcal{U}_\gamma$, with $\varepsilon_\gamma := \dist_\Eucl(A^{(1)}_\gamma, \partial \mathcal{U}_\gamma) > 0$. Now, by compactness of $\widetilde{K} \subset \widetilde{K}_+^\circ \setminus \cB_\delta$, choose a \emph{single uniform radius} $r_* > 0$ satisfying $\frac{1}{4} r_* \le \eta_1$, $2\cdot 10^{-3} r_* < \min_\gamma \varepsilon_\gamma$, and $4r_* < \min\{\dist_\Eucl(\widetilde{K}, \partial U_+),\, \frac{1}{8}\min_{c \neq c'} \dist(\widetilde{K}_{+, c}, \widetilde{K}_{+, c'})\}$ (also smaller than the tubular radius of $U_+$ and the collar width of $\partial \widetilde{K}_c \subset \widetilde{K}_{+, c}^\circ$, and small enough relative to $\sup_{\widetilde{K}_+} |A_{\Sigma_{\tilde{t}_0}}|$ that for every $x \in \widetilde{K}$, $\Sigma_{\tilde{t}_0} \cap B(x, 4r_*)$ is a $C^2$ graph over $T_x \Sigma_{\tilde{t}_0}$ of gradient $\le 10^{-3}$ and every fiber of $\pi$ on $U_+ \cap B(x, 2r_*)$ makes angle $\le 10^{-3}$ with $(T_x \Sigma_{\tilde{t}_0})^\perp$) such that $\alpha(\overline{B(y, 4r_*)}) < \delta$ for every $y \in \widetilde{K}$; set $A_\gamma := \{x \in A^{(0)}_\gamma : |h_\gamma(x)| \le \frac{1}{4} r_*\} \cong S^1 \times [-\frac{1}{4} r_*, \frac{1}{4} r_*] \subset A^{(1)}_\gamma \subset \widetilde{K}_c^\circ$. Choose a maximal $\frac{1}{4} r_*$-separated net $\{x_1, \dots, x_N\} \subset \widetilde{K} = \bigsqcup_{c=1}^L \widetilde{K}_c$; then $\{B(x_\alpha, \frac{1}{2} r_*)\}_{\alpha=1}^N$ covers $\widetilde{K}$ (and hence every subsurface $K''_c \subset \widetilde{K}_c$ constructed below), every $B(x_\alpha, 4r_*)$ intersects at most $C_0$ other balls $B(x_\beta, 4r_*)$, and for all sufficiently large $i$ we have $\int_{M_i \cap B(x_\alpha, 4r_*)} |A_\Eucl^{M_i}|^2\, d\cH^2_\Eucl < \delta$, $M_i \cap \bigcup_{\alpha=1}^N B(x_\alpha, 2r_*) \subset U_+$, and $|x - \pi(x)| < \frac{1}{8} r_*$ on all of $M_i \cap U_+$ (by Hausdorff convergence $M_i \cap \overline{U_+} \to \Sigma_{\tilde{t}_0} \cap \overline{U_+} = \widetilde{K}_+$). Applying~\cite[Theorem~10, pp.~17--18]{Ilm95} on each ball $B(x_\alpha, 4r_*)$ (so $R = 4r_*$ and $[R/4, R/2] = [r_*, 2r_*]$) and choosing the good transverse radius $s_{\alpha, i}$ inside the upper subinterval $[\frac{3}{2} r_*, 2 r_*]$ (possible since $\sum_{\ell, p} \diam(P_{i, \alpha, \ell, p}) \le 4 C_{\mathrm{Sim}}(A)\delta^{1/4} r_* < 10^{-3} r_* \ll \frac{1}{2} r_*$), we obtain a decomposition $M_i \cap B(x_\alpha, s_{\alpha, i}) = \bigsqcup_\ell D_{i, \alpha, \ell}$ into pairwise disjoint embedded disks, with pairwise disjoint \emph{closed} pimple $2$-disks $P_{i, \alpha, \ell, p} \subset D_{i, \alpha, \ell}$ (disjoint from $\partial B(x_\alpha, s_{\alpha, i})$) satisfying $\sum_{\ell, p} \diam(P_{i, \alpha, \ell, p}) \le 4 C_{\mathrm{Sim}}(A)\delta^{1/4} r_* < 10^{-3} r_*$, outside which each open graphical subsurface $G_{i, \alpha, \ell} := D_{i, \alpha, \ell} \setminus \bigcup_p P_{i, \alpha, \ell, p}$ is the smooth graph of $u_{i, \alpha, \ell} : \Omega_{i, \alpha, \ell} \setminus \bigcup_p B_{i, \alpha, \ell, p} \to L_{i, \alpha, \ell}^\perp$ over a simply connected domain $\Omega_{i, \alpha, \ell}$ in a $2$-plane $L_{i, \alpha, \ell}$ punctured by pairwise disjoint closed disks $B_{i, \alpha, \ell, p} \subset \Omega_{i, \alpha, \ell}$, with $|u_{i, \alpha, \ell}|/(4r_*) + |Du_{i, \alpha, \ell}| \le C_{\mathrm{Sim}}(A)\delta^{1/12} < 10^{-3}$. We also denote by $\overline{G}_{i, \alpha, \ell} := \overline{D}_{i, \alpha, \ell} \setminus \bigcup_p P_{i, \alpha, \ell, p}^\circ = \cl_{\overline{D}_{i, \alpha, \ell}}(G_{i, \alpha, \ell})$ the closed graphical subsurface obtained by deleting only the \emph{open} pimple interiors $P_{i, \alpha, \ell, p}^\circ$.

For every disk $D_{i, \alpha, \ell}$ meeting $B(x_\alpha, r_*)$ (note $r_* \le \frac{2}{3} s_{\alpha, i} < \frac{7}{8} s_{\alpha, i}$), the \emph{unrestricted boundary-correspondence property} proved at the start of Step~2 already yields on the full unrestricted domain $\Omega_{i, \alpha, \ell} \setminus \bigcup_p B_{i, \alpha, \ell, p}^\circ$: the unique continuous extension $\bar{u}_{i, \alpha, \ell} : \Omega_{i, \alpha, \ell} \setminus \bigcup_p B_{i, \alpha, \ell, p}^\circ \to L_{i, \alpha, \ell}^\perp$, the exact $1$-to-$1$ correspondence $\partial P_{i, \alpha, \ell, p} = \operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\partial B_{i, \alpha, \ell, p}})$ for every $p$, the planar hole bound $\sum_p \diam(B_{i, \alpha, \ell, p}) \le \sum_p \diam(P_{i, \alpha, \ell, p}) < 10^{-3} r_*$, and the outer boundary identity $\partial\Omega_{i, \alpha, \ell} = \operatorname{proj}_{L_{i, \alpha, \ell}}(\partial D_{i, \alpha, \ell})$. From these already-established unrestricted identities we deduce:
\begin{itemize}
  \item \emph{(Buffered base disk $\overline{B_{L_{i, \alpha, \ell}}(v_0, 1.35 r_*)} \Subset \Omega_{i, \alpha, \ell}$)} Pick a point $q \in \overline{G}_{i, \alpha, \ell} \cap B(x_\alpha, 1.001 r_*)$ (moving from any point of $D_{i, \alpha, \ell} \cap B(x_\alpha, r_*)$ across its pimple by $< 10^{-3} r_*$), and set $v_q := \operatorname{proj}_{L_{i, \alpha, \ell}}(q) \in \Omega_{i, \alpha, \ell}$. Because every $y \in \partial D_{i, \alpha, \ell} \subset \partial B(x_\alpha, s_{\alpha, i})$ ($s_{\alpha, i} \ge 1.50 r_*$) satisfies $|y - q| \ge 0.499 r_*$ and lies within $4\cdot 10^{-3} r_*$ of $L_{i, \alpha, \ell}$, the identity $\partial \Omega_{i, \alpha, \ell} = \operatorname{proj}_{L_{i, \alpha, \ell}}(\partial D_{i, \alpha, \ell})$ keeps $\partial\Omega_{i, \alpha, \ell}$ at distance $\ge 0.49 r_*$ from $v_q$, so $B_{L_{i, \alpha, \ell}}(v_q, 0.49 r_*) \subset \Omega_{i, \alpha, \ell}$. By Hausdorff convergence $M_i \cap \overline{B(x_\alpha, 2r_*)} \to \Sigma_{\tilde{t}_0} \cap \overline{B(x_\alpha, 2r_*)}$ (which lies within $2\cdot 10^{-3} r_*$ of $P_\alpha := x_\alpha + T_{x_\alpha}\Sigma_{\tilde{t}_0}$), for all large $i$ every point of $D_{i, \alpha, \ell}$ lies within $0.003 r_*$ of $P_\alpha$, while $\sum_p \diam(B_{i, \alpha, \ell, p}) < 10^{-3} r_*$ ensures every point of $B_{L_{i, \alpha, \ell}}(v_q, 0.48 r_*)$ lies within $10^{-3} r_*$ of a point of $\Omega_{i, \alpha, \ell} \setminus \bigcup_p B_{i, \alpha, \ell, p}$ (whose lift stays within $4\cdot 10^{-3} r_*$ of $L_{i, \alpha, \ell}$), forcing $B_{L_{i, \alpha, \ell}}(v_q, 0.48 r_*)$ to stay within $0.008 r_*$ of $P_\alpha$. Consequently, $\sin\angle(L_{i, \alpha, \ell}, T_{x_\alpha}\Sigma_{\tilde{t}_0}) \le \frac{0.008}{0.48} < 0.02$ and $\dist(x_\alpha, L_{i, \alpha, \ell}) \le 0.003 r_* + 0.004 r_* + 1.001 r_*\cdot 0.02 < 0.03 r_*$ for all large $i$. Setting $v_0 := \operatorname{proj}_{L_{i, \alpha, \ell}}(x_\alpha) \in L_{i, \alpha, \ell}$, every $y \in \partial D_{i, \alpha, \ell} \subset \partial B(x_\alpha, s_{\alpha, i})$ has $|\operatorname{proj}_{L_{i, \alpha, \ell}}(y) - v_0| \ge \sqrt{(1.50 r_*)^2 - (0.04 r_*)^2} > 1.49 r_*$, while $|v_q - v_0| < 1.001 r_* < 1.49 r_*$; hence $\overline{B_{L_{i, \alpha, \ell}}(v_0, 1.35 r_*)} \Subset \Omega_{i, \alpha, \ell}$.
  \item \emph{(Pimple-avoiding buffered disk and global diffeomorphism of $\pi$)} Since the radial projection of $\bigcup_p B_{i, \alpha, \ell, p}$ around $v_0$ has $1$-dimensional measure at most $\sum_p \diam(B_{i, \alpha, \ell, p}) < 10^{-3} r_* \ll 0.04 r_*$, choose a \emph{pimple-avoiding buffered radius} $r_{\mathrm{buf}} \in (1.28 r_*, 1.32 r_*)$ such that $\partial B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}}) \cap \bigcup_p B_{i, \alpha, \ell, p} = \emptyset$ (so every hole $B_{i, \alpha, \ell, p}$ lies either completely inside $B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})$ or completely outside $\overline{B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})}$, with no clipped or tangent holes). Define the compact punctured disk
  \[
    \overline{U}_{i, \alpha, \ell}
    := \overline{B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})} \setminus \bigcup_{B_{i, \alpha, \ell, p} \subset B(v_0, r_{\mathrm{buf}})} B_{i, \alpha, \ell, p}^\circ
    \;\Subset\; \Omega_{i, \alpha, \ell}.
  \]
  For any $v_1, v_2 \in \overline{U}_{i, \alpha, \ell}$, detouring the straight segment $[v_1, v_2] \subset \overline{B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})}$ around the pairwise disjoint closed disks $B_{i, \alpha, \ell, p}$ it meets along slightly nudged exterior circular arcs (staying inside $B_{L_{i, \alpha, \ell}}(v_0, 1.35 r_*) \Subset \Omega_{i, \alpha, \ell}$ since $\sum_p \diam(B_{i, \alpha, \ell, p}) < 10^{-3} r_*$) multiplies path length by at most $\frac{\pi}{2} + o(1)$, giving the global Lipschitz bound $|\bar{u}_{i, \alpha, \ell}(v_1) - \bar{u}_{i, \alpha, \ell}(v_2)| \le \frac{\pi}{2}\cdot 10^{-3}|v_1 - v_2| < 0.002|v_1 - v_2|$ on $\overline{U}_{i, \alpha, \ell}$. By the unrestricted correspondence $\partial P_{i, \alpha, \ell, p} = \operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\partial B_{i, \alpha, \ell, p}})$, the graph $\operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\overline{U}_{i, \alpha, \ell}})$ equals $\overline{G}_{i, \alpha, \ell} \cap \operatorname{proj}_{L_{i, \alpha, \ell}}^{-1}(\overline{B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})})$ (its inner boundary circles being precisely the complete pimple boundaries $\partial P_{i, \alpha, \ell, p}$ with $B_{i, \alpha, \ell, p} \subset B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})$) and contains $\overline{G}_{i, \alpha, \ell} \cap B(x_\alpha, 1.25 r_*)$ (since $|\operatorname{proj}_{L_{i, \alpha, \ell}}(y) - v_0| \le |y - x_\alpha| < 1.25 r_* < r_{\mathrm{buf}}$). Every chord and every tangent plane of $\operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\overline{U}_{i, \alpha, \ell}})$ makes angle $\le 0.03$ with $T_{x_\alpha}\Sigma_{\tilde{t}_0}$---uniformly transverse to the fibers of $\pi$ (which lie within $10^{-3}$ of $(T_{x_\alpha}\Sigma_{\tilde{t}_0})^\perp$)---proving that $\pi|_{\operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\overline{U}_{i, \alpha, \ell}})}$ is a \emph{smooth global diffeomorphism} onto its image in $\widetilde{K}_+^\circ$ (up to and including every inner boundary circle $\partial P_{i, \alpha, \ell, p}$ with $B_{i, \alpha, \ell, p} \subset B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{buf}})$).
\end{itemize}

Set $\mathcal{P}_i := \bigcup_{\beta=1}^N \bigcup_{\ell, p} \pi(P_{i, \beta, \ell, p}) \subset \widetilde{K}_+^\circ$ (well-defined since every $P_{i, \beta, \ell, p} \subset B(x_\beta, 2r_*) \cap M_i \subset U_+$). Because at most $C_0$ balls $B(x_\beta, 4r_*)$ meet any $B(x_\alpha, r_*)$ and $\|d\pi\| \le 2$ gives $8 C_0 C_{\mathrm{Sim}}(A)\delta^{1/4} r_* < 10^{-3} r_*$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item every connected component of the compact set $\mathcal{P}_i$ has diameter $< 10^{-3} r_*$ (indeed, if a connected component $C \subset \mathcal{P}_i$ contained points $y_1, y_2$ with $|y_1 - y_2| \ge 10^{-3} r_*$, then choosing $\alpha$ with $y_1 \in \pi(P_{i, \alpha, \ell, p}) \subset B(x_\alpha, 2.2 r_*)$, the boundary bumping theorem implies that the connected component $C'$ of $C \cap \overline{B(y_1, 10^{-3} r_*)}$ containing $y_1$ meets $\partial B(y_1, 10^{-3} r_*)$, so $y \mapsto |y - y_1|$ maps $C'$ onto $[0, 10^{-3} r_*]$; yet every pimple $P_{i, \beta, \ell', p'}$ whose projection meets $C' \subset B(x_\alpha, 2.3 r_*)$ lies in $B(x_\beta, 2r_*) \cap B(x_\alpha, 2.5 r_*)$, so $B(x_\beta, 4r_*)$ intersects $B(x_\alpha, 4r_*)$---limiting $\beta$ to at most $C_0$ indices whose projected pimples have total radial image measure $\le 8 C_0 C_{\mathrm{Sim}}(A)\delta^{1/4} r_* < 10^{-3} r_*$, a contradiction); since each connected component of a compact metric space is the intersection of its clopen neighborhoods in that space, $\mathcal{P}_i$ partitions into finitely many pairwise disjoint compact subsets $E_1, \dots, E_J$ of diameter $< 2\cdot 10^{-3} r_*$ at strictly positive pairwise separation. For each boundary circle $\gamma \subset \partial K'_c$ and its fixed smooth annular collar $A_\gamma = \{|h_\gamma| \le \frac{1}{4} r_*\} \cong S^1 \times [-\frac{1}{4} r_*, \frac{1}{4} r_*] \subset A^{(1)}_\gamma \subset \widetilde{K}_c^\circ$ (with core $\gamma = \{h_\gamma = 0\} = S^1 \times \{0\}$ and collar ends $\gamma_\pm := \{h_\gamma = \pm \frac{1}{4} r_*\} = S^1 \times \{\pm \frac{1}{4} r_*\}$), any two points $p, q \in E_j \cap A_\gamma$ satisfy $|p - q| \le \diam(E_j) < 2\cdot 10^{-3} r_* < \varepsilon_\gamma = \dist_\Eucl(A^{(1)}_\gamma, \partial \mathcal{U}_\gamma)$, so the Euclidean straight segment $[p, q]$ remains inside $\mathcal{U}_\gamma$ where $|\nabla_\Eucl \widetilde{h}_\gamma| \le 2$; by the mean value theorem, $|h_\gamma(p) - h_\gamma(q)| = |\widetilde{h}_\gamma(p) - \widetilde{h}_\gamma(q)| \le 2|p - q| < 4\cdot 10^{-3} r_* < \frac{1}{100} r_*$. Hence each $E_j$ intersecting $A_\gamma$ has $h_\gamma$-oscillation $< 4\cdot 10^{-3} r_* < \frac{1}{100} r_*$. Partition $\mathcal{P}_i \cap A_\gamma$ together with the collar ends into two compact sets
  \begin{align*}
    K^-_\gamma &:= \gamma_- \cup \bigcup\Big\{E_j \cap A_\gamma : E_j \cap \big(S^1 \times [-\tfrac{1}{4} r_*,\, \tfrac{1}{12} r_*]\big) \neq \emptyset\Big\}, \\
    K^+_\gamma &:= \gamma_+ \cup \bigcup\Big\{E_j \cap A_\gamma : E_j \cap \big(S^1 \times [-\tfrac{1}{4} r_*,\, \tfrac{1}{12} r_*]\big) = \emptyset\Big\}.
  \end{align*}
  Because each $E_j$ in $K^-_\gamma$ stays inside $S^1 \times [-\frac{1}{4} r_*, \frac{1}{10} r_*]$ (disjoint from $\gamma_+$) while the sets $E_1, \dots, E_J$ are pairwise disjoint and each $E_j$ in $K^+_\gamma$ stays disjoint from $\gamma_-$, we have $K^-_\gamma \cap K^+_\gamma = \emptyset$ and $(\mathcal{P}_i \cap A_\gamma) \cup \gamma_- \cup \gamma_+ \subset K^-_\gamma \cup K^+_\gamma$. Choose a smooth function $f_\gamma \in C^\infty(A_\gamma; [0, 1])$ with $f_\gamma \equiv 0$ on a neighborhood of $K^-_\gamma$ and $f_\gamma \equiv 1$ on a neighborhood of $K^+_\gamma$, and by Sard's theorem pick a regular value $\tau \in (0, 1)$ of $f_\gamma$. Then $f_\gamma^{-1}(\tau)$ is a finite disjoint union of smooth embedded circles in $A_\gamma^\circ \setminus (K^-_\gamma \cup K^+_\gamma) \subset A_\gamma^\circ \setminus \mathcal{P}_i$. Since $\{f_\gamma \le \tau\}$ is a compact smooth $2$-manifold in $A_\gamma$ with boundary $\gamma_- \sqcup f_\gamma^{-1}(\tau)$, mod-$2$ homology gives $[\gamma_-] = \sum_{\gamma' \subset f_\gamma^{-1}(\tau)} [\gamma'] \neq 0$ in $H_1(A_\gamma; \bZ_2) \cong \bZ_2$, so at least one component $\gamma'' \subset f_\gamma^{-1}(\tau)$ is an essential smooth embedded circle in $A_\gamma^\circ \cong S^1 \times (-\frac{1}{4} r_*, \frac{1}{4} r_*)$---hence smoothly isotopic inside $A_\gamma^\circ$ to the core circle $\gamma$ while satisfying $\gamma'' \cap \mathcal{P}_i = \emptyset$. Replacing each boundary collar strip $\{-\frac{1}{4} r_* \le h_\gamma \le 0\} \subset K'_c$ by the compact sub-annulus of $A_\gamma$ bounded by $\gamma_-$ and $\gamma''$ yields pairwise disjoint compact smooth subsurfaces $K''_c \subset \widetilde{K}_c$ diffeomorphic to $K'_c$ with $\partial K''_c = \bigsqcup_\gamma \gamma''$ disjoint from $\mathcal{P}_i$;
  \item for each $\alpha = 1, \dots, N$, the radial projection of $\mathcal{P}_i \cap B(x_\alpha, r_*)$ onto $[\frac{1}{2} r_*, \frac{3}{4} r_*]$ has $1$-dimensional measure $< 10^{-3} r_* \ll \frac{1}{4} r_*$, so by Sard's theorem there exists a good radius $\rho_{\alpha, i} \in [\frac{1}{2} r_*, \frac{3}{4} r_*]$ such that $\partial B(x_\alpha, \rho_{\alpha, i})$ is transverse to $\Sigma_{\tilde{t}_0}$ and $\partial K''_c$ and $\partial B(x_\alpha, \rho_{\alpha, i}) \cap K''_c$ is completely disjoint from $\mathcal{P}_i$.
\end{enumerate}
Now form the finite closed cover $W_\alpha := (K''_c \cap \overline{B(x_\alpha, \rho_{\alpha, i})}) \setminus \bigcup_{\beta < \alpha} \Int_{K''_c}(W_\beta)$ ($1 \le \alpha \le N$) of $K''_c$ (with pairwise disjoint relative interiors $W_\alpha^\circ := \Int_{K''_c}(W_\alpha) \subset B(x_\alpha, \frac{3}{4} r_*)$ and compact interface set $\Gamma_i := \partial K''_c \cup \bigcup_{\alpha=1}^N (\partial B(x_\alpha, \rho_{\alpha, i}) \cap K''_c)$ completely disjoint from the compact set $\mathcal{P}_i$), and set $Y_{i, c} := \pi^{-1}(K''_c) \cap M_i \cap U_+$ (enclosed inside $B(0, R)$ for a fixed $R > 0$ with $M_i \pitchfork \partial B(0, R)$). Because $|x - \pi(x)| < \frac{1}{8} r_*$ on all of $M_i \cap U_+$, we have $\pi^{-1}(W_\alpha) \cap Y_{i, c} \subset M_i \cap B(x_\alpha, \frac{7}{8} r_*) \Subset M_i \cap B(x_\alpha, s_{\alpha, i})$.

Fix $\alpha$ and a disk component $D_{i, \alpha, \ell}$ meeting $\pi^{-1}(W_\alpha)$ (hence meeting $B(x_\alpha, \frac{7}{8} r_*)$). Because the radial projection of $\bigcup_p B_{i, \alpha, \ell, p}$ around $v_0$ has $1$-dimensional measure at most $\sum_p \diam(B_{i, \alpha, \ell, p}) < 10^{-3} r_* \ll 0.04 r_*$, there exists a \emph{good outer radius} $r_{\mathrm{out}} = r_{\mathrm{out}}(i, \alpha, \ell) \in (1.06 r_*, 1.10 r_*)$ such that the circle $C_{\mathrm{out}} := \partial B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{out}})$ is completely disjoint from $\bigcup_p B_{i, \alpha, \ell, p}$. Restricting $\bar{u}_{i, \alpha, \ell}$ to the compact punctured planar disk
\[
  \Omega^*_{i, \alpha, \ell}
  := \overline{B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{out}})} \setminus \bigcup_{B_{i, \alpha, \ell, p} \subset B(v_0, r_{\mathrm{out}})} B_{i, \alpha, \ell, p}^\circ
  \;\subset\; \overline{U}_{i, \alpha, \ell},
\]
its inner boundary circles are precisely the complete hole circles $\partial B_{i, \alpha, \ell, p}$ enclosed by $C_{\mathrm{out}}$ (corresponding $1$-to-$1$ to the complete pimple boundaries $\partial P_{i, \alpha, \ell, p} = \operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\partial B_{i, \alpha, \ell, p}})$), and its graph $\Gamma^*_{i, \alpha, \ell} := \operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\Omega^*_{i, \alpha, \ell}})$ lies strictly inside $\operatorname{graph}(\bar{u}_{i, \alpha, \ell}|_{\overline{U}_{i, \alpha, \ell}}) \cap B(x_\alpha, 1.20 r_*)$ (as $r_{\mathrm{out}} + 0.03 r_* + 0.004 r_* < 1.14 r_* < 1.20 r_*$). Let $F := \pi \circ \mathrm{graph}(\bar{u}_{i, \alpha, \ell}) : \Omega^*_{i, \alpha, \ell} \hookrightarrow \widetilde{K}_+^\circ \cap B(x_\alpha, 1.35 r_*)$ be the resulting smooth embedding into the smooth $2$-disk $\widetilde{K}_+^\circ \cap B(x_\alpha, 1.35 r_*)$ (which projects diffeomorphically onto a planar domain in $T_{x_\alpha}\Sigma_{\tilde{t}_0}$ via the shifted linear orthogonal projection $\Pi_\alpha(z) := \mathrm{proj}_{T_{x_\alpha}\Sigma_{\tilde{t}_0}}(z - x_\alpha)$). For every $v \in C_{\mathrm{out}}$, writing $y(v) := (v, \bar{u}_{i, \alpha, \ell}(v))$ and $L_0(v) := \mathrm{proj}_{T_{x_\alpha}\Sigma_{\tilde{t}_0}}(v - v_0)$, the linear isomorphism $v - v_0 \mapsto L_0(v)$ maps $C_{\mathrm{out}} - v_0$ onto an ellipse in $T_{x_\alpha}\Sigma_{\tilde{t}_0}$ with semi-axes in $[0.99 r_{\mathrm{out}}, r_{\mathrm{out}}] \subset [1.04 r_*, 1.10 r_*]$ winding once around every point of $B_{T_{x_\alpha}\Sigma_{\tilde{t}_0}}(0, 0.90 r_*)$, while
\begin{align*}
  |\Pi_\alpha(\pi(y(v))) - L_0(v)|
  &\le |\pi(y(v)) - y(v)| + |(y(v) - x_\alpha) - (v - v_0)| \\
  &< 0.125 r_* + 0.034 r_* = 0.159 r_*
  < 1.04 r_* - 0.75 r_*.
\end{align*}
Since every $w \in W_\alpha \subset \overline{B(x_\alpha, \frac{3}{4} r_*)}$ has $|\Pi_\alpha(w)| \le 0.75 r_*$, straight-line homotopy in $T_{x_\alpha}\Sigma_{\tilde{t}_0} \setminus \{\Pi_\alpha(w)\}$ proves that the smooth Jordan curve $F(C_{\mathrm{out}})$ has winding number $\pm 1$ around every $w \in W_\alpha$, so $W_\alpha$ lies strictly in the interior $\Delta_{\mathrm{out}}^\circ$ of the closed $2$-disk $\Delta_{\mathrm{out}} \subset \widetilde{K}_+^\circ \cap B(x_\alpha, 1.35 r_*)$ bounded by $F(C_{\mathrm{out}})$. Moreover, because $d(\Pi_\alpha \circ F)$ stays within $0.04$ of the linear isomorphism $\Pi_\alpha|_{L_{i, \alpha, \ell}}$ everywhere, $F(\Omega^*_{i, \alpha, \ell})$ enters $\Delta_{\mathrm{out}}^\circ$ along $F(C_{\mathrm{out}})$, hence $F(\Omega^*_{i, \alpha, \ell}) \subset \Delta_{\mathrm{out}}$; letting $\Delta_{i, \alpha, \ell, p} \subset \Delta_{\mathrm{out}}^\circ$ denote the closed $2$-disk bounded by the smooth Jordan curve $\gamma_{i, \alpha, \ell, p} := F(\partial B_{i, \alpha, \ell, p}) = \pi(\partial P_{i, \alpha, \ell, p})$ (for each complete hole $B_{i, \alpha, \ell, p} \subset B(v_0, r_{\mathrm{out}})$), connectedness of $F(\Omega^*_{i, \alpha, \ell})$ implies that the disks $\Delta_{i, \alpha, \ell, p}$ are pairwise disjoint and $F(\Omega^*_{i, \alpha, \ell}) = \Delta_{\mathrm{out}} \setminus \bigcup_{B_{i, \alpha, \ell, p} \subset B(v_0, r_{\mathrm{out}})} \Delta_{i, \alpha, \ell, p}^\circ$.

Since $\Gamma_i \cap \mathcal{P}_i = \emptyset$ and each pimple $P_{i, \alpha, \ell, p}$ is connected, every pimple of $D_{i, \alpha, \ell}$ lies either completely inside $\pi^{-1}(W_\alpha^\circ)$ or completely outside $\pi^{-1}(W_\alpha)$. For each complete hole $B_{i, \alpha, \ell, p} \subset B(v_0, r_{\mathrm{out}})$, because $\pi : P_{i, \alpha, \ell, p} \to \widetilde{K}_+^\circ \cap B(x_\alpha, 1.35 r_*)$ is a continuous map from a $2$-disk sending $\partial P_{i, \alpha, \ell, p}$ homeomorphically onto $\partial \Delta_{i, \alpha, \ell, p}$, Brouwer degree / no-retraction forces $\Delta_{i, \alpha, \ell, p} \subset \pi(P_{i, \alpha, \ell, p}) \subset \mathcal{P}_i$; hence $\Delta_{i, \alpha, \ell, p} \subset W_\alpha^\circ$ whenever $P_{i, \alpha, \ell, p} \subset \pi^{-1}(W_\alpha^\circ)$, while $\Delta_{i, \alpha, \ell, p} \cap W_\alpha = \emptyset$ whenever $P_{i, \alpha, \ell, p} \cap \pi^{-1}(W_\alpha) = \emptyset$. Because $D_{i, \alpha, \ell} \cap \pi^{-1}(W_\alpha) \subset B(x_\alpha, \frac{7}{8} r_*)$ projects strictly inside $B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{out}})$ (every pimple $P_{i, \alpha, \ell, p} \subset \pi^{-1}(W_\alpha^\circ)$ lies in $B(x_\alpha, \frac{7}{8} r_*)$ and therefore has $B_{i, \alpha, \ell, p} \subset B_{L_{i, \alpha, \ell}}(v_0, r_{\mathrm{out}})$) and $W_\alpha \subset \Delta_{\mathrm{out}}^\circ$, intersecting $F(\Omega^*_{i, \alpha, \ell}) = \Delta_{\mathrm{out}} \setminus \bigcup \Delta_{i, \alpha, \ell, p}^\circ$ with $W_\alpha$ shows that $\pi$ maps the closed graphical piece $\overline{G}_{i, \alpha, \ell} \cap \pi^{-1}(W_\alpha)$ homeomorphically onto $W_\alpha \setminus \bigcup_{P_{i, \alpha, \ell, p} \subset \pi^{-1}(W_\alpha^\circ)} \Delta_{i, \alpha, \ell, p}^\circ$. For each pimple $P_{i, \alpha, \ell, p} \subset \pi^{-1}(W_\alpha^\circ)$, extending the boundary homeomorphism $\pi|_{\partial P_{i, \alpha, \ell, p}} : \partial P_{i, \alpha, \ell, p} \xrightarrow{\sim} \partial \Delta_{i, \alpha, \ell, p}$ radially (Alexander trick) gives a homeomorphism $\varphi_{i, \alpha, \ell, p} : P_{i, \alpha, \ell, p} \xrightarrow{\sim} \Delta_{i, \alpha, \ell, p}$ agreeing with $\pi$ on $\partial P_{i, \alpha, \ell, p}$. On the compact Hausdorff space $X_{i, \alpha, \ell} := D_{i, \alpha, \ell} \cap \pi^{-1}(W_\alpha)$, define $\widetilde{\pi}_{i, c}$ to equal $\pi$ on $\overline{G}_{i, \alpha, \ell} \cap \pi^{-1}(W_\alpha)$ and $\varphi_{i, \alpha, \ell, p}$ on each $P_{i, \alpha, \ell, p} \subset \pi^{-1}(W_\alpha^\circ)$. Because these closed pieces intersect precisely along the pairwise disjoint seams $\partial P_{i, \alpha, \ell, p}$ where $\varphi_{i, \alpha, \ell, p} \equiv \pi$, the pasting lemma makes $\widetilde{\pi}_{i, c} : X_{i, \alpha, \ell} \to W_\alpha$ a continuous bijection from a compact space onto a Hausdorff space, hence a \emph{global homeomorphism} (in particular preserving the local homeomorphism property across every seam $\partial P_{i, \alpha, \ell, p}$). Consequently, $\widetilde{\pi}_{i, c}^{-1}(W_\alpha^\circ) = \bigsqcup_\ell (D_{i, \alpha, \ell} \cap \pi^{-1}(W_\alpha^\circ))$ is evenly covered over $W_\alpha^\circ$. Moreover, because $\mathcal{P}_i$ is compact and disjoint from $\Gamma_i$, on an open neighborhood $V$ of $\Gamma_i$ in $K''_c$ disjoint from $\mathcal{P}_i$ (hence disjoint from every $\Delta_{i, \alpha, \ell, p} \subset \mathcal{P}_i$), $\widetilde{\pi}_{i, c}^{-1}(V) = \pi^{-1}(V) \cap Y_{i, c}$ meets no pimples of any $B(x_\alpha, s_{\alpha, i})$, so $\widetilde{\pi}_{i, c} \equiv \pi$ agrees identically across all cover interfaces $\partial W_\alpha \cap \partial W_\beta$ and is a proper smooth local diffeomorphism (hence a finite-sheeted covering) over $V$. Since every point of $K''_c$ lies in either some $W_\alpha^\circ$ or $V$, $\widetilde{\pi}_{i, c} : Y_{i, c} \to K''_c$ is a finite-sheeted \emph{unbranched topological covering map} mapping $\partial Y_{i, c}$ onto $\partial K''_c$ (with topological Euler characteristic $\chi(\widetilde{Y}_{i, c}) = d_c\,\chi(K'_c)$ on every connected component $\widetilde{Y}_{i, c}$ of $Y_{i, c}$). For each $c$, pick a connected component $\widetilde{Y}_{i, c}$ of $Y_{i, c}$; then $\widetilde{\pi}_{i, c}|_{\widetilde{Y}_{i, c}} : \widetilde{Y}_{i, c} \to K''_c$ is a connected $d_c$-sheeted unbranched covering ($d_c \ge 1$) of the orientable surface $K''_c$, so $\widetilde{Y}_{i, c}$ is orientable with $\chi(\widetilde{Y}_{i, c}) = d_c\,\chi(K'_c) = d_c(2 - 2g_c - h_c)$ and $\tilde{h}_c \le d_c h_c$ boundary circles. Hence
\[
  2\genus(\widetilde{Y}_{i, c}) = 2 - \tilde{h}_c - \chi(\widetilde{Y}_{i, c})
  = 2g_c + 2(d_c - 1)(g_c - 1) + (d_c h_c - \tilde{h}_c) \ge 2g_c.
\]
Finally, cap every boundary circle of the compact subsurface $S_i := M_i \cap \overline{B(0, R)}$ with a topological disk to form a closed surface $\widehat{S}_i$ satisfying $\genus(\widehat{S}_i) = \genus(S_i) \le \genus(\widehat{\cM}_{i, \tilde{t}_0}) \le A$. Inside each $\Int(\widetilde{Y}_{i, c}) \subset \widehat{S}_i$, choosing $2\genus(\widetilde{Y}_{i, c})$ embedded loops carrying the nondegenerate mod-$2$ intersection form of the capped surface $\widehat{Y}_{i, c}$ yields $\sum_{c=1}^L 2\genus(\widetilde{Y}_{i, c})$ loops in the \emph{closed} surface $\widehat{S}_i$ with a nondegenerate block-diagonal mod-$2$ intersection matrix (since $\widetilde{Y}_{i, 1}, \dots, \widetilde{Y}_{i, L}$ are pairwise disjoint). Thus $2\sum_{c=1}^L g_c \le 2\sum_{c=1}^L \genus(\widetilde{Y}_{i, c}) \le \dim_{\bZ_2} H_1(\widehat{S}_i; \bZ_2) = 2\genus(\widehat{S}_i) \le 2A$, proving $\genus(\Sigma_{\tilde{t}_0}) \le A$.

\smallskip
\noindent\textbf{Step 3 (Static or self-similar extension to all $\tilde{t} \in I_\infty$).}
In Case~(a), for any $\varphi \in C_c^\infty(\bR^3)$ and any $[t_1, t_2] \subset I_\infty$, exact Brakke equality~\eqref{eq:brakke-exact} on $\widehat{\cM}_i$ gives
\[
  \left|\int \varphi\, d\widehat{\mu}^i_{t_2} - \int \varphi\, d\widehat{\mu}^i_{t_1}\right|
  \le \int_{t_1}^{t_2} \int_{\widehat{\cM}_{i, \reg, \tilde{t}} \cap \supp\varphi} \Big(|\nabla^{\widehat{g}_i}\varphi|_{\widehat{g}_i}\,|\widehat{H}_i|_{\widehat{g}_i} + |\varphi|\,|\widehat{H}_i|_{\widehat{g}_i}^2\Big)\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} \longrightarrow 0
\]
by Cauchy--Schwarz, uniform local area bounds, and the hypothesis of~(a). Passing to $i \to \infty$ gives $\mu^\infty_{t_2} = \mu^\infty_{t_1}$ for all $t_1, t_2 \in I_\infty$, hence $\mu^\infty_{\tilde{t}} = \mu^\infty_{\tilde{t}_0} = k\,\cH^2_\Eucl \llcorner \Sigma_{\tilde{t}_0}$ for all $\tilde{t} \in I_\infty$.

In Case~(b), fix any $\psi \in C_c^\infty(\bR^3)$ and $[t_1, t_2] \subset I_\infty$, and set $u(y, \tilde{t}) := \tilde{\psi}(y, \tilde{t})\,\rho_{(y^*, \tilde{t}^*)}(y, \tilde{t})$ where $\tilde{\psi}(y, \tilde{t}) := \psi((y - y^*)/\sqrt{\tilde{t}^* - \tilde{t}})$. On a smooth surface $M \subset \bR^3$, integrating $-\tilde{\psi}\Delta_M \rho$ by parts cancels the tangential part of $\partial_{\tilde{t}}\tilde{\psi} = \nabla \tilde{\psi}\cdot \frac{y - y^*}{2(\tilde{t}^* - \tilde{t})}$ identically, giving the exact Euclidean identity
\begin{align*}
  \int_M \Big(\partial_{\tilde{t}} u + \nabla u \cdot H_\Eucl - u |H_\Eucl|^2\Big)\, d\cH^2_\Eucl
  &= \int_M \bigg[\nabla^\perp \tilde{\psi} \cdot \left(H_\Eucl + \frac{(y - y^*)^\perp}{2(\tilde{t}^* - \tilde{t})}\right) \\
  &\qquad - \tilde{\psi}\left|H_\Eucl + \frac{(y - y^*)^\perp}{2(\tilde{t}^* - \tilde{t})}\right|^2\bigg]\rho_{(y^*, \tilde{t}^*)}\, d\cH^2_\Eucl.
\end{align*}
Testing exact Brakke equality~\eqref{eq:brakke-exact} on $\widehat{\cM}_i$ against $u \in C_c^\infty(\bR^3 \times [t_1, t_2])$, using $\|\widehat{g}_i - g_\Eucl\|_{C^2(\supp u)} \to 0$ (which yields $|H_\Eucl - \widehat{H}_i| \le o(1)(1 + |A_{\widehat{g}_i}|_{\widehat{g}_i})$ and hence a metric comparison error bounded by $o(1)(1 + |A_{\widehat{g}_i}|_{\widehat{g}_i}^2 + |\widehat{H}_i|_{\widehat{g}_i}^2)$ on $\supp u$, vanishing in $L^1(\supp u)$ by the uniform spacetime $L^2$-bound on $A_{\widehat{g}_i}$ from Lemma~\ref{lem:ilmanen-A2}(1), uniform local area bounds, and the $L^2$-bound on $\widehat{H}_i$), Cauchy--Schwarz, and the shrinker-defect hypothesis of~(b), we obtain in the limit $i \to \infty$ that
\[
  \int_{\bR^3} \psi\!\left(\frac{y - y^*}{\sqrt{\tilde{t}^* - t_2}}\right) \rho_{(y^*, \tilde{t}^*)}(y, t_2)\, d\mu^\infty_{t_2}(y)
  = \int_{\bR^3} \psi\!\left(\frac{y - y^*}{\sqrt{\tilde{t}^* - t_1}}\right) \rho_{(y^*, \tilde{t}^*)}(y, t_1)\, d\mu^\infty_{t_1}(y).
\]
Since $\psi \in C_c^\infty(\bR^3)$ is arbitrary and $\rho_{(y^*, \tilde{t}^*)}(y, \tilde{t}) = (4\pi(\tilde{t}^* - \tilde{t}))^{-1}\exp(-|\frac{y - y^*}{\sqrt{\tilde{t}^* - \tilde{t}}}|^2/4) > 0$, the rescaled measure $(\tilde{t}^* - \tilde{t})^{-1}(y \mapsto \frac{y - y^*}{\sqrt{\tilde{t}^* - \tilde{t}}})_\# \mu^\infty_{\tilde{t}}$ is independent of $\tilde{t} \in I_\infty$. Evaluating at $\tilde{t}_0$ and setting $\Sigma := |\tilde{t}^* - \tilde{t}_0|^{-1/2}(\Sigma_{\tilde{t}_0} - y^*) + y^*$ yields the formula in~(b), with $\Theta(\Sigma) \le A$ passing to the limit from $\Thhat^{\widehat{\cM}_i} \le A$ by Proposition~\ref{prop:mono}(2).
\end{proof}

\section{Curved Smoothed Local Scale, Distributional Viscosity, and the Integral Bound on \texorpdfstring{$\rloc^{-2}$}{r\_loc\^{}\{-2\}}}\label{sec:sec5}

\subsection{Curved Smoothed Local Scale and Distributional Viscosity Lemma}\label{sec:smoothing}

Fix a smooth nonincreasing cutoff $\psi_\sm : [0, \infty) \to [0, 1]$ with $\psi_\sm \equiv 1$ on $[0, 1/4]$ and $\psi_\sm \equiv 0$ on $[1, \infty)$. For a weak set flow $\cM \subset N^3 \times I$ (where $I$ is either an open interval or a left-closed, right-open interval $[a, b)$) with capped local scale $\rloc \in [0, r_0]$ and a small universal constant $\zeta \in (0, 10^{-4})$ fixed in Lemma~\ref{lem:trloc}, define on $\cM_\reg$:
\begin{equation}\label{eq:trloc-def}
  \trloc(x, t) :=
  \frac{\displaystyle \int_I \int_{\cM_{\reg, t'}} \rloc(x', t')\,\psi_\sm\!\left(\frac{d_g(x, x')^2}{\zeta\,\rloc(x', t')^2}\right)\psi_\sm\!\left(\frac{|t - t'|}{\zeta\,\rloc(x', t')^2}\right) d\cH^2_g(x')\, dt'}
       {\displaystyle \int_I \int_{\cM_{\reg, t'}} \psi_\sm\!\left(\frac{d_g(x, x')^2}{\zeta\,\rloc(x', t')^2}\right)\psi_\sm\!\left(\frac{|t - t'|}{\zeta\,\rloc(x', t')^2}\right) d\cH^2_g(x')\, dt'}.
\end{equation}
Because $\rloc \le r_0$, $\zeta < 10^{-4}$, and $\psi_\sm \equiv 1$ on $[0, 1/4]$ (making $\psi_\sm(|t - t'|/(\zeta \rloc^2))$ smooth at $t' = t$), while the domain $I$ is fixed independently of $(x, t)$, we have $\trloc \in C^\infty(\cM_\reg)$ whenever $I$ is open or $I = [a, b)$.

\begin{lemma}[Properties of the curved smoothed local scale $\trloc$]\label{lem:trloc}
There exists a universal constant $\zeta \in (0, 10^{-4})$ (fixed henceforth) such that for any weak set flow $\cM \subset N^3 \times I$ (with $I$ open or $I = [a, b)$) in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}:
\begin{enumerate}[label=(\alph*)]
  \item $0.9\,\rloc \le \trloc \le 1.1\,\rloc$ everywhere on $\cM_\reg$.
  \item There is a universal constant $C_{\sm} < \infty$ (independent of $(N^3, g)$ and $I$) such that everywhere on $\cM_\reg$,
  \begin{equation}\label{eq:trloc-deriv}
    |\nabla^{\cM_t} \trloc|_g \le C_{\sm}, \qquad
    |\nabla^2_{\cM_t} \trloc|_g,\; |\dt \trloc| \le C_{\sm}\,\trloc^{-1}.
  \end{equation}
  \item Under parabolic rescaling $(N^3, g, r_0) \mapsto (N^3, \lambda^2 g, \lambda r_0)$,
  \[
    \trloc^{\lambda\cM, \lambda^2 g, \lambda r_0}(x, \lambda^2 t) = \lambda\,\trloc^{\cM, g, r_0}(x, t).
  \]
  \item If $\cM_i$ is a sequence of parabolically rescaled bounded almost-regular flows in $(N^3, g_i)$ (or in expanding pointed normal-coordinate balls $(B^{\bR^3}(0, R_i), g_i)$ with $R_i \to \infty$) over $I_i \to \bR$ with $g_i \to g_\Eucl$ smoothly in pointed $C^\infty$ and $r_{0, i} \to \infty$, whose associated Brakke flows converge weakly to the multiplicity-one stationary flow $\Sigma \times \bR$ of a properly embedded non-planar minimal surface $\Sigma \subset \bR^3$ (hence converging locally smoothly to $\Sigma \times \bR$), then for every $(x_i, t_i) \in \cM_i$ converging to $(x_\infty, t_\infty) \in \Sigma \times \bR$, $\lim_{i\to\infty} |\dt \trloc^{\cM_i}|(x_i, t_i) = 0$.
  \item Under the same blow-up assumptions $g_i \to g_\Eucl$ (on $(N^3, g_i)$ or $(B^{\bR^3}(0, R_i), g_i)$ with $R_i \to \infty$) and $r_{0, i} \to \infty$, if the associated Brakke flows converge weakly to $(\mu^\infty_t)_{t \in \bR}$ with $d\mu^\infty_t = k_t\, d(\cH^2 \llcorner P)$ for an affine plane $P \subset \bR^3$ and $t^* \in \bR$ with $k_t \ge 2$ for $t < t^*$ and $k_t = 1$ for $t > t^*$, then $\cM_i \to P \times (t^*, \infty)$ locally smoothly on $(t^*, \infty)$, and locally uniformly on $P \times (t^*, \infty)$,
  \[
    \rloc^{\cM_i}(x, t) \to \sqrt{t - t^*}, \qquad
    |\nabla \trloc^{\cM_i}| \to 0, \qquad
    |\nabla^2 \trloc^{\cM_i}| \to 0, \qquad
    \dt \trloc^{\cM_i}(x, t) \to \frac{c_{\psi_\sm}}{2\sqrt{t - t^*}} > 0
  \]
  for a positive universal constant $c_{\psi_\sm} \in [0.9, 1.1]$ (hence $\Box_{g_i} \log \trloc^{\cM_i} \to \frac{1}{2(t - t^*)} > 0$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Identical to~\cite[Lemma~4.1(a)]{BK24} using Lemma~\ref{lem:rloc-lip}: for $\zeta$ sufficiently small, $\psi_\sm \neq 0$ implies $(x', t') \in P_g(x, t, C_1\sqrt{\zeta}\,\rloc(x, t))$, on which $0.9\,\rloc(x, t) \le \rloc(x', t') \le 1.1\,\rloc(x, t)$.

(b) Rescale by $\lambda := \rloc(x, t)^{-1}$ so $\tilde{g} = \lambda^2 g$ has $|\Sec_{\tilde{g}}| \le K_0 \rloc^2 \le \frac{1}{100}$ and $\inj(\tilde{g}) \ge 8$. Because Definition~\ref{def:rloc}(1) forces $[t - r^2, t + r^2] \cap I$ to be compact for every admissible $r < \rloc(x, t)$, for $I$ open or $I = [a, b)$ we always have $t + \rloc(x, t)^2 \le \sup I$; hence the strictly smaller forward half-cylinder $t' \in [t, t + \frac{1}{5}\zeta\rloc(x, t)^2] \subset [t, t + \rloc(x, t)^2)$ is always contained in $I$ (even at $t = a$, and on $P_g(x, t, \sqrt{\zeta}\,\rloc)$ where $\rloc(x', t') \ge 0.9\,\rloc(x, t)$, we still have $|t' - t| \le \frac{1}{5}\zeta\rloc(x, t)^2 < \frac{1}{4}\zeta\rloc(x', t')^2$), giving the uniform denominator lower bound $D(x, t) \ge c\,\zeta^2$ in rescaled units. On $B_{\tilde{g}}(x, 1)$,~\eqref{eq:hess-comp} gives uniform intrinsic covariant gradient and Hessian bounds ($|\nabla^{\tilde{g}} d_{\tilde{g}}(\cdot, x')^2|_{\tilde{g}}$ and $|\Hess_{\tilde{g}} d_{\tilde{g}}(\cdot, x')^2|_{\tilde{g}}$, using only $K_0$), and $|A_{\tilde{g}}| \le 10^{-2}$ gives uniform geometric bounds on the slice $\cM_{\reg, t'}$. Differentiating~\eqref{eq:trloc-def} covariantly with respect to $\tilde{g}$ yields uniform ambient bounds $|\nabla^{\tilde{g}}\trloc|, |\Hess_{\tilde{g}}\trloc|, |\dtamb \trloc| \le C$, and passing to intrinsic derivatives on $\cM_\reg$ via $\dt = \dtamb + \langle \nabla^{\tilde{g}}(\cdot), H_{\tilde{g}}\rangle$ and $\Hess_{M_t} = \Hess_{\tilde{g}}|_{TM} + \langle \nabla^{\tilde{g}}(\cdot), \mathrm{II}\rangle$ proves~\eqref{eq:trloc-deriv} after unrescaling.

(c) Direct substitution in~\eqref{eq:trloc-def}.

(d) Since $\Sigma \subset \bR^3$ is non-planar and properly embedded, $r_\infty(x, t) := \rloc^{\Sigma \times \bR}(x, t) \in (0, \infty)$ is finite, strictly positive, and independent of $t$. For any $(x_\infty, t_\infty) \in \Sigma \times \bR$ and any strictly smaller radius $r' \in (0, r_\infty(x_\infty, t_\infty))$, on $\overline{B(x_\infty, r')} \cap \Sigma$ we have $|A_\Sigma| \le 10^{-2} r_\infty^{-1} < 10^{-2} (r')^{-1}$, and $B(x_\infty, r') \cap \Sigma$ is connected and transverse to $\partial B(x_\infty, r')$ (by~\eqref{eq:hess-subball}). Since the associated Brakke flows converge weakly to the multiplicity-one flow $\Sigma \times \bR$, Lemma~\ref{lem:brakke-compact}(b) guarantees smooth multiplicity-one convergence $\cM_i \to \Sigma \times \bR$ on $\overline{P(x_\infty, t_\infty, r')}$ with no additional sheets in $P_{g_i}(x_i, t_i, r')$ for all large $i$, whence $|A_{g_i}|_{g_i} < 10^{-2}(r')^{-1}$ and $B_{g_i}(x_i, r') \cap \cM_{i, t'}$ is connected on $[t_i - (r')^2, t_i + (r')^2]$. Thus $\liminf_{i\to\infty} \rloc^{\cM_i}(x_i, t_i) \ge r_\infty(x_\infty, t_\infty)$. Conversely, if $\limsup_{i\to\infty} \rloc^{\cM_i}(x_i, t_i) > r_\infty(x_\infty, t_\infty)$, pick $r'' \in (r_\infty(x_\infty, t_\infty), \limsup \rloc^{\cM_i}(x_i, t_i))$ and a subsequence along which $r''$ is admissible at $(x_i, t_i)$. For any intermediate $r''' \in (r_\infty(x_\infty, t_\infty), r'')$, smooth multiplicity-one convergence on $\overline{B(x_\infty, r''')}$ yields $|A_\Sigma| \le 10^{-2}(r'')^{-1} < 10^{-2}(r''')^{-1}$ on $B(x_\infty, r''') \cap \Sigma$, while by Definition~\ref{def:rloc}(4) on the time interval $[t_i - (r'')^2, t_i + (r'')^2]$, strict convexity of $h(y) = \frac{1}{2}|y - x_\infty|^2$ on $B_{g_i}(x_i, r'') \cap \cM_{i, t'}$ (as in~\eqref{eq:hess-subball}) passes to the smooth limit on $[t_\infty - (r''')^2, t_\infty + (r''')^2]$ to show $B(x_\infty, r''') \cap \Sigma$ is connected, contradicting the definition of $r_\infty(x_\infty, t_\infty)$. Hence $\rloc^{\cM_i} \to \rloc^{\Sigma \times \bR}$ locally uniformly on $\Sigma \times \bR$ (by Lemma~\ref{lem:rloc-lip} equicontinuity). Passing to the limit in~\eqref{eq:trloc-def} yields $\trloc^{\cM_i} \to \trloc^{\Sigma \times \bR}$ in $C^\infty_\loc(\Sigma \times \bR)$; since $\trloc^{\Sigma \times \bR}$ is independent of $t$, $|\dt \trloc^{\cM_i}|(x_i, t_i) \to 0$.

(e) By Lemma~\ref{lem:brakke-compact}(b), since $k_t = 1$ on $P \times (t^*, \infty)$, $\cM_i \to P \times (t^*, \infty)$ locally smoothly with multiplicity $1$ (excluding any additional sheets on compact subsets of $\bR^3 \times (t^*, \infty)$). Fix $(x, t) \in P \times (t^*, \infty)$ and set $r_\infty := \sqrt{t - t^*}$. For every $r' \in (0, r_\infty)$, $\overline{P(x, t, r')} \subset \bR^3 \times (t^*, \infty)$, so smooth convergence to the flat plane $P$ gives $|A_{g_i}|_{g_i} \to 0 < 10^{-2}(r')^{-1}$ and connected single-sheet slices on $P_{g_i}(x, t, r')$ for all large $i$, whence $\liminf \rloc^{\cM_i}(x, t) \ge r_\infty$. Conversely, suppose along a subsequence $\rloc^{\cM_i}(x, t) \ge r'' > r_\infty$, and fix a time $t' \in (t - (r'')^2, t^*)$ and radius $\rho := \frac{1}{2} r''$. For all large $i$, $B_{g_i}(x, r'') \cap \cM_{i, t'}$ is a single connected smooth surface with $|A_{g_i}|_{g_i} \le 10^{-2}(r'')^{-1}$ and $g_i \to g_\Eucl$, so by~\eqref{eq:hess-subball} its slice inside $B_{g_i}(x, \rho)$ is a single nearly flat graph of area at most $1.1\,\pi\rho^2$, contradicting $\mu^i_{t'}(B(x, \rho)) \to k_{t'}\,\pi\rho^2 \ge 2\pi\rho^2$. Thus $\rloc^{\cM_i}(x', t') \to \sqrt{t' - t^*}$ locally uniformly on $P \times (t^*, \infty)$. To justify passing to the limit inside the convolution~\eqref{eq:trloc-def}, observe first from part~(a) and Lemma~\ref{lem:rloc-lip} (without yet invoking the limiting formula) that for $(x, t)$ in a compact subset $K \Subset P \times (t^*, \infty)$ and all large $i$, $\rloc^{\cM_i}(x, t) \le 1.05\sqrt{t - t^*}$; since $|t - t'| \le \zeta\,\rloc^{\cM_i}(x', t')^2$ and $0.9\,\rloc^{\cM_i}(x, t) \le \rloc^{\cM_i}(x', t') \le 1.1\,\rloc^{\cM_i}(x, t)$ on the support of the integrand (by part~(a) and Lemma~\ref{lem:rloc-lip}), we have $|t - t'| \le 2\zeta(t - t^*) \le \frac{1}{2}(t - t^*)$ uniformly in $i$, keeping $t' - t^* \ge \frac{1}{2}(t - t^*) > 0$ strictly bounded away from $t^*$. Passing to the limit on this compact support inside $P \times (t^*, \infty)$,~\eqref{eq:trloc-def} converges in $C^\infty_\loc$ to the Euclidean convolution~\cite[Lemma~4.1(e)]{BK24}, which by parabolic homogeneity in $t - t^*$ equals $c_{\psi_\sm}\sqrt{t - t^*}$ with $c_{\psi_\sm} \in [0.9, 1.1]$, yielding~(e).
\end{proof}

\begin{lemma}[Curved distributional supersolution lemma]\label{lem:visc-dist}
Let $[T_1, T_2] \subset I$ ($T_1 < T_2$), let $K \subset \cM_{\reg, [T_1, T_2]}$ be a compact subset of the regular part of a weak set flow $\cM \subset N^3 \times I$, and let $u : U \to \bR$ be a bounded function on an open neighborhood $U \subset \cM_{\reg, [T_1, T_2]}$ of $K$ that is locally uniformly spatially Lipschitz on each time-slice (i.e.\ every point of $K$ admits a spacetime neighborhood in $U$ on which $u(\cdot, t)$ is uniformly Lipschitz in $x$ with constant independent of $t$), lower semicontinuous on $U$, jointly left-continuous in time (meaning $u(x_i, t_i) \to u(x, t)$ whenever $(x_i, t_i) \to (x, t)$ in $U$ with $t_i \le t$), and obeys $\Boxg u \ge -M_0$ ($M_0 \in \bR$) in the viscosity sense on $U$. Then for every nonnegative $v \in C_c^2(U)$ with $\supp v \subset K$,
\begin{equation}\label{eq:visc-dist}
  \int_{T_1}^{T_2} \int_{\cM_{\reg, t}} u\,(\Boxgs v)\, d\cH^2_g\, dt
  \ge -\left.\int_{\cM_{\reg, t}} u\, v\, d\cH^2_g\right|_{t=T_1}^{t=T_2}
      - M_0 \int_{T_1}^{T_2} \int_{\cM_{\reg, t}} v\, d\cH^2_g\, dt.
\end{equation}
\end{lemma}

\begin{proof}
Set $\tilde{u}(x, t) := u(x, t) + M_0 t$, which is bounded, locally uniformly spatially Lipschitz on each slice, lower semicontinuous, jointly continuous from the left in time, and obeys $\Boxg \tilde{u} \ge 0$ in the viscosity sense on $U$. Cover $K$ inside $U$ by finitely many local spacetime normal-flow product charts $\Phi_\alpha : \Omega_\alpha \times [t_1^\alpha, t_2^\alpha] \xrightarrow{\sim} U_\alpha \subset U$ ($\Omega_\alpha \subset \bR^2$ bounded convex open Euclidean balls, $\Phi_\alpha(\cdot, t)$ normal trajectories of $\cM_\reg$) on each of which $u(\cdot, t)$ is uniformly spatially Lipschitz and each $\Phi_\alpha$ extends smoothly to the closure $\overline{\Omega_\alpha} \times [t_1^\alpha, t_2^\alpha] \subset U$ (so $|D\Phi_\alpha|$ is uniformly bounded on the convex ball $\Omega_\alpha$, making the pullback of $\tilde{u}(\cdot, t)$ uniformly Euclidean-Lipschitz on $\Omega_\alpha \times [t_1^\alpha, t_2^\alpha]$) with smooth positive area-density weights $\omega_\alpha(y, t) := \sqrt{\det g_{\cM_t}(y, t)}$. Letting $U_\alpha^\circ$ denote the relative interior of $U_\alpha$ inside $\cM_{\reg, [T_1, T_2]}$ (so $\Phi_\alpha^{-1}(U_\alpha^\circ) = \Omega_\alpha \times ((t_1^\alpha, t_2^\alpha) \cup (\{T_1, T_2\} \cap [t_1^\alpha, t_2^\alpha]))$), choose a smooth partition of unity $\{\chi_\alpha\}$ subordinate to the open cover $\{U_\alpha^\circ\}$ of $K$ in $\cM_{\reg, [T_1, T_2]}$. In each chart, $\Boxg \tilde{u} = \partial_t \tilde{u} - \omega_\alpha^{-1}\partial_i(\omega_\alpha g^{ij}_\alpha \partial_j \tilde{u}) =: \partial_t \tilde{u} - a^{ij}_\alpha \partial_{ij}\tilde{u} - b^i_\alpha \partial_i \tilde{u} \ge 0$ in the viscosity sense, with formal $L^2(\omega_\alpha\, dy\, dt)$-adjoint $\Boxgs$. Applying~\cite[Lemma~2.26]{BK24} in local coordinates to each nonnegative test function $v_\alpha := \chi_\alpha v \in C_c^2(U_\alpha^\circ)$ (which vanishes identically near $t_1^\alpha$ whenever $t_1^\alpha > T_1$ and near $t_2^\alpha$ whenever $t_2^\alpha < T_2$, so every interior time-boundary term vanishes identically, while uniform Euclidean slice-Lipschitzness, compact support, left-continuity in time, and the smooth positive weight $\omega_\alpha$ satisfy all hypotheses of~\cite[Lemma~2.26]{BK24} verbatim) and summing over $\alpha$ yields
\[
  \int_{T_1}^{T_2} \int_{\cM_{\reg, t}} (u + M_0 t)\,(\Boxgs v)\, d\cH^2_g\, dt
  \ge -\left.\int_{\cM_{\reg, t}} (u + M_0 t)\, v\, d\cH^2_g\right|_{t=T_1}^{t=T_2}.
\]
Subtracting the exact integration-by-parts identity for the smooth function $t \mapsto M_0 t$ (for which $\Boxg(M_0 t) = M_0$) yields~\eqref{eq:visc-dist}.
\end{proof}

Throughout Appendices~\ref{sec:sec5} and~\ref{sec:main-arg}, $(N^3, g)$ is a complete smooth Riemannian three-manifold of bounded geometry satisfying~\eqref{eq:bgeom}--\eqref{eq:Ktilde}, with geometry scale $r_0 \in (0, \min\{r_{\mathrm{inj}}/4, (10\sqrt{K_0})^{-1}\}]$ (so $\widetilde{K}_0 = K_0 r_0^2 \le 1/100$), and every time interval $I \subset \bR$ is assumed open or left-closed, right-open $[a, b)$ (so the smoothed local scale $\trloc$ is well-defined and smooth on $\cM_\reg$ by Lemma~\ref{lem:trloc}), with dimensionless curvature ratios $\widetilde{K}_k = K_k r_0^{2+k}$ ($k \ge 0$), and universal Bishop--Gromov volume comparison constant $C_B < \infty$ on geodesic balls of radius at most $2r_0$. All dimensionless constants in Appendices~\ref{sec:sec5}--\ref{sec:main-arg} depend monotonically on $\{\widetilde{K}_k\}_{k \ge 0}$ (with upper-bound constants and reciprocals of smallness thresholds nondecreasing in $\{\widetilde{K}_k\}_{k \ge 0}$, and dimensional time ceilings $\tau_\capsub, \tau_{\max}$ scaling as $c(\cdot) r_0^2$ with $c(\cdot)^{-1}$ nondecreasing in $\{\widetilde{K}_k\}_{k \ge 0}$), and therefore are strictly invariant under parabolic rescaling $(g, r_0) \mapsto (\lambda^2 g, \lambda r_0)$. For any $D > 0$, we abbreviate
\[
  \tau_\loc(D, r_0) := \min\!\left\{r_0^2,\; \frac{r_0^2}{16(D + 2)^2}\right\},
\]
so that $2\tau_2 \le \tau_\loc(D, r_0)$ implies $(D + 2)\sqrt{2\tau_2} \le r_0/4 < r_0/2$ and hence $B_g(x_0, (D+2)\sqrt{2\tau_2}) \subset \{\psi_{x_0} \equiv 1\}$.

\subsection{Minimal-Surface and Plane-Drop Model Region}\label{subsec:M-eps-A}

For any point $(x, t) \in \cM_\reg$ with $r := \rloc(x, t) \in (0, r_0]$ and any $\varepsilon \in (0, 1/4]$ such that $4\varepsilon^{-1} r \le r_0$ (which holds automatically whenever $r \le \varepsilon^2 \min\{r_0, K_0^{-1/2}\}$, since $4\varepsilon^{-1} r \le 4\varepsilon r_0 \le r_0$), fix an orthonormal linear identification $\iota_x : (\bR^3, g_\Eucl) \xrightarrow{\sim} (T_x N, g_x)$ and define the rescaled normal-coordinate chart with spatial margin $4\varepsilon^{-1}$:
\begin{align*}
  \Phi_{(x, t), \iota_x} &: B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times r^{-2}(I - t) \longrightarrow N^3 \times I,\\
  \Phi_{(x, t), \iota_x}(y, \sigma) &:= \big(\exp_x^g(r\,\iota_x(y)),\, t + r^2 \sigma\big).
\end{align*}
Since $4\varepsilon^{-1} r \le r_0 \le r_{\mathrm{inj}}/4$, $\Phi_{(x, t), \iota_x}$ is a smooth diffeomorphism onto $B_g(x, 4\varepsilon^{-1} r) \times I$. We denote by $\widehat{\cM}_{(x, t), \iota_x} := \Phi_{(x, t), \iota_x}^{-1}(\cM)$ the pulled-back flow, endowed with the rescaled ambient metric $\widehat{g}_{(x, t), \iota_x} := r^{-2}(\exp_x^g \circ r\iota_x)^* g$. Whenever $r \le \varepsilon^2 \min\{r_0, K_0^{-1/2}\}$, we have $r/r_0 \le \varepsilon^2$ and $4\varepsilon^{-1} r \le 4\varepsilon r_0 \le r_0$. Rescaling the ambient metric to $\tilde{g} := r_0^{-2} g$ (which has $\tilde{r}_0 = 1$ and $|\nabla_{\tilde{g}}^j \Rm_{\tilde{g}}|_{\tilde{g}} \le \widetilde{K}_j$ for all $j \ge 0$), standard Jacobi-field differentiation in $\tilde{g}$-normal coordinates on the unit ball $B^{\bR^3}(\vec 0, 1)$ bounds $\|\tilde{g} - g_\Eucl\|_{C^m(B^{\bR^3}(\vec 0, 1))} \le C_m(\{\widetilde{K}_j\}_{0 \le j \le m})$ by polynomials in $\{\widetilde{K}_j\}_{0 \le j \le m}$ (with $\tilde{g}_{ab}(0) = \delta_{ab}$ and $\partial \tilde{g}_{ab}(0) = 0$). Since $\widehat{g}_{(x, t), \iota_x}(y) = \tilde{g}((r/r_0)y)$ on $B^{\bR^3}(\vec 0, 4\varepsilon^{-1})$ (where $(r/r_0)|y| \le 4\varepsilon$), Taylor's theorem and the chain rule give $|\widehat{g} - g_\Eucl| \le 16 C_2(\widetilde{K}_0, \widetilde{K}_1, \widetilde{K}_2)\varepsilon^2$, $|\partial_y \widehat{g}| \le 4 C_2(\widetilde{K}_0, \widetilde{K}_1, \widetilde{K}_2)\varepsilon^3$, and $|\partial_y^m \widehat{g}| \le C_m(\{\widetilde{K}_j\}_{0 \le j \le m})(r/r_0)^m \le C_m(\{\widetilde{K}_j\}_{0 \le j \le m})\varepsilon^{2m}$ for every $m \ge 2$. Hence for every fixed $m \ge 0$, $\|\widehat{g}_{(x, t), \iota_x} - g_\Eucl\|_{C^m(B^{\bR^3}(\vec 0, 4\varepsilon^{-1}))} \to 0$ uniformly as $\varepsilon \to 0$, with rate depending monotonically only on the dimensionless curvature ratios $\{\widetilde{K}_k\}_{0 \le k \le \max\{m, 2\}}$ (under the Euclidean coordinate $C^m$-norm).

In what follows, for the open spacetime cylinder $\Omega := \Int P(\vec 0, 0, \varepsilon^{-1}) = B^{\bR^3}(\vec 0, \varepsilon^{-1}) \times (-\varepsilon^{-2}, \varepsilon^{-2}) \Subset B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times r^{-2}(I - t)$, \emph{time-slice-preserving ambient $\varepsilon$-closeness} of $\widehat{\cM}_{(x, t), \iota_x}$ to a smooth stationary hypersurface flow $\Sigma \times \bR \subset \bR^3 \times \bR$ on $\Omega$ means that there exists a smooth \emph{time-slice-preserving} ambient diffeomorphism
\[
  \psi : \Omega \longrightarrow \psi(\Omega) \subset B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times (-\varepsilon^{-2}, \varepsilon^{-2}), \qquad
  \psi(y, \sigma) = \big(\psi_{\mathrm{sp}}(y, \sigma),\, \sigma\big),
\]
satisfying $\|\psi - \mathrm{id}\|_{C^{\lfloor \varepsilon^{-1}\rfloor}(\Omega)} < \varepsilon$ such that
\[
  \widehat{\cM}_{(x, t), \iota_x} \cap \psi(\Omega) = \psi\big((\Sigma \times \bR) \cap \Omega\big)
\]
(in particular, for every fixed $\sigma \in (-\varepsilon^{-2}, \varepsilon^{-2})$, $\widehat{\cM}_{(x, t), \iota_x, \sigma} \cap \psi_{\mathrm{sp}}(\cdot, \sigma)(B^{\bR^3}(\vec 0, \varepsilon^{-1})) = \psi_{\mathrm{sp}}(\cdot, \sigma)(\Sigma \cap B^{\bR^3}(\vec 0, \varepsilon^{-1}))$ is smooth and regular, with no additional sheets beyond $\psi_{\mathrm{sp}}(\cdot, \sigma)(\Sigma \cap B^{\bR^3}(\vec 0, \varepsilon^{-1}))$). For a linear plane $P \subset \bR^3$ through $\vec 0$ with unit normal $n_P$, \emph{$\varepsilon$-closeness} of $\Phi_{(x, t), \iota_x}^{-1}(U)$ to $B_P(\vec 0, \varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1})$ means that $\Phi_{(x, t), \iota_x}^{-1}(U) \subset B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1})$ is the Euclidean normal graph
\[
  \Phi_{(x, t), \iota_x}^{-1}(U) = \big\{\big(y + f(y, \sigma)\, n_P,\, \sigma\big) : (y, \sigma) \in B_P(\vec 0, \varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1})\big\}
\]
of a smooth function $f : B_P(\vec 0, \varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1}) \to \bR$ with $\|f\|_{C^{\lfloor \varepsilon^{-1}\rfloor}} < \varepsilon$. (Because $|y + f(y, \sigma)\, n_P| < \varepsilon^{-1} + \frac{1}{4} < 4\varepsilon^{-1}$, the entire graph sits strictly inside the interior of the chart ball $B^{\bR^3}(\vec 0, 4\varepsilon^{-1})$ with no boundary condition along $\partial B_P(\vec 0, \varepsilon^{-1})$.)

\begin{definition}[Minimal-surface and plane-drop region $\cM_\reg^{(\varepsilon, A)}$]\label{def:M-eps-A}
Let $\cM \subset N^3 \times I$ ($I$ open or $[a, b)$) be a bounded almost-regular mean curvature flow and let $\varepsilon \in (0, 1/4]$, $A < \infty$. We define $\cM_\reg^{(\varepsilon, A)} \subset \cM_\reg$ to be the set of points $(x, t) \in \cM_\reg$ satisfying the scale cap
\begin{equation}\label{eq:scale-cap}
  r := \rloc(x, t) \le \varepsilon^2 \min\!\big\{r_0,\, K_0^{-1/2}\big\}
\end{equation}
and at least one of the following two properties:
\begin{enumerate}
  \item \emph{(Nontrivial minimal surface model)} We have
  \begin{equation}\label{eq:time-slab-min}
    \big[t - \varepsilon^{-2} r^2,\; t + \varepsilon^{-2} r^2\big] \subset I,
  \end{equation}
  and there exists an orthonormal identification $\iota_x : \bR^3 \xrightarrow{\sim} T_x N$ such that $\widehat{\cM}_{(x, t), \iota_x}$ is time-slice-preservingly ambiently $\varepsilon$-close on $\Omega := \Int P(\vec 0, 0, \varepsilon^{-1})$ to the stationary flow $\Sigma \times \bR$ of a nontrivial (i.e.\ non-planar), smooth, properly embedded, multiplicity-one minimal surface $\Sigma \subset \bR^3$ satisfying
  \begin{equation}\label{eq:min-bounds}
    \Theta(\Sigma) \le A \qquad \text{and} \qquad \genus(\Sigma) \le A.
  \end{equation}
  \item \emph{(Flat sheet / post-drop model)} There exist an orthonormal identification $\iota_x : \bR^3 \xrightarrow{\sim} T_x N$, a linear plane $P \subset \bR^3$ through $\vec 0$, and a connected open neighborhood $U \subset \cM_\reg$ of $(x, t)$ such that:
  \begin{itemize}
    \item $\Phi_{(x, t), \iota_x}^{-1}(U)$ is $\varepsilon$-close to $B_P(\vec 0, \varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1})$ inside $B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times r^{-2}(I - t)$ (in particular $(t - (1-\varepsilon)r^2, t + \varepsilon^{-1} r^2) \subset I$);
    \item on every time-slice $U_{t'} := \cM_{t'} \cap U$ ($t' \in (t - (1-\varepsilon)r^2, t + \varepsilon^{-1} r^2)$), $\rloc$ is spatially nearly constant:
    \[
      (1 - \varepsilon)\,\rloc(x', t') \le \rloc(x'', t') \le (1 + \varepsilon)\,\rloc(x', t')
      \qquad \text{for all } x', x'' \in U_{t'};
    \]
    \item whenever $(x', t') \in U$ satisfies $s(x', t') \ge (1 + \varepsilon)\,\rloc(x', t')$, we have
    \begin{equation}\label{eq:box-trloc-pos}
      \big(\Boxg \log \trloc\big)(x', t') > 0.
    \end{equation}
  \end{itemize}
\end{enumerate}
\end{definition}

\begin{remark}[Openness margin in $\cM_\reg$]\label{rem:open-margin}
Because $\rloc$ is continuous on $\cM_\reg$ (Lemma~\ref{lem:rloc-lip}), $\Theta(\Sigma)$ and $\genus(\Sigma)$ are invariant under Euclidean translations and dilations of $\Sigma \subset \bR^3$, and both time-slice-preserving ambient diffeomorphism closeness and interior normal-graph closeness compose cleanly under smooth coordinate transitions inside the $4\varepsilon^{-1}$-margin chart, we have for every $\varepsilon \in (0, 1/4]$:
\begin{equation}\label{eq:open-margin}
  \cl_{\cM_\reg}\!\big(\cM_\reg^{(\varepsilon/2, A)}\big) \subset \cM_\reg^{(\varepsilon, A)}.
\end{equation}
Indeed, if $(x_k, t_k) \in \cM_\reg^{(\varepsilon/2, A)}$ converges to $(x, t) \in \cM_\reg$, then $r_k := \rloc(x_k, t_k) \to r := \rloc(x, t) \le (\varepsilon/2)^2 \min\{r_0, K_0^{-1/2}\} < \varepsilon^2 \min\{r_0, K_0^{-1/2}\}$, so the chart $\Phi_{(x_k, t_k), \iota_{x_k}}$ is defined on $B^{\bR^3}(\vec 0, 8\varepsilon^{-1}) \times r_k^{-2}(I - t_k)$ and $\Phi_{(x, t), \iota_x}$ is defined on $B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times r^{-2}(I - t)$. Passing to a subsequence, parallel transport of the orthonormal frames $\iota_{x_k} : \bR^3 \xrightarrow{\sim} T_{x_k} N$ along the minimizing geodesics from $x_k$ to $x$ converges to an orthonormal frame $\iota_x : \bR^3 \xrightarrow{\sim} T_x N$, so the smooth curved transition map $\Psi_k := \Phi_{(x, t), \iota_x}^{-1} \circ \Phi_{(x_k, t_k), \iota_{x_k}}$ has the exact split form
\[
  \Psi_k(y, \sigma) = \big(\Psi_{k, \mathrm{sp}}(y),\; \alpha_k \sigma + \beta_k\big),
  \qquad \alpha_k := \frac{r_k^2}{r^2} \to 1,\quad \beta_k := \frac{t_k - t}{r^2} \to 0,
\]
and converges in $C^\infty$ to $\mathrm{id}$ on every compact subset of $\overline{B^{\bR^3}(\vec 0, 3\varepsilon^{-1})} \times \bR$ (with spatial image strictly inside $B^{\bR^3}(\vec 0, 4\varepsilon^{-1})$ for all large $k$). In Property~(1),~\eqref{eq:time-slab-min} with $\varepsilon/2$ gives $[-4\varepsilon^{-2}, 4\varepsilon^{-2}] \subset r_k^{-2}(I - t_k)$, so $\Psi_k$ maps $\overline{B^{\bR^3}(\vec 0, 3\varepsilon^{-1})} \times [-2\varepsilon^{-2}, 2\varepsilon^{-2}]$ into $B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times r^{-2}(I - t)$ for all large $k$. Let $\psi_k(y, \sigma) = (\psi_{k, \mathrm{sp}}(y, \sigma), \sigma)$ be the time-slice-preserving ambient diffeomorphism on $\Omega_k := \Int P(\vec 0, 0, 2\varepsilon^{-1})$ with $\|\psi_k - \mathrm{id}\|_{C^{\lfloor 2\varepsilon^{-1}\rfloor}(\Omega_k)} < \varepsilon/2$ and $\widehat{\cM}_{(x_k, t_k), \iota_{x_k}} \cap \psi_k(\Omega_k) = \psi_k((\Sigma_k \times \bR) \cap \Omega_k)$. Setting $\tau_k(y, \sigma) := (y, \alpha_k^{-1}(\sigma - \beta_k))$ (which maps $\Sigma_k \times \bR$ onto itself since $\Sigma_k \times \bR$ is stationary, and satisfies $\tau_k(\Omega) \subset \Omega_k$ for large $k$), the composite diffeomorphism
\[
  \widetilde{\psi}_k(y, \sigma) := (\Psi_k \circ \psi_k \circ \tau_k)(y, \sigma)
  = \Big(\Psi_{k, \mathrm{sp}}\!\big(\psi_{k, \mathrm{sp}}(y, \alpha_k^{-1}(\sigma - \beta_k))\big),\; \sigma\Big)
\]
is \emph{strictly time-slice-preserving} on $\Omega := \Int P(\vec 0, 0, \varepsilon^{-1})$, maps $\Omega$ into $B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times (-\varepsilon^{-2}, \varepsilon^{-2})$, satisfies $\|\widetilde{\psi}_k - \mathrm{id}\|_{C^{\lfloor \varepsilon^{-1}\rfloor}(\Omega)} < \varepsilon$ for all large $k$ (requiring no curvature bounds on $\Sigma_k$), and obeys $\widehat{\cM}_{(x, t), \iota_x} \cap \widetilde{\psi}_k(\Omega) = \widetilde{\psi}_k((\Sigma_k \times \bR) \cap \Omega)$, transferring Property~(1) with $\Sigma_k$. In Property~(2), passing to a subsequence with $P_k \to P$, the smooth $(\varepsilon/2)$-graph $\Phi_{(x_k, t_k), \iota_{x_k}}^{-1}(U_k)$ is defined over $B_{P_k}(\vec 0, 2\varepsilon^{-1}) \times (-1 + \varepsilon/2, 2\varepsilon^{-1}) \subset B^{\bR^3}(\vec 0, 2\varepsilon^{-1} + 1) \times r_k^{-2}(I - t_k)$. Restricting $\Psi_k$ to the compact intermediate cylinder $\overline{B^{\bR^3}(\vec 0, 3\varepsilon^{-1})} \times [-1 + \frac{3}{4}\varepsilon, \frac{3}{2}\varepsilon^{-1}] \Subset \overline{B^{\bR^3}(\vec 0, 3\varepsilon^{-1})} \times (-1 + \varepsilon/2, 2\varepsilon^{-1})$, we have $\Psi_k \to \mathrm{id}$ in $C^\infty$ into $B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times r^{-2}(I - t)$ while its image contains $B^{\bR^3}(\vec 0, 2\varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1})$ for all large $k$; hence $\Psi_k(\Phi_{(x_k, t_k), \iota_{x_k}}^{-1}(U_k))$ contains a smooth Euclidean normal graph over $B_P(\vec 0, \varepsilon^{-1}) \times (-1 + \varepsilon, \varepsilon^{-1})$ of $C^{\lfloor \varepsilon^{-1}\rfloor}$-norm strictly less than $\varepsilon$ (defining a connected open neighborhood $U' \subset U_k$ containing $(x, t)$), while $s \ge (1 + \varepsilon)\rloc$ implies $s \ge (1 + \varepsilon/2)\rloc$, transferring Property~(2).
\end{remark}

\subsection{Curved Integral Bound on \texorpdfstring{$\rloc^{-2}$}{r\_loc\^{}\{-2\}} and Local \texorpdfstring{$L^2$}{L\^{}2} Deviation Lemma}\label{subsec:thm55}

For any $t_0 \in \bR$ and $\delta_* > 0$, define the large-scale set
\begin{equation}\label{eq:X-set}
  X^{t_0, \delta_*} := \Big\{(x, t) \in \cM_{< t_0} : \rloc(x, t) \ge \delta_* \sqrt{t_0 - t}\Big\}.
\end{equation}

\begin{theorem}[Curved integral bound on $\rloc^{-2}$]\label{thm:integral-rloc}
For any $10^4 \le A \le D < \infty$ and $\varepsilon \in (0, 1/4]$, there exist dimensionless constants $\delta = \delta(A, D, \varepsilon; \{\widetilde{K}_k\}) \in (0, \min\{\frac{1}{4}, \varepsilon\})$ and $C = C(A, D, \varepsilon; \{\widetilde{K}_k\}) < \infty$ (with $\delta^{-1}$ and $C$ nondecreasing in $D$, $\varepsilon^{-1}$, and the dimensionless curvature ratios $\{\widetilde{K}_k\}_{k \ge 0}$ of~\eqref{eq:Ktilde} at fixed $A$) such that the following holds with $\delta_* := \delta^2$.

Let $\cM \subset N^3 \times I$ ($I$ open or $[a, b)$) be a bounded almost-regular mean curvature flow satisfying
\[
  \Thhat(\cM) \le A \qquad \text{and} \qquad \genus(\cM) \le A.
\]
\begin{enumerate}
  \item \emph{(Regular-part form, uniform over all scales)} For every $(x_0, t_0) \in N^3 \times I$, every $\tau_0 \in (0, \tau_\loc(D, r_0)]$ with $t_0 - \tau_0 \in I$, and every $0 < \tau_1 < \tau_2 \le \frac{1}{2}\tau_0$, setting $\cU_\reg := \cM_\reg \setminus \cl_{\cM_\reg}(\cM_\reg^{(\varepsilon/2, A)})$ (which is open in $\cM_\reg$ and contains $\cM_\reg \setminus \cM_\reg^{(\varepsilon, A)}$), we have
  \begin{equation}\label{eq:thm55-1}
    \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t}
    \int_{(\cU_\reg \setminus X^{t_0, \delta_*})_t \cap B_g(x_0, D\sqrt{t_0 - t})} \rloc^{-2}\, d\cH^2_g\, dt
    \le C(A, D, \varepsilon)\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big).
  \end{equation}
  \item \emph{(Open neighborhood of $\cM \setminus \cM_\reg^{(\varepsilon, A)}$ on any compact slab and positive scale floor)} For any compact subinterval $[t_a, t_b] \subset I$ and any $\tau_{\min} > 0$, there exists an open neighborhood $\cU = \cU(\cM, \varepsilon, A, [t_a, t_b], \tau_{\min})$ of $(\cM \setminus \cM_\reg^{(\varepsilon, A)}) \cap \cM_{[t_a, t_b]}$ in $\cM$, depending \emph{only} on $(\cM, \varepsilon, A, [t_a, t_b], \tau_{\min})$ and \emph{not} on $D$, such that for every $D \ge A$, every $(x_0, t_0) \in N^3 \times [t_a, t_b]$, every $\tau_0 \in (0, \tau_\loc(D, r_0)]$ with $t_0 - \tau_0 \in [t_a, t_b]$, and every $\tau_{\min} \le \tau_1 < \tau_2 \le \frac{1}{2}\tau_0$,
  \begin{multline}\label{eq:thm55-2}
    \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t}
    \int_{((\cU \cap \cM_\reg) \setminus X^{t_0, \delta_*})_t \cap B_g(x_0, D\sqrt{t_0 - t})} \rloc^{-2}\, d\cH^2_g\, dt\\
    \le \big(C(A, D, \varepsilon) + 1\big)\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big).
  \end{multline}
  Crucially, $\delta(A, D, \varepsilon)$ and $C(A, D, \varepsilon)$ are completely independent of $[t_a, t_b]$, $\tau_{\min}$, and $\cA_0 = \sup_{t \in I} \cH^2_g(\cM_{\reg, t})$.
\end{enumerate}
\end{theorem}

The main input to Theorem~\ref{thm:integral-rloc} is the following curved contrapositive blow-up lemma, stated in unrescaled coordinates with $\delta_* = \delta^2$.

\begin{lemma}[Curved local $L^2$ deviation lemma]\label{lem:local-L2}
For every $10^4 \le A \le D < \infty$ and $\varepsilon \in (0, 1/4]$, there exists $\delta = \delta(A, D, \varepsilon; \{\widetilde{K}_k\}) \in (0, \min\{\frac{1}{4}, \varepsilon\})$ (with $\delta^{-1}$ nondecreasing in $D$, $\varepsilon^{-1}$, and $\{\widetilde{K}_k\}_{k \ge 0}$ at fixed $A$) such that the following holds.

Let $\cM \subset N^3 \times I$ be a bounded almost-regular mean curvature flow with $\Thhat(\cM) \le A$ and $\genus(\cM) \le A$. Let $(x_0, t_0) \in N^3 \times I$, let $\tau_0 \in (0, \tau_\loc(D, r_0)]$ with $t_0 - \tau_0 \in I$, and let $(x_*, t_*) \in \cM_\reg$ with $r_* := \rloc(x_*, t_*) > 0$. Suppose:
\begin{enumerate}[label=(\roman*)]
  \item $0 < t_0 - t_* \le \frac{1}{2}\tau_0$ and $r_* < \delta^2 \sqrt{t_0 - t_*}$ (note that this automatically implies $\delta^{-2} r_*^2 < \delta^2(t_0 - t_*) \le \frac{1}{2}\delta^2\tau_0 < r_0^2$ and $t - \delta^{-2} r_*^2 > t_0 - \tau_0 \in I$ for every $(x, t) \in P_g(x_*, t_*, \delta^{-1} r_*)$, so~\eqref{eq:L2-mon} is unconditionally well-defined);
  \item $d_g(x_*, x_0) \le D\sqrt{t_0 - t_*}$;
  \item there exists a subset $Z \subset \cM \cap P_g(x_*, t_*, \delta^{-1} r_*)$ such that:
  \begin{itemize}
    \item for every $(x, t) \in Z$,
    \begin{equation}\label{eq:L2-mon}
      \big|\Thhat_{(x, t)}(\delta^{-2} r_*^2) - \Thhat_{(x, t)}(\delta^2 r_*^2)\big| \le \delta;
    \end{equation}
    \item on the complement of $Z$,
    \begin{equation}\label{eq:L2-int}
      \int_{\max\{t_* - \delta^{-2} r_*^2,\; t_0 - \tau_0\}}^{\min\{t_* + \delta^{-2} r_*^2,\; t_0 - \frac{1}{2}(t_0 - t_*)\}}
      \int_{(\cM_\reg \setminus Z)_t \cap B_g(x_*, \delta^{-1} r_*)}
      \big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}\, d\cH^2_g\, dt
      \le \delta\,\frac{r_*^2}{t_0 - t_*}.
    \end{equation}
  \end{itemize}
\end{enumerate}
Then $(x_*, t_*) \in \cM_\reg^{(\varepsilon, A)}$.
\end{lemma}

\begin{proof}
We argue by contradiction. Fix $A, D, \varepsilon$ and $\{\widetilde{K}_k\}_{k \ge 0}$. By exact parabolic rescaling $(N_i^3, g_i, r_{0, i}) \mapsto (N_i^3, r_{0, i}^{-2} g_i, 1)$ (which preserves all dimensionless quantities in~\eqref{eq:L2-mon}--\eqref{eq:L2-int}, $\cM_\reg^{(\varepsilon, A)}$, and $\widetilde{K}_k = K_{k, i} r_{0, i}^{2+k}$ identically), we may normalize $r_{0, i} \equiv 1$ (so $K_{k, i} \le \widetilde{K}_k$ and $r_{\mathrm{inj}, i} \ge 4$ uniformly in $i$). Suppose there exist sequences of parameters $D_i \in [A, D]$ and $\varepsilon_i \in [\varepsilon, 1/4]$, such manifolds $(N_i^3, g_i)$ (with $r_0 = 1$), bounded almost-regular flows $\cM_i \subset N_i^3 \times I_i$ with $\Thhat(\cM_i) \le A$ and $\genus(\cM_i) \le A$, basepoints $(x_{0,i}, t_{0,i})$, scales $\tau_{0,i} \in (0, \tau_\loc(D_i, 1)]$, points $(x_{*,i}, t_{*,i}) \in \cM_{i,\reg}$ with $r_{*,i} := \rloc(x_{*,i}, t_{*,i})$, subsets $Z_i$, and $\delta_i \to 0^+$ satisfying~(i)--(iii) with $D_i$ in place of $D$---in particular
\begin{equation}\label{eq:L2-scale}
  r_{*,i} < \delta_i^2 \sqrt{t_{0,i} - t_{*,i}}
\end{equation}
---yet violating the conclusion with $\varepsilon_i$: $(x_{*,i}, t_{*,i}) \notin \cM_{i,\reg}^{(\varepsilon_i, A)}$, whence (since $\varepsilon_i \ge \varepsilon$ implies $\cM_{i,\reg}^{(\varepsilon, A)} \subset \cM_{i,\reg}^{(\varepsilon_i, A)}$)
\begin{equation}\label{eq:L2-contra}
  (x_{*,i}, t_{*,i}) \notin \cM_{i,\reg}^{(\varepsilon, A)}.
\end{equation}
(Allowing $D_i \in [A, D]$ and $\varepsilon_i \in [\varepsilon, 1/4]$ to vary simultaneously ensures that the resulting $\delta(A, D, \varepsilon; \{\widetilde{K}_k\})$ works for every $D' \in [A, D]$ and $\varepsilon' \in [\varepsilon, 1/4]$, making $\delta^{-1}$ nondecreasing in $D$ and $\varepsilon^{-1}$ at fixed $A$.)

\smallskip
\noindent\textbf{Step 1 (Scale collapse and pointed $C^\infty_\loc$ convergence to $\bR^3$).}
Set $\tilde{t}_{0,i} := r_{*,i}^{-2}(t_{0,i} - t_{*,i})$ and $\tilde{T}_i := r_{*,i}^{-2}(t_{*,i} - (t_{0,i} - \tau_{0,i}))$. By~\eqref{eq:L2-scale} and hypothesis~(i),
\[
  \tilde{T}_i \ge \tilde{t}_{0,i} > \delta_i^{-4} \longrightarrow \infty,
  \qquad r_{*,i} < \delta_i^2 \sqrt{\tfrac{1}{2}\tau_{0,i}} \le \delta_i^2 r_0 \longrightarrow 0.
\]
In particular, for all sufficiently large $i$, the scale cap~\eqref{eq:scale-cap} holds at $(x_{*,i}, t_{*,i})$ (namely $r_{*,i} \le \varepsilon^2 \min\{r_0, K_0^{-1/2}\}$), and $\delta_i^{-2} < \frac{1}{2}\tilde{t}_{0,i} \le \frac{1}{2}\tilde{T}_i$, so the time interval in~\eqref{eq:L2-int} is $[t_{*,i} - \delta_i^{-2} r_{*,i}^2,\, t_{*,i} + \delta_i^{-2} r_{*,i}^2]$.

Fix orthonormal frames $\iota_i : \bR^3 \xrightarrow{\sim} T_{x_{*,i}} N_i$ and pull back by $\Phi_i(y, \tilde{t}) := (\exp_{x_{*,i}}^{g_i}(r_{*,i}\iota_i(y)),\, t_{*,i} + r_{*,i}^2 \tilde{t})$ to obtain flows $\widehat{\cM}_i := \Phi_i^{-1}(\cM_i)$ on $B^{\bR^3}(\vec 0, r_{\mathrm{inj}}/r_{*,i}) \times [-\tilde{T}_i, \tilde{t}_{0,i})$ with rescaled ambient metrics $\widehat{g}_i := r_{*,i}^{-2}(\exp_{x_{*,i}}^{g_i} \circ r_{*,i}\iota_i)^* g_i$. Since $r_{*,i} \to 0$ and the geometry bounds are uniform, $r_{\mathrm{inj}}/r_{*,i} \to \infty$ and $\widehat{g}_i \to g_\Eucl$ in $C^\infty_\loc(\bR^3)$.

By~\eqref{eq:area-ratio} and $\Thhat(\cM_i) \le A$, the unit-regular Brakke flows $(\widehat{\mu}^i_{\tilde{t}})$ associated with $\widehat{\cM}_i$ enjoy uniform local area bounds on every compact subset of $\bR^3 \times \bR$. Passing to a subsequence via Lemma~\ref{lem:brakke-compact}(a), $(\widehat{\mu}^i_{\tilde{t}})$ converges weakly to a unit-regular Brakke flow $(\mu^\infty_{\tilde{t}})_{\tilde{t} \in \bR}$ in flat $(\bR^3, g_\Eucl)$ with support $\cM^\infty \subset \bR^3 \times \bR$. Since $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$, we have
\begin{equation}\label{eq:L2-origin}
  (\vec 0, 0) \in \cM^\infty_\reg, \qquad \rloc^{\cM^\infty}(\vec 0, 0) \ge 1,
\end{equation}
and the multiplicity of $(\mu^\infty_{\tilde{t}})$ on $\Int P(\vec 0, 0, 1)$ equals $1$.

Let $\widehat{Z}_i := \Phi_i^{-1}(Z_i)$, let $Z^\infty \subset \bR^3 \times \bR$ be the subsequential Kuratowski limit set of $\widehat{Z}_i$ (so $(y^*, \tilde{t}^*) \in Z^\infty$ iff after passing to a subsequence there exist $(y_i^*, \tilde{t}_i^*) \in \widehat{Z}_i$ converging to $(y^*, \tilde{t}^*)$), and set $I^* := \{\tilde{t}^* \in \bR : Z^\infty_{\tilde{t}^*} \neq \emptyset\}$.

\begin{claim}\label{clm:stat-min}
For any open interval $I' \subset \bR \setminus I^*$, the restriction $(\mu^\infty_{\tilde{t}})_{\tilde{t} \in I'}$ is the stationary flow of a smooth properly embedded minimal surface $\Sigma \subset \bR^3$ with locally constant multiplicity $k : \Sigma \to \bN$ (i.e., $d\mu^\infty_{\tilde{t}} = k\, d(\cH^2 \llcorner \Sigma)$ for all $\tilde{t} \in I'$) satisfying
\begin{equation}\label{eq:L2-Sigma-bounds}
  \Theta(\Sigma) \le A \qquad \text{and} \qquad \genus(\Sigma) \le A.
\end{equation}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:stat-min}]
Fix any compact $K \subset \bR^3$ and compact $[a, b] \subset I'$. By definition of $I^*$, for all sufficiently large $i$ we have $(K \times [a, b]) \cap \widehat{Z}_i = \emptyset$, $K \subset B_{\widehat{g}_i}(\vec 0, \delta_i^{-1})$, and $[a, b] \subset [-\delta_i^{-2}, \delta_i^{-2}]$. For $(y, \tilde{t}) \in K \times [a, b]$, write $(x, t) = \Phi_i(y, \tilde{t})$. By hypothesis~(ii) (with $D_i \in [A, D]$ and $\tau_{0,i} \le \tau_\loc(D_i, 1)$) and the triangle inequality,
\[
  d_{g_i}(x, x_{0,i}) \le r_{*,i}|y| + D_i\sqrt{t_{0,i} - t_{*,i}} = \big(D_i + o(1)\big)\sqrt{t_{0,i} - t_{*,i}} < \frac{r_0}{4}
\]
(and $d_{g_i}(x, x_{0,i}) \le (D + o(1))\sqrt{t_{0,i} - t_{*,i}}$),
and $t_{0,i} - t = r_{*,i}^2(\tilde{t}_{0,i} - \tilde{t}) = (1 + o(1))(t_{0,i} - t_{*,i})$ (as $\tilde{t} \in [a, b]$ is bounded and $\tilde{t}_{0,i} \to \infty$). Consequently, on $K \times [a, b]$:
\begin{itemize}
  \item the rescaled curved drift $\widehat{V}_i := r_{*,i} V_{(x_{0,i}, t_{0,i})} \circ \Phi_i$ vanishes uniformly: since $0 \le f'(r) \le 2r$,
  \[
    |\widehat{V}_i(y, \tilde{t})|_{\widehat{g}_i}
    \le r_{*,i}\,\frac{d_{g_i}(x, x_{0,i})}{2(t_{0,i} - t)}
    \le \frac{|y| + D\sqrt{\tilde{t}_{0,i}}}{2(1 + o(1))\tilde{t}_{0,i}} \longrightarrow 0;
  \]
  \item the scaled Gaussian kernel has a uniform positive lower bound: since $f(r) \le r^2$ and $16 K_0(t_{0,i} - t) \ge 0$,
  \begin{align*}
    (t_{0,i} - t_{*,i})\, w_{(x_{0,i}, t_{0,i})}(x, t)
    &= \frac{t_{0,i} - t_{*,i}}{4\pi(t_{0,i} - t)}\exp\!\left(-\frac{f(d_{g_i}(x, x_{0,i}))}{4(t_{0,i} - t)} + 16 K_0(t_{0,i} - t)\right)\\
    &\ge \frac{1}{8\pi} e^{-(D+1)^2/2} =: c(D) > 0.
  \end{align*}
\end{itemize}
Rewriting~\eqref{eq:L2-int} in the rescaled variables $(y, \tilde{t})$ (using $|H_{g_i} + V|_{g_i}^2 = r_{*,i}^{-2}|\widehat{H}_i + \widehat{V}_i|_{\widehat{g}_i}^2$ and $d\cH^2_{g_i}\, dt = r_{*,i}^4\, d\cH^2_{\widehat{g}_i}\, d\tilde{t}$, so the factor $r_{*,i}^2/(t_{0,i} - t_{*,i})$ cancels identically with the right-hand side of~\eqref{eq:L2-int}) gives
\[
  c(D)\int_a^b \int_{\widehat{\cM}_{i,\reg, \tilde{t}} \cap K} |\widehat{H}_i + \widehat{V}_i|_{\widehat{g}_i}^2\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} \le \delta_i \longrightarrow 0.
\]
Since $\widehat{V}_i \to 0$ uniformly on $K \times [a, b]$ and local area is uniformly bounded,
\[
  \int_a^b \int_{\widehat{\cM}_{i,\reg, \tilde{t}} \cap K} |\widehat{H}_i|_{\widehat{g}_i}^2\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} \longrightarrow 0.
\]
Combined with Lemma~\ref{lem:ilmanen-A2} and $\widehat{g}_i \to g_\Eucl$, Lemma~\ref{lem:curved-213}(a) yields Claim~\ref{clm:stat-min}. (The density bound $\Theta(\Sigma) \le A$ follows from passing $\Thhat(\cM_i) \le A$ to the limit via Proposition~\ref{prop:mono}(2).)
\end{proof}

\begin{claim}\label{clm:shrinker}
If $\tilde{t}^* \in I^*$, then there exist $(y^*, \tilde{t}^*) \in Z^\infty$ and a smooth properly embedded shrinker $\Sigma \subset \bR^3$ satisfying~\eqref{eq:L2-Sigma-bounds} with a locally constant multiplicity function $k : \Sigma \to \bN$ such that
\[
  d\mu^\infty_{\tilde{t}} = k_{\tilde{t}}\, d\Big(\cH^2 \llcorner \big(|\tilde{t}^* - \tilde{t}|^{1/2}(\Sigma - y^*) + y^*\big)\Big)
  \qquad \text{for all } \tilde{t} < \tilde{t}^*,
\]
where $k_{\tilde{t}}(y) := k(|\tilde{t}^* - \tilde{t}|^{-1/2}(y - y^*) + y^*)$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:shrinker}]
Pick $(x_i^*, t_i^*) \in Z_i$ whose rescaled coordinates $(y_i^*, \tilde{t}_i^*) = \Phi_i^{-1}(x_i^*, t_i^*)$ converge to $(y^*, \tilde{t}^*) \in Z^\infty$. First note the super-exponential decay of the additive monotonicity tail at scale $\tau_i := \delta_i^{-2} r_{*,i}^2$: by~\eqref{eq:L2-scale} and hypothesis~(i), $\tau_i < \delta_i^2(t_{0,i} - t_{*,i}) \le \frac{1}{2}\delta_i^2 \tau_{0,i}$, while $\Thhat_{(x_{0,i}, t_{0,i})}(\tau_{0,i}) \le A$ implies $C_\mon \cA_{0,i} r_0^{-2} e^{-r_0^2/(25\tau_{0,i})} \le A$ and $\tau_{0,i} \le r_0^2$ implies $r_0^2/(25\tau_{0,i}) \ge 1/25$. Hence
\begin{equation}\label{eq:tail-decay}
  0 \le C_\mon\,\cA_{0,i}\, r_0^{-2}\, e^{-r_0^2/(25\tau_i)}
  \le A\,\exp\!\left(-\frac{r_0^2}{25\tau_{0,i}}\Big(\frac{2}{\delta_i^2} - 1\Big)\right)
  \le A\,\exp\!\left(-\frac{2/\delta_i^2 - 1}{25}\right) \longrightarrow 0,
\end{equation}
completely independently of $\cA_{0,i}$. Applying curved monotonicity~\eqref{eq:theta-mon} together with~\eqref{eq:L2-mon} at $(x_i^*, t_i^*) \in Z_i$ yields
\begin{multline*}
  \frac{1}{2}\int_{t_i^* - \delta_i^{-2} r_{*,i}^2}^{t_i^* - \delta_i^2 r_{*,i}^2}
  \int_{\cM_{i,\reg, t}} \psi_{x_i^*}\big|H_{g_i} + V_{(x_i^*, t_i^*)}\big|_{g_i}^2\, w_{(x_i^*, t_i^*)}\, d\cH^2_{g_i}\, dt\\
  \le \Thhat_{(x_i^*, t_i^*)}(\delta_i^{-2} r_{*,i}^2) - \Thhat_{(x_i^*, t_i^*)}(\delta_i^2 r_{*,i}^2)
  \le \delta_i \longrightarrow 0.
\end{multline*}
For any fixed $R > 0$ and $0 < \eta < L < \infty$, when $i$ is large enough we have $B_{\widehat{g}_i}(y_i^*, \frac{r_0}{2 r_{*,i}}) \supset B(\vec 0, R)$ (so $\psi_{x_i^*} \equiv 1$ on $B(\vec 0, R)$), $[\tilde{t}_i^* - \delta_i^{-2}, \tilde{t}_i^* - \delta_i^2] \supset [\tilde{t}^* - L, \tilde{t}^* - \eta]$, $r_{*,i} V_{(x_i^*, t_i^*)} \circ \Phi_i \to \frac{(y - y^*)^\perp}{2(\tilde{t}^* - \tilde{t})}$ smoothly, and $r_{*,i}^2 w_{(x_i^*, t_i^*)} \circ \Phi_i \to \rho_{(y^*, \tilde{t}^*)}$ smoothly on $B(\vec 0, R) \times [\tilde{t}^* - L, \tilde{t}^* - \eta]$. Thus
\[
  \int_{\tilde{t}^* - L}^{\tilde{t}^* - \eta} \int_{\widehat{\cM}_{i,\reg, \tilde{t}} \cap B(\vec 0, R)}
  \left|\widehat{H}_i + \frac{(y - y^*)^\perp}{2(\tilde{t}^* - \tilde{t})}\right|^2 \rho_{(y^*, \tilde{t}^*)}\, d\cH^2_{\widehat{g}_i}\, d\tilde{t} \longrightarrow 0.
\]
Together with~\eqref{eq:tail-decay}, $\Thhat(\cM_i) \le A$, and Lemma~\ref{lem:ilmanen-A2}, Lemma~\ref{lem:curved-213}(b) yields Claim~\ref{clm:shrinker}.
\end{proof}

\begin{claim}\label{clm:no-nontriv-min}
The limit flow $(\mu^\infty_{\tilde{t}})_{\tilde{t} \in \bR}$ is not the stationary flow of a nontrivial, smooth, properly embedded, multiplicity-one minimal surface $\Sigma \subset \bR^3$ satisfying~\eqref{eq:L2-Sigma-bounds}.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:no-nontriv-min}]
Otherwise, by Lemma~\ref{lem:brakke-compact}(b) in smoothly converging metrics $\widehat{g}_i \to g_\Eucl$, $\widehat{\cM}_i \to \Sigma \times \bR$ smoothly with multiplicity one on compact subsets of $\bR^3 \times \bR$. Since $\Sigma$ is fixed, smooth, and properly embedded (hence two-sided with a smooth unit normal $\nu_\Sigma$), $\Sigma \cap \overline{B(\vec 0, 2\varepsilon^{-1})}$ admits a positive normal tubular radius $\rho_\Sigma > 0$. For all large $i$, each fixed-time slice $\widehat{\cM}_{i, \sigma} \cap B(\vec 0, 2\varepsilon^{-1})$ ($\sigma \in [-\varepsilon^{-2}, \varepsilon^{-2}]$) is the smooth normal graph $\{p + u_i(p, \sigma)\nu_\Sigma(p)\}$ over $\Sigma$ with $\|u_i\|_{C^{\lfloor \varepsilon^{-1}\rfloor}} \to 0$. Multiplying $u_i(\pi_\Sigma(y), \sigma)\nu_\Sigma(\pi_\Sigma(y))$ by a smooth spatial cutoff supported inside the $\rho_\Sigma/2$-tubular neighborhood of $\Sigma$ produces time-slice-preserving ambient diffeomorphisms $\psi_i(y, \sigma) = (\psi_{i, \mathrm{sp}}(y, \sigma), \sigma)$ on $\Omega := \Int P(\vec 0, 0, \varepsilon^{-1})$ with image in $B^{\bR^3}(\vec 0, 4\varepsilon^{-1}) \times (-\varepsilon^{-2}, \varepsilon^{-2})$, $\|\psi_i - \mathrm{id}\|_{C^{\lfloor \varepsilon^{-1}\rfloor}(\Omega)} < \varepsilon$, and $\widehat{\cM}_i \cap \psi_i(\Omega) = \psi_i((\Sigma \times \bR) \cap \Omega)$ for all large $i$. Since $r_{*,i} \le \varepsilon^2 \min\{r_0, K_0^{-1/2}\}$ and $[-\varepsilon^{-2}, \varepsilon^{-2}] \subset [-\tilde{T}_i, \tilde{t}_{0,i})$ for large $i$, Property~(1) of Definition~\ref{def:M-eps-A} holds at $(x_{*,i}, t_{*,i})$ for large $i$, contradicting~\eqref{eq:L2-contra}.
\end{proof}

\begin{claim}\label{clm:two-times}
If $\tilde{t}_1^*, \tilde{t}_2^* \in I^*$ with $\tilde{t}_1^* < \tilde{t}_2^*$, then $(\mu^\infty_{\tilde{t}})_{\tilde{t} < \tilde{t}_2^*}$ is a stationary affine plane of constant multiplicity.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:two-times}]
As in~\cite[Claim~5.18]{BK24}, by Claim~\ref{clm:shrinker}, $(\mu^\infty_{\tilde{t}})_{\tilde{t} < \tilde{t}_1^*}$ is simultaneously a shrinker centered at $(y_1^*, \tilde{t}_1^*)$ and at $(y_2^*, \tilde{t}_2^*)$ with $\tilde{t}_1^* < \tilde{t}_2^*$, hence is translation-invariant in time and therefore a stationary affine plane of constant multiplicity (cf.~\cite[\S 3.2]{CHN13}), which by Claim~\ref{clm:shrinker} persists on $(-\infty, \tilde{t}_2^*)$.
\end{proof}

\smallskip
\noindent\textbf{Step 2 (Case distinction finishing Lemma~\ref{lem:local-L2}).}

\emph{Case 1: $I^* = \emptyset$.} By Claim~\ref{clm:stat-min}, $(\mu^\infty_{\tilde{t}})_{\tilde{t} \in \bR}$ is a stationary minimal surface $\Sigma \subset \bR^3$ satisfying~\eqref{eq:L2-Sigma-bounds} with locally constant multiplicity. By~\eqref{eq:L2-origin}, the component $\Sigma' \subset \Sigma$ passing through $\vec 0$ has multiplicity $1$. If $\Sigma' = \Sigma$ and $\Sigma$ is nontrivial, this contradicts Claim~\ref{clm:no-nontriv-min}; if $\Sigma' = \Sigma$ is a single multiplicity-one plane, then smooth convergence implies $\rloc^{\widehat{\cM}_i}(\vec 0, 0) \to \infty$, contradicting $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$. Hence $\Sigma' \subsetneq \Sigma$, so by~\cite[Lemma~2.18(a)]{BK24}, $\Sigma$ is a finite union of parallel affine planes, with multiplicity $1$ on $\Sigma'$.

Let $d := \dist(\Sigma', \Sigma \setminus \Sigma') > 0$. Since $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$, for every admissible $r' \in (0, 1)$, $B_{\widehat{g}_i}(\vec 0, r') \cap \widehat{\cM}_{i, 0}$ is connected with $|A| \le 10^{-2}(r')^{-1}$, so $d \ge r'$ and letting $r' \uparrow 1$ gives $d \ge 1$; if $d > 1$, smooth convergence on $P(\vec 0, 0, \frac{1+d}{2})$ would give $\rloc^{\widehat{\cM}_i}(\vec 0, 0) \ge \frac{1+d}{2} > 1$ for large $i$, impossible. Thus $d = 1$. By the same argument at every $(y, \tilde{t}) \in \Sigma' \times \bR$, we have local uniform convergence $\rloc^{\widehat{\cM}_i} \to 1$ on $\Sigma' \times \bR$. Consequently, on a connected open neighborhood $U_i$ of $(x_{*,i}, t_{*,i})$ whose pullback $\Phi_i^{-1}(U_i)$ converges smoothly to $B_{\Sigma'}(\vec 0, \varepsilon^{-1}) \times (-1+\varepsilon, \varepsilon^{-1})$, the scale cap~\eqref{eq:scale-cap} and the first two bullets of Definition~\ref{def:M-eps-A}(2) hold for all large $i$. By~\eqref{eq:L2-contra}, the third bullet must fail for all large $i$: there exist $(y'_i, \tilde{t}'_i) \in \Phi_i^{-1}(U_i)$ with
\[
  s^{\widehat{\cM}_i}(y'_i, \tilde{t}'_i) \ge (1 + \varepsilon)\,\rloc^{\widehat{\cM}_i}(y'_i, \tilde{t}'_i).
\]
Since $\rloc^{\widehat{\cM}_i}(y'_i, \tilde{t}'_i) \to 1$, we have $s^{\widehat{\cM}_i}(y'_i, \tilde{t}'_i) \ge 1 + \frac{1}{2}\varepsilon$ for all large $i$. Passing to a subsequence with $(y'_i, \tilde{t}'_i) \to (y'_\infty, \tilde{t}'_\infty) \in \Sigma' \times \bR$, by the avoidance principle against shrinking spheres in the open separating slab $B(y'_\infty, 1 + \frac{1}{2}\varepsilon) \setminus \Sigma'$ (since $\widehat{\cM}_{i, \tilde{t}'_i} \cap B_{\widehat{g}_i}(y'_i, 1 + \frac{1}{2}\varepsilon)$ is connected and coincides with the sheet near $\Sigma'$), $\Sigma \setminus \Sigma'$ must be disjoint from $B(y'_\infty, 1 + \frac{1}{4}\varepsilon)$, contradicting $d = 1$.

\emph{Case 2: $I^* = \{\tilde{t}^*\}$ for a single $\tilde{t}^* \in \bR$.} By Claims~\ref{clm:stat-min} and~\ref{clm:shrinker}, $(\mu^\infty_{\tilde{t}})_{\tilde{t} < \tilde{t}^*}$ is both stationary and a shrinker centered at time $\tilde{t}^*$, hence a stationary affine plane $\Sigma$ of constant multiplicity $k^- \in \bN_0$. By the avoidance principle, $\cM^\infty_{\tilde{t}} \subset \Sigma$ for all $\tilde{t} \in \bR$, and by Claim~\ref{clm:stat-min}, $\mu^\infty_{\tilde{t}} = k^+(\cH^2 \llcorner \Sigma)$ for all $\tilde{t} > \tilde{t}^*$ with constant $k^+ \in \bN_0$. Monotonicity gives $k^+ \le k^-$; if $k^+ = k^-$, then $(\mu^\infty_{\tilde{t}})$ is a stationary plane of constant multiplicity $k^- = 1$ by~\eqref{eq:L2-origin}, contradicting $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$ as in Case~1. Thus $k^+ < k^-$. On $\Int P(\vec 0, 0, 1)$, $(\mu^\infty_{\tilde{t}})$ is smooth of multiplicity $1$ for all $\tilde{t} \in (-1, 1)$. If $\tilde{t}^* > -1$, then $k^- = 1$, forcing $k^+ = 0$, contradicting unit-regularity at $(\vec 0, \tilde{t}^*)$ (since $\Theta(\mu^\infty, (\vec 0, \tilde{t}^*)) = k^- = 1$ forces smoothness on a two-sided neighborhood of $\tilde{t}^*$). Hence $\tilde{t}^* \le -1$, which implies $k^- > k^+ = 1$.

Because $\tilde{t}^* \le -1$, we have $(-1 + \frac{1}{2}\varepsilon, 2\varepsilon^{-1}) \subset (\tilde{t}^*, \infty)$, and $\widehat{\cM}_i \to \Sigma \times (\tilde{t}^*, \infty)$ locally smoothly. By Lemma~\ref{lem:trloc}(e) (applied to $\widehat{\cM}_i$ with $\widehat{g}_i \to g_\Eucl$ and rescaled cap $r_0/r_{*,i} \to \infty$), locally uniformly on $\Sigma \times (\tilde{t}^*, \infty)$:
\[
  \rloc^{\widehat{\cM}_i}(y, \tilde{t}) \to \sqrt{\tilde{t} - \tilde{t}^*}, \qquad
  |\nabla_{\widehat{g}_i} \trloc^{\widehat{\cM}_i}| \to 0, \qquad
  |\nabla^2_{\widehat{g}_i} \trloc^{\widehat{\cM}_i}| \to 0, \qquad
  \partial_{\tilde{t}} \trloc^{\widehat{\cM}_i} \to \frac{c_{\psi_\sm}}{2\sqrt{\tilde{t} - \tilde{t}^*}} > 0.
\]
Therefore, on every time-slice $\tilde{t} \in (-1+\varepsilon, \varepsilon^{-1})$, $\rloc^{\widehat{\cM}_i}(\cdot, \tilde{t})$ converges uniformly on $B_\Sigma(\vec 0, \varepsilon^{-1})$ to the spatially constant value $\sqrt{\tilde{t} - \tilde{t}^*} > 0$, giving the slice-wise $(1 \pm \varepsilon)$ bound of Definition~\ref{def:M-eps-A}(2) for large $i$, and $\Box_{g_i} \log \trloc = r_{*,i}^{-2} \Box_{\widehat{g}_i} \log \trloc^{\widehat{\cM}_i} > 0$ everywhere on $U_i$ for large $i$, giving~\eqref{eq:box-trloc-pos}. Thus $(x_{*,i}, t_{*,i}) \in \cM_{i,\reg}^{(\varepsilon, A)}$ for large $i$, contradicting~\eqref{eq:L2-contra}.

\emph{Case 3: $\# I^* \ge 2$.} Set $\tilde{t}^* := \sup I^* \le \infty$. By Claim~\ref{clm:two-times}, $(\mu^\infty_{\tilde{t}})_{\tilde{t} < \tilde{t}^*}$ is a stationary affine plane $\Sigma$ of constant multiplicity $k^- \in \bN_0$, and (if $\tilde{t}^* < \infty$) by avoidance and Claim~\ref{clm:stat-min}, $(\mu^\infty_{\tilde{t}})_{\tilde{t} > \tilde{t}^*}$ is $\Sigma$ with constant multiplicity $k^+ \in \bN_0$. If $\tilde{t}^* = \infty$ then $k^- = 1$ by~\eqref{eq:L2-origin}, contradicting $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$; if $\tilde{t}^* < \infty$ we conclude identically to Case~2.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:integral-rloc}}\label{subsec:proof-thm55}

\begin{proof}[Proof of Theorem~\ref{thm:integral-rloc}]
Fix $10^4 \le A \le D < \infty$ and $\varepsilon \in (0, 1/4]$. Let $\delta := \delta(A, D, \varepsilon/2; \{\widetilde{K}_k\}) \in (0, \min\{\frac{1}{4}, \varepsilon/2\})$ be the constant from Lemma~\ref{lem:local-L2} applied with $\varepsilon/2$ in place of $\varepsilon$, and set $\delta_* := \delta^2$.

\smallskip
\noindent\textbf{Step 1 (Proof of Part~(1) on $\cU_\reg$).}
Set $\cU_\reg := \cM_\reg \setminus \cl_{\cM_\reg}(\cM_\reg^{(\varepsilon/2, A)})$. By Remark~\ref{rem:open-margin}~\eqref{eq:open-margin}, $\cU_\reg$ is open in $\cM_\reg$ and satisfies $\cM_\reg \setminus \cM_\reg^{(\varepsilon, A)} \subset \cU_\reg \subset \cM_\reg \setminus \cM_\reg^{(\varepsilon/2, A)}$. Fix $(x_0, t_0) \in N^3 \times I$, $\tau_0 \in (0, \tau_\loc(D, r_0)]$ with $t_0 - \tau_0 \in I$, and $0 < \tau_1 < \tau_2 \le \frac{1}{2}\tau_0$. Define
\[
  \cM' := \bigcup_{t \in [t_0 - \tau_2,\, t_0 - \tau_1]} \Big(\big(\cU_\reg \setminus X^{t_0, \delta_*}\big)_t \cap B_g\big(x_0, D\sqrt{t_0 - t}\big)\Big) \times \{t\}.
\]
For every $(x, t) \in \cM'$, we have $\rloc(x, t) < \delta^2\sqrt{t_0 - t} \le \delta^2 r_0$. Applying the Vitali covering lemma in the parabolic metric space $(N^3 \times I, d_P)$ (where $d_P((x, t), (x', t')) := \max\{d_g(x, x'), |t - t'|^{1/2}\}$) to $\{P_g(x, t, \frac{1}{100}\rloc(x, t))\}_{(x, t) \in \cM'}$ yields a countable subcollection $(x_j, t_j) \in \cM'$ with $r_j := \rloc(x_j, t_j) < \delta^2\sqrt{t_0 - t_j}$ such that the parabolic balls $P_g(x_j, t_j, \frac{1}{100} r_j)$ are pairwise disjoint and
\begin{equation}\label{eq:vitali-cov}
  \cM' \subset \bigcup_j P_g\big(x_j, t_j, \tfrac{1}{10} r_j\big).
\end{equation}

For every $j$ and every $(x, t) \in P_g(x_j, t_j, \delta^{-1} r_j)$, we have two immediate inclusions:
\begin{itemize}
  \item \emph{Spatial inclusion in $\{\psi_{x_0} \equiv 1\}$:} Since $r_j < \delta^2\sqrt{t_0 - t_j} \le \delta^2\sqrt{\tau_2}$,
  \[
    d_g(x, x_0) \le d_g(x_j, x_0) + \delta^{-1} r_j < (D + \delta)\sqrt{\tau_2} < (D + 2)\sqrt{2\tau_2} \le \frac{r_0}{4} < \frac{r_0}{2},
  \]
  so $\psi_{x_0}(x) = 1$ everywhere on $B_g(x_j, \delta^{-1} r_j)$.
  \item \emph{Time inclusion:} Since $\delta^{-2} r_j^2 < \delta^2(t_0 - t_j) \le \frac{1}{16}\tau_2$ and $t_j \in [t_0 - \tau_2, t_0 - \tau_1]$, we have $t \in [t_0 - \frac{17}{16}\tau_2,\, t_0 - \frac{15}{16}\tau_1] \subset [t_0 - 2\tau_2,\, t_0 - \frac{1}{2}\tau_1]$ and $t - \delta^{-2} r_j^2 \ge t_j - 2\delta^{-2} r_j^2 \ge t_0 - \frac{9}{8}\tau_2 > t_0 - \tau_0 \in I$.
\end{itemize}

\begin{claim}[Curved bounded overlap]\label{clm:overlap}
There exists $N = N(A, \delta) < \infty$ (depending only on $A, \delta$, and $C_B$) such that for every $(x, t) \in \cM_{[t_0 - 2\tau_2,\, t_0 - \frac{1}{2}\tau_1]}$, the number of indices $j$ satisfying both
\begin{equation}\label{eq:overlap-ball}
  (x, t) \in P_g(x_j, t_j, \delta^{-1} r_j)
\end{equation}
and
\begin{equation}\label{eq:overlap-mon}
  \big|\Thhat_{(x, t)}(\delta^{-2} r_j^2) - \Thhat_{(x, t)}(\delta^2 r_j^2)\big| > \delta
\end{equation}
is at most $N$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:overlap}]
Fix $(x, t) \in \cM_{[t_0 - 2\tau_2,\, t_0 - \frac{1}{2}\tau_1]}$. For every $j$ satisfying~\eqref{eq:overlap-ball}, $0 < \delta^2 r_j^2 < \delta^{-2} r_j^2 < \min\{t - (t_0 - \tau_0),\, r_0^2\}$, so $\Thhat_{(x, t)}$ is defined, nonnegative, nondecreasing, and bounded above by $A$ on $(0, \delta^{-2} r_j^2]$. For any integer $k \in \bZ$ containing at least one index $j$ with $r_j \in [2^{-k-1}, 2^{-k}]$ satisfying~\eqref{eq:overlap-mon}, monotonicity gives $\Thhat_{(x, t)}(\delta^{-2} 2^{-2k}) - \Thhat_{(x, t)}(\delta^2 2^{-2k-2}) > \delta$. Partitioning $\bZ$ into $M(\delta) := \lceil 2\log_2(2/\delta^2)\rceil$ congruence classes modulo $M(\delta)$, the intervals $[\delta^2 2^{-2k-2}, \delta^{-2} 2^{-2k}]$ within each class are pairwise disjoint, so at most $\lfloor A/\delta\rfloor$ scales $k$ per class can occur, giving at most $M(\delta)\lfloor A/\delta\rfloor$ admissible dyadic scales $k$.

For a fixed admissible scale $k$, every $j$ with $r_j \in [2^{-k-1}, 2^{-k}]$ satisfying~\eqref{eq:overlap-ball} satisfies
\[
  P_g\big(x_j, t_j, \tfrac{1}{100} 2^{-k-1}\big) \subset P_g\big(x_j, t_j, \tfrac{1}{100} r_j\big) \cap P_g\big(x, t, 2\delta^{-1} 2^{-k}\big),
\]
with $2\delta^{-1} 2^{-k} \le 4\delta^{-1} r_j < 4\delta\sqrt{\tau_2} < r_0/4$. Since the balls $P_g(x_j, t_j, \frac{1}{100} 2^{-k-1})$ are pairwise disjoint and Bishop--Gromov comparison on $B_g(x, r_0/4)$ controls the spacetime volume $\Vol_g(B_g(\cdot, \rho)) \cdot (2\rho^2)$ within a universal factor of $\frac{8\pi}{3}\rho^5$, at most $C(C_B)\,\delta^{-5}$ such indices $j$ occur for each $k$. Thus $N(A, \delta) := C(C_B)\,\delta^{-5} M(\delta)\lfloor A/\delta\rfloor$ suffices.
\end{proof}

For each index $j$, define
\[
  Z_j := \Big\{(x, t) \in \cM \cap P_g(x_j, t_j, \delta^{-1} r_j) : \big|\Thhat_{(x, t)}(\delta^{-2} r_j^2) - \Thhat_{(x, t)}(\delta^2 r_j^2)\big| \le \delta\Big\}.
\]
By Claim~\ref{clm:overlap}, every $(x, t) \in \cM_{[t_0 - 2\tau_2,\, t_0 - \frac{1}{2}\tau_1]}$ lies in at most $N$ of the sets $P_g(x_j, t_j, \delta^{-1} r_j) \setminus Z_j$. Since $\psi_{x_0} \equiv 1$ on every $B_g(x_j, \delta^{-1} r_j)$, summing over $j$ and invoking~\eqref{eq:theta-mon} gives
\begin{align}
  &\sum_j \int_{\max\{t_j - \delta^{-2} r_j^2,\; t_0 - \tau_0\}}^{\min\{t_j + \delta^{-2} r_j^2,\; t_0 - \frac{1}{2}(t_0 - t_j)\}}
  \int_{(\cM_\reg \setminus Z_j)_t \cap B_g(x_j, \delta^{-1} r_j)}
  \big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}\, d\cH^2_g\, dt \nonumber\\
  &\qquad \le N \int_{t_0 - 2\tau_2}^{t_0 - \frac{1}{2}\tau_1} \int_{\cM_{\reg, t}} \psi_{x_0}\big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}\, d\cH^2_g\, dt
  \le 2N\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big). \label{eq:thm55-sum-upper}
\end{align}
On the other hand, since $(x_j, t_j) \in \cU_\reg \setminus X^{t_0, \delta^2} \subset \cM_\reg \setminus \cM_\reg^{(\varepsilon/2, A)}$ and $r_j < \delta^2\sqrt{t_0 - t_j}$, the contrapositive of Lemma~\ref{lem:local-L2} (with $\varepsilon/2$ in place of $\varepsilon$) applied to $(x_j, t_j)$ gives
\begin{equation}\label{eq:thm55-sum-lower}
  \delta\,\frac{r_j^2}{t_0 - t_j}
  \le \int_{\max\{t_j - \delta^{-2} r_j^2,\; t_0 - \tau_0\}}^{\min\{t_j + \delta^{-2} r_j^2,\; t_0 - \frac{1}{2}(t_0 - t_j)\}}
  \int_{(\cM_\reg \setminus Z_j)_t \cap B_g(x_j, \delta^{-1} r_j)}
  \big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}\, d\cH^2_g\, dt.
\end{equation}
Combining~\eqref{eq:thm55-sum-upper} and~\eqref{eq:thm55-sum-lower} yields
\begin{equation}\label{eq:thm55-rj-sum}
  \sum_j \frac{r_j^2}{t_0 - t_j} \le \frac{2N}{\delta}\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big).
\end{equation}
On each ball $P_g(x_j, t_j, \frac{1}{10} r_j)$, Lemma~\ref{lem:rloc-lip} gives $\rloc \ge \frac{9}{10} r_j$, Definition~\ref{def:rloc}(3)--(4) gives $\cH^2_g(\cM_{\reg, t} \cap B_g(x_j, \frac{1}{10} r_j)) \le C_\univ r_j^2$ for all $t \in [t_j - \frac{1}{100} r_j^2, t_j + \frac{1}{100} r_j^2]$, and $t_0 - t \ge t_0 - t_j - \frac{1}{100} r_j^2 \ge \frac{1}{2}(t_0 - t_j)$. Hence
\[
  \int_{t_j - (\frac{1}{10} r_j)^2}^{t_j + (\frac{1}{10} r_j)^2} \frac{1}{t_0 - t}
  \int_{(\cM_\reg \cap P_g(x_j, t_j, \frac{1}{10} r_j))_t} \rloc^{-2}\, d\cH^2_g\, dt
  \le C'_\univ\,\frac{r_j^2}{t_0 - t_j}.
\]
Summing over $j$ and using~\eqref{eq:vitali-cov} and~\eqref{eq:thm55-rj-sum} proves~\eqref{eq:thm55-1} with $C(A, D, \varepsilon) := \frac{2 C'_\univ N}{\delta}$.

\smallskip
\noindent\textbf{Step 2 (Proof of Part~(2)---open neighborhood $\cU$ of $\cM \setminus \cM_\reg^{(\varepsilon, A)}$).}
If $\cA_0 = 0$ then $\cM = \emptyset$ and~\eqref{eq:thm55-2} is trivial. Assume $\cA_0 > 0$, and fix a compact subinterval $[t_a, t_b] \subset I$ and $\tau_{\min} > 0$. For every $D \ge A$, every $(x_0, t_0) \in N^3 \times [t_a, t_b]$, and every $\tau_{\min} \le \tau_1 < \tau_2 \le \frac{1}{2}\tau_0 \le \frac{1}{2} r_0^2$, set $x := \frac{r_0^2}{50\tau_1} \in (\frac{1}{25}, \frac{r_0^2}{50\tau_{\min}}]$ and apply the strict tail increment in Proposition~\ref{prop:mono}(1)~\eqref{eq:theta-mon} (using $\tau_2 > \tau_1$ and $1 - e^{-3/25} > \frac{1}{10}$):
\begin{align*}
  \Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)
  &\ge \frac{1}{200}\, C_\mon\,\cA_0\, r_0^{-2}\Big(e^{-r_0^2/(50\tau_2)} - e^{-r_0^2/(12.5\tau_1)}\Big)\\
  &\ge \frac{1}{200}\, C_\mon\,\cA_0\, r_0^{-2}\, e^{-x}(1 - e^{-3x})\\
  &\ge \frac{1}{2000}\, C_\mon\,\cA_0\, r_0^{-2}\, e^{-r_0^2/(50\tau_{\min})} =: c_0(\tau_{\min}) > 0.
\end{align*}
Because $\cM_{[t_a, t_b]}$ is compact and $\int_{t_a}^{t_b} \int_{\cM_{\reg, t}} \rloc^{-2}\, d\cH^2_g\, dt < \infty$ by Definition~\ref{def:almost-reg}(2), by dominated convergence we may choose an open neighborhood $\cU_\sing$ of $\cM_\sing \cap \cM_{[t_a, t_b]}$ in $\cM$---depending only on $(\cM, [t_a, t_b], \tau_{\min})$ and not on $D$---so small that
\[
  \int_{t_a}^{t_b} \int_{(\cU_\sing \cap \cM_\reg)_t} \rloc^{-2}\, d\cH^2_g\, dt \le \tau_{\min}\, c_0(\tau_{\min}).
\]
Define $\cU := \cU_\reg \cup \cU_\sing$. Then $\cU$ is open in $\cM$, depends only on $(\cM, \varepsilon, A, [t_a, t_b], \tau_{\min})$ (and not on $D$), contains $(\cM \setminus \cM_\reg^{(\varepsilon, A)}) \cap \cM_{[t_a, t_b]}$, and for every $D \ge A$, every $(x_0, t_0) \in N^3 \times [t_a, t_b]$, and every $\tau_{\min} \le \tau_1 < \tau_2 \le \frac{1}{2}\tau_0$,
\begin{align*}
  \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t} \int_{(\cU_\sing \cap \cM_\reg)_t} \rloc^{-2}\, d\cH^2_g\, dt
  &\le \frac{1}{\tau_{\min}} \int_{t_a}^{t_b} \int_{(\cU_\sing \cap \cM_\reg)_t} \rloc^{-2}\, d\cH^2_g\, dt\\
  &\le c_0(\tau_{\min})
  \le \Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big).
\end{align*}
Adding this to~\eqref{eq:thm55-1} yields~\eqref{eq:thm55-2}.
\end{proof}

\section{Proof of the Local-Scale Integral Lower Bound}\label{sec:main-arg}

\subsection{Global Cutoff Function \texorpdfstring{$\eta$}{eta} and Minimal-Surface Region \texorpdfstring{$Y$}{Y}}\label{subsec:cutoff-eta}

\begin{lemma}[Curved global cutoff $\eta$ and region $Y$]\label{lem:cutoff-eta}
There exists a universal constant $C_0 < \infty$ (in particular $C_0 = 2000$ suffices) such that the following holds. Let $A \ge 10^4$, $\alpha > 0$, let $\cM \subset N^3 \times I$ ($I$ open or $[a, b)$) be a bounded almost-regular mean curvature flow satisfying
\begin{equation}\label{eq:A-hyp}
  \Thhat(\cM) \le A, \qquad \genus(\cM) \le A,
\end{equation}
and fix any compact subinterval $[t_a, t_b] \subset I$ and any $\tau_{\min} > 0$. Then there exist a continuous function $\eta : \cM_{[t_a, t_b]} \to [0, 1]$ and a closed subset $Y \subset \cM_\reg \cap \cM_{[t_a, t_b]}$ with the following properties:
\begin{enumerate}[label=(\alph*)]
  \item $\supp(1 - \eta) \subset \cM_\reg$, $\eta|_{\cM_\reg}$ is locally Lipschitz, and almost everywhere on $\cM_\reg \cap \cM_{[t_a, t_b]}$,
  \[
    |\nabla^M \eta|_g \le C_0\,\rloc^{-1}, \qquad |\dt \eta| \le C_0\,\rloc^{-2}.
  \]
  \item For every $(x, t) \in \supp(1 - \eta)$:
  \begin{enumerate}[label=(b\arabic*)]
    \item[(b1)] if $\trloc(x, t) \ge \frac{1}{10} s(x, t)$, then $(x, t) \in \cM_\good$ and $s(x, t) < r_0$, so whenever $t > \inf I$ we have $\Boxg \log s \ge -2K_0$ in the viscosity sense on a backward neighborhood of $(x, t)$ in $\cM_\good$;
    \item if $\trloc(x, t) \le \frac{1}{2} s(x, t)$, then $(\Boxg \log \trloc)(x, t) > 0$;
    \item either $(x, t) \in \cM_\good$ (with $s(x, t) < r_0$), or there exists an open neighborhood $V \subset \cM_\reg$ of $(x, t)$ on which $\frac{1}{2} s > \trloc$ everywhere (so $s_{\loc, a} = \min\{\trloc, a\}$ identically on $V$).
  \end{enumerate}
  \item There exists an open subset $\Omega_{\mathrm{col}} \subset \cM_\good \cap \cM_{[t_a, t_b]}$ on which $s < r_0$ and $\trloc \ge 0.8\, s$ everywhere, such that $Y \cap \{\nabla^M \eta \neq 0\} \subset \Omega_{\mathrm{col}}$ up to a set of spacetime $\cH^2_g \otimes dt$-measure zero (in particular, $\trloc \ge 0.8\, s$ a.e.\ on $Y \cap \{\nabla^M \eta \neq 0\}$).
  \item There exists $\delta_Y = \delta_Y(\alpha, A; \{\widetilde{K}_k\}) > 0$ (independent of $[t_a, t_b]$ and $\tau_{\min}$) such that for every $(x_0, t_0) \in N^3 \times [t_a, t_b]$ and every $0 < \tau_1 < \tau_2$ with $\tau_2 \ge 2\tau_1$, $2\tau_2 \le \tau_\loc(A, r_0)$, and $t_0 - 2\tau_2 \in [t_a, t_b]$,
  \begin{multline}\label{eq:Y-bound}
    \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t}
    \int_{(Y \setminus X^{t_0, \delta_Y})_t \cap B_g(x_0, A\sqrt{t_0 - t})}
    \left(|\dt \eta| + \frac{|\dt \trloc|}{\trloc}\right.\\
    \left. + \frac{|\nabla^M \eta|_g\,|\nabla^M s|_g}{s} + \frac{1}{(t_0 - t)^{1/2}\trloc}\right) d\cH^2_g\, dt
    \le \alpha \log\frac{\tau_2}{\tau_1}.
  \end{multline}
  \item For every $D \in [A, \infty)$, there exist $\delta_*' = \delta_*'(\alpha, A, D; \{\widetilde{K}_k\}) > 0$ and $C' = C'(\alpha, A, D; \{\widetilde{K}_k\}) < \infty$ (independent of $[t_a, t_b]$ and $\tau_{\min}$) such that whenever $(x_0, t_0) \in N^3 \times [t_a, t_b]$ and $\tau_{\min} \le \tau_1 < \tau_2$ satisfy $\tau_2 \ge 2\tau_1$, $2\tau_2 \le \tau_\loc(D, r_0)$, and $t_0 - 2\tau_2 \in [t_a, t_b]$,
  \begin{multline}\label{eq:outside-Y-bound}
    \int_{t_0 - \tau_2}^{t_0 - \tau_1} \frac{1}{t_0 - t}
    \int_{(\supp\eta \setminus (X^{t_0, \delta_*'} \cup Y))_t \cap \cM_{\reg, t} \cap B_g(x_0, D\sqrt{t_0 - t})} \rloc^{-2}\, d\cH^2_g\, dt\\
    \le C'\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big).
  \end{multline}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $A, \alpha, [t_a, t_b], \tau_{\min}$. Parameters $\beta = \beta(A, \alpha) > 0$, $\delta_Y = \delta_Y(A, \alpha) > 0$, and $\varepsilon = \varepsilon(A, \alpha) \in (0, 1/40]$ will be chosen at the end of the proof (all independent of $D$, $[t_a, t_b]$, and $\tau_{\min}$). Let $\cU = \cU(\cM, \varepsilon, A, [t_a, t_b], \tau_{\min})$ be the open neighborhood of $(\cM \setminus \cM_\reg^{(\varepsilon, A)}) \cap \cM_{[t_a, t_b]}$ in $\cM$ constructed in Theorem~\ref{thm:integral-rloc}(2) (independent of $D$, so~\eqref{eq:thm55-2} holds on this same $\cU$ for every $D \ge A$). We construct $\eta := \max\{\eta', \eta''\}$ in two steps.

\begin{claim}[First cutoff $\eta'$ supported in $\cU$]\label{clm:eta-prime}
There exists a universal $\bar{\varepsilon} \in (0, 1/40]$ such that for any $\varepsilon \in (0, \bar{\varepsilon}]$, there is a continuous function $\eta' : \cM_{[t_a, t_b]} \to [0, 1]$ satisfying:
\begin{enumerate}[label=(\alph*)]
  \item $\eta'|_{\cM_\reg}$ is locally Lipschitz;
  \item $|\nabla^M \eta'|_g \le 2000\,\rloc^{-1}$ and $|\dt \eta'| \le 2000\,\rloc^{-2}$ a.e.\ on $\cM_\reg$;
  \item $\supp\eta' \subset \cU$;
  \item $\supp(1 - \eta') \subset \cM_\reg \cap \cM_{[t_a, t_b]}$, and every $(x, t) \in \supp(1 - \eta')$ satisfies either Assertion~(b) of Lemma~\ref{lem:cutoff-eta}, or else there exists a witness $(x^*, t^*) \in \cM_\reg^{(\varepsilon, A)} \cap \overline{P_g(x, t, \frac{1}{4}\rloc(x, t))}$ satisfying Property~(1) of Definition~\ref{def:M-eps-A} (in particular $\frac{3}{4}\rloc(x, t) \le \rloc(x^*, t^*) \le \frac{5}{4}\rloc(x, t)$ and $\rloc(x^*, t^*) \le \varepsilon^2\min\{r_0, K_0^{-1/2}\}$).
\end{enumerate}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:eta-prime}]
Fix a smooth cutoff $\varphi : \bR \to [0, 1]$ with $\varphi \equiv 1$ on $[-10^{-2}, 10^{-2}]$, $\supp\varphi \subset [-10^{-1}, 10^{-1}]$, and $|\varphi'| \le 20$ (possible since the transition width is $0.09 > 1/20$). For $(x, t) \in \cM_\reg \cap \cM_{[t_a, t_b]}$, define
\[
  \eta'_{(x, t)}(x', t') := \varphi\!\left(\frac{d_g(x, x')}{\rloc(x, t)}\right) \varphi\!\left(\frac{10(t' - t)}{\rloc(x, t)^2}\right).
\]
Since $\rloc(x, t) \le r_0$ and $\varphi \equiv 1$ near $0$, $\eta'_{(x, t)}$ is smooth everywhere on $N^3 \times \bR$, equals~$1$ on $P_g(x, t, 10^{-2}\rloc(x, t))$, and satisfies $d_g(x, x') \le \frac{1}{10}\rloc(x, t)$ and $|t' - t| \le 10^{-2}\rloc(x, t)^2 = (\frac{1}{10}\rloc(x, t))^2$ on $\supp \eta'_{(x, t)}$, so $\supp \eta'_{(x, t)} \subset P_g(x, t, \frac{1}{10}\rloc(x, t))$. On $P_g(x, t, \frac{1}{10}\rloc(x, t))$, Lemma~\ref{lem:rloc-lip} gives $\rloc(x', t') \le \rloc(x, t) + \frac{1}{10}\rloc(x, t) + \frac{1}{10}\rloc(x, t) = 1.2\,\rloc(x, t)$ and Definition~\ref{def:rloc}(3) gives $|H_g|_g \le \sqrt{2}|A_g|_g \le 2\cdot 10^{-2}\rloc(x, t)^{-1}$, hence
\begin{gather*}
  |\nabla^M \eta'_{(x, t)}|_g \le 20\,\rloc(x, t)^{-1} \le 24\,\rloc^{-1}, \\
  |\dt \eta'_{(x, t)}| \le |\dtamb \eta'_{(x, t)}| + |H_g|_g\,|\nabla^g \eta'_{(x, t)}|_g \le (200 + 0.4)\,\rloc(x, t)^{-2} \le 300\,\rloc^{-2},
\end{gather*}
both strictly below $2000$.
Set $\eta'(x', t') := 1$ on $\cM_\sing \cap \cM_{[t_a, t_b]}$, and on $\cM_\reg \cap \cM_{[t_a, t_b]}$ define $\eta'(x', t') := \sup \eta'_{(x, t)}(x', t')$, where the supremum runs over all $(x, t) \in \cM_\reg \cap \cM_{[t_a, t_b]}$ such that $\cM_{[t_a, t_b]} \cap P_g(x, t, \frac{1}{4}\rloc(x, t)) \subset \cU$ (taking $\eta' \equiv 0$ if no such $(x, t)$ exists). Since $\cM_\sing \cap \cM_{[t_a, t_b]} \subset \cU$ and $\rloc \to 0$ near $\cM_\sing$, we have $\eta' \equiv 1$ on a neighborhood of $\cM_\sing \cap \cM_{[t_a, t_b]}$ in $\cM_{[t_a, t_b]}$ (giving $\supp(1 - \eta') \subset \cM_\reg \cap \cM_{[t_a, t_b]}$); since $\frac{1}{10} < \frac{1}{4}$ and $\rloc$ is continuous on $\cM_\reg$, every limit point $(x'_\infty, t'_\infty) \in \cM_{[t_a, t_b]}$ of $\{\eta' > 0\}$ either lies in $\cM_\sing \cap \cM_{[t_a, t_b]} \subset \cU$ or belongs to $\cM_{[t_a, t_b]} \cap P_g(x_k, t_k, \frac{1}{4}\rloc(x_k, t_k)) \subset \cU$ for a large-$k$ supporting center $(x_k, t_k)$. Thus Assertions~(a)--(c) hold.

For Assertion~(d), let $(x, t) \in \supp(1 - \eta') \subset \cM_\reg \cap \cM_{[t_a, t_b]}$, and choose $(x_k, t_k) \in \cM_\reg \cap \cM_{[t_a, t_b]}$ converging to $(x, t)$ with $\eta'(x_k, t_k) < 1$. For each $k$, $\cM_{[t_a, t_b]} \cap P_g(x_k, t_k, \frac{1}{4}\rloc(x_k, t_k)) \not\subset \cU$, giving $(x_k^*, t_k^*) \in (\cM_{[t_a, t_b]} \setminus \cU) \cap P_g(x_k, t_k, \frac{1}{4}\rloc(x_k, t_k))$. Since $\cM_{[t_a, t_b]} \setminus \cU$ is compact and $\rloc$ is continuous at $(x, t) \in \cM_\reg$, passing to a subsequence yields a witness
\[
  (x^*, t^*) \in (\cM_{[t_a, t_b]} \setminus \cU) \cap \overline{P_g\big(x, t, \tfrac{1}{4}\rloc(x, t)\big)} \subset \cM_\reg^{(\varepsilon, A)}.
\]
Writing $r := \rloc(x, t)$ and $r^* := \rloc(x^*, t^*)$, Lemma~\ref{lem:rloc-lip} gives $P_g(x^*, t^*, \frac{3}{4} r) \subset P_g(x, t, r)$ and conversely $P_g(x, t, r^* - \frac{1}{4} r) \subset P_g(x^*, t^*, r^*)$ whenever $r^* > \frac{1}{4} r$, so $\frac{3}{4} r \le r^* \le \frac{5}{4} r$ (equivalently $\frac{4}{5} \le r/r^* \le \frac{4}{3}$), and in the rescaled chart $\Phi_{(x^*, t^*), \iota_{x^*}}$ the point $(x, t)$ lies in $\overline{B^{\bR^3}(\vec 0, \frac{1}{3})} \times [-\frac{1}{9}, \frac{1}{9}] \subset \overline{P(\vec 0, 0, \frac{1}{3})}$.
\begin{itemize}
  \item If $(x^*, t^*)$ satisfies Definition~\ref{def:M-eps-A}(1), this directly gives the second alternative of Claim~\ref{clm:eta-prime}(d) without any basepoint shift.
  \item If $(x^*, t^*)$ satisfies Definition~\ref{def:M-eps-A}(2) with connected open neighborhood $U \subset \cM_\reg$, then $\cM \cap \Int P_g(x, t, \frac{1}{2}\rloc(x, t))$ is a smooth connected graphical sheet containing both $(x, t)$ and $(x^*, t^*)$ whose pullback under $\Phi_{(x^*, t^*), \iota_{x^*}}$ lies in $B^{\bR^3}(\vec 0, 1) \times (-\frac{5}{9}, \frac{5}{9}) \Subset B^{\bR^3}(\vec 0, \varepsilon^{-1}) \times (-1+\varepsilon, \varepsilon^{-1})$, hence cannot meet $\partial U$, so $(x, t) \in U$.
  \begin{itemize}
    \item For~(b1): if $\trloc(x, t) \ge \frac{1}{10} s(x, t)$, then $s(x, t) \le 10\trloc(x, t) \le 11\rloc(x, t) \le 15\rloc(x^*, t^*) \le 15\varepsilon^2 r_0 < r_0$. Because $\partial U_t$ lies outside $B_g(x, 20\rloc(x^*, t^*))$ (for $\varepsilon \le \bar{\varepsilon} \le 1/40$) and $\cM_t \cap B_g(x, s(x, t))$ is connected, we have $\overline{\cM_t \cap B_g(x, s(x, t))} \subset U_t \subset \cM_{\reg, t}$. Moreover, $U_t \cap B_g(x, 20\rloc(x^*, t^*))$ is a single smooth $\varepsilon$-nearly flat disk meeting every geodesic sphere $S_g(x, r')$ ($0 < r' \le 20\rloc(x^*, t^*)$) transversely, so $(x, t) \in \cM_\good$ and $s(x, t) < r_0$, whence Theorem~\ref{thm:sep-evol} gives $\Boxg \log s \ge -2K_0$ on a backward neighborhood of $(x, t)$ in $\cM_\good$ whenever $t > \inf I$.
    \item For~(b2): if $\trloc(x, t) \le \frac{1}{2} s(x, t)$, then $s(x, t) \ge 2\trloc(x, t) \ge 1.8\,\rloc(x, t) \ge (1 + \varepsilon)\rloc(x, t)$, so~\eqref{eq:box-trloc-pos} gives $(\Boxg \log \trloc)(x, t) > 0$.
    \item For~(b3): if $s(x, t) \le 15\rloc(x^*, t^*)$, then as in~(b1) above we have $(x, t) \in \cM_\good$ with $s(x, t) < r_0$. If instead $s(x, t) > 15\rloc(x^*, t^*)$, then $\cM_t \cap \overline{B_g(x, 14\rloc(x^*, t^*))} \subset U_t$ is disjoint from the closed set $\cM \setminus U$, so there exists an open neighborhood $V \subset U$ of $(x, t)$ on which $\rloc \le 2\rloc(x^*, t^*)$ and $(\cM \setminus U)_{t'} \cap \overline{B_g(x', 12\rloc(x^*, t^*))} = \emptyset$ for all $(x', t') \in V$; hence $\cM_{t'} \cap B_g(x', 12\rloc(x^*, t^*)) = U_{t'} \cap B_g(x', 12\rloc(x^*, t^*))$ is connected, giving $\frac{1}{2} s(x', t') \ge 6\rloc(x^*, t^*) > 2.2\rloc(x^*, t^*) \ge \trloc(x', t')$ everywhere on $V$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

Now let $Y' \subset \supp(1 - \eta')$ be the set of points $(x, t) \in \supp(1 - \eta')$ that do not satisfy Lemma~\ref{lem:cutoff-eta}(b). By Claim~\ref{clm:eta-prime}(d), every $(x, t) \in Y'$ is regular and admits a witness $(x^*, t^*) \in \cM_\reg^{(\varepsilon, A)} \cap \overline{P_g(x, t, \frac{1}{4}\rloc(x, t))}$ satisfying Definition~\ref{def:M-eps-A}(1) with $\varepsilon$. For $\beta \in (0, 1]$, denote
\begin{align*}
  P_{g,\beta}(x, t, r) &:= B_g(x, r) \times \big[t - \beta^{-1} r^2,\, t + \beta^{-1} r^2\big],\\
  A_{g,\beta}(x, t, r) &:= A_g(x, 10^{-3} r, r) \times \big[t - \beta^{-1} r^2,\, t + \beta^{-1} r^2\big].
\end{align*}

\begin{claim}[Minimal-surface collar structure around $Y'$]\label{clm:collar}
For any $A \ge 10^4$ and $\beta \in (0, 1]$, there exist dimensionless constants $B = B(A, \beta; \{\widetilde{K}_k\}) < \infty$ and $\varepsilon = \varepsilon(A, \beta; \{\widetilde{K}_k\}) \in (0, \bar{\varepsilon}]$ such that for every $(x, t) \in Y'$ with $r := \rloc(x, t)$, there exists $b \in [10^5, B]$ satisfying $10 br < r_0$ and:
\begin{enumerate}[label=(\alph*)]
  \item $\cM \cap P_{g,\beta}(x, t, br) \subset \cM_\reg$ and $\cM \cap A_{g,\beta}(x, t, br) \subset \cM_\good \setminus Y'$ with $s < r_0$ everywhere on $\cM \cap A_{g,\beta}(x, t, br)$;
  \item on $\cM \cap P_{g,\beta}(x, t, br)$,
  \[
    \frac{|\dt \trloc|}{\trloc} \le \frac{\beta}{(br)^2}, \qquad |H_g|_g \le \frac{\beta}{br}, \qquad \frac{r}{b} \le \trloc, \qquad \rloc \le 2 br,
  \]
  and on $\cM \cap A_{g,\beta}(x, t, br)$,
  \[
    \frac{|\nabla^M s|_g}{s} \le \frac{\beta}{br} \quad \text{a.e.}, \qquad \trloc \ge 0.8\, s;
  \]
  \item $\displaystyle\int_{t - 10^{-6}\beta^{-1}(br)^2}^{t + 10^{-6}\beta^{-1}(br)^2} \int_{\cM_{t'} \cap B_g(x, 10^{-3} br)} |A_g|_g^2\, d\cH^2_g\, dt' \ge 10^{-6}\pi\beta^{-1}(br)^2$.
\end{enumerate}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:collar}]
Argue by contradiction with $B_i \to \infty$, $\varepsilon_i \to 0$, and $(x_i, t_i) \in Y'_i$ having witnesses $(x_i^*, t_i^*) \in \cM_{i,\reg}^{(\varepsilon_i, A)} \cap \overline{P_{g_i}(x_i, t_i, \frac{1}{4} r_i)}$ satisfying Definition~\ref{def:M-eps-A}(1) with $\varepsilon_i$, where $r_i := \rloc(x_i, t_i)$ and $r_i^* := \rloc(x_i^*, t_i^*) \in [\frac{3}{4} r_i, \frac{5}{4} r_i]$. By exact parabolic rescaling $(g_i, r_{0, i}) \mapsto (r_{0, i}^{-2} g_i, 1)$ (preserving $\{\widetilde{K}_k\}$ and all scale-invariant conclusions of Claim~\ref{clm:collar} identically), we normalize $r_0 = 1$ (so $K_{k, i} \le \widetilde{K}_k$ uniformly). By the scale cap~\eqref{eq:scale-cap},
\[
  r_i^* \le \varepsilon_i^2 \min\{1, K_{0, i}^{-1/2}\} \le \varepsilon_i^2 \longrightarrow 0
  \qquad \text{(and hence } r_i \le \tfrac{4}{3} r_i^* \longrightarrow 0\text{)}.
\]
Blow up at the witness $(x_i^*, t_i^*)$ by $(r_i^*)^{-1}$ using the chart $\Phi_{(x_i^*, t_i^*), \iota_i^*}$ from Definition~\ref{def:M-eps-A}(1) (with no basepoint shift). Then the rescaled normal-coordinate metrics $\widehat{g}_i = (r_i^*)^{-2}(\exp_{x_i^*}^{g_i} \circ r_i^*\iota_i^*)^* g_i$ converge in $C^\infty_\loc(\bR^3)$ to $g_\Eucl$, the pulled-back flows $\widehat{\cM}_i := \Phi_{(x_i^*, t_i^*), \iota_i^*}^{-1}(\cM_i)$ are time-slice-preservingly ambiently $\varepsilon_i$-close on $\Omega_i := \Int P(\vec 0, 0, \varepsilon_i^{-1})$ via smooth time-slice-preserving ambient diffeomorphisms $\psi_i(y, \sigma) = (\psi_{i, \mathrm{sp}}(y, \sigma), \sigma)$ ($\|\psi_i - \mathrm{id}\|_{C^{\lfloor \varepsilon_i^{-1}\rfloor}(\Omega_i)} < \varepsilon_i$, $\widehat{\cM}_i \cap \psi_i(\Omega_i) = \psi_i((\Sigma_i \times \bR) \cap \Omega_i)$) to stationary minimal surfaces $\Sigma_i \times \bR$ with $\Theta(\Sigma_i), \genus(\Sigma_i) \le A$, and the rescaled points $(\hat{x}_i, \hat{t}_i) := \Phi_{(x_i^*, t_i^*), \iota_i^*}^{-1}(x_i, t_i) \in \overline{P(\vec 0, 0, \frac{1}{3})}$ satisfy $\lambda_i := \rloc^{\widehat{\cM}_i}(\hat{x}_i, \hat{t}_i) = r_i / r_i^* \in [\frac{4}{5}, \frac{4}{3}]$. Passing to a subsequence, $(\hat{x}_i, \hat{t}_i) \to (\hat{x}_\infty, \hat{t}_\infty) \in \overline{P(\vec 0, 0, \frac{1}{3})}$ and $\lambda_i \to \lambda_\infty \in [\frac{4}{5}, \frac{4}{3}]$. Set $p_i := \psi_{i, \mathrm{sp}}(\cdot, \hat{t}_i)^{-1}(\hat{x}_i) \in \Sigma_i \cap B(\vec 0, \varepsilon_i^{-1})$ (so $|p_i - \hat{x}_i| < \varepsilon_i \to 0$ and $p_i \to \hat{x}_\infty$). Because $\rloc^{\widehat{\cM}_i}(\hat{x}_i, \hat{t}_i) = \lambda_i \ge \frac{4}{5}$, the fixed-time slice $\widehat{\cM}_{i, \hat{t}_i} \cap B_{\widehat{g}_i}(\hat{x}_i, \frac{4}{5})$ is connected with $|A_{\widehat{\cM}_i}|_{\widehat{g}_i} \le 0.0125$; because $\psi_i$ preserves the time-slice $\sigma = \hat{t}_i$ verbatim, pulling back by the spatial diffeomorphism $\psi_{i, \mathrm{sp}}(\cdot, \hat{t}_i)^{-1}$ (which captures every sheet of $\Sigma_i$ in $B(\vec 0, \varepsilon_i^{-1})$ and obeys $\|\psi_{i, \mathrm{sp}}(\cdot, \hat{t}_i)^{-1} - \mathrm{id}\|_{C^4} = O(\varepsilon_i) \to 0$) ensures that for all large $i$, $\Sigma_i \cap B(p_i, \frac{1}{2})$ is connected with $|A_{\Sigma_i}| \le 0.02$ everywhere and normal injectivity radius $\ge \frac{1}{5}$ at every point of $\Sigma_i \cap B(p_i, \frac{1}{4})$. Translating $\Sigma_i$ by $-p_i$ to place the basepoint at $\vec 0$, all hypotheses of~\cite[Lemma~2.25]{BK24} are discharged for the shifted minimal surfaces $\Sigma_i - p_i$:
\begin{itemize}
  \item If a subsequence of the intrinsic exponential maps at $\vec 0$ of the connected component of $\Sigma_i - p_i$ through $\vec 0$ converges smoothly on compact sets to the exponential map of an affine plane $P_0$ through $\vec 0$ (the first alternative of~\cite[Lemma~2.25]{BK24}), then restoring the original coordinates via $p_i \to \hat{x}_\infty$ yields the affine plane $P := P_0 + \hat{x}_\infty$ through $\hat{x}_\infty$, and the distinguished connected sheet of $\widehat{\cM}_i$ through $(\hat{x}_i, \hat{t}_i)$ converges smoothly on compact sets to $P \times \bR$ (with $|A| \to 0$ on that sheet over $P_{\widehat{g}_i}(\hat{x}_i, \hat{t}_i, 2)$). Consequently, for all large $i$, the curvature bound $|A| \le 10^{-2} r^{-1}$ along the distinguished sheet cannot limit $\rloc^{\widehat{\cM}_i}(\hat{x}_i, \hat{t}_i) = \lambda_i \le \frac{4}{3}$: any obstruction to admissibility of the radius $1.05\lambda_i$ (whether failing connectedness in Definition~\ref{def:rloc}(4) or introducing curvature on another component) must come from a distinct nearby sheet of $\widehat{\cM}_{i, t'_i}$ entering $B_{\widehat{g}_i}(\hat{x}_i, 1.05\lambda_i)$ at some $t'_i \in [\hat{t}_i - (1.05\lambda_i)^2, \hat{t}_i + (1.05\lambda_i)^2]$; pulling back and pushing forward via the time-slice-preserving diffeomorphisms $\psi_{i, \mathrm{sp}}(\cdot, t'_i)^{-1}$ and $\psi_{i, \mathrm{sp}}(\cdot, \hat{t}_i)$ against the stationary flow $\Sigma_i \times \bR$ transports that second sheet to the central slice $\hat{t}_i$ inside $B_{\widehat{g}_i}(\hat{x}_i, 1.1\lambda_i)$ (as in~\cite[pp.~37--38]{BK24}), giving $s^{\widehat{\cM}_i}(\hat{x}_i, \hat{t}_i) \le 1.1\,\lambda_i$ for large $i$. Moreover, because the distinguished sheet through $(\hat{x}_i, \hat{t}_i)$ converges smoothly to the flat plane $P$, every geodesic sphere around $\hat{x}_i$ of radius $\le s^{\widehat{\cM}_i}(\hat{x}_i, \hat{t}_i)$ intersects that sheet transversely, placing $(\hat{x}_i, \hat{t}_i) \in \widehat{\cM}_{i, \good}$. Hence $s(x_i, t_i) \le 1.1\, r_i < r_0$, $\trloc(x_i, t_i) \ge 0.9\, r_i > 0.8\, s(x_i, t_i) > \frac{1}{2} s(x_i, t_i)$, and $(x_i, t_i) \in \cM_{i,\good}$, verifying Lemma~\ref{lem:cutoff-eta}(b) at $(x_i, t_i)$ and contradicting $(x_i, t_i) \in Y'_i$.
  \item Otherwise,~\cite[Lemma~2.25]{BK24} yields smooth convergence $\Sigma_i - p_i \to \Sigma_{\infty, 0} \subset \bR^3$ through $\vec 0$, and shifting back via $p_i \to \hat{x}_\infty$ yields smooth convergence $\Sigma_i \to \Sigma_\infty := \Sigma_{\infty, 0} + \hat{x}_\infty \subset \bR^3$, a nontrivial connected properly embedded minimal surface through $\hat{x}_\infty$ of finite total curvature satisfying~\eqref{eq:min-bounds}. By~\cite[Lemmas~2.18 and~3.12]{BK24} centered at $\hat{x}_\infty$, there exists $b \ge 10^5$ such that:
  \begin{itemize}
    \item $\trloc^{\Sigma_\infty} \ge 20/b$ on $\Sigma_\infty \cap B(\hat{x}_\infty, 10\lambda_\infty b)$, giving $\trloc^{\widehat{\cM}_i} \ge 10/b > \lambda_i/b$ (hence $\trloc \ge r_i/b$) on $P_{g_i, \beta}(x_i, t_i, b r_i)$;
    \item $|\nabla s|/s \le \beta/(20b)$ and $\trloc^{\Sigma_\infty} \ge 0.85\, s^{\Sigma_\infty}$ on $\Sigma_\infty \cap A(\hat{x}_\infty, \frac{1}{2}\cdot 10^{-3}\lambda_\infty b, 2\lambda_\infty b) \subset \Sigma_{\infty,\good}$ (where, as in~\cite[Lemma~3.12]{BK24}, smooth convergence controls the gradients of the two adjacent sheet-distance functions $s^\pm$ individually before taking $s = \min\{s^+, s^-\}$ via Stampacchia's theorem);
    \item $\int_{\Sigma_\infty \cap B(\hat{x}_\infty, \frac{1}{2}\cdot 10^{-3}\lambda_\infty b)} |A_{\Sigma_\infty}|^2\, d\cH^2 \ge \pi$.
  \end{itemize}
  We also obtain the $\beta$-independent and $A$-independent upper bound $\rloc \le 2 br$ on $\cM_i \cap P_{g_i,\beta}(x_i, t_i, b r_i)$ directly by smooth convergence: since $\Sigma_\infty$ is nontrivial (non-planar), pick a fixed point $z_\infty \in \Sigma_\infty$ with $|A_{\Sigma_\infty}(z_\infty)| > 0$, and enlarge $b \ge 10^5$ if necessary so that $z_\infty \in B(\hat{x}_\infty, \frac{1}{2}\cdot 10^{-3}\lambda_\infty b)$ and $|A_{\Sigma_\infty}(z_\infty)| > 10(\lambda_\infty b)^{-1}$. By smooth convergence $\widehat{\cM}_i \to \Sigma_\infty \times \bR$ on the compact spacetime cylinder $\overline{B(\hat{x}_\infty, 2\lambda_\infty b)} \times [\hat{t}_\infty - 2\beta^{-1}(\lambda_\infty b)^2,\, \hat{t}_\infty + 2\beta^{-1}(\lambda_\infty b)^2]$, for all sufficiently large $i$ and every time-slice $t' \in [t_i - \beta^{-1}(b r_i)^2,\, t_i + \beta^{-1}(b r_i)^2]$, there exists $y \in \cM_{i, t'} \cap B_{g_i}(x_i, 10^{-3} b r_i)$ with $|A_{g_i}(y, t')|_{g_i} \ge \frac{1}{2}(r_i^*)^{-1}|A_{\Sigma_\infty}(z_\infty)| > 4(b r_i)^{-1} > 10^{-2}(10^{-1} b r_i)^{-1}$, whence $\rloc(y, t') < 10^{-1} b r_i$; spatial $1$-Lipschitzness of $\rloc(\cdot, t')$ (Lemma~\ref{lem:rloc-lip}) immediately gives $\rloc(x', t') \le 10^{-1} b r_i + (1 + 10^{-3}) b r_i < 2 b r_i$ for all $x' \in B_{g_i}(x_i, b r_i)$.

  Since $10 b r_i \to 0 < r_0$, $b \le B_i$ for large $i$, integrating $\int_{\Sigma_\infty \cap B(\hat{x}_\infty, \frac{1}{2}\cdot 10^{-3}\lambda_\infty b)} |A_{\Sigma_\infty}|^2\, d\cH^2 \ge \pi$ over the rescaled time interval of length $2\cdot 10^{-6}\beta^{-1}(\lambda_\infty b)^2$ gives $\ge 2\cdot 10^{-6}\pi\beta^{-1}(\lambda_\infty b)^2$ (a factor-of-$2$ margin above the rescaled target $10^{-6}\pi\beta^{-1}(\lambda_i b)^2 = (r_i^*)^{-2}\cdot 10^{-6}\pi\beta^{-1}(b r_i)^2$ that explicitly absorbs the $O(\varepsilon_i)$ metric distortion and $\lambda_i \to \lambda_\infty$ error for large $i$; unrescaling time by $(r_i^*)^2$ while $|A|^2\, d\cH^2$ is scale-invariant yields Assertion~(c)), and Lemma~\ref{lem:trloc}(d) gives $\partial_{\tilde{t}} \trloc^{\widehat{\cM}_i} \to 0$ on compact sets, Assertions~(a)--(c) all hold for large $i$ (on $A_{g_i,\beta}(x_i, t_i, b r_i)$ we have $s \le 2 b r_i < r_0$, $\cM_i \cap A_{g_i,\beta} \subset \cM_{i,\good}$, and $\trloc \ge 0.8\, s > \frac{1}{2} s$, so Lemma~\ref{lem:cutoff-eta}(b) holds there and $A_{g_i,\beta} \cap Y'_i = \emptyset$), a contradiction. \qedhere
\end{itemize}
\end{proof}

\smallskip
\noindent\textbf{Construction of $\eta''$, $\eta$, and $Y$.}
Fix a smooth cutoff $\psi : \bR \to [0, 1]$ with $\psi \equiv 1$ on $[-10^{-1}, 10^{-1}]$, $\supp\psi \subset (-1, 1)$, and $|\psi'| \le 10^2$. For $(x, t) \in Y'$ and $b \in [10^5, B]$ from Claim~\ref{clm:collar}, define
\[
  \eta''_{(x, t), b}(x', t') := \psi\!\left(\frac{d_g(x, x')}{b\,\rloc(x, t)}\right) \psi\!\left(\frac{t' - t}{\beta^{-1}(b\,\rloc(x, t))^2}\right).
\]
Since $Y' \subset \supp(1 - \eta') \cap \cM_{[t_a, t_b]} \subset \cM_\reg$ is relatively compact in $\cM_\reg$, $\rloc$ has a positive lower bound on $\overline{Y'}$. By Vitali covering (after rescaling the time axis by $\beta$), there exist finitely many points $(x_j, t_j) \in Y'$ with $b_j \in [10^5, B]$ and $r_j := \rloc(x_j, t_j)$ such that the interiors of $P_{g,\beta}(x_j, t_j, 10^{-1} b_j r_j)$ cover $\overline{Y'}$ and the balls $P_{g,\beta}(x_j, t_j, 10^{-3} b_j r_j)$ are pairwise disjoint. Set $\eta'' := \max_j \eta''_{(x_j, t_j), b_j}$,
\[
  \eta := \max\{\eta', \eta''\}, \qquad Y := \{\eta' \le \eta''\} \cap \supp\eta'' \subset \cM_\reg \cap \cM_{[t_a, t_b]}.
\]
We verify Assertions~(a)--(e):
\begin{itemize}
  \item \emph{(a)} On $P_{g,\beta}(x_j, t_j, b_j r_j)$, Claim~\ref{clm:collar}(b) gives $\rloc \le 2 b_j r_j$ and $|H_g|_g \le \beta(b_j r_j)^{-1}$ ($\beta \le 1$), whence
  \begin{equation}\label{eq:eta-pp-deriv}
    |\nabla^M \eta''_{(x_j, t_j), b_j}|_g \le 10^2 (b_j r_j)^{-1} \le 200\,\rloc^{-1},
    \qquad |\dt \eta''_{(x_j, t_j), b_j}| \le 200\beta (b_j r_j)^{-2} \le 800\,\rloc^{-2}.
  \end{equation}
  Combined with Claim~\ref{clm:eta-prime}(b), Assertion~(a) holds with the universal constant $C_0 = 2000$.
  \item \emph{(b)--(c)} Since $\eta'' \equiv 1$ on a neighborhood of $\overline{Y'}$, we have $\supp(1 - \eta) \subset \supp(1 - \eta') \setminus Y'$, giving~(b) via Claim~\ref{clm:eta-prime}(d). For~(c), set $\Omega_{\mathrm{col}} := \bigcup_j (\cM_\reg \cap \Int A_{g,\beta}(x_j, t_j, b_j r_j)) \cap \cM_{[t_a, t_b]}$, which is open in $\cM_\reg \cap \cM_{[t_a, t_b]}$ and satisfies $\Omega_{\mathrm{col}} \subset \cM_\good$, $s < r_0$, and $\trloc \ge 0.8\, s$ everywhere by Claim~\ref{clm:collar}(a)--(b). On $Y = \{\eta' \le \eta''\} \cap \supp\eta''$ we have $\eta = \eta'' = \max_j \eta''_{(x_j, t_j), b_j}$, so by Stampacchia's lemma $\nabla^M \eta = \nabla^M \eta''$ a.e.\ on $Y$, and at a.e.\ $(x', t') \in Y$ the spatial gradient $\nabla^M \eta(x', t')$ coincides with $\nabla^M \eta''_{(x_{j_0}, t_{j_0}), b_{j_0}}(x', t')$ for an active index $j_0$ with $\eta''(x', t') = \eta''_{(x_{j_0}, t_{j_0}), b_{j_0}}(x', t')$. Because $\psi(d_g(x_j, x')/(b_j r_j))$ is identically~$1$ on $\overline{B_g(x_j, 10^{-1} b_j r_j)}$ and identically~$0$ outside $B_g(x_j, b_j r_j)$ (with $\supp\psi \subset (-1, 1)$), the open set $\{\nabla^M \eta''_{(x_j, t_j), b_j} \neq 0\}$ is contained in $\Int A_{g,\beta}(x_j, t_j, b_j r_j)$ (in particular, $\nabla^M \eta''_{(x_j, t_j), b_j} \equiv 0$ on the temporal transition caps $B_g(x_j, 10^{-1} b_j r_j) \times \{|t' - t_j| \in (10^{-1}\beta^{-1}(b_j r_j)^2, \beta^{-1}(b_j r_j)^2)\}$). Consequently, $Y \cap \{\nabla^M \eta \neq 0\} \subset \Omega_{\mathrm{col}}$ up to a set of spacetime $\cH^2_g \otimes dt$-measure zero, proving~(c).
  \item \emph{(d)} Since $\eta = \eta''$ on $Y = \{\eta' \le \eta''\} \cap \supp\eta''$, Stampacchia's lemma gives $\nabla^M \eta = \nabla^M \eta''$ and $\dt \eta = \dt \eta''$ a.e.\ on $Y$. Moreover, at a.e.\ $(x', t') \in Y$ the derivatives of $\eta'' = \max_j \eta''_{(x_j, t_j), b_j}$ coincide with those of an active index $j_0$ satisfying $(x', t') \in P_{g,\beta}(x_{j_0}, t_{j_0}, b_{j_0} r_{j_0})$ (with $\nabla^M \eta''_{(x_{j_0}, t_{j_0}), b_{j_0}} = 0$ outside $A_{g,\beta}(x_{j_0}, t_{j_0}, b_{j_0} r_{j_0})$). Bounding the active-index estimate from Claim~\ref{clm:collar}(b) and~\eqref{eq:eta-pp-deriv} by the sum over all $j$ covering $(x', t')$ gives a.e.\ on $Y$:
  \begin{multline}\label{eq:Y-integrand}
    \left(|\dt \eta| + \frac{|\dt \trloc|}{\trloc} + \frac{|\nabla^M \eta|_g\,|\nabla^M s|_g}{s} + \frac{1}{(t_0 - t')^{1/2}\trloc}\right)(x', t')\\
    \le \sum_{j : (x', t') \in P_{g,\beta}(x_j, t_j, b_j r_j)} \left(10^3\beta (b_j r_j)^{-2} + \frac{b_j}{(t_0 - t')^{1/2} r_j}\right).
  \end{multline}
  Let $J$ be the set of indices $j$ for which $P_{g,\beta}(x_j, t_j, b_j r_j)$ meets $(Y \setminus X^{t_0, \delta_Y})_{t'} \cap B_g(x_0, A\sqrt{t_0 - t'})$ for some $t' \in [t_0 - \tau_2, t_0 - \tau_1]$. For every $j \in J$, Claim~\ref{clm:collar}(b) and Lemma~\ref{lem:trloc}(a) give
  \begin{equation}\label{eq:rj-deltaY}
    r_j \le b_j \trloc(x', t') \le 1.1\, b_j \rloc(x', t') < 1.1\, b_j \delta_Y \sqrt{t_0 - t'}.
  \end{equation}
  Choosing $\delta_Y \le \delta_Y(\alpha, A, \beta, B(A, \beta; \{\widetilde{K}_k\}))$ small enough that $2\beta^{-1}(1.1\, B^2 \delta_Y)^2 \le \frac{1}{4A}$ and $2(1.1\, B^2 \delta_Y) \le \frac{1}{4}$ ensures for all $j \in J$ and all $(x, t) \in P_{g,\beta}(x_j, t_j, b_j r_j)$:
  \begin{itemize}
    \item $|t - t'| \le 2\beta^{-1}(b_j r_j)^2 \le \frac{1}{4A}(t_0 - t')$, whence $P_{g,\beta}(x_j, t_j, b_j r_j) \subset N^3 \times [t_0 - 2\tau_2,\, t_0 - \frac{1}{2}\tau_1]$, $\frac{1}{2}(t_0 - t_j) \le t_0 - t \le 2(t_0 - t_j)$, and $\sqrt{t_0 - t'} \le (1 + \frac{1}{2A})\sqrt{t_0 - t}$;
    \item $2 b_j r_j \le \frac{1}{4}\sqrt{t_0 - t'} \le \frac{1}{2}\sqrt{t_0 - t}$, whence $d_g(x, x_0) \le d_g(x', x_0) + 2 b_j r_j \le A(1 + \frac{1}{2A})\sqrt{t_0 - t} + \frac{1}{2}\sqrt{t_0 - t} = (A + 1)\sqrt{t_0 - t}$, so $(P_{g,\beta}(x_j, t_j, b_j r_j))_t \subset B_g(x_0, (A + 1)\sqrt{t_0 - t})$.
  \end{itemize}
  Since $b_j r_j < r_0/10$ and $\Thhat(\cM) \le A$,~\eqref{eq:area-ratio} gives $\cH^2_g((\cM \cap P_{g,\beta}(x_j, t_j, b_j r_j))_t) \le C(A)(b_j r_j)^2$. Integrating~\eqref{eq:Y-integrand} and using~\eqref{eq:rj-deltaY}, Claim~\ref{clm:collar}(c), disjointness of $P_{g,\beta}(x_j, t_j, 10^{-3} b_j r_j)$, and Lemma~\ref{lem:ilmanen-A2}(2)~\eqref{eq:A2-bound} (with radius $(A + 1)\sqrt{t_0 - t}$ and $2\tau_2 \le \tau_\loc(A, r_0) \le \frac{r_0^2}{16(A+1)^2}$) yields
  \begin{align*}
    \text{LHS of~\eqref{eq:Y-bound}}
    &\le C(A)\sum_{j \in J} \left(\frac{10^3(b_j r_j)^2}{t_0 - t_j} + \frac{\beta^{-1} b_j^5 r_j^3}{(t_0 - t_j)^{3/2}}\right)
    \le C(A)(\beta + \delta_Y B^4)\sum_{j \in J} \frac{\beta^{-1}(b_j r_j)^2}{t_0 - t_j}\\
    &\le \frac{C(A)}{10^{-6}\pi}(\beta + \delta_Y B^4) \int_{t_0 - 2\tau_2}^{t_0 - \frac{1}{2}\tau_1} \frac{1}{t_0 - t}
    \int_{\cM_{\reg, t} \cap B_g(x_0, (A+1)\sqrt{t_0 - t})} |A_g|_g^2\, d\cH^2_g\, dt\\
    &\le C_*(A)(\beta + \delta_Y B^4)\log\frac{\tau_2}{\tau_1}.
  \end{align*}
  Choose $\beta = \beta(A, \alpha) \in (0, 1]$ so that $C_*(A)\beta \le \frac{1}{2}\alpha$, choose $\delta_Y = \delta_Y(A, \alpha; \{\widetilde{K}_k\}) > 0$ so that $\delta_Y B(A, \beta; \{\widetilde{K}_k\})^4 \le \beta$ (and the inclusion conditions above hold), and set $\varepsilon = \varepsilon(A, \beta; \{\widetilde{K}_k\}) = \varepsilon(A, \alpha; \{\widetilde{K}_k\}) \in (0, \bar{\varepsilon}]$ from Claim~\ref{clm:collar}. This proves~\eqref{eq:Y-bound}.
  \item \emph{(e)} Since $\supp\eta \setminus (X^{t_0, \delta_*'} \cup Y) \subset \supp\eta' \setminus X^{t_0, \delta_*'} \subset \cU \setminus X^{t_0, \delta_*'}$, Assertion~(e) follows directly from Theorem~\ref{thm:integral-rloc}(2) with parameters $(A, D, \varepsilon(A, \alpha))$, giving $\delta_*' = \delta(A, D, \varepsilon(A, \alpha))^2$ and $C' = C(A, D, \varepsilon(A, \alpha)) + 1$ (independent of $[t_a, t_b]$ and $\tau_{\min}$). \qedhere
\end{itemize}
\end{proof}

\subsection{Modified Separation Function and Integral Variation}\label{subsec:S-var}

Define on $\cM_\reg$:
\[
  \sloc := \min\big\{\tfrac{1}{2} s,\; \trloc\big\},
\]
and for any scale $a \in (0, r_0/4]$:
\[
  r_{\loc, a} := \min\{\rloc, a\}, \qquad \tilde{r}_{\loc, a} := \min\{\trloc, a\}, \qquad s_{\loc, a} := \min\{\sloc, a\}.
\]
Since $\rloc \le s$ (Definition~\ref{def:rloc}(4)) and $0.9\,\rloc \le \trloc \le 1.1\,\rloc$ (Lemma~\ref{lem:trloc}(a)), we have everywhere on $\cM_\reg$:
\begin{equation}\label{eq:sloc-comp}
  \frac{1}{4}\tilde{r}_{\loc, a} \le s_{\loc, a} \le \tilde{r}_{\loc, a} \le a.
\end{equation}

\begin{lemma}[Curved supersolution inequality for $\log s_{\loc, a}$]\label{lem:sloc-super}
In the setting of Lemma~\ref{lem:cutoff-eta}, for every $a \in (0, r_0/4]$, we have in the viscosity sense on $\supp(1 - \eta) \cap (N^3 \times (I \setminus \{\inf I\}))$:
\begin{equation}\label{eq:sloc-super}
  \Boxg \log s_{\loc, a} \ge -2K_0.
\end{equation}
Moreover, on the open set $\Omega_{\mathrm{col}} \subset \cM_\reg$ of Lemma~\ref{lem:cutoff-eta}(c) (which contains $Y \cap \{\nabla^M \eta \neq 0\}$ up to a set of spacetime $\cH^2_g \otimes dt$-measure zero), we have $s_{\loc, a} = \min\{\frac{1}{2} s, a\}$ everywhere, and hence $|\nabla^M s_{\loc, a}|_g / s_{\loc, a} \le |\nabla^M s|_g / s$ a.e.\ on $\Omega_{\mathrm{col}}$ and a.e.\ on $Y \cap \{\nabla^M \eta \neq 0\}$.
\end{lemma}

\begin{proof}
Let $(x, t) \in \supp(1 - \eta)$ and let $v$ be a smooth function defined near $(x, t)$ in $\cM_{\reg, \le t}$ with $v \le \log s_{\loc, a} = \min\{\log(\frac{1}{2} s), \log\trloc, \log a\}$ and equality at $(x, t)$.
\begin{itemize}
  \item If $s_{\loc, a}(x, t) = a$, then $v \le \log a$ with equality at $(x, t)$, so $\Boxg v(x, t) \ge 0 \ge -2K_0$.
  \item If $s_{\loc, a}(x, t) = \trloc(x, t)$, then $\trloc(x, t) \le \frac{1}{2} s(x, t)$, so Lemma~\ref{lem:cutoff-eta}(b2) gives $\Boxg v(x, t) \ge (\Boxg \log\trloc)(x, t) > 0 \ge -2K_0$.
  \item If $s_{\loc, a}(x, t) = \frac{1}{2} s(x, t)$, then $\trloc(x, t) \ge \frac{1}{2} s(x, t) \ge \frac{1}{10} s(x, t)$ (and $s(x, t) \le 2a \le r_0/2 < r_0$), so Lemma~\ref{lem:cutoff-eta}(b1) and Theorem~\ref{thm:sep-evol} give $\Boxg v(x, t) \ge -2K_0$.
\end{itemize}
The second statement follows immediately from Lemma~\ref{lem:cutoff-eta}(c): on the open set $\Omega_{\mathrm{col}} \subset \cM_\good$ we have $s < r_0$ and $\trloc \ge 0.8\, s > \frac{1}{2} s$ everywhere, so $s$ is locally Lipschitz on each time-slice of $\Omega_{\mathrm{col}}$ by Lemma~\ref{lem:sep-reg}(d) and $s_{\loc, a} = \min\{\frac{1}{2} s, a\}$ identically on $\Omega_{\mathrm{col}}$; applying Stampacchia's lemma on $\Omega_{\mathrm{col}}$ gives $|\nabla^M s_{\loc, a}|_g / s_{\loc, a} \le |\nabla^M s|_g / s$ a.e.\ on $\Omega_{\mathrm{col}}$ and hence a.e.\ on $Y \cap \{\nabla^M \eta \neq 0\}$.
\end{proof}

\begin{definition}[Curved logarithmic scale functional]\label{def:S-func}
Given $\eta$ from Lemma~\ref{lem:cutoff-eta} on $\cM_{[t_a, t_b]}$, for any $(x_0, t_0) \in N^3 \times [t_a, t_b]$, $\tau \in (0, \min\{t_0 - t_a, r_0^2\}]$, and $a \in (0, r_0/4]$, define
\begin{equation}\label{eq:S-def}
  S_{(x_0, t_0), a}(\tau)
  := \int_{\cM_{\reg, t_0 - \tau}} \left((1 - \eta)\log\frac{s_{\loc, a}}{a} + \eta\log\frac{\tilde{r}_{\loc, a}}{a}\right)
     \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_0 - \tau)\, d\cH^2_g \le 0.
\end{equation}
\end{definition}

\begin{lemma}[Curved integral variation of $S_{(x_0, t_0), a}$]\label{lem:S-var}
Let $a \in (0, r_0/4]$, $(x_0, t_0) \in N^3 \times [t_a, t_b]$, and $0 < \tau_1 < \tau_2 \le \min\{t_0 - t_a, r_0^2\}$ with $t_0 - \tau_2 > \inf I$, such that $t_0 - \tau_2$ and $t_0 - \tau_1$ are regular times of $\cM$. Write $\tilde{w} := \psi_{x_0} w_{(x_0, t_0)}$, $u_1 := \log(s_{\loc, a}/a) \le 0$, and $u_2 := \log(\tilde{r}_{\loc, a}/a) \le 0$. Then
\begin{equation}\label{eq:S-var}
  S_{(x_0, t_0), a}(\tau_1) - S_{(x_0, t_0), a}(\tau_2)
  \ge \int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{\cM_{\reg, t}} Q\, d\cH^2_g\, dt
      - 2 K_0 A\, (\tau_2 - \tau_1) - \cE_\ann(x_0, t_0; \tau_1, \tau_2, a),
\end{equation}
where
\begin{align*}
  Q &:= -(\dt \eta)\log\frac{s_{\loc, a}}{\tilde{r}_{\loc, a}}\,\tilde{w}
       + \eta\,\frac{\dt \tilde{r}_{\loc, a}}{\tilde{r}_{\loc, a}}\,\tilde{w}
       + \frac{\langle \nabla^M \eta, \nabla^M s_{\loc, a}\rangle_g}{s_{\loc, a}}\,\tilde{w}\\
    &\qquad + \eta\,\frac{\langle \nabla^M \tilde{r}_{\loc, a}, \nabla^M \tilde{w}\rangle_g}{\tilde{r}_{\loc, a}}
       - \log\frac{s_{\loc, a}}{\tilde{r}_{\loc, a}}\,\langle \nabla^M \eta, \nabla^M \tilde{w}\rangle_g,
\end{align*}
and the nonnegative annulus cutoff error is
\begin{multline*}
  \cE_\ann(x_0, t_0; \tau_1, \tau_2, a)
  := C_\cut \int_{t_0 - \tau_2}^{t_0 - \tau_1} (t_0 - t)^{-2} e^{-r_0^2/(20(t_0 - t))}\\
     \times \int_{\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)} \Big(-\big((1 - \eta)u_1 + \eta u_2\big)\Big)\, d\cH^2_g\, dt \ge 0,
\end{multline*}
where $-\big((1 - \eta)u_1 + \eta u_2\big) = (1 - \eta)|u_1| + \eta|u_2| \ge 0$ since $u_1, u_2 \le 0$.
\end{lemma}

\begin{proof}
Translating time, assume $t_0 = 0$. It suffices to establish separately
\begin{align}
  &\left.\int_{\cM_t} (1 - \eta)u_1 \tilde{w}\, d\cH^2_g\right|_{t = -\tau_2}^{t = -\tau_1} \nonumber\\
  &\qquad \ge \int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} \Big(-(\dt \eta) u_1 \tilde{w} + \langle \nabla^M \eta, \nabla^M u_1\rangle_g \tilde{w} - u_1\langle \nabla^M \eta, \nabla^M \tilde{w}\rangle_g\Big)\, d\cH^2_g\, dt \nonumber\\
  &\qquad\qquad - 2 K_0 A(\tau_2 - \tau_1) - C_\cut \int_{-\tau_2}^{-\tau_1} |t|^{-2} e^{-r_0^2/(20|t|)} \int_{\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)} (1 - \eta)|u_1|\, d\cH^2_g\, dt \label{eq:S-var-1}
\end{align}
and
\begin{align}
  \left.\int_{\cM_t} \eta u_2 \tilde{w}\, d\cH^2_g\right|_{t = -\tau_2}^{t = -\tau_1}
  &\ge \int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} \Big((\dt \eta) u_2 \tilde{w} + \eta(\dt u_2)\tilde{w}\nonumber\\
  &\qquad\qquad + \eta\langle \nabla^M u_2, \nabla^M \tilde{w}\rangle_g + u_2\langle \nabla^M \eta, \nabla^M \tilde{w}\rangle_g\Big)\, d\cH^2_g\, dt \nonumber\\
  &\qquad - C_\cut \int_{-\tau_2}^{-\tau_1} |t|^{-2} e^{-r_0^2/(20|t|)} \int_{\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)} \eta |u_2|\, d\cH^2_g\, dt, \label{eq:S-var-2}
\end{align}
since summing~\eqref{eq:S-var-1} and~\eqref{eq:S-var-2} and noting $(1 - \eta)|u_1| + \eta|u_2| = |(1 - \eta)u_1 + \eta u_2|$ (as $u_1, u_2 \le 0$) yields~\eqref{eq:S-var}.

\emph{Proof of~\eqref{eq:S-var-1}.} Fix $\delta \in (0, 1)$, and define the nested compact sets
\begin{align*}
  K_\delta := \{1 - \eta \ge \delta\} \cap \cM_{[-\tau_2, -\tau_1]}
  &\;\Subset\;
  K_{\delta/2} := \{1 - \eta \ge \delta/2\} \cap \cM_{[-\tau_2, -\tau_1]} \\
  &\;\Subset\;
  U := \{1 - \eta > 0\} \cap \cM_{\reg, [-\tau_2, -\tau_1]}
\end{align*}
(noting $\supp(1 - \eta) \cap \cM_{[-\tau_2, -\tau_1]} \subset \cM_{\reg, [-\tau_2, -\tau_1]}$ is compact by Lemma~\ref{lem:cutoff-eta}(a)). Choose an ordinary relatively compact open neighborhood $U_{\delta/2}$ of $K_{\delta/2}$ in $\cM_{\reg, [-\tau_2, -\tau_1]}$ with $\overline{U_{\delta/2}} \Subset U$, so that $\rloc \ge r_{\min} > 0$ everywhere on $\overline{U_{\delta/2}}$.

We first verify all hypotheses of Lemma~\ref{lem:visc-dist} for $u_1 = \log(s_{\loc, a}/a)$ on $(K_{\delta/2}, U_{\delta/2})$ \emph{pointwise} (without invoking backward openness of $\cM_\good$ to form an open spacetime cover):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{(Boundedness and viscosity inequality)} Since $s \ge \rloc \ge r_{\min}$ and $\trloc \ge \frac{1}{2}\rloc \ge \frac{1}{2} r_{\min}$ on $U_{\delta/2}$ (Definition~\ref{def:sep}, Lemma~\ref{lem:trloc}(a)), we have $\min\{\frac{1}{2} r_{\min}, a\} \le s_{\loc, a} \le a$, so $u_1$ is uniformly bounded on $U_{\delta/2}$. Moreover, $\Boxg u_1 \ge -2K_0$ in the viscosity sense on $U_{\delta/2} \subset \supp(1 - \eta)$ by Lemma~\ref{lem:sloc-super}.
  \item \emph{(Pointwise lower semicontinuity and joint left-continuity)} Fix any $(x, t) \in U_{\delta/2}$. By Lemma~\ref{lem:cutoff-eta}(b3), either there is an open neighborhood $V \subset \cM_\reg$ of $(x, t)$ on which $\frac{1}{2} s > \trloc$ everywhere (making $u_1 = \log(\min\{\trloc, a\}/a)$ continuous at $(x, t)$), or $(x, t) \in \cM_\good$. In the latter case, Lemma~\ref{lem:sep-reg}(b) gives lower semicontinuity of $s$ along \emph{all} sequences in $\cM$ approaching $(x, t)$ (hence lower semicontinuity of $u_1$ at $(x, t)$); furthermore, for any sequence $(x_i, t_i) \to (x, t)$ in $U_{\delta/2}$ with $t_i \le t$, backward openness of $\cM_\good$ (Lemma~\ref{lem:sep-reg}(a)) places $(x_i, t_i) \in \cM_\good$ for all large $i$, whence Lemma~\ref{lem:sep-reg}(c) yields $s(x_i, t_i) \to s(x, t)$ and therefore $u_1(x_i, t_i) \to u_1(x, t)$.
  \item \emph{(Local uniform spatial Lipschitzness on each time-slice)} Fix any $(x_*, t_*) \in K_{\delta/2}$ and any normal-flow product chart $\Phi : \Omega \times [t_1, t_2] \xrightarrow{\sim} W \subset U_{\delta/2}$ around $(x_*, t_*)$ where $\Omega \subset \bR^2$ is a bounded convex open Euclidean ball and $\Phi$ extends smoothly to $\overline{\Omega} \times [t_1, t_2] \subset U_{\delta/2}$ (with $|D\Phi(\cdot, t)| \le \Lambda_\Phi$ uniformly for $t \in [t_1, t_2]$). Fix any slice $t \in [t_1, t_2]$ and any $y \in \Omega$, with $x := \Phi(y, t) \in W_t \subset U_{\delta/2}$. By Lemma~\ref{lem:cutoff-eta}(b3), either $\frac{1}{2} s > \trloc$ on an open neighborhood $V$ of $(x, t)$ (so $s_{\loc, a}(\cdot, t) = \min\{\trloc(\cdot, t), a\}$ on a small ball $\Phi(B_\Omega(y, r_y), t)$, where $\trloc(\cdot, t)$ is $C_{\sm}$-Lipschitz by Lemma~\ref{lem:trloc}(b)), or $(x, t) \in \cM_\good$ (in which case Lemma~\ref{lem:sep-reg}(a) at the fixed slice $t$ gives a spatial open ball $\Phi(B_\Omega(y, r_y), t) \subset \cM_{\good, t}$ on which $s(\cdot, t)$ is $1$-Lipschitz by Lemma~\ref{lem:sep-reg}(d) and $\trloc(\cdot, t)$ is $C_{\sm}$-Lipschitz by Lemma~\ref{lem:trloc}(b)). In both alternatives, $u_1(\Phi(\cdot, t), t)$ is $L$-Lipschitz on $B_\Omega(y, r_y)$ with the \emph{same} constant $L := \Lambda_\Phi \max\{1, C_{\sm}\}/\min\{\frac{1}{2} r_{\min}, a\}$ independent of $y$ and $t$. For any $y_1, y_2 \in \Omega$, compactness of the straight segment $[y_1, y_2] \subset \Omega$ covers $[y_1, y_2]$ by finitely many such spatial balls $B_\Omega(y, r_y)$ (requiring no uniform lower bound on $r_y$); subdividing $[y_1, y_2]$ accordingly yields $|u_1(\Phi(y_1, t), t) - u_1(\Phi(y_2, t), t)| \le L|y_1 - y_2|$ for all $y_1, y_2 \in \Omega$ and all $t \in [t_1, t_2]$. Thus $u_1(\cdot, t)$ is uniformly spatially Lipschitz on $W$ with constant independent of $t$.
\end{enumerate}

Next, because $t = -\tau_2, -\tau_1$ are regular times of $\cM$, the smooth normal flow extends $\cM_\reg$ smoothly across both endpoints near $K_{\delta/2}$. Extending $(1 - \eta - \delta)_+$ by even reflection in normal-flow time across $t = -\tau_2$ and $t = -\tau_1$ yields a nonnegative compactly supported \emph{Lipschitz} function supported in the reflected collar of $K_\delta$, with uniform first-derivative bounds $|\nabla^M(\cdot)|_g \le C_0 r_{\min}^{-1}$ and $|\dt(\cdot)| \le C_0 r_{\min}^{-2}$ a.e.\ (Lemma~\ref{lem:cutoff-eta}(a)). Standard spacetime mollification at small radius $\sigma > 0$ produces nonnegative smooth cutoffs $\zeta_{\delta, \sigma} \in C_c^\infty(U_{\delta/2})$ with $0 \le \zeta_{\delta, \sigma} \le 1 - \delta \le 1$ and $\supp \zeta_{\delta, \sigma} \subset K_{\delta/2}$ (strictly inside $U_{\delta/2}$ for all sufficiently small $\sigma > 0$), obeying $\zeta_{\delta, \sigma} \to (1 - \eta - \delta)_+$ uniformly on $\cM_{[-\tau_2, -\tau_1]}$ (including at the boundary slices $t = -\tau_2, -\tau_1$), $\nabla^M \zeta_{\delta, \sigma} \to \nabla^M(1 - \eta - \delta)_+$ and $\dt \zeta_{\delta, \sigma} \to \dt(1 - \eta - \delta)_+$ a.e., and uniform first-derivative bounds $|\nabla^M \zeta_{\delta, \sigma}|_g + |\dt \zeta_{\delta, \sigma}| \le C_\delta$ (uniform in $\sigma > 0$ for fixed $\delta$). Applying Lemma~\ref{lem:visc-dist}~\eqref{eq:visc-dist} directly on $(K_{\delta/2}, U_{\delta/2})$ to $u_1$ with $M_0 = 2K_0$ and the nonnegative test function $v := \zeta_{\delta, \sigma}\tilde{w} \in C_c^2(U_{\delta/2})$ (which has $\supp v \subset K_{\delta/2}$) yields
\[
  \left.\int_{\cM_t} \zeta_{\delta, \sigma} u_1 \tilde{w}\, d\cH^2_g\right|_{-\tau_2}^{-\tau_1}
  \ge -\int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} u_1\,\Boxgs(\zeta_{\delta, \sigma}\tilde{w})\, d\cH^2_g\, dt
      - 2K_0 \int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} \zeta_{\delta, \sigma}\tilde{w}\, d\cH^2_g\, dt.
\]
Since $0 \le \zeta_{\delta, \sigma} \le 1$, we have $\int_{\cM_{\reg, t}} \zeta_{\delta, \sigma}\tilde{w}\, d\cH^2_g \le \Thhat_{(x_0, 0)}(-t) \le A$, so the last term is $\ge -2K_0 A(\tau_2 - \tau_1)$. Expanding $\Boxgs(\zeta_{\delta, \sigma}\tilde{w}) = -(\dt \zeta_{\delta, \sigma})\tilde{w} - (\Delta_M \zeta_{\delta, \sigma})\tilde{w} - 2\langle \nabla^M \zeta_{\delta, \sigma}, \nabla^M \tilde{w}\rangle_g + \zeta_{\delta, \sigma}\Boxgs\tilde{w}$, using $-u_1 = |u_1| \ge 0$ together with~\eqref{eq:psi-w-super} ($\Boxgs\tilde{w} \ge -C_\cut |t|^{-2} e^{-r_0^2/(20|t|)}\mathbf{1}_{A_g(x_0, r_0/2, r_0)}$---introducing no $H_g$, $A_M$, or $\nabla u_1$ error), and integrating $\int u_1(\Delta_M \zeta_{\delta, \sigma})\tilde{w} = -\int \langle \nabla^M \zeta_{\delta, \sigma}, \nabla^M u_1\rangle_g \tilde{w} - \int u_1\langle \nabla^M \zeta_{\delta, \sigma}, \nabla^M \tilde{w}\rangle_g$ by parts on each regular slice \emph{before} taking limits (valid because $\zeta_{\delta, \sigma}$ is smooth and compactly supported in $K_{\delta/2}$ and $u_1(\cdot, t)$ is uniformly spatially Lipschitz on $K_{\delta/2}$) yields
\begin{align*}
  &\left.\int_{\cM_t} \zeta_{\delta, \sigma} u_1 \tilde{w}\, d\cH^2_g\right|_{-\tau_2}^{-\tau_1}\\
  &\qquad \ge \int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} \Big((\dt \zeta_{\delta, \sigma}) u_1 \tilde{w} - \langle \nabla^M \zeta_{\delta, \sigma}, \nabla^M u_1\rangle_g \tilde{w} + u_1\langle \nabla^M \zeta_{\delta, \sigma}, \nabla^M \tilde{w}\rangle_g\Big)\, d\cH^2_g\, dt\\
  &\qquad\qquad - 2 K_0 A(\tau_2 - \tau_1) - C_\cut \int_{-\tau_2}^{-\tau_1} |t|^{-2} e^{-r_0^2/(20|t|)} \int_{\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)} \zeta_{\delta, \sigma}|u_1|\, d\cH^2_g\, dt.
\end{align*}
Only first derivatives of $\zeta_{\delta, \sigma}$ remain: holding $\delta > 0$ fixed and sending $\sigma \downarrow 0$ via dominated convergence (using the uniform first-derivative bounds on $\zeta_{\delta, \sigma}$ and the uniform bounds on $u_1$, $|\nabla^M u_1|_g$, $\tilde{w}$, $|\nabla^M \tilde{w}|_g$ on $K_{\delta/2}$) replaces $\zeta_{\delta, \sigma}$ by $(1 - \eta - \delta)_+$ throughout. Finally, since $\supp(1 - \eta) \cap \cM_{[-\tau_2, -\tau_1]} \subset \cM_\reg$ is compact (on which $\rloc$ has a strictly positive minimum independent of $\delta$, making $u_1$, $|\nabla^M u_1|_g$, $|\dt \eta|$, $|\nabla^M \eta|_g$, $\tilde{w}$, $|\nabla^M \tilde{w}|_g$ uniformly bounded independently of $\delta$) and $\dt(1 - \eta - \delta)_+ = -\mathbf{1}_{\{1 - \eta > \delta\}}\,\dt \eta$, $\nabla^M(1 - \eta - \delta)_+ = -\mathbf{1}_{\{1 - \eta > \delta\}}\,\nabla^M \eta$ a.e., sending $\delta \downarrow 0$ by dominated convergence proves~\eqref{eq:S-var-1}.

\emph{Proof of~\eqref{eq:S-var-2}.} Choose a smooth cutoff $\chi : [-\infty, \infty) \to [0, 1]$ with $\chi \equiv 1$ on $[-\infty, 1]$ and $\chi \equiv 0$ on $[2, \infty)$, and for $\varepsilon > 0$ set $\omega_\varepsilon := \chi(\varepsilon \log(-u_2))$. On $\supp\omega_\varepsilon$, $r_{\loc, a} \ge \frac{1}{2}\tilde{r}_{\loc, a} \ge \frac{a}{2} e^{-e^{2/\varepsilon}} > 0$, so $(\supp\omega_\varepsilon) \cap \cM_{[-\tau_2, -\tau_1]} \subset \cM_\reg$ is compact. Differentiating along $\cM_\reg$, integrating $-\eta u_2 \omega_\varepsilon \Delta_M \tilde{w}$ by parts, and applying~\eqref{eq:psi-w-super} to $-\eta u_2 \omega_\varepsilon (\Boxgs \tilde{w}) = \eta|u_2|\omega_\varepsilon(\Boxgs \tilde{w})$ gives
\begin{align*}
  \left.\int_{\cM_t} \eta u_2 \tilde{w}\omega_\varepsilon\, d\cH^2_g\right|_{-\tau_2}^{-\tau_1}
  &\ge \int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} \Big(\tilde{w}\omega_\varepsilon \dt(\eta u_2) + \omega_\varepsilon\langle \nabla^M \tilde{w}, \nabla^M(\eta u_2)\rangle_g\\
  &\qquad\qquad + \eta u_2 \tilde{w}\dt\omega_\varepsilon + \eta u_2\langle \nabla^M \tilde{w}, \nabla^M\omega_\varepsilon\rangle_g\Big)\, d\cH^2_g\, dt\\
  &\qquad - C_\cut \int_{-\tau_2}^{-\tau_1} |t|^{-2} e^{-r_0^2/(20|t|)} \int_{\cM_{\reg, t} \cap A_g(x_0, r_0/2, r_0)} \eta |u_2|\omega_\varepsilon\, d\cH^2_g\, dt.
\end{align*}
Since $\tau_1 > 0$ is fixed, $\tilde{w}$ and $|\nabla^M \tilde{w}|_g$ are uniformly bounded on $[-\tau_2, -\tau_1]$ by $C(\tau_1, r_0)$ (and since $\eta \equiv 1$ on an open neighborhood of $\cM_\sing \cap \cM_{[-\tau_2, -\tau_1]}$ by Lemma~\ref{lem:cutoff-eta}(a), $\dt\eta$ and $\nabla^M\eta$ vanish near $\cM_\sing$ and are uniformly bounded), while $|u_2|(|\dt \omega_\varepsilon| + |\nabla^M \omega_\varepsilon|_g) \le C\varepsilon(|\dt u_2| + |\nabla^M u_2|_g) \le C\varepsilon(r_{\loc, a}^{-2} + r_{\loc, a}^{-1})$ by Lemma~\ref{lem:trloc}(b). Because $\int_{-\tau_2}^{-\tau_1} \int_{\cM_{\reg, t}} (\rloc^{-2} + a^{-2} + 1)\, d\cH^2_g\, dt < \infty$ by Definition~\ref{def:almost-reg}(2) and the uniform area bound $\cA_0$, the $\dt\omega_\varepsilon$ and $\nabla^M\omega_\varepsilon$ terms vanish as $\varepsilon \to 0$, and dominated convergence yields~\eqref{eq:S-var-2}.
\end{proof}

\subsection{Single-Step and Scale-Invariant Drop Estimates}\label{subsec:drop}

\begin{proposition}[Curved single-step estimate for $S_{(x_0, t_0), a}$]\label{prop:single-step}
For any $\varepsilon > 0$ and $A \ge 10^4$, there exist dimensionless constants $\alpha(\varepsilon, A; \{\widetilde{K}_k\}) > 0$, $\delta'(\varepsilon, A; \{\widetilde{K}_k\}) > 0$, $C_1(\varepsilon, A; \{\widetilde{K}_k\}), C_2(\varepsilon, A; \{\widetilde{K}_k\}) \in (0, \infty)$, $D(\varepsilon, A; \{\widetilde{K}_k\}) \in [A, \infty)$, and time ceiling $\tau_\capsub(\varepsilon, A; N^3, g) := \frac{1}{2}\tau_\loc(D, r_0) \in (0, \frac{1}{2} r_0^2]$ (with upper bounds $C_1, C_2, D$ and reciprocals $\alpha^{-1}, (\delta')^{-1}, r_0^2\tau_\capsub^{-1}$ nondecreasing in $\{\widetilde{K}_k\}_{k \ge 0}$, and completely independent of $[t_a, t_b]$ and $\tau_{\min}$) such that the following holds.

Let $\cM \subset N^3 \times I$ be a bounded almost-regular mean curvature flow satisfying~\eqref{eq:A-hyp}, fix $[t_a, t_b] \subset I$ and $\tau_{\min} > 0$, and let $\eta, Y$ be from Lemma~\ref{lem:cutoff-eta} for parameters $(\alpha, A, [t_a, t_b], \tau_{\min})$. Let $(x_0, t_0) \in N^3 \times [t_a, t_b]$, $a \in (0, r_0/4]$, and $\tau_{\min} \le \tau_1 < \tau_2 \le \tau_\capsub(\varepsilon, A)$ with $2 \le \tau_2/\tau_1 \le A$ and $t_0 - 2\tau_2 \in [t_a, t_b]$, such that $t_0 - \tau_2$ and $t_0 - \tau_1$ are regular times. Then
\begin{equation}\label{eq:step-coarse}
  S_{(x_0, t_0), a}(\tau_1) - S_{(x_0, t_0), a}(\tau_2)
  \ge -C_1(\varepsilon, A) - 2 K_0 A(\tau_2 - \tau_1) - \cE_\ann(x_0, t_0; \tau_1, \tau_2, a).
\end{equation}
Moreover, at least one of the following holds:
\begin{enumerate}[label=(\alph*)]
  \item
  \begin{multline}\label{eq:step-fine}
    S_{(x_0, t_0), a}(\tau_1) - S_{(x_0, t_0), a}(\tau_2)
    \ge -C_2(\varepsilon, A)\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big)\\
        - \varepsilon - 2 K_0 A(\tau_2 - \tau_1) - \cE_\ann(x_0, t_0; \tau_1, \tau_2, a);
  \end{multline}
  \item there exists $(x, t) \in \cM$ with $x \in B_g(x_0, D\sqrt{\tau_1})$ and $t \in [t_0 - \tau_2, t_0 - \tau_1]$ such that $\rloc(x, t) \ge \delta'\sqrt{\tau_1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $\varepsilon > 0$ and $A \ge 10^4$; parameters $\alpha > 0$ and $D \ge A$ will be chosen below. Let $\delta_Y(\alpha, A)$, $\delta_{*A}' := \delta_*'(\alpha, A, A)$, and $\delta_{*D}' := \delta_*'(\alpha, A, D)$ be the constants from Lemma~\ref{lem:cutoff-eta}(d)--(e), assuming without loss of generality $\delta_{*D}' \le \delta_{*A}' \le \delta_Y$. Require $\tau_\capsub \le \frac{1}{2}\tau_\loc(D, r_0)$ so that $2\tau_2 \le \tau_\loc(D, r_0) \le \tau_\loc(A, r_0) \le r_0^2$.

By Lemma~\ref{lem:S-var},
\begin{equation}\label{eq:step-start}
  S_{(x_0, t_0), a}(\tau_1) - S_{(x_0, t_0), a}(\tau_2)
  \ge \int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{\cM_{\reg, t}} Q\, d\cH^2_g\, dt - 2 K_0 A(\tau_2 - \tau_1) - \cE_\ann(x_0, t_0; \tau_1, \tau_2, a).
\end{equation}
On $B_g(x_0, r_0)$ for $\tau = t_0 - t \in [\tau_1, A\tau_1]$ (with $\tau \le r_0^2$), we have $|\nabla^M w|_g \le \frac{f'(r)}{4\tau} w \le \frac{r}{2\tau} w$ and, by~\eqref{eq:psi-deriv}, $|\nabla^M \psi_{x_0}|_g \le \frac{40}{r_0}\mathbf{1}_{A_g(x_0, r_0/2, r_0)} \le \frac{40}{\sqrt{\tau}}$. Since $f(r) \ge 0.99\, r^2$ and $\tau \in [\tau_1, A\tau_1]$, setting $u := r/\sqrt{\tau_1}$ gives $e^{-f(r)/(4\tau)} \le e^{-0.99\, u^2/(4A)} \le C(A) e^{-u}$ and $\frac{r}{\tau} e^{-f(r)/(4\tau)} \le \frac{C(A)}{\sqrt{\tau}} e^{-u}$. Hence on $B_g(x_0, r_0) \times [t_0 - \tau_2, t_0 - \tau_1]$,
\[
  0 \le \tilde{w} \le \frac{C(A)}{\tau}\, e^{-d_g(x, x_0)/\sqrt{\tau_1}},
  \qquad |\nabla^M \tilde{w}|_g \le \frac{C(A)}{\tau^{3/2}}\, e^{-d_g(x, x_0)/\sqrt{\tau_1}}.
\]

\emph{Region 1: $Y \setminus X^{t_0, \delta_Y}$.} By~\eqref{eq:sloc-comp} ($|\log(s_{\loc, a}/\tilde{r}_{\loc, a})| \le \log 4$), Lemmas~\ref{lem:trloc}(a)--(b),~\ref{lem:cutoff-eta}(a), and~\ref{lem:sloc-super} (giving $|\nabla^M \eta|_g\,|\nabla^M s_{\loc, a}|_g / s_{\loc, a} \le |\nabla^M \eta|_g\,|\nabla^M s|_g / s$ a.e.\ on $Y$, since both sides vanish a.e.\ on $Y \cap \{\nabla^M \eta = 0\}$), we obtain a.e.\ on $Y \cap B_g(x_0, r_0) \times [t_0 - \tau_2, t_0 - \tau_1]$:
\[
  |Q| \le \frac{C(A)}{t_0 - t}\left(|\dt \eta| + \frac{|\dt \trloc|}{\trloc} + \frac{|\nabla^M \eta|_g\,|\nabla^M s|_g}{s} + \frac{1}{(t_0 - t)^{1/2}\trloc}\right) e^{-d_g(x, x_0)/\sqrt{\tau_1}} =: \overline{Q}\, e^{-d_g(x, x_0)/\sqrt{\tau_1}}.
\]
Choose a maximal $\sqrt{\tau_1}$-separated net $\{z_k\}_{k=1}^M \subset B_g(x_0, r_0)$ so that $\{B_g(z_k, 100\sqrt{\tau_1})\}$ covers $B_g(x_0, r_0)$ while $\{B_g(z_k, \frac{1}{2}\sqrt{\tau_1})\}$ are pairwise disjoint. By Bishop--Gromov comparison on $B_g(x_0, 2r_0)$, at most $C_B(m+2)^3$ net points lie in the shell $d_g(z_k, x_0) \in [m\sqrt{\tau_1}, (m+1)\sqrt{\tau_1}]$. Applying Lemma~\ref{lem:cutoff-eta}(d) centered at each $z_k$ (noting $B_g(z_k, 100\sqrt{\tau_1}) \subset B_g(z_k, A\sqrt{t_0 - t})$ since $A \ge 10^4$, and $\log(\tau_2/\tau_1) \le \log A$) gives
\begin{align}
  &\int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{(Y \setminus X^{t_0, \delta_Y})_t} Q\, d\cH^2_g\, dt \nonumber\\
  &\qquad \ge -e^{100} \sum_{k=1}^M e^{-d_g(z_k, x_0)/\sqrt{\tau_1}} \int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{(Y \setminus X^{t_0, \delta_Y})_t \cap B_g(z_k, 100\sqrt{\tau_1})} \overline{Q}\, d\cH^2_g\, dt
  \ge -C_I(A)\,\alpha. \label{eq:step-reg1}
\end{align}

\emph{Region 2: $\cM_\reg \setminus (Y \setminus X^{t_0, \delta_Y})$.} Every term of $Q$ vanishes outside $\supp\eta \cap B_g(x_0, r_0)$. On $\supp(\nabla^M \eta) \subset \supp(1 - \eta)$, whenever $s_{\loc, a} = \frac{1}{2} s$ we have $(x, t) \in \cM_\good$ by Lemma~\ref{lem:cutoff-eta}(b1), so $|\nabla^M s|_g \le 1$ by Lemma~\ref{lem:sep-reg}(d); hence $|\nabla^M s_{\loc, a}|_g \le C$ a.e.\ on $\supp(\nabla^M \eta)$. By~\eqref{eq:sloc-comp} and Lemmas~\ref{lem:trloc}(a)--(b) and~\ref{lem:cutoff-eta}(a),
\[
  |Q| \le \frac{C(A)}{t_0 - t}\Big(\rloc^{-2} + (t_0 - t)^{-1/2}\rloc^{-1}\Big)\, e^{-d_g(x, x_0)/\sqrt{\tau_1}}\,\mathbf{1}_{\supp\eta \cap B_g(x_0, r_0)}.
\]
Set $\cS := (\supp\eta \setminus (Y \setminus X^{t_0, \delta_Y})) \cap \cM_\reg$ and note $\cS \setminus X^{t_0, \delta_{*D}'} \subset \cS \setminus X^{t_0, \delta_{*A}'} \subset (\supp\eta \setminus Y) \cap \cM_\reg$. Cover $B_g(x_0, r_0)$ by $B_0 := B_g(x_0, D\sqrt{\tau_1})$ together with those net balls $B_g(z_k, 100\sqrt{\tau_1})$ having $d_g(z_k, x_0) \ge (D - 100)\sqrt{\tau_1}$ (index set $K_\out$). On $X^{t_0, \delta_*}$, $\rloc^{-2} + (t_0 - t)^{-1/2}\rloc^{-1} \le 2(\delta_*)^{-2}\tau_1^{-1}$, while~\eqref{eq:area-ratio} gives $\cH^2_g(\cM_{\reg, t} \cap B_g(z_k, 100\sqrt{\tau_1})) \le C(A)\tau_1$. Applying Lemma~\ref{lem:cutoff-eta}(e) on $B_0$ (with parameter $D$) and on each $B_g(z_k, 100\sqrt{\tau_1})$ for $k \in K_\out$ (with parameter $A$, using $\Thhat_{(z_k, t_0)}(2\tau_2) \le A$) yields
\begin{align*}
  &\int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{(\cM_\reg \setminus (Y \setminus X^{t_0, \delta_Y}))_t} Q\, d\cH^2_g\, dt\\
  &\qquad \ge -C(\alpha, A, D)\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big)\\
  &\qquad\qquad - \sum_{k \in K_\out} e^{100 - d_g(z_k, x_0)/\sqrt{\tau_1}}\Big(C(\alpha, A)A + C(A)(\delta_{*A}')^{-2}\Big)\\
  &\qquad\qquad - \frac{C(A)(\delta_{*D}')^{-2}}{\tau_1^2} \int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{X^{t_0, \delta_{*D}'}_t \cap B_g(x_0, D\sqrt{\tau_1})} e^{-d_g(x, x_0)/\sqrt{\tau_1}}\, d\cH^2_g\, dt.
\end{align*}
Using $\sum_{k \in K_\out} e^{-d_g(z_k, x_0)/\sqrt{\tau_1}} \le C_B \sum_{m \ge \max(0, \lfloor D - 100\rfloor)} (m+2)^3 e^{-m} \le C'_\net e^{-D/2}$ and combining with~\eqref{eq:step-start}--\eqref{eq:step-reg1}:
\begin{align*}
  &S_{(x_0, t_0), a}(\tau_1) - S_{(x_0, t_0), a}(\tau_2)\\
  &\qquad \ge -C(\alpha, A, D)\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big) - C_I(A)\alpha - C_{II}(\alpha, A) e^{-D/2}\\
  &\qquad\qquad - \frac{C(A)(\delta_{*D}')^{-2}}{\tau_1^2} \int_{t_0 - \tau_2}^{t_0 - \tau_1} \int_{X^{t_0, \delta_{*D}'}_t \cap B_g(x_0, D\sqrt{\tau_1})} d\cH^2_g\, dt - 2 K_0 A(\tau_2 - \tau_1) - \cE_\ann.
\end{align*}
Choose $\alpha = \alpha(\varepsilon, A) > 0$ so that $C_I(A)\alpha \le \frac{1}{2}\varepsilon$, then choose $D = D(\varepsilon, A) \ge A$ so that $C_{II}(\alpha, A) e^{-D/2} \le \frac{1}{2}\varepsilon$, and define $\delta'(\varepsilon, A) := \delta_{*D}'$, $C_2(\varepsilon, A) := C(\alpha, A, D)$, and $\tau_\capsub(\varepsilon, A) := \frac{1}{2}\tau_\loc(D, r_0)$.
\begin{itemize}
  \item If $X^{t_0, \delta'}_t \cap B_g(x_0, D\sqrt{\tau_1}) = \emptyset$ for all $t \in [t_0 - \tau_2, t_0 - \tau_1]$, Assertion~(a) holds.
  \item Otherwise, there exists $(x, t) \in X^{t_0, \delta'}$ with $x \in B_g(x_0, D\sqrt{\tau_1})$ and $t \in [t_0 - \tau_2, t_0 - \tau_1]$, so $\rloc(x, t) \ge \delta'\sqrt{t_0 - t} \ge \delta'\sqrt{\tau_1}$, giving Assertion~(b).
  \item Finally, since $B_g(x_0, D\sqrt{\tau_1}) \subset B_g(x_0, r_0/4) \subset \{\psi_{x_0} \equiv 1\}$, on $B_g(x_0, D\sqrt{\tau_1}) \times [t_0 - \tau_2, t_0 - \tau_1]$ we have $w_{(x_0, t_0)} \ge \frac{e^{-D^2/4}}{4\pi A\tau_1}$, so $\cH^2_g(\cM_{\reg, t} \cap B_g(x_0, D\sqrt{\tau_1})) \le 4\pi A^2 e^{D^2/4}\tau_1$; integrating over $[t_0 - \tau_2, t_0 - \tau_1]$ (length $\le A\tau_1$) and noting $\Thhat_{(x_0, t_0)}(2\tau_2) \le A$ yields~\eqref{eq:step-coarse}. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Curved scale-invariant drop estimate]\label{prop:drop}
For any $A \ge 10^4$ and $R \in [200, \infty)$, there exist dimensionless constants $\alpha(A; \{\widetilde{K}_k\}) > 0$, $C_3(A; \{\widetilde{K}_k\}) \in (0, \infty)$, $\delta(A, R; \{\widetilde{K}_k\}) > 0$, $C_4(A, R; \{\widetilde{K}_k\}) \in (0, \infty)$, and dimensionless ratio $c_{\max}(A, R; \{\widetilde{K}_k\}) \in (0, \frac{1}{16(R+100)^2}]$ defining the time ceiling $\tau_{\max}(A, R; N^3, g) := c_{\max}(A, R; \{\widetilde{K}_k\})\, r_0^2$---all completely independent of $[t_a, t_b]$ and $\tau_{\min}$, with $C_3, C_4, \delta^{-1}, c_{\max}^{-1}$ continuous and nondecreasing in $A \ge 10^4$ and nondecreasing in $\{\widetilde{K}_k\}_{k \ge 0}$ (while $\alpha(A; \{\widetilde{K}_k\}) = \alpha_{\mathrm{raw}}(\lceil A \rceil; \{\widetilde{K}_k\})$ is piecewise constant in $A$)---such that the following holds.

Let $\cM \subset N^3 \times I$ be a bounded almost-regular mean curvature flow satisfying~\eqref{eq:A-hyp}, fix $[t_a, t_b] \subset I$ and $\tau_{\min} > 0$, and let $\eta$ be from Lemma~\ref{lem:cutoff-eta} for parameters $(\alpha(A), \lceil A \rceil, [t_a, t_b], \tau_{\min})$. Let $(x_0, t_0) \in N^3 \times [t_a, t_b]$ and $\tau_{\min} \le \tau_1 < \tau_2 \le \tau_{\max}(A, R)$ with $2 \le \tau_2/\tau_1 \le A$ and $t_0 - 2\tau_2 \in [t_a, t_b]$, such that $t_0 - \tau_2$ and $t_0 - \tau_1$ are regular times. Then
\begin{equation}\label{eq:drop-coarse}
  S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1) - S_{(x_0, t_0), \sqrt{\tau_2}}(\tau_2)
  \ge -C_3(A) - 2 K_0 A(\tau_2 - \tau_1) - \cE_\ann(x_0, t_0; \tau_1, \tau_2, \sqrt{\tau_1}).
\end{equation}
Moreover, at least one of the following holds:
\begin{enumerate}[label=(\alph*)]
  \item
  \begin{multline}\label{eq:drop-fine}
    S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1) - S_{(x_0, t_0), \sqrt{\tau_2}}(\tau_2)
    \ge -C_4(A, R)\,\Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big)\\
        - 2 K_0 A(\tau_2 - \tau_1) - \cE_\ann(x_0, t_0; \tau_1, \tau_2, \sqrt{\tau_1});
  \end{multline}
  \item
  \begin{equation}\label{eq:drop-rloc}
    \rloc(x, t) \ge \delta(A, R)\sqrt{\tau_1}
    \qquad \text{for all } (x, t) \in \cM \cap \Big(B_g(x_0, R\sqrt{\tau_1}) \times [t_0 - \tau_2,\, t_0 - \tau_1]\Big).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\varepsilon > 0$ be chosen below depending only on $A$ and $\{\widetilde{K}_k\}$, and set $\alpha(A) := \alpha(\varepsilon, A)$ and $C_3(A) := C_1(\varepsilon, A)$ using Proposition~\ref{prop:single-step}; later we choose $C_4(A, R) \ge C_2(\varepsilon, A) + 1$. Note that $\sqrt{\tau_1} < \sqrt{\tau_2} \le r_0/4$, so both $a = \sqrt{\tau_1}$ and $a = \sqrt{\tau_2}$ are admissible in Definition~\ref{def:S-func} and Proposition~\ref{prop:single-step}.

First observe that for every $q > 0$ and $0 < a_1 < a_2$, $\frac{\min(q, a_1)a_2}{\min(q, a_2)a_1} = \max\!\big\{1,\, \min\{\frac{a_2}{a_1}, \frac{a_2}{q}\}\big\} \ge 1$. Applying this with $a_1 = \sqrt{\tau_1}$ and $a_2 = \sqrt{\tau_2}$ gives
\begin{multline*}
  S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_2) - S_{(x_0, t_0), \sqrt{\tau_2}}(\tau_2)\\
  = \int_{\cM_{\reg, t_0 - \tau_2}} \left((1 - \eta)\log\frac{s_{\loc, \sqrt{\tau_1}}\sqrt{\tau_2}}{s_{\loc, \sqrt{\tau_2}}\sqrt{\tau_1}} + \eta\log\frac{\tilde{r}_{\loc, \sqrt{\tau_1}}\sqrt{\tau_2}}{\tilde{r}_{\loc, \sqrt{\tau_2}}\sqrt{\tau_1}}\right) \psi_{x_0} w_{(x_0, t_0)}\, d\cH^2_g \ge 0.
\end{multline*}
Adding this to~\eqref{eq:step-coarse} (with $a = \sqrt{\tau_1}$) immediately gives~\eqref{eq:drop-coarse}.

Next, suppose Proposition~\ref{prop:single-step}(a) holds (with $a = \sqrt{\tau_1}$) while Assertion~(a) of Proposition~\ref{prop:drop}~\eqref{eq:drop-fine} is violated (with $C_4 \ge C_2 + 1$). Subtracting the reverse of~\eqref{eq:drop-fine} from~\eqref{eq:step-fine}, the curved error terms $-2K_0 A(\tau_2 - \tau_1)$ and $-\cE_\ann(x_0, t_0; \tau_1, \tau_2, \sqrt{\tau_1})$ cancel identically, yielding
\begin{multline*}
  \int_{\cM_{\reg, t_0 - \tau_2}} \left((1 - \eta)\log\frac{s_{\loc, \sqrt{\tau_1}}\sqrt{\tau_2}}{s_{\loc, \sqrt{\tau_2}}\sqrt{\tau_1}} + \eta\log\frac{\tilde{r}_{\loc, \sqrt{\tau_1}}\sqrt{\tau_2}}{\tilde{r}_{\loc, \sqrt{\tau_2}}\sqrt{\tau_1}}\right) \psi_{x_0} w_{(x_0, t_0)}\, d\cH^2_g\\
  + \Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big) \le \varepsilon.
\end{multline*}
Whenever $\rloc \le \frac{1}{2}\sqrt{\tau_1}$, we have $\sloc \le \trloc \le 1.1\,\rloc \le \sqrt{\tau_1}$, so both quotients inside the logarithms equal $\sqrt{\tau_2/\tau_1} \ge \sqrt{2}$. Hence
\begin{equation}\label{eq:drop-eps}
  \frac{\log 2}{2} \int_{\cM_{\reg, t_0 - \tau_2} \cap \{\rloc \le \frac{1}{2}\sqrt{\tau_1}\}} \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_0 - \tau_2)\, d\cH^2_g
  + \Big(\Thhat_{(x_0, t_0)}(2\tau_2) - \Thhat_{(x_0, t_0)}\big(\tfrac{1}{2}\tau_1\big)\Big) \le \varepsilon.
\end{equation}

\begin{claim}\label{clm:drop-pt}
There exist a dimensionless threshold $\varepsilon(A; \{\widetilde{K}_k\}) > 0$ and a dimensionless constant $c_{\mathrm{claim}}(A; \{\widetilde{K}_k\}) > 0$ setting $\tau_{\mathrm{claim}}(A; N^3, g) := c_{\mathrm{claim}}(A; \{\widetilde{K}_k\})\, r_0^2$ such that whenever $\varepsilon \le \varepsilon(A; \{\widetilde{K}_k\})$, $\tau_2 \le \tau_{\mathrm{claim}}(A)$, and $\cM_{t_0 - \tau_2} \cap B_g(x_0, 10\sqrt{\tau_2}) \neq \emptyset$, inequality~\eqref{eq:drop-eps} implies the existence of a point $x \in \cM_{t_0 - \tau_2} \cap B_g(x_0, 10\sqrt{\tau_2})$ with $\rloc(x, t_0 - \tau_2) \ge \frac{1}{2}\sqrt{\tau_1}$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:drop-pt}]
Argue by contradiction (after parabolic rescaling $(g_i, r_{0, i}) \mapsto (r_{0, i}^{-2} g_i, 1)$ to normalize $r_0 = 1$ with $K_{k, i} \le \widetilde{K}_k$ uniformly) with $\varepsilon_i \to 0$, $\tau_{2,i} \to 0$ (hence $\tau_{1,i} \le \frac{1}{2}\tau_{2,i} \to 0$), $\lambda_i := \tau_{2,i}/\tau_{1,i} \in [2, A]$, and points $p_i \in \cM_{i, t_{0,i} - \tau_{2,i}} \cap B_{g_i}(x_{0,i}, 10\sqrt{\tau_{2,i}})$. Rescale at $(x_{0,i}, t_{0,i})$ by $\tau_{1,i}^{-1/2}$ via geodesic normal coordinates $\Psi_i(y, \tilde{t}) := (\exp_{x_{0,i}}^{g_i}(\sqrt{\tau_{1,i}}\iota_i(y)),\, t_{0,i} + \tau_{1,i}\tilde{t})$. Since $\tau_{1,i} \to 0$, the rescaled metrics $\widehat{g}_i := \tau_{1,i}^{-1}(\exp_{x_{0,i}}^{g_i} \circ \sqrt{\tau_{1,i}}\iota_i)^* g_i$ converge in $C^\infty_\loc(\bR^3)$ to $g_\Eucl$, and $r_0/\sqrt{\tau_{1,i}} \to \infty$ so $\psi_{x_{0,i}} \circ \Psi_i \to 1$ on compact sets. Passing to a subsequence with $\lambda_i \to \lambda_\infty \in [2, A]$ and rescaled points $\hat{p}_i \to \hat{p}_\infty \in \overline{B(\vec 0, 10\sqrt{\lambda_\infty})}$, by Lemma~\ref{lem:brakke-compact}(a) the rescaled unit-regular Brakke flows $(\widehat{\mu}^i_{\tilde{t}})$ converge weakly on $(-2\lambda_\infty, -\frac{1}{2})$ to a Brakke flow $(\mu^\infty_{\tilde{t}})$ in flat $\bR^3$. By~\eqref{eq:drop-eps} and~\eqref{eq:theta-mon}, $\int_{-2\lambda_i}^{-1/2} \int_{B(\vec 0, R)} |\widehat{H}_i + \frac{y^\perp}{2|\tilde{t}|}|^2 \rho_{(\vec 0, 0)}\, d\widehat{\mu}^i_{\tilde{t}}\, d\tilde{t} \to 0$ for every $R > 0$. Hence by Lemma~\ref{lem:curved-213}(b) and~\cite[Lemma~2.17]{BK24}, there exist a smooth (possibly empty) connected shrinker $\Sigma \subset \bR^3$ and a constant $k \in \bN$ such that $d\mu^\infty_{\tilde{t}} = k\, d(\cH^2 \llcorner (\sqrt{-\tilde{t}}\Sigma))$ on $(-2\lambda_\infty, -\frac{1}{2})$.

On $[-1.5\lambda_\infty, -0.6] \subset (-2\lambda_\infty, -\frac{1}{2})$, the $L^2$-convergence $|\widehat{H}_i + \frac{y^\perp}{2|\tilde{t}|}| \to 0$ implies uniform integrability of $|\widehat{H}_i|^2$ in time on every compact spatial ball, so by Lemma~\ref{lem:brakke-exact} the maps $\tilde{t} \mapsto \int u\, d\widehat{\mu}^i_{\tilde{t}}$ are equicontinuous for every $u \in C_c^\infty(\bR^3)$. To verify $\Sigma \neq \emptyset$, note that unit-regularity at $(p_i, t_{0,i} - \tau_{2,i})$ gives $\Theta_{g_i}(\cM_i, (p_i, t_{0,i} - \tau_{2,i})) \ge 1$. Evaluating monotonicity~\eqref{eq:theta-mon} at $(p_i, t_{0,i} - \tau_{2,i})$ with backward shift $\sigma_i := \frac{1}{4}\tau_{1,i}$ (noting $t_{0,i} - \tau_{2,i} - \sigma_i > t_{0,i} - 2\tau_{2,i} \in I_i$ and $2\tau_{2,i} \ge 4\tau_{1,i} = 16\sigma_i$, so $\Thhat_{(x_{0,i}, t_{0,i})}(2\tau_{2,i}) \le A$ yields super-exponential tail decay $C_\mon \cA_{0,i} r_0^{-2} e^{-r_0^2/(25\sigma_i)} \le A e^{-15 r_0^2/(50\tau_{2,i})} \to 0$ as in~\eqref{eq:tail-decay}) gives $\Thtil_{(p_i, t_{0,i} - \tau_{2,i})}(\frac{1}{4}\tau_{1,i}) \ge 1 - o(1)$. Because $\Thhat(\cM_i) \le A$ yields uniform Gaussian tail decay outside $B_{g_i}(p_i, L\sqrt{\tau_{1,i}})$ as $L \to \infty$ (via Bishop--Gromov covering by $\sqrt{\tau_{1,i}}$-balls), and $-\lambda_i - \frac{1}{4} \to -\lambda_\infty - \frac{1}{4} \in [-1.125\lambda_\infty, -2.25] \subset [-1.5\lambda_\infty, -0.6]$ (using $\lambda_\infty \ge 2$), equicontinuity yields $\widehat{\mu}^i_{-\lambda_i - 1/4} \rightharpoonup \mu^\infty_{-\lambda_\infty - 1/4}$ and hence $\mu^\infty_{-\lambda_\infty - 1/4} \not\equiv 0$, proving $\Sigma \neq \emptyset$.

Evaluating equicontinuity at $\tilde{t}_i = -\lambda_i \to -\lambda_\infty$ also gives $\widehat{\mu}^i_{-\lambda_i} \rightharpoonup \mu^\infty_{-\lambda_\infty}$. Under the contradiction hypothesis ($\rloc < \frac{1}{2}\sqrt{\tau_{1,i}}$ everywhere on $\cM_{i, t_{0,i} - \tau_{2,i}} \cap B_{g_i}(x_{0,i}, 10\sqrt{\tau_{2,i}})$), the first term of~\eqref{eq:drop-eps} forces $\mu^\infty_{-\lambda_\infty}(B(\vec 0, 10\sqrt{\lambda_\infty})) = 0$, so $\Sigma \cap B(\vec 0, 10) = \emptyset$. However, every nonempty smooth self-shrinker $\Sigma \subset \bR^3$ meets $\overline{B(\vec 0, 2)} \subset B(\vec 0, 10)$: indeed, at a point $x_0 \in \Sigma$ minimizing $|x|^2$, we have $x_0^\top = 0$ and the shrinker equation $H_\Sigma(x_0) = -\frac{1}{2} x_0^\perp = -\frac{1}{2} x_0$ gives $0 \le \Delta_\Sigma(|x|^2)(x_0) = 4 + 2\langle x_0, H_\Sigma(x_0)\rangle = 4 - |x_0|^2$, forcing $|x_0| \le 2$, a contradiction.
\end{proof}

Fix $\varepsilon := \varepsilon(A) > 0$ from Claim~\ref{clm:drop-pt} (independent of $R$), which fixes $\alpha(A)$ and $C_3(A)$ and $D(A) := D(\varepsilon(A), A)$ from Proposition~\ref{prop:single-step}. We finish the proof of Proposition~\ref{prop:drop} by contradiction (again normalizing $r_0 = 1$ by parabolic rescaling $(g_i, r_{0, i}) \mapsto (r_{0, i}^{-2} g_i, 1)$ with $K_{k, i} \le \widetilde{K}_k$ uniformly) with $\delta_i \to 0$, $C_{4,i} \to \infty$, and $c_{\max, i} = \tau_{\max, i} \to 0$ (so $\tau_{1,i} < \tau_{2,i} \le \tau_{\max, i} \to 0$ with $\lambda_i = \tau_{2,i}/\tau_{1,i} \in [2, A]$). Suppose both Assertions~(a) and~(b) fail for every $i$. Comparing the reverse of~\eqref{eq:drop-fine} with~\eqref{eq:drop-coarse} cancels $-2K_0 A(\tau_{2,i} - \tau_{1,i})$ and $-\cE_\ann$ identically, yielding
\[
  C_{4,i}\Big(\Thhat_{(x_{0,i}, t_{0,i})}(2\tau_{2,i}) - \Thhat_{(x_{0,i}, t_{0,i})}\big(\tfrac{1}{2}\tau_{1,i}\big)\Big) \le C_3(A)
  \implies \Thhat_{(x_{0,i}, t_{0,i})}(2\tau_{2,i}) - \Thhat_{(x_{0,i}, t_{0,i})}\big(\tfrac{1}{2}\tau_{1,i}\big) \longrightarrow 0.
\]
Rescaling by $\tau_{1,i}^{-1/2}$ at $(x_{0,i}, t_{0,i})$ as in Claim~\ref{clm:drop-pt}, since $\tau_{1,i} \to 0$ we obtain $\widehat{g}_i \to g_\Eucl$ in $C^\infty_\loc(\bR^3)$ and weak convergence of a subsequence on $(-2\lambda_\infty, -\frac{1}{2})$ to a constant-multiplicity smooth shrinker $k\, d(\cH^2 \llcorner (\sqrt{-\tilde{t}}\Sigma))$ ($k \in \bN$), with equicontinuity $\widehat{\mu}^i_{\tilde{t}_i} \rightharpoonup \mu^\infty_{\tilde{t}_\infty}$ on $[-1.5\lambda_\infty, -0.6]$. Because Assertion~(b) fails, there exists $(x_i, t_i) \in \cM_i \cap (B_{g_i}(x_{0,i}, R\sqrt{\tau_{1,i}}) \times [t_{0,i} - \tau_{2,i}, t_{0,i} - \tau_{1,i}])$ with $\rloc(x_i, t_i) < \delta_i\sqrt{\tau_{1,i}}$; applying the exact same $\Theta \ge 1$ monotonicity argument at $(x_i, t_i)$ with backward shift $\sigma_i = \frac{1}{4}\tau_{1,i}$ (noting $\hat{t}_i - \frac{1}{4} \in [-\lambda_i - \frac{1}{4}, -1.25] \subset [-1.25\lambda_\infty, -1.1] \subset [-1.5\lambda_\infty, -0.6]$ for all large $i$, since $\lambda_\infty \ge 2$) forces $\Sigma \neq \emptyset$. Since every nonempty shrinker $\Sigma \subset \bR^3$ meets $\overline{B(\vec 0, 2)}$, $\sqrt{\lambda_\infty}\Sigma$ meets $\overline{B(\vec 0, 2\sqrt{\lambda_\infty})} \Subset B(\vec 0, 10\sqrt{\lambda_\infty})$, so $\widehat{\mu}^i_{-\lambda_i}(B(\vec 0, 10\sqrt{\lambda_i})) > 0$ for all large $i$, discharging $\cM_{i, t_{0,i} - \tau_{2,i}} \cap B_{g_i}(x_{0,i}, 10\sqrt{\tau_{2,i}}) \neq \emptyset$.

Therefore, for every large $i$, either Proposition~\ref{prop:single-step}(b) holds (giving a point in $B_{g_i}(x_{0,i}, D(A)\sqrt{\tau_{1,i}}) \times [t_{0,i} - \tau_{2,i}, t_{0,i} - \tau_{1,i}]$ with $\rloc \ge \delta'(\varepsilon(A), A)\sqrt{\tau_{1,i}}$), or Proposition~\ref{prop:single-step}(a) holds and hence Claim~\ref{clm:drop-pt} gives a point in $B_{g_i}(x_{0,i}, 10\sqrt{\tau_{2,i}}) \times \{t_{0,i} - \tau_{2,i}\}$ with $\rloc \ge \frac{1}{2}\sqrt{\tau_{1,i}}$. Passing to a subsequence yields a limit point $(y_\infty, \tilde{t}_\infty) \in \overline{B(\vec 0, \max\{D(A), 10\sqrt{A}\})} \times [-\lambda_\infty, -1]$ with uniformly positive lower bound on $\rloc^{\widehat{\cM}_i}$, forcing $k = 1$. By Lemma~\ref{lem:brakke-compact}(b) in $\widehat{g}_i \to g_\Eucl$, the convergence $\widehat{\cM}_i \to \bigcup_{\tilde{t}} (\sqrt{-\tilde{t}}\Sigma) \times \{\tilde{t}\}$ is smooth on compact subsets of $\bR^3 \times (-2\lambda_\infty, -\frac{1}{2})$, in particular on $\overline{B(\vec 0, R)} \times [-\lambda_\infty, -1]$. Thus $\inf_{\overline{B(\vec 0, R)} \times [-\lambda_i, -1]} \rloc^{\widehat{\cM}_i}$ stays uniformly bounded below, contradicting the failure of~\eqref{eq:drop-rloc} for $\delta_i \to 0$.

Finally, to ensure monotonicity and continuity in $A \ge 10^4$ (without breaking the coupling between $\alpha$ and the cutoff $\eta$), we evaluate the contradiction construction above at each integer $k \in \bZ_{\ge 10^4}$ (noting that any flow with $\Thhat(\cM) \le A$ and $\genus(\cM) \le A$ satisfies the same bounds with $k := \lceil A \rceil$, $2 \le \tau_2/\tau_1 \le A \le k$, and rescaling $(g, r_0) \mapsto (r_0^{-2} g, 1)$ makes all contradiction limits depend solely on $(k, R, \{\widetilde{K}_m\})$, so $\tau_{\max} = c_{\max} r_0^2$). We set $\alpha(A; \{\widetilde{K}_m\}) := \alpha_{\mathrm{raw}}(\lceil A \rceil; \{\widetilde{K}_m\})$ (left unsmoothed, matching the parameters $(\alpha(A), \lceil A \rceil, [t_a, t_b], \tau_{\min})$ passed into Lemma~\ref{lem:cutoff-eta}, so $\eta$ is literally the cutoff for integer $k = \lceil A \rceil$ with $\tau_{\max}(A, R) \le \tau_\capsub(\varepsilon(\lceil A \rceil), \lceil A \rceil)$). Crucially, in Lemma~\ref{lem:S-var} the curvature loss comes solely from $-2K_0 \int_{t_0-\tau_2}^{t_0-\tau_1} \int (1 - \eta)\tilde{w}\, d\cH^2_g\, dt \ge -2K_0 A(\tau_2 - \tau_1)$, which retains the \emph{actual} bound $\Thhat(\cM) \le A$ for every cutoff $\eta \in [0, 1]$ (regardless of $k = \lceil A \rceil$), and cancels identically in the subtraction leading to~\eqref{eq:drop-eps}; thus~\eqref{eq:drop-coarse}--\eqref{eq:drop-fine} hold with $-2K_0 A(\tau_2 - \tau_1)$ literally. Defining the monotone step-functions $f_{\mathrm{step}}(A) := \max_{10^4 \le j \le \lceil A \rceil} f_{\mathrm{raw}}(j)$ for each upper-bound quantity $f \in \{C_3, C_4, \delta^{-1}, c_{\max}^{-1}\}$ and replacing each $f_{\mathrm{step}}$ by its continuous nondecreasing majorant $\bar{f}(A) := \int_0^1 f_{\mathrm{step}}(A + s)\, ds + 1$ preserves~\eqref{eq:drop-coarse}--\eqref{eq:drop-rloc} strictly for the already-fixed $\alpha(A)$ and $\eta$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-log}}\label{subsec:proof-main-log}

\begin{proof}[Proof of Theorem~\ref{thm:main-log}]
Fix the global ceiling $A := \max\{A_0, \genus(\cM), 10^4\} < \infty$ non-circularly from~\eqref{eq:global-A} (depending continuously on $M_0$ in $C^2$, independently of $T$). Next, fix the universal covering radius $R \ge 200$ below (depending only on universal Bishop--Gromov constants, independently of $A$ and $\tau_{\max}$). With $A$ and $R$ both fixed, Proposition~\ref{prop:drop} fixes $\alpha(A) > 0$, $C_3(A) < \infty$, $\delta(A, R) > 0$, $C_4(A, R) < \infty$, and $\tau_{\max} := \tau_{\max}(A, R; N^3, g) \in (0, \frac{r_0^2}{16(R+100)^2}]$.

Fix any compact subinterval $[0, T'] \subset [0, T)$ (at the end we pass to $T' \nearrow T$ since every constant depends continuously on $T'$) and any $\tau_{\min} > 0$, and let $\eta = \eta_{\tau_{\min}}$ be the cutoff from Lemma~\ref{lem:cutoff-eta} on $\cM_{[0, T']}$ for parameters $(\alpha(A), \lceil A \rceil, [0, T'], \tau_{\min})$. For every $t_0 \in (0, T']$ and every $\tau \in (0, \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}]$ such that $t_0 - \tau$ is a regular time of $\cM$, define
\begin{equation}\label{eq:St0-def}
  S_{t_0}(\tau) := \inf_{x_0 \in N^3} \Big(S_{(x_0, t_0), \sqrt{\tau}}(\tau) - C_4(A, R)\,\big(\Thhat_{(x_0, t_0)}(\tfrac{1}{2}\tau) + \Thhat_{(x_0, t_0)}(\tau) + \Thhat_{(x_0, t_0)}(2\tau)\big)\Big) \le 0.
\end{equation}

\smallskip
\noindent\textbf{Step 1 (Measurability and a priori $L^1$ integrability of $S_{t_0}$).}
For each fixed regular $\tau$, the expression inside the infimum in~\eqref{eq:St0-def} is continuous in $x_0 \in N^3$; because $N^3$ is separable, the infimum over $x_0 \in N^3$ coincides with the infimum over a countable dense subset of $N^3$, so $\tau \mapsto S_{t_0}(\tau)$ is Lebesgue measurable. For every regular time $t = t_0 - \tau$ and every $x_0 \in N^3$, using~\eqref{eq:sloc-comp}, $0.9\,\rloc \le \trloc$, $-\log y \le \frac{1}{2} y^{-2}$ for $y \in (0, 1]$, and $\psi_{x_0} w_{(x_0, t_0)} \le \frac{e^{0.16}}{4\pi\tau}$ (as $16 K_0 \tau \le 16 K_0 r_0^2 \le 0.16$), we have
\begin{align*}
  0 \le -S_{(x_0, t_0), \sqrt{\tau}}(\tau)
  &\le \frac{e^{0.16}}{4\pi\tau} \int_{\cM_{\reg, t_0 - \tau}} \left(\log 4 + \frac{\tau}{2(0.9)^2 r_{\loc, \sqrt{\tau}}^2}\right) d\cH^2_g\\
  &\le \frac{C}{\tau}\cH^2_g(M_0) + C \int_{\cM_{\reg, t_0 - \tau}} \rloc^{-2}\, d\cH^2_g.
\end{align*}
Taking the supremum over $x_0 \in N^3$ and integrating over any $[s, 2s] \subset (0, \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}]$ gives
\begin{equation}\label{eq:St0-L1}
  \int_s^{2s} \big(-S_{t_0}(\tau)\big)\, d\tau
  \le 3 C_4 A s + C \cH^2_g(M_0)\log 2 + C \int_{t_0 - 2s}^{t_0 - s} \int_{\cM_{\reg, t}} \rloc^{-2}\, d\cH^2_g\, dt < \infty
\end{equation}
by Definition~\ref{def:almost-reg}(2) (since $\cM_{[0, T']}$ is compact).

\smallskip
\noindent\textbf{Step 2 (Pointwise covering bound on the annulus error $\cE_\ann$).}
Let $0 < \tau_1 < \tau_2 \le \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}$. For every $\tau \in [\tau_1, \tau_2]$ and every $q > 0$, $|\log(\min(q, a)/a)| = \max\{0, \log(a/q)\}$ is nondecreasing in $a$, so $\sqrt{\tau_1} \le \sqrt{\tau}$ yields pointwise on $\cM_{\reg, t_0 - \tau}$:
\[
  \left|(1 - \eta)\log\frac{s_{\loc, \sqrt{\tau_1}}}{\sqrt{\tau_1}} + \eta\log\frac{\tilde{r}_{\loc, \sqrt{\tau_1}}}{\sqrt{\tau_1}}\right|
  \le -\left((1 - \eta)\log\frac{s_{\loc, \sqrt{\tau}}}{\sqrt{\tau}} + \eta\log\frac{\tilde{r}_{\loc, \sqrt{\tau}}}{\sqrt{\tau}}\right).
\]
Cover $A_g(x_0, r_0/2, r_0)$ by $M \le C_B(r_0/\sqrt{\tau})^3$ geodesic balls $B_g(y_i, \sqrt{\tau})$ (using $\sqrt{\tau} \le r_0/4 < r_0/2$). On each $B_g(y_i, \sqrt{\tau})$, $\psi_{y_i} \equiv 1$ and $w_{(y_i, t_0)}(\cdot, t_0 - \tau) \ge \frac{e^{-1/4}}{4\pi\tau}$, so $1 \le 4\pi e^{1/4}\tau\,\psi_{y_i} w_{(y_i, t_0)}$. Summing over $i = 1, \dots, M$ and using $-S_{(y_i, t_0), \sqrt{\tau}}(\tau) \le -S_{t_0}(\tau)$ yields
\[
  \int_{\cM_{\reg, t_0 - \tau} \cap A_g(x_0, r_0/2, r_0)} \big|(1 - \eta)u_1 + \eta u_2\big|\, d\cH^2_g
  \le 4\pi e^{1/4} C_B r_0^3\,\tau^{-1/2}\big(-S_{t_0}(\tau)\big),
\]
and therefore
\begin{equation}\label{eq:Eann-bound}
  \cE_\ann(x_0, t_0; \tau_1, \tau_2, \sqrt{\tau_1}) \le \int_{\tau_1}^{\tau_2} \big(-S_{t_0}(\tau)\big)\,\varphi(\tau)\, d\tau,
  \qquad \varphi(\tau) := C''(r_0)\,\tau^{-5/2} e^{-r_0^2/(20\tau)},
\end{equation}
where $C''(r_0) := 4\pi e^{1/4} C_B r_0^3 C_\cut$.

\smallskip
\noindent\textbf{Step 3 (Two-case step inequality for $S_{t_0}$).}

\begin{claim}\label{clm:step-St0}
There exist a universal constant $R \ge 200$ (fixed once and for all before choosing $\tau_{\max}$) and a constant $C_5 = C_5(A) < \infty$ (independent of $\tau_{\min}$) such that for every $t_0 \in (0, T']$ and every $\tau_{\min} \le \tau_1 < \tau_2 \le \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}$ with $2 \le \tau_2/\tau_1 \le 3$ such that $t_0 - \tau_1$ and $t_0 - \tau_2$ are regular times, at least one of the following holds:
\begin{enumerate}[label=(\alph*)]
  \item $\displaystyle S_{t_0}(\tau_1) \ge S_{t_0}(\tau_2) - 2 K_0 A(\tau_2 - \tau_1) - \int_{\tau_1}^{\tau_2} \big(-S_{t_0}(\tau)\big)\,\varphi(\tau)\, d\tau$;
  \item $S_{t_0}(\tau_1) \ge -C_5(A)$.
\end{enumerate}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:step-St0}]
Consider points $x_0 \in N^3$ nearly attaining the infimum in~\eqref{eq:St0-def}:
\begin{equation}\label{eq:near-inf}
  S_{t_0}(\tau_1) + 1 \ge S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1) - C_4\big(\Thhat_{(x_0, t_0)}(\tfrac{1}{2}\tau_1) + \Thhat_{(x_0, t_0)}(\tau_1) + \Thhat_{(x_0, t_0)}(2\tau_1)\big).
\end{equation}

\emph{Subcase 1:} Every $x_0 \in N^3$ satisfying~\eqref{eq:near-inf} satisfies Proposition~\ref{prop:drop}(a). Since $2 \le \tau_2/\tau_1 \le 3$ gives $\tau_1 \le \frac{1}{2}\tau_2$ and $2\tau_1 \le \tau_2$, monotonicity of $\Thhat_{(x_0, t_0)}$ on $(0, 2\tau_2] \subset (0, \min\{t_0, r_0^2\}]$ together with~\eqref{eq:drop-fine} and~\eqref{eq:Eann-bound} yields for every such $x_0$:
\begin{align*}
  &S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1) - C_4\big(\Thhat_{(x_0, t_0)}(\tfrac{1}{2}\tau_1) + \Thhat_{(x_0, t_0)}(\tau_1) + \Thhat_{(x_0, t_0)}(2\tau_1)\big)\\
  &\qquad \ge S_{(x_0, t_0), \sqrt{\tau_2}}(\tau_2) - C_4\big(\Thhat_{(x_0, t_0)}(\tfrac{1}{2}\tau_2) + \Thhat_{(x_0, t_0)}(\tau_2) + \Thhat_{(x_0, t_0)}(2\tau_2)\big)\\
  &\qquad\qquad - 2 K_0 A(\tau_2 - \tau_1) - \int_{\tau_1}^{\tau_2} (-S_{t_0}(\tau))\,\varphi(\tau)\, d\tau\\
  &\qquad \ge S_{t_0}(\tau_2) - 2 K_0 A(\tau_2 - \tau_1) - \int_{\tau_1}^{\tau_2} (-S_{t_0}(\tau))\,\varphi(\tau)\, d\tau.
\end{align*}
Taking the infimum over all $x_0$ satisfying~\eqref{eq:near-inf} yields Assertion~(a).

\emph{Subcase 2:} Some $x_0 \in N^3$ satisfies both~\eqref{eq:near-inf} and Proposition~\ref{prop:drop}(b), so $\rloc(\cdot, t_0 - \tau_1) \ge \delta(A, R)\sqrt{\tau_1}$ on $B_g(x_0, R\sqrt{\tau_1})$. Setting $\tilde{\delta}(A, R) := \min\{\delta(A, R), 1\} \in (0, 1]$, on $B_g(x_0, R\sqrt{\tau_1})$~\eqref{eq:sloc-comp} gives $s_{\loc, \sqrt{\tau_1}} \ge \frac{0.9}{4}\tilde{\delta}(A, R)\sqrt{\tau_1}$, so the contribution of $B_g(x_0, R\sqrt{\tau_1})$ to $S_{(x_0, t_0), \sqrt{\tau_1}}(\tau_1)$ is at least $-A\log(5/\tilde{\delta}(A, R))$. Cover $B_g(x_0, r_0) \setminus B_g(x_0, R\sqrt{\tau_1})$ by balls $B_g(z_k, 100\sqrt{\tau_1})$ centered at a maximal $\sqrt{\tau_1}$-separated net $\{z_k\} \subset B_g(x_0, r_0) \setminus B_g(x_0, (R - 100)\sqrt{\tau_1})$. Since $100\sqrt{\tau_1} \le r_0/4 < r_0/2$, on each $B_g(z_k, 100\sqrt{\tau_1})$ we have $\psi_{z_k} \equiv 1$ and $w_{(z_k, t_0)}(\cdot, t_0 - \tau_1) \ge \frac{e^{-2500}}{4\pi\tau_1}$, while $\psi_{x_0} w_{(x_0, t_0)}(\cdot, t_0 - \tau_1) \le \frac{e^{2.16 + 100}}{4\pi\tau_1} e^{-d_g(z_k, x_0)/\sqrt{\tau_1}}$ (using $16 K_0 \tau_1 \le 0.16$ and $\frac{0.99}{4} u^2 - u \ge -2$). Hence on $B_g(z_k, 100\sqrt{\tau_1}) \cap B_g(x_0, r_0)$:
\[
  \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_0 - \tau_1) \le C_\cov\, e^{-d_g(z_k, x_0)/\sqrt{\tau_1}}\,\psi_{z_k}\, w_{(z_k, t_0)}(\cdot, t_0 - \tau_1),
\]
with universal $C_\cov := e^{2604}$. Summing over $k$ and using Bishop--Gromov shell counting ($\le C_B(m+2)^3$ net points per shell $[m\sqrt{\tau_1}, (m+1)\sqrt{\tau_1}]$), we fix $R \ge 200$ (depending only on universal $C_\cov, C_B$) so that
\[
  C_\cov \sum_k e^{-d_g(z_k, x_0)/\sqrt{\tau_1}} \le C_\cov C_B \sum_{m \ge \lfloor R - 100\rfloor} (m+2)^3 e^{-m} < \frac{1}{2}.
\]
Because $S_{(z_k, t_0), \sqrt{\tau_1}}(\tau_1) \ge S_{t_0}(\tau_1)$, summing the inside and outside contributions and combining with~\eqref{eq:near-inf} gives
\[
  S_{t_0}(\tau_1) + 1 + 3 C_4(A, R) A \ge -A\log\frac{5}{\tilde{\delta}(A, R)} + \frac{1}{2} S_{t_0}(\tau_1),
\]
whence $S_{t_0}(\tau_1) \ge -2(1 + 3 C_4(A, R) A + A\log(5/\tilde{\delta}(A, R))) =: -C_5(A)$.
\end{proof}

\smallskip
\noindent\textbf{Step 4 (Dyadically averaged absorption and pointwise regular-time chain).}
Define the nonnegative excess function $g(\tau) := \max\{0, -S_{t_0}(\tau) - C_5(A)\} \ge 0$ for regular $\tau \in (0, \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}]$, and for $s > 0$ define its dyadic average
\[
  E_g(s) := \frac{1}{s}\int_s^{2s} g(\tau)\, d\tau < \infty \qquad \text{(finite a priori by~\eqref{eq:St0-L1})}.
\]
Both cases~(a) and~(b) of Claim~\ref{clm:step-St0} imply the single pointwise inequality for every pair of regular times $\tau_{\min} \le \tau_1 < \tau_2 \le \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}$ with $2 \le \tau_2/\tau_1 \le 3$:
\begin{equation}\label{eq:g-step}
  g(\tau_1) \le g(\tau_2) + \int_{\tau_1}^{\tau_2} \big(g(\tau) + C_5(A)\big)\,\varphi(\tau)\, d\tau + 2 K_0 A(\tau_2 - \tau_1).
\end{equation}

Fix any $s \in [\tau_{\min}, \min\{\frac{1}{8} t_0, \frac{1}{8}\tau_{\max}\}]$. Since the set of singular times of $\cM$ has Lebesgue measure zero, for a.e.\ $\tau_1 \in [s, 2s]$ both $t_0 - \tau_1$ and $t_0 - 2\tau_1$ are regular times. Applying~\eqref{eq:g-step} with $\tau_2 = 2\tau_1$ and averaging over $\tau_1 \in [s, 2s]$ gives
\[
  E_g(s) \le E_g(2s) + \frac{1}{s}\int_s^{2s}\int_{\tau_1}^{2\tau_1} \big(g(\tau) + C_5\big)\,\varphi(\tau)\, d\tau\, d\tau_1 + 3 K_0 A s.
\]
Bounding the double integral via $[\tau_1, 2\tau_1] \subset [s, 4s] = [s, 2s] \cup [2s, 4s]$ and defining
\[
  \varepsilon(s) := C_{\mathrm{ann}}\left(\frac{r_0^2}{s}\right)^{3/2} e^{-r_0^2/(80s)} \ge s\sup_{\tau \in [s, 4s]} \varphi(\tau),
  \qquad C_{\mathrm{ann}} := 4\pi e^{1/4} C_B C_\cut,
\]
(a purely dimensionless function of $r_0^2/s$, strictly increasing in $s$ on $(0, r_0^2/120]$) yields
\[
  \frac{1}{s}\int_s^{2s}\int_{\tau_1}^{2\tau_1} (g(\tau) + C_5)\,\varphi(\tau)\, d\tau\, d\tau_1
  \le \varepsilon(s)\big(E_g(s) + 2 E_g(2s) + 3 C_5\big).
\]
Choose and fix a universal constant $c_{\mathrm{abs}} \in (0, \frac{1}{120}]$ small enough that $\sum_{k=0}^\infty C_{\mathrm{ann}}(2^k/c_{\mathrm{abs}})^{3/2}\allowbreak e^{-2^k/(80 c_{\mathrm{abs}})} \le \frac{1}{10}$, and set $s_\abs := c_{\mathrm{abs}}\, r_0^2$. Then for every $s_0 \in (0, \min\{\frac{1}{8} t_0, \frac{1}{8}\tau_{\max}, s_\abs\}]$ and every $s \in [\tau_{\min}, s_0]$, we have $\varepsilon(s) \le \frac{1}{10}$, so rearranging $(1 - \varepsilon(s))E_g(s) \le (1 + 2\varepsilon(s))E_g(2s) + 3 C_5 \varepsilon(s) + 3 K_0 A s$ gives
\[
  E_g(s) \le e^{4\varepsilon(s)} E_g(2s) + 4 C_5 \varepsilon(s) + 4 K_0 A s.
\]
Iterating along $s_k = 2^{-k} s_0$ for all $k \ge 1$ with $s_k \ge \tau_{\min}$ (using term-by-term monotonicity $\varepsilon(2^{-k} s_0) \le \varepsilon(2^{-k} s_\abs)$, $\prod_{j=1}^\infty e^{4\varepsilon(s_j)} \le e^{0.4} < 2$, $\sum_{j=1}^\infty \varepsilon(s_j) \le \frac{1}{10}$, and $\sum_{j=1}^\infty s_j = s_0$) yields for every $k \ge 0$ with $2^{-k} s_0 \ge \tau_{\min}$:
\[
  E_g(2^{-k} s_0) \le 2 E_g(s_0) + C_5(A) + 8 K_0 A s_0 \le 2 M_0(s_0) + C_5(A) + 8 K_0 A s_0 =: \overline{E}(s_0),
\]
where $M_0(s_0) := \sup\{g(\tau') : \tau' \in [s_0/2, 2s_0],\; t_0 - \tau' \text{ regular}\}$.

To recover a pointwise bound at every regular $\tau_* \in [2\tau_{\min}, 2s_0]$, note that if $\tau_* \in [s_0/2, 2s_0]$ then $g(\tau_*) \le M_0(s_0)$ trivially. Otherwise $\tau_* \in [2\tau_{\min}, s_0/2)$. Construct inductively a finite sequence of regular times $\tau_* = \sigma_0 < \sigma_1 < \dots < \sigma_m$ such that $\sigma_{j+1} \in [2.1\sigma_j, 2.2\sigma_j]$ until the first index $j$ with $\sigma_j \ge s_0/4$; if $\sigma_j \in [s_0/2, 0.55 s_0]$ set $m := j$, and if $\sigma_j \in [s_0/4, s_0/2)$ choose one final regular time $\sigma_{j+1} \in [2\sigma_j, 3\sigma_j] \subset [s_0/2, 2s_0]$ and set $m := j + 1$. (Such regular times exist at every step because regular times have full Lebesgue measure.) In all cases $\sigma_{j+1}/\sigma_j \in [2, 3]$ for $0 \le j < m$, $\sigma_m \in [s_0/2, 2s_0]$ with $g(\sigma_m) \le M_0(s_0)$, and telescoping~\eqref{eq:g-step} over $j = 0, \dots, m - 1$ yields
\[
  g(\tau_*) \le g(\sigma_m) + \int_{\tau_*}^{\sigma_m} \big(g(\tau) + C_5(A)\big)\,\varphi(\tau)\, d\tau + 2 K_0 A(\sigma_m - \tau_*).
\]
Covering $[\tau_*, \sigma_m] \subset [\tau_*, 2s_0]$ by those dyadic intervals $[2^{-k} s_0, 2^{-k+1} s_0]$ ($k \ge 0$) with $2^{-k+1} s_0 \ge \tau_*$ (hence $2^{-k} s_0 \ge \frac{1}{2}\tau_* \ge \tau_{\min}$), on each of which $E_g(2^{-k} s_0) \le \overline{E}(s_0)$, gives
\[
  \int_{\tau_*}^{\sigma_m} (g(\tau) + C_5)\,\varphi(\tau)\, d\tau
  \le \sum_{k=0}^\infty \varepsilon(2^{-k} s_0)\big(\overline{E}(s_0) + C_5\big)
  \le \frac{1}{10}\big(\overline{E}(s_0) + C_5\big),
\]
whence $g(\tau_*) \le 2 M_0(s_0) + C_5(A) + 5 K_0 A s_0$. Recalling $-S_{t_0}(\tau_*) \le g(\tau_*) + C_5(A)$ and $M_0(s_0) \le \sup_{\tau' \in [s_0/2, 2s_0]\text{ reg}} (-S_{t_0}(\tau'))$, we establish for every $t_0 \in (0, T']$, every $s_0 \in (0, \min\{\frac{1}{8} t_0, \frac{1}{8}\tau_{\max}, s_\abs\}]$, and every regular $\tau_* \in [2\tau_{\min}, 2s_0]$:
\begin{equation}\label{eq:dyadic-rec}
  S_{t_0}(\tau_*) \ge 2 \inf_{\substack{\tau' \in [s_0/2,\, 2s_0] \\ t_0 - \tau' \text{ regular}}} S_{t_0}(\tau') - 2 C_5(A) - 5 K_0 A s_0.
\end{equation}

\smallskip
\noindent\textbf{Step 5 (Macroscopic time-stepping and finite-step induction from $0$ to $T'$).}

\begin{claim}\label{clm:time-shift}
There is a universal constant $C'_B < \infty$ (depending only on the universal Bishop--Gromov constant $C_B$, completely independent of $r_0$ and $(N^3, g)$) such that whenever $0 < t^* < t_0 \le t_1 \le T'$ with $t^*$ a regular time and $\tau_0 := t_0 - t^* \le \tau_1 := t_1 - t^* \le \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}, \frac{r_0^2}{16}\}$, we have
\begin{equation}\label{eq:time-shift}
  S_{t_1}(\tau_1) \ge C'_B\,\frac{\tau_1}{\tau_0}\, S_{t_0}(\tau_0) - \frac{A}{2}\log\frac{\tau_1}{\tau_0} - 3 C_4(A, R) A.
\end{equation}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:time-shift}]
Fix any $x_1 \in N^3$, and choose a maximal $\sqrt{\tau_0}$-separated net $\{y_i\} \subset B_g(x_1, r_0)$ so that $\{B_g(y_i, \sqrt{\tau_0})\}$ covers $B_g(x_1, r_0)$ while $\{B_g(y_i, \frac{1}{2}\sqrt{\tau_0})\}$ are pairwise disjoint. By Bishop--Gromov comparison on $B_g(x_1, 2r_0)$, at most $C_B(m + 2)^3$ net points lie in the shell $m\sqrt{\tau_0} \le d_g(y_i, x_1) < (m + 1)\sqrt{\tau_0}$ ($m \ge 0$). Since $\sqrt{\tau_0} \le r_0/4 < r_0/2$, on each $B_g(y_i, \sqrt{\tau_0}) \cap B_g(x_1, r_0)$ we have $\psi_{y_i} \equiv 1$ and $w_{(y_i, t_0)}(\cdot, t^*) \ge \frac{e^{-1/4}}{4\pi\tau_0}$, whereas $d_g(x, x_1) \ge (m - 1)_+ \sqrt{\tau_0}$ (with $f(r) = r^2 - K_0 r^4 \ge 0.99\, r^2$ on $B_g(x_1, r_0)$ and $16 K_0 \tau_1 \le 0.16$) gives
\[
  \psi_{x_1}(x)\, w_{(x_1, t_1)}(x, t^*)
  \le \frac{e^{0.16}}{4\pi\tau_1}\, e^{-0.99(m - 1)_+^2 \tau_0/(4\tau_1)}
  \le e^{0.41}\,\frac{\tau_0}{\tau_1}\, e^{-(m - 1)_+^2 \tau_0/(5\tau_1)}\,\psi_{y_i}(x)\, w_{(y_i, t_0)}(x, t^*).
\]
Setting $\lambda := \tau_1/\tau_0 \ge 1$ and summing over all shells $m \ge 0$ (comparing $\sum_{k=1}^\infty k^3 e^{-k^2/(5\lambda)}$ with $\int_0^\infty x^3 e^{-x^2/(5\lambda)}\, dx = \frac{25}{2}\lambda^2$ plus its single peak height $\le 10\lambda^{3/2} \le 10\lambda^2$) yields
\begin{equation}\label{eq:shell-sum}
  e^{0.41}\,\frac{\tau_0}{\tau_1}\sum_{i} e^{-(m_i - 1)_+^2 \tau_0/(5\tau_1)}
  \le e^{0.41} C_B\,\frac{1}{\lambda}\sum_{m=0}^\infty (m + 2)^3 e^{-(m - 1)_+^2/(5\lambda)}
  \le C'_B\,\lambda = C'_B\,\frac{\tau_1}{\tau_0},
\end{equation}
with a purely universal constant $C'_B < \infty$ completely independent of $r_0$. Moreover, for every $q > 0$, $\log\frac{\min(q, \sqrt{\tau_1})}{\sqrt{\tau_1}} \ge \log\frac{\min(q, \sqrt{\tau_0})}{\sqrt{\tau_0}} - \frac{1}{2}\log\frac{\tau_1}{\tau_0}$. Integrating over $\cM_{\reg, t^*} \cap B_g(x_1, r_0)$, summing over $i$ via~\eqref{eq:shell-sum}, using $S_{(y_i, t_0), \sqrt{\tau_0}}(\tau_0) \ge S_{t_0}(\tau_0)$ and $\Thhat_{(x_1, t_1)}(\tau_1) \le A$, subtracting $3 C_4 A$, and taking the infimum over $x_1 \in N^3$ yields~\eqref{eq:time-shift}.
\end{proof}

Because $M_0 \subset N^3$ is a smooth closed embedded surface and $\cM \subset N^3 \times [0, T)$ is a bounded almost-regular flow starting from $M_0$, by standard short-time smooth existence and continuous dependence of classical mean curvature flow on initial data in $C^2$ (via parabolic graphical estimates over a fixed reference surface in bounded-geometry $(N^3, g)$, applied componentwise when $M_0$ is disconnected with positive separation between distinct components preserved on $[0, 2\theta_0(M_0)]$), there exist $\theta_0(M_0; N^3, g) > 0$ and $c_0(M_0; N^3, g) > 0$ depending continuously on $M_0$ in $C^2$ (and independently of $T$, with $\theta_0^{-1}, c_0^{-1}$ nondecreasing in $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$) such that every surface $M'_0$ in a $C^2$-neighborhood of $M_0$ has a classical smooth mean curvature flow on $[0, 2\theta_0(M_0)]$ with uniform $|A_g| \le (100 c_0(M_0))^{-1}$ and positive tubular reach $\ge 4 c_0(M_0)$ (choosing $c_0(M_0) \le \min\{r_0, \sqrt{\theta_0(M_0)}\}$, so the forward cylinder $[t, t + r^2] \subset [0, 2\theta_0(M_0)]$ remains inside the smooth existence window whenever $t < \theta_0(M_0)$ and $r \le c_0(M_0)$). By unit-regularity and weak-set-flow avoidance~\cite{Ilm94, Whi05, SW20, Whi21}, $\cM$ coincides with this unique classical smooth flow on $[0, \min\{2\theta_0(M_0), T\})$ and satisfies $\rloc(x, t) \ge \min\{c_0(M_0), \sqrt{T - t}\}$ everywhere on $\cM_{[0, \min\{\theta_0(M_0), T\})}$ (the $\sqrt{T - t}$ cap arising from Definition~\ref{def:rloc}(1)).

\emph{Short-horizon case $T \le \theta_0(M_0)$:} For every $x_0 \in N^3$, $t_0 \in (0, T]$, and $t \in [0, t_0)$, we have $T - t \ge t_0 - t$, hence $\rloc(\cdot, t)/\sqrt{t_0 - t} \ge \min\{c_0(M_0)/\sqrt{T}, 1\}$, and therefore
\begin{align*}
  \int_{\cM_{\reg, t}} \left(\log\frac{\rloc(\cdot, t)}{\sqrt{t_0 - t}}\right)_- \psi_{x_0} w_{(x_0, t_0)}(\cdot, t)\, d\cH^2_g
  &\ge -\log\!\left(1 + \frac{\sqrt{T}}{c_0(M_0)}\right) \max\!\left\{A,\; \frac{e^{16 K_0 T}}{4\pi r_0^2}\cH^2_g(M_0)\right\} \\
  &=: -C_{\mathrm{short}}(M_0, T, A),
\end{align*}
proving~\eqref{eq:main-log} directly without induction. Note that $C_{\mathrm{short}}(M_0, T, A) > 0$ is well-defined, nondecreasing, and continuous for all $T \in (0, \infty)$ and $M_0$ in $C^2$, and nondecreasing in $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$.

\emph{General case $T > \theta_0(M_0)$:} Put $\theta(M_0) := \frac{1}{2}\theta_0(M_0) < T$ and $\tilde{c}_0(M_0) := \min\{c_0(M_0),\allowbreak \sqrt{\theta_0(M_0)/2}\} > 0$. Then $[0, \theta(M_0)] \subset [0, T)$ and $\rloc(\cdot, t) \ge \tilde{c}_0(M_0)$ everywhere on $\cM_{[0, \theta(M_0)]}$ (since $T - t \ge \frac{1}{2}\theta_0(M_0)$ there). Taking $T' \in (\theta(M_0), T)$ above, for all $t_0 \in (0, \theta(M_0)]$ and all regular $\tau \in (0, \min\{\frac{1}{2} t_0, \frac{1}{2}\tau_{\max}\}]$ we have $\sqrt{\tau} \le \sqrt{T}$ and hence
\[
  S_{t_0}(\tau) \ge -A\log\!\left(5 + \frac{5\sqrt{T}}{\tilde{c}_0(M_0)}\right) - 3 C_4(A, R) A =: -C_8(M_0, T, A)
\]
(noting that $\tilde{c}_0(M_0)^{-1} = \max\{c_0(M_0)^{-1}, \sqrt{2}\,\theta_0(M_0)^{-1/2}\}$ is manifestly continuous in $M_0$ in $C^2$ and nondecreasing in $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$, so $C_8(M_0, T, A)$ is continuous and nondecreasing in $T$ and in $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$).

Set
\[
  \Delta := \frac{1}{4}\min\!\Big\{\theta(M_0),\; \tau_{\max}(A, R),\; 8 s_\abs,\; \frac{r_0^2}{16}\Big\} > 0,
  \qquad s_0 := \frac{1}{8}\Delta, \qquad \Delta_\step := \frac{1}{32}\Delta.
\]
Note that $\tau_{\max}(A, R) = c_{\max}(A, R; \{\widetilde{K}_k\}) r_0^2$ and $s_\abs = c_{\mathrm{abs}} r_0^2$, so $\Delta^{-1}$ is continuous in $M_0$ (in $C^2$) and nondecreasing in $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$. Fix any target regular time $t_* \in [0, T')$ and any $t_0 \in (t_*, T']$, and choose $\tau_{\min} := \frac{1}{10}\min\{t_0 - t_*,\, \Delta_\step\} > 0$ for the cutoff $\eta = \eta_{\tau_{\min}}$ above. Set $N_{\mathrm{steps}} := \max\{32, \lceil 32 T / \Delta\rceil\} < \infty$. We prove by induction on $m = 32, 33, \dots, N_{\mathrm{steps}}$ that there exist constants $B_m = B_m(M_0, A, m; N^3, g) < \infty$ (independent of $\tau_{\min}$ and $T'$, depending continuously on $M_0$ in $C^2$) such that
\begin{equation}\label{eq:Pm}
  S_{t_1}(\tau) \ge -B_m
  \qquad \text{for all } t_1 \in (0, \min\{m\Delta_\step, T'\}] \text{ and all regular } \tau \in \big[2\tau_{\min},\; \min\{\tfrac{1}{2} t_1,\, \tfrac{1}{4}\Delta\}\big].
\end{equation}
\begin{itemize}
  \item \emph{Base case $m = 32$:} Since $32\Delta_\step = \Delta \le \frac{1}{4}\theta(M_0) < \theta(M_0)$, short-time control gives $B_{32} := C_8(M_0, T, A)$.
  \item \emph{Inductive step $m \implies m + 1$ ($m \ge 32$):} Let $t_1 \in (m\Delta_\step, \min\{(m+1)\Delta_\step, T'\}]$, and set $\bar{t}_0 := m\Delta_\step \ge \Delta$. Then $t_1 > \bar{t}_0 \ge \Delta$ implies $s_0 = \frac{1}{8}\Delta < \frac{1}{8} t_1$ and $\frac{1}{2}\bar{t}_0 \ge \frac{1}{2}\Delta > \frac{1}{4}\Delta$, so $s_0 \le \min\{\frac{1}{8} t_1, \frac{1}{8}\tau_{\max}, s_\abs\}$. For every regular $\tau' \in [s_0/2, 2s_0] = [\frac{1}{16}\Delta, \frac{1}{4}\Delta]$, setting $t^* := t_1 - \tau'$ gives
  \[
    \tau_0 := \bar{t}_0 - t^* = \tau' - (t_1 - m\Delta_\step) \in \big[\tfrac{1}{32}\Delta,\, \tfrac{1}{4}\Delta\big] \subset \big[2\tau_{\min},\; \min\{\tfrac{1}{2}\bar{t}_0,\, \tfrac{1}{4}\Delta\}\big],
  \]
  and in particular $\tau'/\tau_0 \le \frac{\Delta/4}{\Delta/32} = 8$. Hence~\eqref{eq:Pm} yields $S_{\bar{t}_0}(\tau_0) \ge -B_m$, and Claim~\ref{clm:time-shift} gives
  \[
    S_{t_1}(\tau') \ge -8 C'_B\, B_m - \frac{A}{2}\log 8 - 3 C_4 A =: -\widetilde{B}_m.
  \]
  Substituting this into~\eqref{eq:dyadic-rec} (and noting $K_0 s_0 \le \frac{1}{512} K_0 r_0^2 \le 10^{-4}$) yields for every regular $\tau \in [2\tau_{\min}, 2s_0] = [2\tau_{\min}, \min\{\frac{1}{2} t_1, \frac{1}{4}\Delta\}]$:
  \[
    S_{t_1}(\tau) \ge -2\widetilde{B}_m - 2 C_5(A) - 5 K_0 A s_0 =: -B_{m+1}.
  \]
\end{itemize}
After $N_{\mathrm{steps}}$ steps, $S_{t_0}(\tau) \ge -B_{N_{\mathrm{steps}}}$ for all $t_0 \in (0, T']$ and all regular $\tau \in [2\tau_{\min}, \min\{\frac{1}{2} t_0, \frac{1}{4}\Delta\}]$, where $B_{N_{\mathrm{steps}}}$ is independent of $\tau_{\min}$ and $T'$. Here the recurrence obeys the linear upper bound $B_{m+1} \le \Lambda_0 B_m + \Lambda_1$ with universal multiplicative factor $\Lambda_0 := 16 C'_B > 1$ (completely independent of $r_0$) and $\Lambda_1 := A\log 8 + 6 C_4(A, R) A + 2 C_5(A) + A$. Because $C_4(A, R), C_5(A), c_{\max}(A, R)^{-1}$ are continuous nondecreasing functions of $A \ge 10^4$ and nondecreasing in $\{\widetilde{K}_k\}$ (Proposition~\ref{prop:drop}), while $A_0(M_0), \theta_0(M_0)^{-1}, c_0(M_0)^{-1}, \Delta^{-1}$ depend continuously on $M_0$ in $C^2$ and monotonically on $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$ (independently of $T$), the continuous nondecreasing positive upper envelope $B_{\mathrm{env}}(M_0, T, A) := \Lambda_0^{33 + 32 T/\Delta}(B_{32} + \Lambda_1/(\Lambda_0 - 1)) > 0$ dominates $B_{N_{\mathrm{steps}}}$ for all $T > \theta_0(M_0)$ while remaining well-defined, positive, nondecreasing, and continuous for all $T \in (0, \infty)$ and nondecreasing in $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\})$.

\smallskip
\noindent\textbf{Step 6 (Removing $\eta$, covering macroscopic $\tau$, and passing to singular times).}
By~\eqref{eq:sloc-comp} and Lemma~\ref{lem:trloc}(a), pointwise everywhere on $\cM_\reg$ we have $\rloc \ge \frac{1}{1.1}\trloc \ge \frac{1}{2}\sloc$, so for every $a > 0$,
\[
  \left(\log\frac{\rloc}{a}\right)_- = \log\frac{r_{\loc, a}}{a}
  \ge \left((1 - \eta)\log\frac{s_{\loc, a}}{a} + \eta\log\frac{\tilde{r}_{\loc, a}}{a}\right) - \log 2.
\]
For our fixed regular time $t_* \in [0, T')$ and $t_0 \in (t_*, T']$ with $\tau := t_0 - t_*$, set $M_{\mathrm{wt}}(T) := \max\{A,\, \frac{e^{16 K_0 T}}{4\pi r_0^2}\cH^2_g(M_0)\}$ (which bounds $\int_{\cM_{\reg, t_*}} \psi_{x_0} w_{(x_0, t_0)}(\cdot, t_*)\, d\cH^2_g$ for all $\tau \in (0, T]$):
\begin{itemize}
  \item If $\tau \le \min\{\frac{1}{2} t_0, \frac{1}{4}\Delta\}$ (note $\tau \ge 10\tau_{\min} > 2\tau_{\min}$): for every $x_0 \in N^3$,
  \[
    \int_{\cM_{\reg, t_*}} \left(\log\frac{\rloc(\cdot, t_*)}{\sqrt{\tau}}\right)_- \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_*)\, d\cH^2_g
    \ge S_{t_0}(\tau) - A\log 2 \ge -B_{\mathrm{env}} - A\log 2.
  \]
  \item If $\tau > \min\{\frac{1}{2} t_0, \frac{1}{4}\Delta\}$ and $t_* < \Delta$ (note $\Delta < \theta(M_0)$): then $\rloc(\cdot, t_*) \ge \tilde{c}_0(M_0)$ everywhere on $\cM_{t_*}$, giving the direct lower bound $-M_{\mathrm{wt}}(T)\log(1 + \sqrt{T}/\tilde{c}_0(M_0))$.
  \item If $\tau > \min\{\frac{1}{2} t_0, \frac{1}{4}\Delta\}$ and $t_* \ge \Delta$: then $t_0 > t_* \ge \Delta$ implies $\frac{1}{2} t_0 > \frac{1}{4}\Delta$, so $\tau > \frac{1}{4}\Delta$. Set $\tilde{t}_0 := t_* + \frac{1}{4}\Delta < t_0 \le T'$ and $\tilde{\tau} := \frac{1}{4}\Delta \le \min\{\frac{1}{2}\tilde{t}_0, \frac{1}{4}\Delta\}$. Applying the identical $r_0$-independent shell-by-shell Gaussian net covering~\eqref{eq:shell-sum} of Claim~\ref{clm:time-shift} on $B_g(x_0, r_0)$ at scale $\sqrt{\tilde{\tau}}$ (with $e^{16 K_0 T}$ in place of $e^{0.16}$ and $\lambda = \tau/\tilde{\tau} \le 4T/\Delta < 1 + 4T/\Delta$), together with the elementary inequality $\left(\log\frac{\rloc}{\sqrt{\tau}}\right)_- \ge \left(\log\frac{\rloc}{\sqrt{\tilde{\tau}}}\right)_- - \frac{1}{2}\log\!\left(1 + \frac{4T}{\Delta}\right)$ (noting $\log(1 + 4T/\Delta) > 0$ for all $T > 0$), yields
  \begin{align*}
    &\int_{\cM_{\reg, t_*}} \left(\log\frac{\rloc(\cdot, t_*)}{\sqrt{\tau}}\right)_- \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_*)\, d\cH^2_g\\
    &\qquad \ge -C'_B e^{16 K_0 T}\!\left(1 + \frac{4T}{\Delta}\right)\!\big(B_{\mathrm{env}} + A\log 2\big) - \frac{1}{2} M_{\mathrm{wt}}(T)\log\!\left(1 + \frac{4T}{\Delta}\right).
  \end{align*}
\end{itemize}
Define the strictly positive, nondecreasing, continuous long-horizon envelope
\begin{align*}
  C_{\mathrm{long}}(M_0, T, A)
  &:= C'_B e^{16 K_0 T}\!\left(1 + \frac{4T}{\Delta}\right)\!\big(B_{\mathrm{env}}(M_0, T, A) + A\log 2\big) \\
  &\quad + M_{\mathrm{wt}}(T)\!\left(\log\!\left(1 + \frac{\sqrt{T}}{\tilde{c}_0(M_0)}\right) + \frac{1}{2}\log\!\left(1 + \frac{4T}{\Delta}\right)\right) > 0,
\end{align*}
which dominates all three cases above for all $T > \theta_0(M_0)$ and remains positive, continuous, and nondecreasing for all $T \in (0, \infty)$ (with $K_0 T = \widetilde{K}_0\, T/r_0^2$ nondecreasing in $(r_0^{-1}, \widetilde{K}_0)$!). Taking $C(M_0, T, \genus(\cM); N^3, g) := C_{\mathrm{short}}(M_0, T, A) + C_{\mathrm{long}}(M_0, T, A) \ge \max\{C_{\mathrm{short}}, C_{\mathrm{long}}\}$ yields a single constant valid across both horizon regimes $T \le \theta_0(M_0)$ and $T > \theta_0(M_0)$ that depends continuously on $M_0$ in $C^2$, continuously on $T \in (0, \infty)$, and monotonically on $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{\widetilde{K}_k\}_{k \ge 0})$. Since $t_*$ was an arbitrary regular time and $T' < T$ was arbitrary,~\eqref{eq:main-log} holds for all $x_0 \in N^3$, all $t_0 \in (0, T)$, and all regular times $t \in [0, t_0)$ with this constant $C$; for $t_0 = T$ and any fixed regular $t \in [0, T)$, sending $t'_0 \uparrow T$ passes~\eqref{eq:main-log} to $t_0 = T$ by dominated convergence (since $w_{(x_0, t'_0)}(\cdot, t) \to w_{(x_0, T)}(\cdot, t)$ uniformly on $B_g(x_0, r_0)$).

Finally, let $t \in (0, t_0)$ be an arbitrary (possibly singular) time, and choose a sequence of regular times $t_k \to t$ in $(0, t_0)$. By Lemma~\ref{lem:rloc-lip}, $\rloc : N^3 \times (0, T) \to [0, r_0]$ is continuous everywhere (vanishing continuously on $\cM_\sing$). Hence for every truncation level $L > 0$,
\[
  F_L(x, s) := \max\!\left\{-L,\; \left(\log\frac{\rloc(x, s)}{\sqrt{t_0 - s}}\right)_-\right\}\,\psi_{x_0}(x)\, w_{(x_0, t_0)}(x, s)
\]
is continuous and compactly supported on $N^3 \times [t/2, (t + t_0)/2]$. By Lemma~\ref{lem:brakke-exact} together with the uniform mass bound $\mu_s(N^3) \le \cH^2_g(M_0)$ and density of $C_c^2(N^3)$ in $C_c^0(N^3)$, we have weak continuity $\mu_{t_k} = \cH^2_g \llcorner \cM_{\reg, t_k} \rightharpoonup \mu_t = \cH^2_g \llcorner \cM_{\reg, t}$ against $C_c^0$ test functions, yielding
\[
  \int_{\cM_{\reg, t}} F_L(\cdot, t)\, d\cH^2_g = \lim_{k \to \infty} \int_{\cM_{\reg, t_k}} F_L(\cdot, t_k)\, d\cH^2_g \ge -C.
\]
Letting $L \to \infty$ via the Monotone Convergence Theorem yields~\eqref{eq:main-log} at every $t \in [0, t_0)$.
\end{proof}

\subsection{Parabolic Rescaling Invariance}\label{subsec:rescale-inv}

\begin{corollary}[Rescaling invariance of Theorems~\ref{thm:main-log} and~\ref{thm:integral-rloc}(1)]\label{cor:rescale-inv}
Let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be as in Theorem~\ref{thm:main-log}, and let $\cM^i$ be a parabolic blow-up sequence centered at $(x_i, t_i) \in N^3 \times [0, T]$ with scale factors $\lambda_i \to \infty$ (endowing $N^3$ with the rescaled metrics $g_i := \lambda_i^2 g$, geometry scales $r_{0,i} := \lambda_i r_0 \to \infty$, curvature bounds $K_{k,i} := \lambda_i^{-2-k} K_k \to 0$, strictly invariant dimensionless ratios $\widetilde{K}_{k, i} := K_{k, i} r_{0, i}^{2+k} = \widetilde{K}_k$, and rescaled local scales $\rloc^{\cM^i} = \lambda_i \rloc^{\cM} \in [0, \lambda_i r_0]$). Then:
\begin{enumerate}
  \item For all $x_0 \in N^3$, all $t_0 \le \lambda_i^2(T - t_i)$, and all $t \in [-\lambda_i^2 t_i, t_0)$, the rescaled form of~\eqref{eq:main-log} holds with the \emph{same} constant $C = C(M_0, T, \genus(\cM); N^3, g)$:
  \[
    \int_{\cM^i_{\reg, t}} \left(\log\frac{\rloc^{\cM^i}(\cdot, t)}{\sqrt{t_0 - t}}\right)_- \psi_{x_0}^{(i)}\, w_{(x_0, t_0)}^{(i)}(\cdot, t)\, d\cH^2_{g_i} \ge -C,
  \]
  where $\psi_{x_0}^{(i)}(x) := \phi(d_{g_i}(x, x_0)/(\lambda_i r_0))^4$ and $w_{(x_0, t_0)}^{(i)}(x, t) := \frac{1}{4\pi(t_0 - t)}\exp(-\frac{d_{g_i}(x, x_0)^2 - K_{0,i} d_{g_i}(x, x_0)^4}{4(t_0 - t)} + 16 K_{0,i}(t_0 - t))$.
  \item By Proposition~\ref{prop:mono}(2), $\Thhat^{(i)}_{(x_0, \lambda_i^2(t_0 - t_i))}(\lambda_i^2 \tau) = \Thhat_{(x_0, t_0)}(\tau)$ identically, so $\Thhat^{(i)}(\cM^i) = \Thhat(\cM) \le A$, and Theorem~\ref{thm:integral-rloc}(1) holds on $(\cM^i, g_i)$ for all $0 < \tau_1 < \tau_2 \le \frac{1}{2}\tau_0 \le \frac{1}{2}\tau_\loc(D, \lambda_i r_0)$ with the \emph{identical} constants $\delta(A, D, \varepsilon; \{\widetilde{K}_k\})$ and $C(A, D, \varepsilon; \{\widetilde{K}_k\})$.
\end{enumerate}
\end{corollary}

\begin{proof}
Direct parabolic rescaling via the identity map on $N^3$ with rescaled metric $g_i = \lambda_i^2 g$ and rescaled time $\tilde{t} = \lambda_i^2(t - t_i)$: $d_{g_i}(x, x_0) = \lambda_i d_g(x, x_0)$, $K_{0,i} d_{g_i}^4 = \lambda_i^2 K_0 d_g^4$, $K_{0,i}(t_0 - t)_{\mathrm{rescaled}} = K_0(t_0 - t)_{\mathrm{orig}}$, $w^{(i)}\, d\cH^2_{g_i} = w\, d\cH^2_g$, $\psi_{x_0}^{(i)} = \psi_{x_0}$, $\rloc^{\cM^i}/\sqrt{(t_0 - t)_{\mathrm{rescaled}}} = \rloc^{\cM}/\sqrt{(t_0 - t)_{\mathrm{orig}}}$, $(\rloc^{\cM^i})^{-2} d\cH^2_{g_i}\, \frac{dt_{\mathrm{rescaled}}}{(t_0 - t)_{\mathrm{rescaled}}} = \rloc^{-2} d\cH^2_g\, \frac{dt_{\mathrm{orig}}}{(t_0 - t)_{\mathrm{orig}}}$, and $\Thhat^{(i)}(\lambda_i^2 \tau) = \Thhat(\tau)$, so both~(1) and~(2) follow directly from Theorems~\ref{thm:main-log} and~\ref{thm:integral-rloc}(1).
\end{proof}

\section{Compactness, Multiplicity One, Singular Set Structure, and Tangent Flow Uniqueness}
\label{sec:compactness-uniqueness}

Throughout this section, $(N^3, g)$ is a complete smooth Riemannian three-manifold of bounded geometry satisfying~\eqref{eq:bgeom}, with ambient geometric scale $r_0$ as in~\eqref{eq:r0} (so that $K_0 r_0^2 \le \frac{1}{100}$ and $4r_0 \le r_{\inj} \le \frac{1}{2}\inj(N^3, g)$). We prove Theorems~\ref{thm:compactness}, \ref{thm:mult-one}, \ref{thm:sing-dim}, and~\ref{thm:uniqueness}.

\subsection{Curved geodesic-sphere barriers, finite speed of propagation, and dust extinction}

Because $(N^3, g)$ need not be compact, we begin with an elementary barrier lemma derived directly from the weak-set-flow avoidance principle and Hessian comparison~\eqref{eq:hess-comp}.

\begin{lemma}[Curved geodesic-sphere barriers, finite propagation, and dust extinction]
\label{lem:barriers}
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}, and let $p \in N^3$, $[t_1, t_2] \subset I$, and $R_0 \in (0, r_0]$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Empty-ball barrier)} If $\cM_{t_1} \cap \overline{B}_g(p, R_0) = \emptyset$, then for every $t \in [t_1, t_2]$ with $4.1(t - t_1) < R_0^2$,
\begin{equation}
\label{eq:empty-ball}
\cM_t \cap B_g\!\left(p,\, \sqrt{R_0^2 - 4.1(t - t_1)}\right) = \emptyset.
\end{equation}
\item \emph{(Finite speed of propagation)} If $I = [0, T)$ ($0 < T < \infty$) and $\cM_0 = M_0 \subset N^3$ is compact, then
\begin{equation}
\label{eq:fin-prop}
\cM_t \subset \overline{B}_g\!\left(M_0,\, \big(1 + \lceil 6t / r_0^2 \rceil\big) r_0\right) \Subset N^3
\qquad \text{for all } t \in [0, T).
\end{equation}
In particular, every time-slab $\cM_{[0, T']}$ ($T' < T$) is compact.
\item \emph{(Isolated dust extinction)} Suppose $0 < \varepsilon < \frac{1}{4}\delta_p$ with $3\delta_p \le r_0$, and at time $t_1 \in I$ we have $\cM_{t_1} \cap B_g(p, 3\delta_p) \subset B_g(p, \varepsilon)$. Then for every $t \in [t_1, t_2]$ satisfying $\frac{4\varepsilon^2}{3.9} < t - t_1 < \frac{\delta_p^2}{4.2}$,
\begin{equation}
\label{eq:dust-ext}
\cM_t \cap B_g(p, \delta_p) = \emptyset.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r(x) := d_g(p, x)$ on $\overline{B}_g(p, r_0) \setminus \{p\}$. Along any smooth mean curvature flow $\Sigma_t \subset \overline{B}_g(p, r_0) \setminus \{p\}$, we have $\dt r = \langle \nabla^g r, H_g \rangle_g$ and $\Delta_{\Sigma_t} r = \tr_{\Sigma_t}(\Hess_g r) + \langle \nabla^g r, H_g \rangle_g$, so $\langle \nabla^g r, H_g \rangle_g$ cancels identically:
\[
(\dt - \Delta_{\Sigma_t}) r = -\tr_{\Sigma_t}(\Hess_g r).
\]
At any spatial extremum of $r$ on $\Sigma_t$, we have $T_x \Sigma_t \perp \nabla^g r$. By Hessian comparison under $|\Sec_g| \le K_0$ and $u := \sqrt{K_0}\, r \le \frac{1}{10}$, using $\frac{1}{r} - \frac{1}{2} K_0 r \le \sqrt{K_0}\cot(\sqrt{K_0} r) \le \sqrt{K_0}\coth(\sqrt{K_0} r) \le \frac{1}{r} + \frac{1}{2} K_0 r$ (interpreted by its continuous limit $1/r$ when $K_0 = 0$) and $K_0 r^2 \le \frac{1}{100}$, we obtain
\[
\frac{1.99}{r} \le \tr_{T_x \Sigma_t}(\Hess_g r) \le \frac{2.01}{r}
\qquad \text{whenever } T_x \Sigma_t \perp \nabla^g r.
\]
Hence, by the classical maximum principle, any smooth compact mean curvature flow $\Sigma_t$ starting at time $s_0$ from the geodesic sphere $S_g(p, \rho)$ ($\rho \in (0, r_0]$) satisfies, for as long as it remains smooth inside $\overline{B}_g(p, r_0) \setminus \{p\}$,
\begin{equation}
\label{eq:sphere-rad}
\rho^2 - 4.02(t - s_0) \le \min_{\Sigma_t} r^2 \le \max_{\Sigma_t} r^2 \le \rho^2 - 3.98(t - s_0).
\end{equation}

\smallskip
\noindent\emph{Proof of \textup{(1)}.}
Set $R_-(t) := \sqrt{R_0^2 - 4.1(t - t_1)}$, and suppose by contradiction that $\cM_t \cap B_g(p, R_-(t)) \neq \emptyset$ for some $t \in [t_1, t_2]$ with $4.1(t - t_1) < R_0^2$. Since $\cM$ is closed and $\cM_{t_1} \cap \overline{B}_g(p, R_0) = \emptyset$, there exist a minimal time $t_* \in (t_1, t_2]$ with $R_-(t_*) > 0$ and a point $q \in \cM_{t_*} \cap \overline{B}_g(p, R_-(t_*))$ while $\cM_s \cap \overline{B}_g(p, R_-(s)) = \emptyset$ for all $s \in [t_1, t_*)$. Choose a center $\tilde{p}$ equal to $p$ if $q \neq p$, or equal to a nearby point $p' \in B_g(p, R_-(t_*)/4) \setminus \{p\}$ if $q = p$, and set $r_q := d_g(\tilde{p}, q) \in (0, R_-(t_*)]$. For $\delta \in (0, t_* - t_1)$, set $\rho_{\min} := \sqrt{r_q^2 + 3.90\delta}$ and $\rho_{\max} := \sqrt{r_q^2 + 4.08\delta}$, and choose $\delta$ small enough that $r_q^2 > 0.2\delta$ (ensuring $\rho_{\min}^2 - 4.02\delta = r_q^2 - 0.12\delta > 0.08\delta > 0$), $\overline{B}_g(\tilde{p}, \rho_{\max}) \subset B_g(p, R_-(t_* - \delta))$ (via the strict inequality $\rho_{\max} + d_g(\tilde{p}, p) < R_-(t_* - \delta)$, immediate when $\tilde{p} = p$ since $\rho_{\max} = \sqrt{r_q^2 + 4.08\delta} < R_-(t_* - \delta)$, and when $q = p$ since $d_g(p', p) + \sqrt{d_g(p', p)^2 + 4.08\delta} < \frac{3}{4} R_-(t_*) < R_-(t_* - \delta)$ for small $\delta$), and every geodesic sphere $S_g(\tilde{p}, \rho)$ with $\rho \in [\rho_{\min}, \rho_{\max}]$ evolves smoothly by classical mean curvature flow $\Sigma_t^\rho$ on $[t_* - \delta, t_*]$ inside $B_g(\tilde{p}, r_0) \setminus \{\tilde{p}\}$, depending continuously on $\rho$. At $s_0 := t_* - \delta$, every $\Sigma_{s_0}^\rho = S_g(\tilde{p}, \rho)$ lies inside $B_g(p, R_-(s_0))$ and is therefore disjoint from $\cM_{s_0}$. At $t = t_*$,~\eqref{eq:sphere-rad} (applied to $\tilde{r} := d_g(\cdot, \tilde{p})$) gives
\[
\max_{\Sigma_{t_*}^{\rho_{\min}}} \tilde{r}^2 \le r_q^2 - 0.08\delta < r_q^2 < r_q^2 + 0.06\delta \le \min_{\Sigma_{t_*}^{\rho_{\max}}} \tilde{r}^2.
\]
By continuity in $\rho$, the compact separating spheres $\Sigma_{t_*}^\rho$ sweep across $S_g(\tilde{p}, r_q)$, so $q \in \Sigma_{t_*}^{\rho_*}$ for some $\rho_* \in (\rho_{\min}, \rho_{\max})$, contradicting weak-set-flow avoidance.

\smallskip
\noindent\emph{Proof of \textup{(2)}.}
For any $p \in N^3$ with $d_g(p, M_0) > r_0$, we have $\cM_0 \cap \overline{B}_g(p, r_0) = \emptyset$, so~\eqref{eq:empty-ball} yields $\cM_t \cap B_g(p, r_0/2) = \emptyset$ for all $t \in [0, r_0^2/6]$ (since $4.1/6 < 3/4$). Hence $\cM_t \subset \overline{B}_g(M_0, r_0)$ for all $t \in [0, r_0^2/6]$. Iterating over time increments of length $r_0^2/6$ proves~\eqref{eq:fin-prop}, and compactness of time-slabs follows from completeness of $(N^3, g)$ via Hopf--Rinow.

\smallskip
\noindent\emph{Proof of \textup{(3)}.}
By hypothesis, the initial shell $B_g(p, 3\delta_p) \setminus B_g(p, \varepsilon)$ is disjoint from $\cM_{t_1}$. Hence for every $y \in \overline{B}_g(p, 2\delta_p) \setminus B_g(p, \frac{3}{2}\delta_p)$ (since $\frac{3}{2}\delta_p - 0.99\delta_p = 0.51\delta_p > \varepsilon$ and $2\delta_p + 0.99\delta_p < 3\delta_p$), the closed ball $\overline{B}_g(y, 0.99\delta_p) \subset B_g(p, 3\delta_p) \setminus B_g(p, \varepsilon)$ is disjoint from $\cM_{t_1}$, so~\eqref{eq:empty-ball} guarantees $\cM_s \cap (\overline{B}_g(p, 2\delta_p) \setminus B_g(p, \frac{3}{2}\delta_p)) = \emptyset$ for all $s \in [t_1, t_1 + \delta_p^2/4.2) \cap I$ (since $0.99^2/4.1 > 1/4.2$). In particular, $\cM_s \cap S_g(p, 2\delta_p) = \emptyset$ on $[t_1, t_1 + \delta_p^2/4.2) \cap I$. Now set $R_+(s) := \sqrt{(2\varepsilon)^2 - 3.9(s - t_1)}$ for $s \in [t_1, t_1 + 4\varepsilon^2/3.9]$. We claim that $\cM_s \cap B_g(p, 2\delta_p) \subset B_g(p, R_+(s))$ for all $s \in [t_1, t_1 + 4\varepsilon^2/3.9)$. Otherwise, let $s_* \in (t_1, t_1 + 4\varepsilon^2/3.9)$ be the first time at which $\cM_{s_*} \cap (B_g(p, 2\delta_p) \setminus B_g(p, R_+(s_*))) \neq \emptyset$. Because $\cM_s$ stays disjoint from $S_g(p, 2\delta_p)$, there is a point $q \in \cM_{s_*}$ with $r_q := d_g(p, q) \in [R_+(s_*), 2\delta_p)$. For small $\delta > 0$, start smooth mean curvature flows $\Sigma_s^\rho$ at $s_0 := s_* - \delta$ from $S_g(p, \rho)$ for $\rho \in [\rho_{\min}, \rho_{\max}]$, with $\rho_{\min} := \sqrt{r_q^2 + 3.92\delta} > R_+(s_0)$ and $\rho_{\max} := \sqrt{r_q^2 + 4.10\delta} < 2\delta_p$. Every $\Sigma_{s_0}^\rho$ lies in the empty shell $B_g(p, 2\delta_p) \setminus B_g(p, R_+(s_0))$ and is disjoint from $\cM_{s_0}$, yet by~\eqref{eq:sphere-rad} we have
\[
\max_{\Sigma_{s_*}^{\rho_{\min}}} r^2 \le r_q^2 - 0.06\delta < r_q^2 < r_q^2 + 0.08\delta \le \min_{\Sigma_{s_*}^{\rho_{\max}}} r^2,
\]
so some $\Sigma_{s_*}^{\rho_*}$ meets $q$, contradicting avoidance. Taking $s \uparrow s_1 := t_1 + 4\varepsilon^2/3.9$ yields $\cM_{s_1} \cap B_g(p, 2\delta_p) \subset \{p\}$ (since any point $z \in B_g(p, 2\delta_p) \setminus \{p\}$ has an empty ball around it at time $s_1 - \eta$ that persists past $s_1$ by~\eqref{eq:empty-ball}). Finally, for any arbitrarily small $\eta \in (0, \delta_p/4)$, choose two distinct points $p', p'' \in B_g(p, 2\eta)$ at distance $\eta$ from $p$; then the boundary spheres $S_g(p', 2\delta_p - \eta)$ and $S_g(p'', 2\delta_p - \eta)$ lie inside the empty annulus $\overline{B}_g(p, 2\delta_p) \setminus B_g(p, \frac{3}{2}\delta_p)$ and therefore remain disjoint from $\cM_s$ throughout $[s_1, s_2]$ ($s_2 := s_1 + 16\eta^2/3.9 < t_1 + \delta_p^2/4.2$ for small $\eta$), while $\cM_{s_1} \cap B_g(p', 2\delta_p - \eta) \subset \{p\} \subset B_g(p', 2\eta)$ and $\cM_{s_1} \cap B_g(p'', 2\delta_p - \eta) \subset \{p\} \subset B_g(p'', 2\eta)$. Repeating the enclosing barrier from $s_1$ to $s_2$ yields $\cM_{s_2} \cap B_g(p, 2\delta_p - 2\eta) \subset \{p'\} \cap \{p''\} = \emptyset$. Applying~\eqref{eq:empty-ball} on the closed ball $\overline{B}_g(p, 2\delta_p - 3\eta) \subset B_g(p, 2\delta_p - 2\eta)$ from $s_2$ onward (noting $(2\delta_p - 3\eta)^2 - 4.1\,\delta_p^2/4.2 > 3\delta_p^2 > \delta_p^2$ as $\eta \downarrow 0$) yields~\eqref{eq:dust-ext} for all $t \in (t_1 + 4\varepsilon^2/3.9, t_1 + \delta_p^2/4.2) \cap I$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:compactness} (Curved compactness and \texorpdfstring{$L^1$}{L1} local-scale bound)}

\begin{proof}[Proof of Theorem~\ref{thm:compactness}]
Let $\cM_i$ be a sequence of bounded almost-regular flows satisfying either Case~1 (global parabolic rescalings of a fixed bounded almost-regular parent flow $\cM \subset N^3 \times [0, T)$ on $(N^3, \lambda_i^2 g) \times I_i$ centered at $(x_i, t_i) \in K \times [\delta_0, T]$ with $\lambda_i \to \infty$, viewed in $g$-geodesic normal coordinates on $B_{\lambda_i r_{\inj}}(0)$ with rescaled metrics $g_i := \lambda_i^2 (\exp_{x_i}^g \circ \lambda_i^{-1})^* g$ and rescaled ambient scale $r_{0,i} := \lambda_i r_0 \to \infty$) or Case~2 (fixed ambient $(N^3, g)$, $I_i = [0, T_i)$ with $T_i \to T_\infty \in (0, \infty]$, $\cM_{i,0} \to M_\infty$ smoothly, $\sup_i \genus(\cM_i) < \infty$, and $r_{0,i} = r_0$; given any compact $[T_1, T_2] \subset I_\infty$, fix a finite horizon $T' \in (T_2, T_\infty)$ before applying Theorem~\ref{thm:main-log} so $T_i > T'$ for all large $i$, and pass to a diagonal subsequence over the exhausting finite slabs $[0, k)$ ($k \in \bN$) for Assertion~(b) when $T_\infty = \infty$).

In both cases, on every compact subinterval $[0, T'] \subset [0, T_\infty)$ in Case~2 (where $T_i > T'$ for all large $i$) and globally in Case~1, by Proposition~\ref{prop:mono}, Corollary~\ref{cor:rescale-inv}, and continuous dependence of $A_0$ and the constant in Theorem~\ref{thm:main-log} on the initial surface in $C^2$, there exist a uniform global ceiling $A \ge 10^4$ (with $\Thhat(\cM_i) \le A$ and $\genus(\cM_i) \le A$ for all $i$) and a uniform constant $C_{\ref{thm:main-log}} < \infty$ from Theorem~\ref{thm:main-log} (valid for all $t \in [0, t_0)$ with $t_0 \le T'$ in Case~2, and in exact rescaled form via Corollary~\ref{cor:rescale-inv}(1) in Case~1).

\medskip
\noindent\textbf{Proof of Assertion~(a).}
In Case~2, because $\cM_{i,0} \to M_\infty$ smoothly, standard short-time smooth existence and smooth dependence on initial data in $(N^3, g)$ provide $\theta_0 > 0$ such that $\inf_i \inf_{\cM_{i, [0, \theta_0]}} \rloc^{\cM_i} > 0$, while $\cH^2_g(\cM_{i,t}) \le \cH^2_g(\cM_{i,0}) \le C$. Hence in both Case~1 and Case~2, it suffices to bound $\int_{T_1}^{T_2} \int_{U \cap \cM_{i,\reg,t}} (\rloc^{\cM_i})^{-2}\, d\cH^2_{g_i}\, dt$ for an arbitrary compact interval $[T_1, T_2] \subset \Int I_\infty$ and precompact open subset $U$.

Cover $\overline{U} \times [T_1, T_2]$ by finitely many parabolic regions of the form $B_{g_i}(y_\alpha, A\sqrt{\tau_1}) \times [t_\alpha - \tau_2, t_\alpha - \tau_1]$ with $0 < \tau_1 < \tau_2 \le \frac{1}{2}\min\{\tau_{\loc}(A, r_{0,i}),\, t_\alpha - \inf I_i\}$ (where $\tau_{\loc}(A, r_{0,i}) := \min\{r_{0,i}^2,\, r_{0,i}^2/(16(A+2)^2)\}$) and $[t_\alpha - 2\tau_2, t_\alpha] \subset I_i$ for all sufficiently large $i$. Applying Theorem~\ref{thm:integral-rloc}(1) and Corollary~\ref{cor:rescale-inv}(2) on each region gives, for every $\varepsilon \in (0, 1/4]$ (with $\delta = \delta(A, A, \varepsilon) > 0$ and $\delta_* = \delta^2$),
\begin{align*}
  \int_{t_\alpha - \tau_2}^{t_\alpha - \tau_1} \frac{1}{t_\alpha - t}
  \int_{((\cM_{i,\reg} \setminus (\cM_{i,\reg}^{(\varepsilon, A)} \cup X^{i, t_\alpha, \delta_*}))_t) \cap B_{g_i}(y_\alpha, A\sqrt{t_\alpha - t})}
  (\rloc^{\cM_i})^{-2}\, d\cH^2_{g_i}\, dt \\
  \le C(A, \varepsilon)\, \Thhat^{\cM_i}_{(y_\alpha, t_\alpha)}(2\tau_2)
  \le C(A, \varepsilon)\, A.
\end{align*}
On $X^{i, t_\alpha, \delta_*}$ we have $\rloc^{\cM_i}(x, t) \ge \delta_* \sqrt{t_\alpha - t} \ge \delta_* \sqrt{\tau_1}$, so $(\rloc^{\cM_i})^{-2} \le \delta_*^{-2} \tau_1^{-1}$, and the local area-ratio bound~\eqref{eq:area-ratio} controls the integral over $X^{i, t_\alpha, \delta_*}$.

It therefore remains only to prove that there exists $\varepsilon > 0$ (independent of $i$) such that for all sufficiently large $i$,
\begin{equation}
\label{eq:no-M-eps}
\cM_{i,\reg}^{(\varepsilon, A)} \cap (U \times [T_1, T_2]) = \emptyset.
\end{equation}
Suppose by contradiction that, after passing to a subsequence, there exist $\varepsilon_i \to 0^+$ and points $(y_i, s_i) \in \cM_{i,\reg}^{(\varepsilon_i, A)} \cap (U \times [T_1, T_2])$. Set $r_i := \rloc^{\cM_i}(y_i, s_i) > 0$. By Definition~\ref{def:M-eps-A} (in particular the scale cap $\rloc^{\cM_i}(y_i, s_i) \le \varepsilon_i^2 \min\{r_{0,i}, K_{0,i}^{-1/2}\}$), we have:
\begin{itemize}
\item $r_i / r_{0,i} \le \varepsilon_i^2 \to 0$ and $K_{0,i} r_i^2 \le \varepsilon_i^4 \to 0$;
\item in Case~2, $r_i \le \varepsilon_i^2 r_0 \to 0$, and in Case~1 the unrescaled scale $\hat r_i := \lambda_i^{-1} r_i \le \varepsilon_i^2 r_0 \to 0$;
\item since $[T_1, T_2] \subset \Int I_\infty$, we have $\sup I_i - s_i \ge c_0 > 0$, while in Case~1 $(\sup I_i - s_i)/r_i^2 \ge \varepsilon_i^{-1} \to \infty$ (by Definition~\ref{def:M-eps-A}(1)--(2)) and in Case~2 $(\sup I_i - s_i)/r_i^2 \ge c_0/(\varepsilon_i^4 r_0^2) \to \infty$.
\end{itemize}
Moreover, parabolically rescaling $\cM_i$ around $(y_i, s_i)$ by $r_i^{-1}$ in $g_i$-geodesic normal coordinates yields pulled-back flows $\widehat{\cM}_i := \Phi_{(y_i, s_i), \iota_i}^{-1}(\cM_i)$ with $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$, rescaled metrics $\tilde g_i \to g_{\Eucl}$ smoothly on $\bR^3$, and rescaled cap $r_{0,i}/r_i \ge \varepsilon_i^{-2} \to \infty$.

Fix any constant $H > \max\{C_{\ref{thm:main-log}}, 2\}$. We show that there exists $Q = Q(H) \ge 2$ such that for all sufficiently large $i$ (passing to a subsequence), we have $Q^2 r_i^2 < \sup I_i - s_i$, $10 Q r_i \le r_{0,i}/2$, and
\begin{equation}
\label{eq:log-contra}
\int_{\cM_{i,\reg, s_i}} \left(\log\frac{\rloc^{\cM_i}(\cdot, s_i)}{Q r_i}\right)_-
\psi_{y_i}^{(i)}(\cdot)\, w_{(y_i, s_i + Q^2 r_i^2)}^{(i)}(\cdot, s_i)\, d\cH^2_{g_i} \le -H.
\end{equation}
Passing to a subsequence, either Definition~\ref{def:M-eps-A}(2) holds for all $i$, or Definition~\ref{def:M-eps-A}(1) holds for all $i$ (with $\widehat{\cM}_i$ time-slice-preservingly ambiently $\varepsilon_i$-close on $\Omega_i := \Int P(\vec 0, 0, \varepsilon_i^{-1})$ via time-slice-preserving diffeomorphisms $\psi_i(x, t) = (\psi_{i, \mathrm{sp}}(x, t), t)$ obeying $\|\psi_i - \mathrm{id}\|_{C^{\lfloor \varepsilon_i^{-1}\rfloor}(\Omega_i)} < \varepsilon_i$ to stationary minimal flows $\Sigma_i \times \bR$ satisfying $\Theta(\Sigma_i) \le A$ and $\genus(\Sigma_i) \le A$). In the latter case, we work directly with the actual spacetime flows $\widehat{\cM}_i$ via Lemma~\ref{lem:curved-213}(a) (without invoking~\cite[Lemma~2.25]{BK24} on $\Sigma_i$): on every compact cylinder $B(\vec 0, R) \times [-T_*, T_*]$, (1)~the rescaled local area-ratio bound~\eqref{eq:area-ratio} gives $\cH^2_{\tilde g_i}(\widehat{\cM}_{i, t} \cap B(\vec 0, R)) \le C(A) R^2$; and (2)~since $H_{\Sigma_i} \equiv 0$, $\Theta(\Sigma_i), \genus(\Sigma_i) \le A$, Euclidean local Gauss--Bonnet (Lemma~\ref{lem:ilmanen-A2}(1) with $K_0 = 0$) gives $\int_{\Sigma_i \cap B(\vec 0, 2R)} |A_{\Sigma_i}|^2\, d\cH^2 \le C(A, R)$ uniformly in $i$, while pushing forward each fixed-time slice $\Sigma_i \times \{t\}$ by the spatial diffeomorphism $\psi_{i, \mathrm{sp}}(\cdot, t)$ ($\|\psi_{i, \mathrm{sp}}(\cdot, t) - \mathrm{id}\|_{C^2} < \varepsilon_i \to 0$) and comparing $\tilde g_i \to g_{\Eucl}$ in $C^1$ gives $|H_{\tilde g_i}(\psi_{i, \mathrm{sp}}(x, t), t)|_{\tilde g_i} \le C(\varepsilon_i + \|\tilde g_i - g_{\Eucl}\|_{C^1(B(\vec 0, 2R))})(|A_{\Sigma_i}(x)| + 1)$, whence $\int_{-T_*}^{T_*} \int_{\widehat{\cM}_{i, t} \cap B(\vec 0, R)} |H_{\tilde g_i}|_{\tilde g_i}^2\, d\cH^2_{\tilde g_i}\, dt \to 0$. Applying Lemma~\ref{lem:brakke-compact}(a) and Lemma~\ref{lem:curved-213}(a) to $\widehat{\cM}_i$ yields (along a subsequence) a smooth properly embedded complete minimal surface $\widehat{\Sigma}_\infty \subset \bR^3$ with locally constant multiplicity $k : \widehat{\Sigma}_\infty \to \bN$, $\Theta(\widehat{\Sigma}_\infty) \le A$, and $\genus(\widehat{\Sigma}_\infty) \le A$ such that $\widehat{\cM}_i \rightharpoonup \widehat{\Sigma}_\infty \times \bR$ weakly as spacetime Brakke flows. Because $\rloc^{\widehat{\cM}_i}(\vec 0, 0) = 1$, taking the strictly smaller admissible radius $r' := \frac{3}{4} \in (0, 1)$, on $P_{\tilde g_i}(\vec 0, 0, \frac{3}{4})$ the flow $\widehat{\cM}_i$ is smooth with $|A_{\tilde g_i}|_{\tilde g_i} \le 10^{-2}(\frac{3}{4})^{-1}$ and connected time-slices $B_{\tilde g_i}(\vec 0, \frac{3}{4}) \cap \widehat{\cM}_{i, t}$ (containing $(\vec 0, 0)$ at $t = 0$), so passing to the smooth limit on $B(\vec 0, 1/2) \times (-1/4, 1/4)$ shows $\vec 0 \in \widehat{\Sigma}_\infty$ and $k \equiv 1$ on the connected component $\widehat{\Sigma}'_\infty$ of $\widehat{\Sigma}_\infty$ containing $\vec 0$. By~\cite[Lemma~2.18(a)]{BK24} applied to the finite-total-curvature minimal surface $\widehat{\Sigma}_\infty$, this yields three exhaustive subcases:
\begin{itemize}
\item \emph{Subcase \textup{(i)}: Definition~\ref{def:M-eps-A}(2) holds along a subsequence.} There exists a connected open neighborhood $U_i \subset \cM_{i,\reg}$ of $(y_i, s_i)$ of spatial scale $a_i r_i$ ($a_i = \varepsilon_i^{-1} \to \infty$) such that $\Phi_{(y_i, s_i), \iota_i}^{-1}(U_{i, s_i})$ converges smoothly to a flat plane $P$ and $\sup_{U_{i, s_i}} \rloc^{\cM_i}(\cdot, s_i)/r_i \le 1 + \varepsilon_i \to 1$. Choose $Q := \max\{2, 2e^{2H}\}$. For all sufficiently large $i$, $10 Q r_i < \min\{a_i r_i, r_{0,i}/2\}$ (so $\psi_{y_i}^{(i)} \equiv 1$ on $B_{g_i}(y_i, 10 Q r_i)$), $Q^2 r_i^2 < T' - s_i$ in Case~2 (resp.\ $< \sup I_i - s_i$ in Case~1), and $K_{0,i} (Q r_i)^2 \to 0$. Rescaling by $(Q r_i)^{-1}$, the kernel $(Q r_i)^2 w_{(y_i, s_i + Q^2 r_i^2)}^{(i)}(\cdot, s_i)$ converges uniformly on $B_{10}(0)$ to $(4\pi)^{-1} e^{-|X|^2/4}$, whose integral over $P \cap B_{10}(0)$ equals $1 - e^{-25} > \frac{3}{4}$. Since the integrand in~\eqref{eq:log-contra} is everywhere nonpositive and $\log(\rloc^{\cM_i}/(Q r_i)) \le \log(2/Q) \le -2H$ on $U_{i, s_i} \cap B_{g_i}(y_i, 10 Q r_i)$ for large $i$, restricting the integral to $U_{i, s_i} \cap B_{g_i}(y_i, 10 Q r_i)$ (dropping any sheets outside $U_{i, s_i}$) yields $\le \frac{1}{2}(-2H) = -H$, proving~\eqref{eq:log-contra}.
\item \emph{Subcase \textup{(ii)}: Definition~\ref{def:M-eps-A}(1) holds and $\widehat{\Sigma}'_\infty$ is a flat affine plane $P_1 \ni \vec 0$.} By~\cite[Lemma~2.18(a)]{BK24}, since $\widehat{\Sigma}_\infty$ is a properly embedded finite-total-curvature minimal surface containing the plane $P_1$, $\widehat{\Sigma}_\infty = P_1 \cup P_2 \cup \dots \cup P_m$ ($m \ge 1$) is a finite union of distinct parallel affine planes, with multiplicity $k_1 = 1$ on $P_1$. Because $P_1$ has multiplicity~$1$ and is separated from any remaining planes of $\widehat{\Sigma}_\infty$, Lemma~\ref{lem:brakke-compact}(b) applied to the spacetime Brakke convergence $\widehat{\cM}_i \rightharpoonup \widehat{\Sigma}_\infty \times \bR$ yields smooth multiplicity-one spacetime convergence of $\widehat{\cM}_i$ to $P_1 \times \bR$ on a neighborhood of $(P_1 \cap B(\vec 0, 20Q)) \times [-2, 2]$. If $m = 1$ or if $d_{\min} := \min\{\dist(P_\ell, P_1) : 2 \le \ell \le m\} > 1.1$, then $\widehat{\Sigma}_\infty \times \bR$ coincides with the multiplicity-one static plane $P_1 \times \bR$ on $B(\vec 0, 1.08) \times (-1.08^2, 1.08^2)$, so Lemma~\ref{lem:brakke-compact}(b) gives smooth multiplicity-one spacetime convergence $\widehat{\cM}_i \to P_1 \times \bR$ on $P(\vec 0, 0, 1.05)$, forcing $\rloc^{\widehat{\cM}_i}(\vec 0, 0) \ge 1.04 > 1$ for large $i$, a contradiction. Thus $m \ge 2$ and $\widehat{\Sigma}_\infty$ contains a distinct parallel plane $P_2 \neq P_1$ at distance $d_{\min} \le 1.1$ from $P_1$. We claim that on the smooth graphical sheet $\widehat{\cM}_{i, 0}^{(0)} := \widehat{\cM}_{i, 0} \cap B(\vec 0, 10Q) \cap \{\dist(\cdot, P_1) < d_{\min}/4\}$, we have $\rloc^{\widehat{\cM}_i}(x_i, 0) \le 1.2$ for all large $i$ and all $x_i \in \widehat{\cM}_{i, 0}^{(0)}$. Otherwise, passing to a subsequence, $x_i \to x \in P_1 \cap \overline{B(\vec 0, 10Q)}$ with $\rloc^{\widehat{\cM}_i}(x_i, 0) > 1.2$; by Definition~\ref{def:rloc}(3)--(4), $\widehat{\cM}_{i, 0} \cap B(x_i, 1.2)$ is a single connected smooth surface with $|A| \le 10^{-2}/1.2$ whose tangent plane at $x_i$ approaches $P_1$, hence a single graph over $P_1 \cap B(x, 1.15)$ of slope $\le 0.02$ and height $\to 0$ at $x$. Yet the orthogonal projection $x' \in P_2$ of $x$ lies in $\widehat{\Sigma}_\infty \cap B(x, 1.15)$ on the normal line through $x$ at positive height $d_{\min} \le 1.1$, so slice convergence of the spacetime limit $\widehat{\cM}_i \rightharpoonup \widehat{\Sigma}_\infty \times \bR$ supplies points $x'_i \in \widehat{\cM}_{i, 0}$ with $x'_i \to x'$, which cannot lie on that single graph, a contradiction. Choosing $Q := \max\{2, 2e^{2H}\}$ and integrating~\eqref{eq:log-contra} over the smooth sheet corresponding to $\widehat{\cM}_{i, 0}^{(0)}$ (on which $\log(\rloc^{\cM_i}/(Q r_i)) \le \log(1.2/Q) < -2H$ and the Gaussian weight integral converges to $1 - e^{-25} > \frac{3}{4}$) yields~\eqref{eq:log-contra} for all large $i$.
\item \emph{Subcase \textup{(iii)}: Definition~\ref{def:M-eps-A}(1) holds and $\Sigma := \widehat{\Sigma}'_\infty$ is a non-planar connected complete minimal surface.} Here $\Sigma$ is connected, properly embedded, non-planar, of finite total curvature with $\Theta(\Sigma) \le A$ and $\genus(\Sigma) \le A$, and carries multiplicity~$1$ everywhere in $\widehat{\Sigma}_\infty$; moreover, by~\cite[Lemma~2.18(a)]{BK24}, since $\widehat{\Sigma}_\infty$ contains the non-planar component $\Sigma$, $\widehat{\Sigma}_\infty$ is connected ($\widehat{\Sigma}_\infty = \Sigma$). Hence Lemma~\ref{lem:brakke-compact}(b) yields smooth multiplicity-one convergence of $\widehat{\cM}_i$ to $\Sigma \times \bR$ on a neighborhood of $(\Sigma \cap B(\vec 0, 15Q)) \times [-2Q^2, 2Q^2]$. By~\cite[Lemma~2.18]{BK24} (in flat $\bR^3$), outside a compact ball $\Sigma$ is a union of $k \ge 2$ ordered minimal graphs $u_1 < \dots < u_k$ over $\bR^2 \setminus B(0, R_\Sigma)$ obeying $r^{-1}(u_{j+1} - u_j) \to 0$ as $r \to \infty$ (since $r^{-1}|u_j| \to 0$). Consequently, the Euclidean separation function satisfies $s^\Sigma(X) = o(|X|)$, hence $\rloc^\Sigma(X) \le s^\Sigma(X) = o(|X|)$ as $|X| \to \infty$. Thus as $Q \to \infty$, $Q^{-1}\Sigma$ converges in $C^\infty_{\loc}(\bR^3 \setminus \{0\})$ to a multiplicity-$k$ plane ($k \ge 2$) with $\sup_{A(0, 1/10, 10) \cap (Q^{-1}\Sigma)} \rloc^{Q^{-1}\Sigma} \to 0$. Pick $Q = Q(H) \ge 2$ large enough that $\rloc^{Q^{-1}\Sigma} \le e^{-2H}$ on $A(0, 1/10, 10) \cap (Q^{-1}\Sigma)$ and $\int_{(Q^{-1}\Sigma) \cap A(0, 1/10, 10)} (4\pi)^{-1} e^{-|X|^2/4}\, d\cH^2 \ge 1.5$ (possible since $k \ge 2$ sheets give limiting Gaussian weight $k(e^{-1/400} - e^{-25}) \ge 1.99 > 1.5$). For large $i$, the smooth sheets of $\widehat{\cM}_{i, 0}$ near $\Sigma \cap B_{10Q}(0)$ converge smoothly to $\Sigma \cap B_{10Q}(0)$ (with $10 Q r_i < r_{0,i}/2$, $Q^2 r_i^2 < T' - s_i$ in Case~2 and $< \sup I_i - s_i$ in Case~1, carrying Gaussian weight $> 1$), and pointwise upper semicontinuity $\limsup_{i\to\infty} \rloc^{\widehat{\cM}_i}(x, 0) \le \rloc^{\Sigma \times \bR}(x, 0)$ (proved independently below in Claim~\ref{clm:lsc-fatou}(a)) combined with $1$-Lipschitz equicontinuity (Lemma~\ref{lem:rloc-lip}) on the compact annulus gives $\rloc^{\cM_i}(\cdot, s_i)/(Q r_i) \le 2e^{-2H}$ (with $\log(2e^{-2H}) = \log 2 - 2H < -\frac{3}{2} H$ since $H > 2$) on these sheets over $A_{g_i}(y_i, \frac{1}{10} Q r_i, 10 Q r_i)$; restricting the nonpositive integral~\eqref{eq:log-contra} to these sheets yields $\le -\frac{3}{2} H < -H$ and hence~\eqref{eq:log-contra} for large $i$.
\end{itemize}
In Case~2,~\eqref{eq:log-contra} with $H > C_{\ref{thm:main-log}}(T')$ directly contradicts Theorem~\ref{thm:main-log} (which holds at every time $s_i \in [0, t_0)$) at $t_0 = s_i + Q^2 r_i^2 < T' < T_i$ and $t = s_i$. In Case~1,~\eqref{eq:log-contra} directly contradicts the exact rescaled bound of Corollary~\ref{cor:rescale-inv}(1). This proves~\eqref{eq:no-M-eps} and Assertion~(a).

\medskip
\noindent\textbf{Proof of Assertion~(b).}
By the uniform local area-ratio bound~\eqref{eq:area-ratio} and Lemma~\ref{lem:brakke-compact}(a), passing to a subsequence yields weak convergence of the unit-regular integral Brakke flows $(\mu^i_t)$ to a unit-regular integral Brakke flow $(\mu^\infty_t)_{t \in I_\infty}$ (living in $\bR^3 \times I_\infty$ in Case~1, or $N^3 \times [0, T_\infty)$ in Case~2) with slice-by-slice weak Radon-measure convergence $\mu^i_t \rightharpoonup \mu^\infty_t$ at \emph{every} $t \in I_\infty$, whose support $\cM_\infty$ is a weak set flow~\cite[Theorem~34]{HW23} (cf.~\cite[\S 10.5]{Ilm94} in $\bR^3$). In Case~2, applying Lemma~\ref{lem:barriers}(2) uniformly to the approximating flows $\cM_i$ (whose initial slices $\cM_{i, 0} \to M_\infty$ stay inside a fixed compact neighborhood of $M_\infty$) places every $\cM_{i, [0, T']}$ inside a fixed compact subset (contained in a single compact geodesic ball of connected $(N^3, g)$) independent of $i$, and passing to the weak limit ensures that every compact time-slab $\cM_{\infty, [0, T']}$ ($T' < T_\infty$) is compact.

We now establish the curved analogues of~\cite[Claims~7.1--7.3]{BK24}.

\begin{claim}[Lower semicontinuity and Fatou bound]
\label{clm:lsc-fatou}
For every precompact open subset $U$ (understanding $\rloc^{\cM_\infty} \in [0, \infty]$ as the uncapped Euclidean local scale in Case~1, where the rescaled cap $r_{0,i} = \lambda_i r_0 \to \infty$ disappears in the limit per Definition~\ref{def:rloc}):
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all $(x, t)$ in the limit spacetime, $\rloc^{\cM_\infty}(x, t) \ge \limsup_{i\to\infty} \rloc^{\cM_i}(x, t)$.
\item For every $t \in I_\infty$, $\int_U (\rloc^{\cM_\infty})^{-2}(\cdot, t)\, d\mu^\infty_t \le \liminf_{i\to\infty} \int_U (\rloc^{\cM_i})^{-2}(\cdot, t)\, d\mu^i_t$.
\item For almost every $t \in I_\infty$, $t$ is a regular time for $\cM_i$ for all sufficiently large $i$ and $\liminf_{i\to\infty} \int_U (\rloc^{\cM_i})^{-2}(\cdot, t)\, d\mu^i_t < \infty$.
\item For every $[T_1, T_2] \subset I_\infty$, $\int_{T_1}^{T_2} \int_U (\rloc^{\cM_\infty})^{-2}\, d\mu^\infty_t\, dt \le C(T_1, T_2, U) < \infty$.
\end{enumerate}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:lsc-fatou}]
\textup{(a)} Fix $(x, t)$ in the limit spacetime (so $t \in I_i$ for all sufficiently large $i$), and let $r \in (0, \limsup_{i\to\infty} \rloc^{\cM_i}(x, t))$ be arbitrary (allowing $r$ arbitrarily large in Case~1 if $\limsup \rloc^{\cM_i}(x, t) = +\infty$). Passing to a subsequence along which $r$ is an admissible radius for $\cM_i$ at $(x, t)$ (by Definition~\ref{def:rloc}, $[t - r^2, t + r^2] \cap I_i$ is compact, $P_{g_i}(x, t, r) \cap \cM_{i, \sing} = \emptyset$, $|A_{g_i}|_{g_i} \le 10^{-2} r^{-1}$, and each time-slice $B_{g_i}(x, r) \cap \cM_{i, t'}$ is connected), fix any strictly smaller $r' \in (0, r)$. On $P_{g_i}(x, t, r)$, each $\cM_i$ is smooth with uniformly bounded second fundamental form $|A_{g_i}|_{g_i} \le 10^{-2} r^{-1}$ and every time-slice $B_{g_i}(x, r) \cap \cM_{i, t'}$ is connected (possibly empty), hence a single nearly flat graph over a $2$-plane on every sub-ball, with no additional sheets in $P_{g_i}(x, t, r)$. By parabolic Schauder estimates (up to $t = 0$ in Case~2 as well, using smooth initial-data convergence $\cM_{i, 0} \to M_\infty$) and Arzel\`a--Ascoli, a further subsequence converges smoothly with multiplicity~$1$ on $P_{g_\infty}(x, t, r') \cap (\mathcal{N}_\infty \times I_\infty)$ (where $\mathcal{N}_\infty := \bR^3$ in Case~1 and $\mathcal{N}_\infty := N^3$ in Case~2 denotes the limit ambient three-manifold) to a smooth mean curvature flow (or the empty set) with $|A_{g_\infty}|_{g_\infty} \le 10^{-2} r^{-1} < 10^{-2}(r')^{-1}$ and connected (possibly empty) time-slices in $B_{g_\infty}(x, r')$ (by~\eqref{eq:hess-subball}). In particular, $\mu^\infty \llcorner P_{g_\infty}(x, t, r')$ coincides with this smooth multiplicity-one limit (establishing $\Theta_{g_\infty}(\mu^\infty, \cdot) = 1$ on $\supp(\mu^\infty) \cap P_{g_\infty}(x, t, r') \cap (\mathcal{N}_\infty \times \Int I_\infty)$ directly, while at $t = 0$ in Case~2 smooth multiplicity-one convergence holds directly up to the initial slice with no extra support), so $\rloc^{\cM_\infty}(x, t) \ge r'$. Letting $r' \uparrow r$ and then $r \uparrow \limsup_{i\to\infty} \rloc^{\cM_i}(x, t)$ proves~\textup{(a)}.

\textup{(b)} Fix $t \in I_\infty$ (so $t \in I_i$ for all sufficiently large $i$, with $\mu^i_t \rightharpoonup \mu^\infty_t$ by Lemma~\ref{lem:brakke-compact}(a)) and any $\delta > 0$. By Lemma~\ref{lem:rloc-lip}, for all large $i$ the functions $f_i(x) := (\rloc^{\cM_i}(x, t) + \delta)^{-2}$ are uniformly bounded in $[0, \delta^{-2}]$ and uniformly $2\delta^{-3}$-Lipschitz with respect to $d_{g_i}$ (hence uniformly equicontinuous on $\overline{U}$ even if $\rloc^{\cM_i}(\cdot, t) \to +\infty$). Passing to a subsequence realizing the $\liminf$ in~\textup{(b)}, Arzel\`a--Ascoli gives uniform convergence $f_i \to f_\infty \in C^0(\overline{U})$ on $\overline{U}$. By~\textup{(a)} and monotonicity of $r \mapsto (r + \delta)^{-2}$ on $[0, \infty]$, we have $(\rloc^{\cM_\infty}(x, t) + \delta)^{-2} \le \liminf_{i\to\infty} (\rloc^{\cM_i}(x, t) + \delta)^{-2} = f_\infty(x)$ for every $x \in \overline{U}$. Hence for every cutoff $\chi \in C_c^0(U)$ with $0 \le \chi \le 1$, uniform convergence $\chi f_i \to \chi f_\infty$ on $\supp\chi \subset U$ and weak convergence $\mu^i_t \rightharpoonup \mu^\infty_t$ yield
\begin{align*}
  \int_U \chi\,\big(\rloc^{\cM_\infty}(\cdot, t) + \delta\big)^{-2}\, d\mu^\infty_t
  &\le \int_U \chi\, f_\infty\, d\mu^\infty_t \\
  &= \lim_{i\to\infty} \int_U \chi\,\big(\rloc^{\cM_i}(\cdot, t) + \delta\big)^{-2}\, d\mu^i_t
  \le \liminf_{i\to\infty} \int_U (\rloc^{\cM_i})^{-2}(\cdot, t)\, d\mu^i_t.
\end{align*}
Taking the supremum over $\chi \in C_c^0(U)$ ($0 \le \chi \le 1$) and then sending $\delta \downarrow 0$ via monotone convergence gives~\textup{(b)}. Assertions~\textup{(c)}--\textup{(d)} follow from~\textup{(b)} and Assertion~(a) of Theorem~\ref{thm:compactness} via Fatou's lemma.
\end{proof}

\begin{claim}[Component count and diameter-scale control]
\label{clm:comp-diam}
For almost every $t \in I_\infty$ and any precompact open subsets $U \Subset U'$, after passing to a subsequence there exists $C'(t, U, U') < \infty$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the number of connected components of $\cM_{i,t} \cap U'$ intersecting $U$ is bounded by $C'(t, U, U')$;
\item for every connected component $N \subset \cM_{i,t} \cap U'$ intersecting $U$, we have $C'(t, U, U')\, \rloc^{\cM_i}(\cdot, t) \ge \diam_{g_i}(N \cap U')$ on $N \cap U$.
\end{enumerate}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:comp-diam}]
Set $D_{g_\infty}(U') := \diam_{g_\infty}(U') < \infty$ (finite since $N^3$ is connected and $U'$ is precompact; more generally, on a disconnected ambient manifold one sets $D_{g_\infty}(U') := \max_\alpha \diam_{g_\infty}(U' \cap N_\alpha) < \infty$ over the finitely many connected components $N_\alpha$ meeting $U'$). Fix $t \in I_\infty$ satisfying Claim~\ref{clm:lsc-fatou}(c) on a precompact open $U'' \Supset U'$ chosen to contain the $D_{g_\infty}(U')$-neighborhood of $U'$ (and such that whenever $y \in U$ and $s > 0$ satisfy $B_{g_i}(y, s) \subset U'$, we have $B_{g_i}(y, 10s) \subset U''$ for all large $i$). Fix a connected component $N \subset \cM_{i,t} \cap U'$ intersecting $U$, and let $x_0 \in N \cap \overline{U}$ minimize $r := \rloc^{\cM_i}(\cdot, t)$ on $N \cap \overline{U}$.

For~\textup{(b)}: whenever $2^j r < \min\{\frac{1}{2}\diam_{g_i}(N \cap U'),\, r_0/2\}$ ($j \ge 0$), connectedness of $N$ gives $x_j \in N$ with $d_{g_i}(x_0, x_j) = 2^j r$. Set $\rho_j := 2^{j-2} r < \min\{\frac{1}{8}\diam_{g_i}(N \cap U'),\, r_0/8\}$. By Lemma~\ref{lem:rloc-lip}, $\rloc^{\cM_i}(x_j, t) \le (2^j + 1)r \le 2^{j+1} r = 8\rho_j$. Put $\rho_* := \min\{\frac{1}{4}\rloc^{\cM_i}(x_j, t),\, \frac{1}{2}\rho_j\} \in (0, \rho_j/2]$. Because $2\rho_* \le \rho_j < \frac{1}{4}\diam_{g_i}(N \cap U')$, the component of $\cM_{i, t}$ containing $x_j$ exits $B_{g_i}(x_j, \rho_*) \subset U''$. By Definition~\ref{def:rloc}(3)--(4) applied at the strictly smaller admissible radius $3\rho_* \le \frac{3}{4}\rloc^{\cM_i}(x_j, t) < \rloc^{\cM_i}(x_j, t)$, on $B_{g_i}(x_j, \rho_*)$ the slice $\cM_{i,t} \cap B_{g_i}(x_j, \rho_*)$ contains a smooth connected nearly flat graph over the tangent disk of radius $0.9\,\rho_*$ (with gradient $\le 0.1$ and $|A_{g_i}|_{g_i} \le 10^{-2}(3\rho_*)^{-1}$, lying strictly inside $B_{g_i}(x_j, \rho_*)$), so $\cH^2_{g_i}(\cM_{i,t} \cap B_{g_i}(x_j, \rho_*)) \ge \frac{\pi}{2}\rho_*^2$. Meanwhile, $1$-Lipschitzness on $B_{g_i}(x_j, \rho_*)$ gives $\rloc^{\cM_i}(\cdot, t) \le \rloc^{\cM_i}(x_j, t) + \rho_* \le 17\rho_*$ (checking both cases $\rloc^{\cM_i}(x_j, t) \le 2\rho_j \implies \rloc^{\cM_i} \le 5\rho_*$ and $2\rho_j < \rloc^{\cM_i}(x_j, t) \le 8\rho_j \implies \rloc^{\cM_i} \le 8.5\rho_j = 17\rho_*$). Hence
\[
\int_{B_{g_i}(x_j, 2^{j-2} r) \cap \cM_{i,t}} (\rloc^{\cM_i})^{-2}(\cdot, t)\, d\cH^2_{g_i}
\ge \int_{B_{g_i}(x_j, \rho_*) \cap \cM_{i,t}} (17\rho_*)^{-2}\, d\cH^2_{g_i}
\ge \frac{\pi}{578} > 0.
\]
Since the balls $B_{g_i}(x_j, 2^{j-2} r) \subset U''$ are pairwise disjoint, Claim~\ref{clm:lsc-fatou}(c) yields a uniform bound $J_0$ on the number of admissible $j$, giving $2^{J_0} r \ge \min\{\frac{1}{2}\diam_{g_i}(N \cap U'),\, r_0/2\}$ and hence $C'(t, U, U')\, r \ge \diam_{g_i}(N \cap U')$ (since $\diam_{g_i}(N \cap U') \le D_{g_i}(U') < \infty$, with $D_{g_i}(U') \to D_{g_\infty}(U') < \infty$), proving~\textup{(b)}.

For~\textup{(a)}: set $\bar r := \min\{r_0/4,\, \frac{1}{2}\dist_{g_\infty}(U, \partial U')\} > 0$ (with the convention $\dist_{g_\infty}(U, \emptyset) = +\infty$ if $N^3$ is compact and $U' = N^3$) and split components $N \subset \cM_{i,t} \cap U'$ meeting $U$ at the threshold $\bar r$:
\begin{itemize}
\item If $\inf_{N \cap U} \rloc^{\cM_i}(\cdot, t) < \bar r$, pick $x_0 \in N \cap U$ with $r := \rloc^{\cM_i}(x_0, t) < \bar r$, so $B_{g_i}(x_0, r) \subset U'$ for large $i$. Notice $N$ cannot lie inside $B_{g_i}(x_0, r/2)$ (otherwise at a point $p \in N$ maximizing $d_{g_i}(x_0, \cdot)$ at distance $d < r/2 < r_0/8$, comparison with the geodesic sphere $S_{g_i}(x_0, d)$ gives $|A_{g_i}(p)|_{g_i} \ge 1/d > 2/r > 10^{-2}(\frac{3}{4} r)^{-1}$, contradicting Definition~\ref{def:rloc}(3) at the strictly smaller admissible radius $\frac{3}{4} r < r$). Hence $N \cap B_{g_i}(x_0, r/2)$ is a nearly flat graph exiting $B_{g_i}(x_0, r/2)$ with area $\ge \frac{\pi}{8} r^2$ and $\rloc^{\cM_i} \le \frac{3}{2} r$, contributing $\int_{N \cap B_{g_i}(x_0, r/2)} (\rloc^{\cM_i})^{-2}\, d\cH^2_{g_i} \ge \frac{\pi}{18} > 0$. Claim~\ref{clm:lsc-fatou}(c) bounds the number of such components uniformly.
\item If $\inf_{N \cap U} \rloc^{\cM_i}(\cdot, t) \ge \bar r$, then for any $x_N \in N \cap U$, Definition~\ref{def:rloc}(4) applied at the strictly smaller admissible radius $\frac{3}{4}\bar r < \bar r \le \rloc^{\cM_i}(x_N, t)$ shows that the ball $B_{g_i}(x_N, \frac{3}{4}\bar r)$ meets $\cM_{i,t}$ in a single connected component, so distinct such components are pairwise $\frac{3}{4}\bar r$-separated on $U$. Compactness of $\overline{U}$ bounds their number uniformly. \qedhere
\end{itemize}
\end{proof}

\begin{claim}[Post-dust local smooth convergence]
\label{clm:post-dust}
For every precompact open subset $U$ and almost every $t \in I_\infty$, there exists $\delta(t, U) > 0$ such that, after passing to a subsequence, $\cM_{i, t'} \cap U \to \cM_{\infty, t'} \cap U$ smoothly with multiplicity one for all $t' \in (t, t + \delta(t, U))$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:post-dust}]
Fix a four-layer nested exhaustion of precompact open subsets $U \Subset V \Subset U' \Subset U''$ and $t \in I_\infty$ satisfying Claim~\ref{clm:comp-diam} for the pair $U' \Subset U''$. Partition the uniformly finite family of connected components of $\cM_{i,t} \cap U''$ intersecting $U'$ into $\cM'_{i,t}$ (components with $\inf_{N \cap U'} \rloc^{\cM_i}(\cdot, t) \ge c > 0$ along a subsequence, shrinking $c \le \frac{1}{2}\dist_{g_\infty}(U', \partial U'')$ so that $B_{g_i}(x, c) \Subset U''$ for every $x \in U'$ and all large $i$) and $\cM''_{i,t}$ (components whose $\rloc$ and hence diameter by Claim~\ref{clm:comp-diam}(b) shrink to $0$). Passing to a subsequence:
\begin{itemize}
\item $\cM'_{i,t} \cap U'$ converges smoothly with multiplicity one to a smooth embedded surface $M'_\infty \subset U'$;
\item $\cM''_{i,t} \cap U'$ converges in Hausdorff distance to a finite set of points $M''_\infty \subset \overline{U'}$ disjoint from $M'_\infty$ (since any $x \in M'_\infty$ is a limit of points $x_i \in \cM'_{i, t} \cap U'$ with $\rloc^{\cM_i}(x_i, t) \ge c > 0$, keeping $\cM''_{i,t}$ at distance $\ge r'$ from $x_i$ for every strictly smaller admissible radius $r' \in (0, c)$ by Definition~\ref{def:rloc}(4), hence at distance $\ge c$ from $M'_\infty$ in the limit).
\end{itemize}
Restrict attention to the finite set of dust cluster points $P_{\mathrm{dust}} := M''_\infty \cap \overline{V} \Subset U'$, and choose
\[
  \delta_0 \in \left(0,\, \min\!\left\{\frac{r_0}{6},\; \frac{c}{12},\; \frac{1}{4}\dist_{g_\infty}(U, \partial V),\; \frac{1}{4}\dist_{g_\infty}(V, \partial U'),\; \sqrt{\sup I_\infty - t}\right\}\right)
\]
small enough that $6\delta_0 < \min\{d_{g_\infty}(p, p') : p, p' \in M''_\infty,\, p \neq p'\}$ (whenever $\# M''_\infty \ge 2$) and, for every $p \in P_{\mathrm{dust}}$, the closed ball $\overline{B}_{g_\infty}(p, 3\delta_0)$ is strictly contained in $U'$ (with $\overline{B}_{g_i}(p, 3\delta_0) \Subset U'$ for all large $i$) and disjoint from $M'_\infty$ (so the closed balls $\overline{B}_{g_\infty}(p, 3\delta_0)$ for $p \in P_{\mathrm{dust}}$ are pairwise disjoint and each is disjoint from $M''_\infty \setminus \{p\}$, including any dust points in $M''_\infty \setminus \overline{V}$). Because every component of $\cM_{i, t}$ entering $U'$ belongs to $\cM'_{i, t} \cup \cM''_{i, t}$ (so no unscreened component of $\cM_{i, t} \setminus U'$ can enter $B_{g_i}(p, 3\delta_0) \Subset U'$) and $\cM'_{i, t}$ as well as every dust cluster in $M''_\infty \setminus \{p\}$ stays away from $\overline{B}_{g_i}(p, 3\delta_0)$, for all sufficiently large $i$ the \emph{entire} flow slice satisfies $\cM_{i, t} \cap B_{g_i}(p, 3\delta_0) = \cM''_{i, t} \cap B_{g_i}(p, 3\delta_0) \subset B_{g_i}(p, \varepsilon_i)$ with $\varepsilon_i \to 0$. We now cover $\overline{U}$ by three controlled regions:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{(Dust balls)} For every $p \in P_{\mathrm{dust}}$, Lemma~\ref{lem:barriers}(3) applies directly to the full slice $\cM_{i, t}$ on $B_{g_i}(p, 3\delta_0)$, giving $\cM_{i, t'} \cap B_{g_i}(p, \delta_0) = \emptyset$ for all $t' \in (t + \frac{4\varepsilon_i^2}{3.9},\, t + \frac{\delta_0^2}{4.2}) \cap I_i$.
\item \emph{(Smooth collar)} Set $c' := \min\{\frac{3}{4} c, \dist_{g_\infty}(U, \partial V), \sqrt{\sup I_\infty - t}\}/2 > 0$. By Definition~\ref{def:rloc}(2)--(4) applied at each center $x \in \cM'_{i, t} \cap \overline{V}$ with the strictly smaller admissible radius $\frac{3}{4} c < c \le \rloc^{\cM_i}(x, t)$ (so $\cM_i \cap P_{g_i}(x, t, \frac{3}{4} c)$ is smooth with $|A_{g_i}|_{g_i} \le 10^{-2}(\frac{3}{4} c)^{-1}$ and connected time-slices $B_{g_i}(x, \frac{3}{4} c) \cap \cM_{i, t'}$), on the collar $N_{c'/2}(M'_\infty \cap \overline{U}) \times [t, t + (c')^2/4]$ the flow $\cM_i$ consists solely of the smooth graphical sheets evolving from $\cM'_{i, t}$ (locally a single smooth graphical sheet over each connected component of $M'_\infty \cap \overline{U}$, with no other sheet of $\cM_i$ entering the collar!) and converges smoothly with multiplicity~$1$ to a smooth mean curvature flow $M'_{\infty, t', U}$.
\item \emph{(Empty compact complement)} Consider the compact complement
\[
  K_{\mathrm{emp}} := \overline{U} \setminus \left(N_{c'/2}(M'_\infty \cap \overline{U}) \;\cup\; \bigcup_{p \in P_{\mathrm{dust}}} B_{g_\infty}(p, \delta_0/2)\right) \Subset V \Subset U'.
\]
(Note that $B_{g_\infty}(p, \delta_0/2) \subset B_{g_i}(p, \delta_0)$ for all large $i$ under $g_i \to g_\infty$, so the three regions cover all of $\overline{U}$ with no metric-convergence sliver.)
Because every point of $\cM_{i, t} \cap U'$ lies in $\cM'_{i, t} \cup \cM''_{i, t}$ (which converges locally in Hausdorff distance on compact subsets of $U'$---and in particular on a compact neighborhood of $K_{\mathrm{emp}} \Subset V \Subset U'$---to $M'_\infty \cup M''_\infty$, disjoint from $K_{\mathrm{emp}}$) while $\cM_{i, t} \setminus U'$ stays at distance $\ge \dist_{g_\infty}(V, \partial U') > 0$ from $K_{\mathrm{emp}}$, there exists $r_{\mathrm{emp}} \in (0, r_0]$ such that the \emph{entire} slice $\cM_{i, t}$ is disjoint from $\overline{B}_{g_i}(q, r_{\mathrm{emp}})$ for every $q \in K_{\mathrm{emp}}$ and all large $i$. Applying the empty-ball barrier Lemma~\ref{lem:barriers}(1) legitimately at every $q \in K_{\mathrm{emp}}$ yields $\cM_{i, t'} \cap K_{\mathrm{emp}} = \emptyset$ for all $t' \in [t, t + r_{\mathrm{emp}}^2/5] \cap I_i$.
\end{enumerate}
Setting $\delta(t, U) := \min\{(c')^2/4,\, \delta_0^2/5,\, r_{\mathrm{emp}}^2/5,\, \frac{1}{2}(\sup I_\infty - t)\} > 0$ and using $\mu^i_{t'} \rightharpoonup \mu^\infty_{t'}$ identifies $M'_{\infty, t', U} = \cM_{\infty, t'} \cap U$ with smooth multiplicity-one convergence $\cM_{i, t'} \cap U \to \cM_{\infty, t'} \cap U$ for all $t' \in (t, t + \delta(t, U))$.
\end{proof}

Let $E_U \subset I_\infty$ be the full-measure set of times $t \in I_\infty$ satisfying Claim~\ref{clm:post-dust}, and define the \emph{open} (hence Borel measurable) set $W_U := \bigcup_{t \in E_U} (t, t + \delta(t, U)) \subset I_\infty$. Every $t' \in W_U$ admits subsequential smooth multiplicity-one convergence $\cM_{i, t'} \cap U \to \cM_{\infty, t'} \cap U$. If $Z := I_\infty \setminus W_U$ had positive Lebesgue measure, then $Z \cap E_U$ would have positive Lebesgue measure and hence a Lebesgue density point $t_0 \in Z \cap E_U$, contradicting $(t_0, t_0 + \delta(t_0, U)) \subset W_U = I_\infty \setminus Z$. Thus $W_U$ has full Lebesgue measure in $I_\infty$. Exhausting the ambient space by countably many precompact open sets $U_k$ shows that for almost every $t' \in I_\infty$ (every $t' \in \bigcap_{k=1}^\infty W_{U_k}$), $\cM_{\infty, t'}$ is smooth with multiplicity one (i.e.\ $\mu^\infty_{t'} = \cH^2_{g_\infty} \llcorner \cM_{\infty, t'}$) on every $U_k$, so $t'$ is a regular time of $\cM_\infty$. At any regular time $t \in I_\infty \setminus \{\inf I_\infty\}$ of $\cM_\infty$, weak convergence $\mu^i_t \rightharpoonup \cH^2_{g_\infty} \llcorner \cM_{\infty, t}$ together with Lemma~\ref{lem:brakke-compact}(b) upgrades subsequential convergence to \emph{full-sequence} local smooth multiplicity-one convergence $\cM_{i,t} \to \cM_{\infty, t}$ on every compact subset of the ambient space ($\bR^3$ in Case~1, $N^3$ in Case~2) (while at $t = 0 = \inf I_\infty$ in Case~2, smooth convergence $\cM_{i, 0} \to M_\infty = \cM_{\infty, 0}$ holds directly by hypothesis and componentwise short-time smooth evolution). On the full-measure common regular-time set $\cT_{\reg}(\cM_\infty) \cap \bigcap_{i=1}^\infty (\cT_{\reg}^{\le A}(\cM_i) \cup (I_\infty \setminus I_i))$ (where $\cT_{\reg}^{\le A}(\cM_i) := \{t \in \cT_{\reg}(\cM_i) : \genus(\cM_{i, t}) \le A\}$ has full measure in $I_i$ by Definition~\ref{def:almost-reg}(3)), every global parent slice $\cM_{i, t}$ (for all sufficiently large $i$) is a closed smooth surface of genus $\le A$, so full-sequence smooth multiplicity-one convergence on exhausting compact domains yields $\genus(\cM_{\infty, t}) \le \liminf_{i\to\infty} \genus(\cM_{i, t}) \le A$. For an arbitrary regular time $t \in \cT_{\reg}(\cM_\infty)$ (even if some $\cM_{i, t}$ has a distant singularity escaping to infinity in Case~1), any compact smooth subsurface $K \subset \cM_{\infty, t}$ evolves by smooth isotopy in a short time neighborhood $(t - \eta, t + \eta) \cap I_\infty$ and hence embeds smoothly into $\cM_{\infty, t'}$ for a nearby common regular time $t' \in (t - \eta, t + \eta) \cap I_\infty \cap \cT_{\reg}(\cM_\infty) \cap \bigcap_{i=1}^\infty (\cT_{\reg}^{\le A}(\cM_i) \cup (I_\infty \setminus I_i))$, giving $\genus(K) \le \genus(\cM_{\infty, t'}) \le A$ and therefore $\genus(\cM_{\infty, t}) \le A$ for every regular time $t \in I_\infty$. Combined with Claim~\ref{clm:lsc-fatou}(d) and unit-regularity of $(\mu^\infty_t)$, $\cM_\infty$ is an almost-regular mean curvature flow (and bounded in Case~2).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mult-one} (Multiplicity one, no minimal blow-ups, and finite separated ends)}

\begin{proof}[Proof of Theorem~\ref{thm:mult-one}]
\textup{(1)} Given any blow-up sequence $\cM_i$ based at $(x_i, t_i)$ with $t_i \in [\delta_0, T]$, $x_i$ in a compact subset of $N^3$, and $\lambda_i \to \infty$ (note that if $x_i$ escapes every compact subset, the blow-up limit is empty by Lemma~\ref{lem:barriers}(2)), pass to a subsequence so that $\lambda_i^2(T - t_i) \to a \in [0, \infty]$. Then the rescaled intervals $I_i = [-\lambda_i^2 t_i, \lambda_i^2(T - t_i))$ converge to the \emph{open} limit interval $I_\infty := (-\infty, a)$ (specifically $(-\infty, \infty)$ if $a = \infty$, and $(-\infty, 0)$ if $a = 0$, e.g.\ for backward tangent flows at $t_0 = T$). Applying Theorem~\ref{thm:compactness}(b) (Case~1) on the open interval $I_\infty$ shows that $\cM_i$ converges weakly along a subsequence to the unit-regular Brakke flow of an almost-regular mean curvature flow $\cM_\infty$ in $\bR^3 \times I_\infty$ of multiplicity one. In particular, every backward tangent flow at $(x_0, t_0) \in \overline{\cM}$ ($t_0 \in (0, T]$) is a backward self-similar almost-regular flow $\cS = \{(\sqrt{-s}\, S, s)\}_{s < 0}$ on $T_{x_0} N^3 \times (-\infty, 0) \cong \bR^3 \times (-\infty, 0)$: because almost every $s < 0$ is regular and $\cS$ is self-similar, every $s < 0$ is regular, so $S$ is a smooth properly embedded multiplicity-one self-shrinker of finite genus ($\le \genus(\cM)$) and finite entropy ($\le A$). By~\cite{Bre16} and~\cite[Theorem~3.11]{CHHW22} (see~\cite[Lemma~2.17]{BK24}), $S$ is connected.

\smallskip
\noindent\textup{(2)} Suppose a blow-up limit $\cM_\infty$ of $\cM$ (in the Brakke or smooth sense) is the static flow $\Sigma \times \bR$ of a complete minimal surface $\Sigma \subset \bR^3$ that is not a single multiplicity-one affine plane. Then $\Sigma$ satisfies $\Theta(\Sigma) \le A$ and $\genus(\Sigma) \le A$, hence has finite total curvature. By~\cite[Lemma~2.18]{BK24}, its blow-down $\lim_{\mu \downarrow 0} \mu \Sigma$ is an affine plane of integer multiplicity $k \ge 2$ (as multiplicity $k = 1$ at infinity for a complete minimal surface forces $\Sigma$ to be a flat plane by equality in Euclidean monotonicity). By diagonal extraction of scales $\mu_j \lambda_{i_j} \to \infty$ (with $\lambda_{i_j}$ growing much faster than $\mu_j^{-1}$), this multiplicity-$k$ plane is itself a blow-up limit of $\cM$ in $(N^3, g)$, contradicting Assertion~\textup{(1)}.

\smallskip
\noindent\textup{(3)} Let $\cS = \{(\sqrt{-s}\, S, s)\}_{s < 0}$ be a tangent flow of $\cM$ at $(x_0, t_0) \in \overline{\cM}$ ($t_0 \in (0, T]$), living in flat $T_{x_0} N^3 \cong \bR^3$. By Assertion~\textup{(1)} and~\eqref{eq:area-ratio} (passed to the blow-up limit, where the radius ceiling tends to $\infty$), $S \subset \bR^3$ is a smooth, connected, properly embedded multiplicity-one self-shrinker of finite genus ($\le A$) and global quadratic area ratio $\cH^2(\cS_s \cap B_R(p)) \le \Lambda R^2$ for all $p \in \bR^3$, $R > 0$, and $s < 0$. Moreover, by diagonal extraction in geodesic normal coordinates around $x_0$, every nonempty tangent flow of $\cS$ at any $(x, 0) \in \bR^3 \times \{0\}$ is itself a blow-up limit of $\cM$ at $(x_0, t_0)$, hence a smooth connected multiplicity-one self-shrinker on $\bR^3 \times (-\infty, 0)$ by Assertion~\textup{(1)}. Define the terminal density cone and its spherical link by
\[
  \cC := \{x \in \bR^3 \setminus \{0\} : \Theta(\cS, (x, 0)) > 0\},
  \qquad L := \cC \cap S^2.
\]
We establish the end structure of $S$ directly in four steps (repairing the cylindrical inference in~\cite[Claim~7.6, pp.~53--54]{BK24} and proving finite topology and disjoint links directly, matching~\cite[Theorem~1.1]{Wan16}):
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{(Radial cluster directions and dichotomy on $L$)} By self-similarity of $\cS$, $\Theta(\cS, (\lambda x, 0)) = \Theta(\cS, (x, 0))$ for all $\lambda > 0$, so $\cC$ is a cone. Every radial cluster direction of $S$ at infinity belongs to $L$ with density $\ge 1$: indeed, if $x_j \in S$ satisfies $r_j := |x_j| \to \infty$ and $x_j / r_j \to v \in S^2$, then $(x_j / r_j, -r_j^{-2}) \in \cS$ is a regular point of $\cS$, so for any fixed $s_* < 0$ and large $j$, Euclidean Huisken monotonicity gives $1 = \Theta(\cS, (x_j/r_j, -r_j^{-2})) \le \Theta(\cS, (x_j/r_j, -r_j^{-2}), |s_*| - r_j^{-2}) \to \Theta(\cS, (v, 0), |s_*|)$ (by dominated convergence on $\cS_{s_*}$ under $\cH^2(\cS_{s_*} \cap B_R(0)) \le \Lambda R^2$); letting $s_* \uparrow 0$ yields $\Theta(\cS, (v, 0)) \ge 1$. (In particular, if $L = \emptyset$, then $S$ is compact and the claim holds trivially.) Next, for any $x \in \cC$ and any tangent flow $\cN = \lim_{j\to\infty} D_{\lambda_j}^{(x, 0)}\cS$ ($\lambda_j \to \infty$) at $(x, 0)$, the global area-ratio bound yields $\Theta(\cN, (0, 0)) = \Theta(\cS, (x, 0)) > 0$, so $\cN = \{(\sqrt{-s}\,\Sigma_\cN, s)\}_{s < 0}$ is a nonempty smooth connected multiplicity-one shrinker. For any $h \in \bR$, setting $\alpha_j := 1 + h\lambda_j^{-1} \to 1$, self-similarity $D_{\alpha_j}^{(0, 0)}\cS = \cS$ maps $(\tilde y, \tilde s) \in D_{\lambda_j}^{(x, 0)}\cS$ to $(\alpha_j \tilde y + h x, \alpha_j^2 \tilde s) \in D_{\lambda_j}^{(x, 0)}\cS$; passing to $j \to \infty$ shows that $\Sigma_\cN$ is invariant under translation along $\bR x$. Hence $\Sigma_\cN \cap x^\perp$ is a complete, connected, smooth, properly embedded $1$-dimensional shrinker in $x^\perp \cong \bR^2$, which by Abresch--Langer~\cite[Theorem~A]{AL86} (for closed curves) and the elementary first integral $\kappa e^{-|\gamma|^2/4} \equiv c_0$ of $\kappa = -\frac{1}{2}\langle \gamma, \nu\rangle$ (forcing $c_0 = 0$, hence a straight line through $0$, on any proper unbounded end, since $|c_0| e^{|\gamma|^2/4} = |\kappa| \le \frac{1}{2}|\gamma|$ cannot hold as $|\gamma| \to \infty$ unless $c_0 = 0$) is either a line through $0$ or the circle $S^1(\sqrt{2})$. Thus $\cN$ is either a multiplicity-$1$ static plane containing $\bR x$ ($\Theta(\cS, (x, 0)) = 1$) or the unique multiplicity-$1$ round shrinking cylinder $\mathrm{Cyl}(x) := \{(\sqrt{-2s}\, S^1 \times \bR\hat x, s)\}_{s < 0}$ of radius $\sqrt{2}$ at $s = -1$ with axis $\bR x$ ($\Theta(\cS, (x, 0)) = \lambda_1 := \sqrt{2\pi/e} > 1$). In particular, $L = \{v \in S^2 : \Theta(\cS, (v, 0)) \ge 1\} = L_{\reg} \sqcup L_{\mathrm{cyl}}$ splits into $L_{\reg} := \{v \in L : \Theta(\cS, (v, 0)) = 1\}$ and $L_{\mathrm{cyl}} := \{v \in L : \Theta(\cS, (v, 0)) = \lambda_1\}$. By upper semicontinuity of $v \mapsto \Theta(\cS, (v, 0)) = \inf_{\tau > 0} \Theta(\cS, (v, 0), \tau)$ on $S^2$, $L$ is compact.

\item \emph{(Regular conical part and isolatedness of $L_{\mathrm{cyl}}$)} At every $v \in L_{\reg}$, since $\Theta(\cS, (v, 0)) = 1$, there exist $\tau_0 \in (0, 1/4)$ and $\rho_v \in (0, \min\{1/4, \sqrt{\tau_0/32}\})$ such that $\Theta(\cS, Y, r^2) \le \Theta(\cS, Y, \tau_0 + s) \le 1 + \frac{1}{2}\bar{\varepsilon}_{\White}$ for all $Y = (y, s) \in \cS \cap U_v$ and all $0 < r < d_P(Y, U_v^c)$ (since $d_P(Y, U_v^c)^2 \le 16\rho_v^2 < \tau_0 + s$), where $U_v := B_{2\rho_v}(v) \times (-4\rho_v^2, 4\rho_v^2)$. Applying White's local regularity theorem~\cite[Theorem~3.1, Remark~3.3, Corollary~3.4, and Proof of Theorem~3.5, pp.~1497--1502]{Whi05} to the truncated smooth flows $\cS \cap U_v \cap \{s \le s_k\}$ ($s_k \uparrow 0$) yields uniform $C^k$ bounds extending $\cS$ smoothly up to $s = 0$ on $B_{\rho_v}(v) \times (-\rho_v^2/4, 0]$; shrinking $\rho_v$ using $\Theta(\cS, (v, 0)) = 1$, the terminal slice $\Sigma_v := \lim_{s \uparrow 0} (\cS_s \cap B_{\rho_v}(v))$ is a single smooth embedded multiplicity-$1$ sheet through $v$ with no other points of $\cS$ in $B_{\rho_v}(v) \times (-\rho_v^2/4, 0)$. Hence, by self-similarity of $\cS$, $\cC \cap B_{\rho_v}(v) = \Sigma_v$ is locally invariant under radial scaling $y \mapsto \lambda y$ ($\lambda$ near $1$) and is therefore a smooth embedded cone surface meeting $S^2$ orthogonally, so $L \cap B_{\rho_v}(v) = \Sigma_v \cap S^2 \subset L_{\reg}$ is a smooth embedded $1$-submanifold of $S^2$.

At every $v \in L_{\mathrm{cyl}}$, the unique tangent flow $\mathrm{Cyl}(v)$ at $(v, 0)$ yields full-family smooth multiplicity-$1$ convergence $D_\lambda^{(v, 0)}\cS \to \mathrm{Cyl}(v)$ in $C^\infty_{\loc}(\bR^3 \times (-\infty, 0))$ as $\lambda \to +\infty$ (by uniqueness of subsequential limits and Lemma~\ref{lem:brakke-compact}(b)), whose $s = -1$ slice reads $S - \lambda v \to S^1(\sqrt{2}) \times \bR v$ in $C^\infty_{\loc}(\bR^3)$. We claim that $v$ is an \emph{isolated} point of $L$. Otherwise, take $w_j \in L \setminus \{v\}$ with $w_j \to v$, write $w_j = \alpha_j v + \beta_j$ ($\beta_j \perp v$, $\rho_j := |\beta_j| \to 0^+$, $\alpha_j - 1 = O(\rho_j^2)$), and pass to a subsequence with $\beta_j / \rho_j \to b_\infty \in S^2 \cap v^\perp$. Under $\cS^{(j)} := D_{\rho_j^{-1}}^{(v, 0)}\cS \rightharpoonup \mathrm{Cyl}(v)$, the points $\tilde w_j := \rho_j^{-1}(w_j - v) \to b_\infty$ satisfy $1 \le \Theta(\cS, (w_j, 0)) = \Theta(\cS^{(j)}, (\tilde w_j, 0)) \le \Theta(\cS^{(j)}, (\tilde w_j, 0), |s_*|)$ for every fixed $s_* < 0$; letting $j \to \infty$ (with uniform quadratic area-ratio tail control) and then $s_* \uparrow 0$ yields $1 \le \Theta(\mathrm{Cyl}(v), (b_\infty, 0)) = 0$ (since $b_\infty \notin \bR v$), a contradiction. Because $L$ is compact and every point of $L_{\mathrm{cyl}}$ is isolated in $L$, $L_{\mathrm{cyl}} = \{v_1, \dots, v_q\}$ is finite, and $L_{\reg} = L \setminus L_{\mathrm{cyl}}$ is a compact smooth embedded $1$-submanifold of $S^2$, hence a finite disjoint union of smooth embedded simple closed curves $\Gamma_1, \dots, \Gamma_m \subset S^2$ pairwise disjoint from each other and from $L_{\mathrm{cyl}}$.

\item \emph{(Exact cylindrical ends---one per $v_j \in L_{\mathrm{cyl}}$)} Choose pairwise disjoint open neighborhoods $U_1, \dots, U_m \subset S^2$ of $\Gamma_1, \dots, \Gamma_m$ and $V_j := B_{S^2}(v_j, \delta_j)$ ($\delta_j \in (0, 1/4)$) of $v_j$ ($1 \le j \le q$, with $\overline{B_{S^2}(v_j, 2\delta_j)} \cap L = \{v_j\}$). For each $v_j \in L_{\mathrm{cyl}}$, we claim that the transverse distance $d(x) := |x - (x \cdot v_j) v_j|$ is uniformly bounded on $S \cap \Gamma(V_j)$, where $\Gamma(V_j) := \{r w : r > 0,\, w \in V_j\}$. Suppose by contradiction that $x_k \in S \cap \Gamma(V_j)$ satisfies $d_k := d(x_k) \to \infty$ (hence $|x_k| \to \infty$). Passing to a subsequence, $x_k/|x_k|$ converges to a point of $L \cap \overline{V_j} = \{v_j\}$ by~\textup{(i)}; writing $x_k = a_k v_j + b_k$ ($b_k \perp v_j$, $|b_k| = d_k$), we have $a_k \to +\infty$, $d_k / a_k \to 0$, and (along a subsequence) $b_k / d_k \to b_\infty \in S^2 \cap v_j^\perp$. Rescaling $\cS$ around $(a_k v_j, 0)$ by $d_k^{-1}$ and using self-similarity $D_{a_k}^{(0, 0)}\cS = \cS$ gives $\widetilde{\cS}^{(k)} := D_{d_k^{-1}}^{(a_k v_j, 0)}\cS = D_{a_k/d_k}^{(v_j, 0)}\cS \rightharpoonup \mathrm{Cyl}(v_j)$ as $a_k / d_k \to \infty$, while the regular points $(x_k, -1) \in \cS$ map to $X_k := (b_k/d_k, -d_k^{-2}) \to (b_\infty, 0)$. For any fixed $s_* < 0$ and large $k$, Huisken monotonicity gives $1 = \Theta(\widetilde{\cS}^{(k)}, X_k) \le \Theta(\widetilde{\cS}^{(k)}, X_k, |s_*| - d_k^{-2})$; sending $k \to \infty$ and then $s_* \uparrow 0$ again gives $1 \le \Theta(\mathrm{Cyl}(v_j), (b_\infty, 0)) = 0$, a contradiction. Thus there exists $M_j \in [2, \infty)$ such that $d(x) \le M_j$ on $S \cap \Gamma(V_j)$. Combining this with full-family multiplicity-one smooth convergence $S - a v_j \to S^1(\sqrt{2}) \times \bR v_j$ in $C^\infty_{\loc}(\bR^3)$ on the solid cylinder $\{t v_j + b : |t| \le 2,\, b \perp v_j,\, |b| \le M_j + 2\}$ yields $A_j \ge \max\{2(M_j + 2)/\sin\delta_j,\, 10\}$ such that for every $a \ge A_j$, $(S - a v_j) \cap \{|t| \le 2,\, |b| \le M_j + 2\}$ is a single smooth normal graph over $S^1(\sqrt{2}) \times [-2, 2] v_j$ with $|b| \in (1, 2)$ and all derivatives tending to $0$ as $a \to +\infty$ (and no other points of $S - a v_j$ in that cylinder). Gluing these overlapping smooth normal graphs over the axial half-cylinder $\{(a, \omega) : a \ge A_j,\, \omega \in S^1(v_j^\perp)\}$ (note $\{a v_j + b : a \ge A_j,\, |b| \le M_j + 2\} \subset \Gamma(V_j)$ since $A_j \ge 2(M_j + 2)/\sin\delta_j$) writes $S \cap \Gamma(V_j) \cap \{x \cdot v_j \ge A_j\}$ as a single smooth normal graph $X(a, \omega) = a v_j + (\sqrt{2} + u(a, \omega))\omega$ with $\|u(a, \cdot)\|_{C^k(S^1(v_j^\perp))} \to 0$ as $a \to +\infty$ for every $k \ge 0$ and $|u| < 1/2$ (so its image lies inside $\{x \in \bR^3 : x \cdot v_j \ge A_j,\, d(x) < 2\} \subset \Gamma(V_j)$). Increasing $A_j$ if needed so that $\partial_a |X(a, \omega)|^2 = 2a + 2(\sqrt{2} + u)\partial_a u > 0$ for all $a \ge A_j$ and setting $R_j := \sqrt{(A_j + 2)^2 + M_j^2}$, every $x = a v_j + b \in S \cap \Gamma(V_j)$ with $|x| \ge R_j$ obeys $|b| \le M_j$ and $a = \sqrt{|x|^2 - |b|^2} \ge A_j + 2$ (as $x \cdot v_j > 0$ on $\Gamma(V_j)$). By the implicit function theorem, for every $R \ge R_j$ the equation $|X(a, \omega)| = R$ has a unique smooth solution $a = a_R(\omega) = \sqrt{R^2 - 2} + o(1) > A_j$, so $S \cap \Gamma(V_j) \cap \{|x| \ge R\} = \{X(a, \omega) : \omega \in S^1(v_j^\perp),\, a \ge a_R(\omega)\}$ is a single smooth annular cylindrical end $E^{\mathrm{cyl}}_j \cong S^1 \times [0, \infty)$ meeting $\partial B_R(0)$ transversely in a single smooth circle and smoothly asymptotic to $S^1(\sqrt{2}) \times \bR_+ v_j$ as $a \to +\infty$.

\item \emph{(Exact conical ends, no escaping components, finite topology, and disjoint links)} For each $\Gamma_i \subset L_{\reg}$, covering $\Gamma_i$ by finitely many regularity balls $B_{\rho_v/2}(v)$ from~\textup{(ii)} and shrinking $U_i$ if needed gives a neighborhood $W_i \subset \bR^3$ of $\Gamma_i$ and $\delta_i > 0$ on which $\cS \cap (W_i \times (-\delta_i, 0])$ is a single smooth multiplicity-one sheet converging in $C^\infty$ as $s \uparrow 0$ to the regular cone $\cC(\Gamma_i) \cap W_i$ (where $\cC(\Gamma_i) := \{r w : r > 0,\, w \in \Gamma_i\}$), which meets $S^2$ orthogonally along $\Gamma_i$. Hence there exists $R_i \ge \delta_i^{-1/2}$ such that for every $r \ge R_i$, the rescaled spherical slice $(r^{-1} S) \cap (S^2 \cap U_i) = \cS_{-r^{-2}} \cap (S^2 \cap U_i)$ is a single smooth embedded circle converging in $C^\infty(S^2)$ to $\Gamma_i$ with $O(r^{-2})$ normal displacement; taking the union over $r \ge R_i$ shows that $E^{\mathrm{con}}_i := S \cap \{|x| \ge R_i,\, x/|x| \in U_i\} \cong S^1 \times [0, \infty)$ is a single smooth graphical end over $\cC(\Gamma_i)$ intersecting $\partial B_r(0)$ transversely for all $r \ge R_i$, with $r^{-1} E^{\mathrm{con}}_i \to \cC(\Gamma_i)$ in $C^\infty_{\loc}(\bR^3 \setminus \{0\})$ and unscaled normal height decaying as $O(|x|^{-1})$ along with all derivatives. With these final shrunk neighborhoods $U_1, \dots, U_m$, the compact complement $K_{\mathrm{out}} := S^2 \setminus \big(\bigcup_{i=1}^m U_i \cup \bigcup_{j=1}^q V_j\big)$ is disjoint from $L$, so~\textup{(i)} yields $R_{\mathrm{out}} < \infty$ such that $S \cap \{r w : r \ge R_{\mathrm{out}},\, w \in K_{\mathrm{out}}\} = \emptyset$. Setting $R_* := \max\{R_{\mathrm{out}}, \max_i R_i, \max_j R_j\}$ and truncating each end to $\{|x| \ge R_*\}$, the exterior $S \setminus B_{R_*}(0)$ is the disjoint union of the $m + q$ pairwise separated smooth annular ends $E^{\mathrm{con}}_1, \dots, E^{\mathrm{con}}_m, E^{\mathrm{cyl}}_1, \dots, E^{\mathrm{cyl}}_q$, whose asymptotic subsets $\{\Gamma_1, \dots, \Gamma_m, \{v_1\}, \dots, \{v_q\}\} \subset S^2$ are pairwise disjoint; since $S \cap \overline{B_{R_*}(0)}$ is a compact smooth surface with $m + q$ boundary circles, $S$ has finite topology (matching~\cite[Theorem~1.1]{Wan16}).
\end{enumerate}
Smoothness of $S$ together with smooth convergence along its finitely many ends to regular cones (where $|\nabla^k A| \to 0$) or round cylinders of radius $\sqrt{2}$ yields uniform curvature bounds $C_k := \sup_S |\nabla^k A_S| < \infty$ for all $k \ge 0$. To establish positive tubular reach in $\bR^3$, observe first that because $S \subset \bR^3$ is smooth, connected, and properly embedded, it is two-sided with a global smooth unit normal field $\nu_S : S \to S^2$. If $C_0 = 0$, then $S$ is a flat plane and $\Phi(p, \sigma) := p + \sigma \nu_S(p)$ is a global diffeomorphism; assume $C_0 > 0$. For $|\sigma| < (4C_0)^{-1}$, the differential $d\Phi_{(p, \sigma)}$ is everywhere invertible since the principal curvatures of $S$ satisfy $|\kappa_\alpha| \le C_0$, so positive tubular reach reduces to injectivity of $\Phi$ on $S \times (-\delta, \delta)$ for some $\delta \in (0, (4C_0)^{-1})$.

Suppose by contradiction that no such $\delta > 0$ exists. Then for every $i > 4C_0$ there exist $(p_i, \sigma_i) \neq (q_i, \sigma'_i)$ in $S \times (-1/i, 1/i)$ with $p_i + \sigma_i \nu_S(p_i) = q_i + \sigma'_i \nu_S(q_i)$; necessarily $p_i \neq q_i$ and $0 < d_i := |p_i - q_i| \le |\sigma_i| + |\sigma'_i| < 2/i \to 0$. We claim that the intrinsic distance obeys $d_S(p_i, q_i) > (4C_0)^{-1}$. Otherwise, setting $L_i := d_S(p_i, q_i) \in (0, (4C_0)^{-1}]$ and taking a unit-speed intrinsic geodesic $\gamma : [0, L_i] \to S$ from $p_i$ to $q_i$ with $e := \gamma'(0) \in T_{p_i} S$, we have $|\gamma''(u)| \le |A_S(\gamma(u))| \le C_0$ and $|(\nu_S \circ \gamma)'(u)| \le C_0$, so $\gamma'(u) \cdot e \ge 1 - C_0 u$ and $|\nu_S(q_i) - \nu_S(p_i)| \le C_0 L_i$; hence
\begin{align*}
\frac{7}{8} L_i \le \int_0^{L_i} (1 - C_0 u)\, du
&\le (q_i - p_i) \cdot e
= \big(\sigma_i \nu_S(p_i) - \sigma'_i \nu_S(q_i)\big) \cdot e \\
&= -\sigma'_i \big(\nu_S(q_i) - \nu_S(p_i)\big) \cdot e
\le |\sigma'_i|\, C_0 L_i < \frac{1}{4} L_i,
\end{align*}
a contradiction. Thus $d_S(p_i, q_i) > (4C_0)^{-1}$, so the intrinsic geodesic balls $U_i := B_S(p_i, (8C_0)^{-1})$ and $V_i := B_S(q_i, (8C_0)^{-1})$ are disjoint smooth subsets of $S$. By the same geodesic bound on balls of radius $(8C_0)^{-1}$, orthogonal projection of $U_i$ (resp.\ $V_i$) onto $T_{p_i} S$ (resp.\ $T_{q_i} S$) covers the disk $B^{T_{p_i} S}(0, (10C_0)^{-1})$ (resp.\ $B^{T_{q_i} S}(0, (10C_0)^{-1})$ shifted by $q_i$), identifying a smooth sub-patch of $U_i$ (resp.\ $V_i$) with a smooth graph over that disk with gradient $\le 1/4$ and Hessian $\le 2C_0$.

Now set $\lambda_i := d_i^{-1} \to \infty$ and form the parabolically rescaled flows $\cS^i := D_{\lambda_i}^{(p_i, -1)} \cS$ on $I_i := [-\frac{1}{2}\lambda_i^2, \frac{1}{2}\lambda_i^2]$ (corresponding to $s \in [-3/2, -1/2]$ in $\cS$, where $\cS_s = \sqrt{-s}\, S$ obeys $|\nabla^k A_{\cS_s}| \le 2^{(k+1)/2} C_k$ globally). On $I_i$, $\cS^i$ is a smooth complete properly embedded mean curvature flow obeying $|\nabla^k A_{\cS^i}| \le 2^{(k+1)/2} C_k \lambda_i^{-(k+1)} \to 0$ globally for all $k \ge 0$, and in particular $|H_{\cS^i}| \le 2 C_0 \lambda_i^{-1} \to 0$. Because each slice $\cS^i_\tau$ is smooth, complete, and properly embedded in $\bR^3$ and the smooth tangent vector field $\partial_\tau + H_{\cS^i}$ on the spacetime track $\cS^i$ has uniformly bounded spatial velocity $|H_{\cS^i}| \le 2 C_0 \lambda_i^{-1}$, its normal flow diffeomorphism $X^i(\cdot, \tau) : \cS^i_0 \to \cS^i_\tau$ ($\partial_\tau X^i = H_{\cS^i}$, $X^i(\cdot, 0) = \mathrm{id}$) is globally defined and bijective across all $\tau \in I_i$, obeying $|X^i(x, \tau) - x| \le 2 C_0 \lambda_i^{-1} |\tau|$. Hence $\tilde U_i(\tau) := X^i(\lambda_i(U_i - p_i), \tau)$ and $\tilde V_i(\tau) := X^i(\lambda_i(V_i - p_i), \tau)$ remain disjoint smooth subsets of $\cS^i_\tau$ for all $\tau \in I_i$. Passing to a subsequence, $\tilde q_i := \lambda_i(q_i - p_i) \in S^2$ converges to $\tilde q_\infty \in S^2$, while for every $\tau \in \bR$, $\tilde U_i(\tau)$ and $\tilde V_i(\tau)$ converge smoothly on compact subsets of $\bR^3$ to affine planes $P_1 \ni 0$ and $P_2 \ni \tilde q_\infty$, respectively. Disjointness of $\tilde U_i(0)$ and $\tilde V_i(0)$ rules out transverse intersection, forcing $P_1 \parallel P_2$ (either $P_1 = P_2$ or $P_1 \cap P_2 = \emptyset$). By diagonal extraction from the tangent-flow sequence $\cM^{\mu_m}$ defining $\cS$ (choosing scales $\mu_{m_i} \gg i\,\lambda_i(|p_i| + 1)$ so that the shifted basepoints $x_i := \exp_{x_0}^g(\mu_{m_i}^{-1} p_i)$ converge to $x_0$ and stay in a compact subset of $N^3$ even if $|p_i| \to \infty$), a further subsequence of $\cS^i$ converges weakly as unit-regular integral Brakke flows on $\bR^3 \times (-\infty, \infty)$ to a blow-up limit $\cS_\infty = (\mu^{\cS_\infty}_\tau)_{\tau \in \bR}$ of $\cM$, which by Assertion~\textup{(1)} is an almost-regular flow of multiplicity one. For every nonnegative $\varphi \in C_c^0(\bR^3)$ and every $\tau \in \bR$, disjointness of $\tilde U_i(\tau)$ and $\tilde V_i(\tau)$ gives
\[
\int_{\bR^3} \varphi\, d\mu^{\cS^i}_\tau \ge \int_{\tilde U_i(\tau)} \varphi\, d\cH^2 + \int_{\tilde V_i(\tau)} \varphi\, d\cH^2
\;\longrightarrow\; \int_{P_1} \varphi\, d\cH^2 + \int_{P_2} \varphi\, d\cH^2,
\]
so $\mu^{\cS_\infty}_\tau \ge \cH^2 \llcorner P_1 + \cH^2 \llcorner P_2$. Moreover, since $|H_{\cS^i}| \le 2 C_0 \lambda_i^{-1} \to 0$ and $\cH^2(\cS^i_\tau \cap B_R(0)) \le \Lambda R^2$ uniformly (by~\eqref{eq:area-ratio}), local exact Brakke equality (Lemma~\ref{lem:brakke-compact}(c)) yields $\big|\int \varphi\, d\mu^{\cS^i}_{\tau_2} - \int \varphi\, d\mu^{\cS^i}_{\tau_1}\big| \le C(\varphi, \Lambda, C_0)\, |\tau_2 - \tau_1|\, \lambda_i^{-1} \to 0$ for every $\varphi \in C_c^2(\bR^3)$, so $\mu^{\cS_\infty}_\tau \equiv \mu_0$ is static (independent of $\tau \in \bR$). If $P_1 = P_2$, then $\mu_0 \ge 2\cH^2 \llcorner P_1$, contradicting multiplicity one of $\cS_\infty$ (Assertion~\textup{(1)}). If $P_1 \neq P_2$, then any blow-down limit $\lim_{\mu \downarrow 0} D_\mu^{(0, 0)} \cS_\infty$ (again a blow-up limit of $\cM$ by diagonal extraction) is static with slice measure $\ge \lim_{\mu \downarrow 0}(\cH^2 \llcorner \mu P_1 + \cH^2 \llcorner \mu P_2) = 2\cH^2 \llcorner P_1$ (since $0 \in P_1$ and $\mu P_2 = P_1 + \mu \tilde q_\infty \to P_1$), again contradicting Assertion~\textup{(1)}. Therefore $\Phi$ is injective on $S \times (-\delta, \delta)$ for some $\delta \in (0, (4C_0)^{-1})$, establishing positive tubular reach and bounded geometry of $S$ in $\bR^3$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sing-dim} (Curved quantitative stratification and backward isolation)}

Rather than invoking the flat-space quantitative stratification theorem~\cite{CHN13} as a black box, we give a self-contained curved quantitative stratification proof directly from our monotone functional $\Thhat_X(\tau)$ of Proposition~\ref{prop:mono}.

Fix a compact spacetime region $K \times [T_1, T_2] \subset N^3 \times (0, T)$, and set $\tau_0 := \min\{T_1, T - T_2, r_0^2\}/4 > 0$. Define the parabolic distance on $N^3 \times I$ by $d_P((x, t), (y, s)) := \max\{d_g(x, y), |t - s|^{1/2}\}$. For $X = (x, t) \in K \times [T_1, T_2]$ and $s \in (0, \sqrt{\tau_0}]$, let $\cM_{X, s}$ denote the parabolic rescaling of $\cM$ by $s^{-1}$ centered at $X$ in $g$-geodesic normal coordinates $\exp_x^{-1}$, living on $B_{s^{-1} r_{\inj}}(0) \times (-s^{-2} t, s^{-2}(T - t))$ with rescaled metric $g_{X, s} := s^{-2} (\exp_x^g \circ s)^* g$. Fix a countable family $\{\varphi_\ell\}_{\ell \ge 1} \subset C_c^0(\bR^3 \times (-\infty, 0))$ with $\|\varphi_\ell\|_{C^0} \le 1$ such that for every $m \in \bN$, on the compact cylinder $K_m := \overline{B_m(0)} \times [-m, -1/m]$ the subfamily $\{\varphi_\ell : \supp\varphi_\ell \subset \Int K_m\}$ is uniformly dense in the closed unit ball $\{f \in C_0(\Int K_m) : \|f\|_{C^0} \le 1\}$, and $\{\varphi_\ell\}$ also contains explicit nonnegative cutoffs $\chi_m \in C_c^0(\Int K_{m+1}; [0, 1])$ with $\chi_m \equiv 1$ on $K_m$; define the full-exhaustion spacetime metric
\[
d_B(\cN_1, \cN_2) := \sum_{\ell=1}^\infty 2^{-\ell} \min\!\left\{1,\; \left|\int_{-\infty}^0 \int_{\bR^3} \varphi_\ell(y, \tau)\, d\nu^1_\tau(y)\, d\tau - \int_{-\infty}^0 \int_{\bR^3} \varphi_\ell(y, \tau)\, d\nu^2_\tau(y)\, d\tau\right|\right\}
\]
metrizing weak convergence of the spacetime Radon measures $\nu_\tau \otimes d\tau$ on all of $\bR^3 \times (-\infty, 0)$ (extending the time-slice measures of $\cM_{X, s}$ by $0$ outside its expanding domain $B_{s^{-1} r_{\inj}}(0) \times (-s^{-2} t, 0)$; by density in the closed unit ball of $C_0(\Int K_m)$ and the presence of $\chi_m \in \{\varphi_\ell\}$, $d_B(\cN_j, \cN) \to 0$ guarantees uniform local mass bounds $\sup_j (\nu^j_\tau \otimes d\tau)(K_m) < \infty$ and hence $\nu^j_\tau \otimes d\tau \rightharpoonup \nu_\tau \otimes d\tau$ against every $f \in C_c^0(\bR^3 \times (-\infty, 0))$). Note that by the uniform local area-ratio bound~\eqref{eq:area-ratio} and dominated convergence in $\tau$, weak convergence of unit-regular Brakke flows $\cM_{X_j, s_j} \rightharpoonup \cN$ on $\bR^3 \times (-\infty, 0)$ implies $d_B(\cM_{X_j, s_j}, \cN) \to 0$.

Recall that a Euclidean ancient Brakke flow $\cN = (\nu_s)_{s < 0}$ in $\bR^3 \times (-\infty, 0)$ is \emph{invariant under translation by $Y = (v, h) \in \bR^3 \times \bR$} if $\nu_{s + h} = (\tau_v)_\# \nu_s$ whenever both $s < 0$ and $s + h < 0$; it is \emph{$k$-symmetric} ($k \in \{0, 1, 2, 3, 4\}$) if it is backward self-similar about $(0, 0)$ ($D_\lambda \cN = \cN$ for all $\lambda > 0$) and its symmetry spine $S(\cN) := \{Y \in \bR^3 \times \bR : \cN \text{ is invariant under translation by } Y\}$ has parabolic dimension $\dim_P S(\cN) \ge k$ (where spatial lines have parabolic dimension~$1$ and the time axis $\{0\} \times \bR$ has parabolic dimension~$2$). Note that if a backward self-similar flow $\cN$ on $(-\infty, 0)$ is invariant under translation by $(v, h)$ with $h \neq 0$ (replacing $(v, h)$ by $(-v, -h)$ if needed, assume $h < 0$), then conjugating by $D_\alpha$ ($\alpha > 0$) gives invariance under $(\alpha v, \alpha^2 h)$. For any $s < 0$ and any $\alpha > 0$ small enough that $s - 2\alpha^2 h = s + 2\alpha^2 |h| < 0$, shifting $s - 2\alpha^2 h < 0$ backward by $(2\alpha v, 4\alpha^2 h)$ and shifting $s < 0$ backward twice by $(\alpha v, \alpha^2 h)$ both land at $s + 2\alpha^2 h < 0$ with the same spatial shift $2\alpha v$, giving $(\tau_{2\alpha v})_\# \nu_{s - 2\alpha^2 h} = \nu_{s + 2\alpha^2 h} = (\tau_{2\alpha v})_\# \nu_s$ and hence $\nu_{s - 2\alpha^2 h} = \nu_s$; thus $s \mapsto \nu_s$ is constant on $(-\infty, 0)$ and $S(\cN)$ contains $\{0\} \times \bR$. Consequently, every $2$-symmetric flow is either a static cone or invariant under a $2$-dimensional spatial plane $V \times \{0\}$, and every $1$-symmetric flow is either a static cone or invariant under a spatial line $\bR v \times \{0\}$. We say $\cM$ is \emph{$(k, \eta)$-symmetric at $(X, s)$} if $d_B(\cM_{X, s}, \cN) < \eta$ for some Euclidean $k$-symmetric ancient Brakke flow $\cN$. For $s_* \in (0, \sqrt{\tau_0}]$ and $r \in (0, s_*]$, define the curved quantitative $k$-stratum
\begin{equation}
\label{eq:quant-strat}
\cS^k_{\eta, r}(\cM; s_*) := \big\{X \in K \times [T_1, T_2] : \cM \text{ is not } (k+1, \eta)\text{-symmetric at } (X, s)\ \forall\, s \in [r, s_*]\big\}.
\end{equation}

\begin{proposition}[Curved quantitative cone-splitting and Minkowski covering bound]
\label{prop:qstrat}
Fix $k \in \{0, 1\}$, $\eta > 0$, and $\varepsilon > 0$. There exist constants $\gamma = \gamma(\varepsilon) \in (0, 1/10)$, $\delta_2 = \delta_2(\cM, K, T_1, T_2, \eta, \gamma) > 0$, $s_2 = s_2(\cM, K, T_1, T_2, \eta, \gamma) \in (0, \min\{\sqrt{\delta_2}\, r_0,\, \sqrt{\delta_2 \tau_0},\, r_0/4\}]$ (ensuring $\delta_2^{-1} s^2 \le \min\{r_0^2, \tau_0\}$ and $t - \delta_2^{-1} s^2 > 0$ for all $(x, t) \in K \times [T_1, T_2]$ and $s \in (0, s_2]$), and $C = C(\cM, \varepsilon, K, T_1, T_2, \eta, N^3, g) < \infty$ (depending on the fixed flow $\cM$) such that taking $s_* = s_2$ in~\eqref{eq:quant-strat}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Curved cone-splitting)} For every $X = (x, t) \in K \times [T_1, T_2]$ and $s \in (0, s_2]$, if $\cM$ is not $(k+1, \eta)$-symmetric at $(X, s)$ and $\Thhat_X(\delta_2^{-1} s^2) - \Thhat_X(\delta_2 s^2) \le \delta_2$, then there exists a bounded local affine parabolic subset $L_{X, s} \subset B_g(x, r_0) \times \{t\}$ of parabolic dimension $k$ through $X$ in geodesic normal coordinates ($L_{X, s} = \{X\}$ if $k = 0$; $L_{X, s} = \exp_x([-2s, 2s]\, v) \times \{t\}$ for a unit vector $v \in T_x N^3$ if $k = 1$) such that every $Y \in P_g(X, s)$ obeying $\Thhat_Y(\delta_2^{-1} s^2) - \Thhat_Y(\delta_2 s^2) \le \delta_2$ satisfies $d_P(Y, L_{X, s}) < \frac{1}{4}\gamma s$.
\item \emph{(Minkowski covering bound)} For every $r \in (0, s_2]$, $\cS^k_{\eta, r}(\cM; s_2)$ can be covered by at most $C\, r^{-(k + \varepsilon)}$ parabolic balls of radius $r$. In particular, for any fixed $s_* \in (0, \sqrt{\tau_0}]$ with $s_2 \le s_*$, since $\cS^k_{\eta, r}(\cM; s_*) \subset \cS^k_{\eta, r}(\cM; s_2)$, the nested limit $\bigcap_{r > 0} \cS^k_{\eta, r}(\cM; s_*)$ has upper parabolic Minkowski dimension $\le k + \varepsilon$ (and hence $\le k$ upon letting $\varepsilon \downarrow 0$).
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Suppose by contradiction that for some $\gamma \in (0, 1/10)$ and $\eta > 0$, there exist sequences $\delta_j \to 0^+$, $s_j \in (0, \min\{\delta_j^2 r_0, r_0/4\}]$ (so $\delta_j^{-1} s_j^2 \le \delta_j^3 r_0^2 \to 0$), and $X_j = (x_j, t_j) \in K \times [T_1, T_2]$ such that $\cM$ is not $(k+1, \eta)$-symmetric at $(X_j, s_j)$, $\Thhat_{X_j}(\delta_j^{-1} s_j^2) - \Thhat_{X_j}(\delta_j s_j^2) \le \delta_j$, and:
\begin{itemize}
\item for $k = 0$: there exists $Y_j \in P_g(X_j, s_j)$ with $d_P(Y_j, X_j) \ge \frac{1}{4}\gamma s_j$ and $\Thhat_{Y_j}(\delta_j^{-1} s_j^2) - \Thhat_{Y_j}(\delta_j s_j^2) \le \delta_j$;
\item for $k = 1$: since every $Y = (y, t') \in P_g(X_j, s_j)$ has rescaled normal coordinates $\tilde y = s_j^{-1}\exp_{x_j}^{-1}(y) \in B^{\bR^3}(0, 1)$ (whose orthogonal projection onto $\bR v$ lies inside $[-1, 1]\, v \subset [-2, 2]\, v$), failure of the conclusion with $L_{X_j, s_j} = \exp_{x_j}([-2s_j, 2s_j]\, v) \times \{t_j\}$ yields $Y_{1,j}, Y_{2,j} \in P_g(X_j, s_j)$ both obeying $\Thhat_{Y_{\ell,j}}(\delta_j^{-1} s_j^2) - \Thhat_{Y_{\ell,j}}(\delta_j s_j^2) \le \delta_j$ such that $d_P(Y_{1,j}, X_j) \ge \frac{1}{4}\gamma s_j$ and either $|t(Y_{1,j}) - t(X_j)| \ge (\frac{1}{4}\gamma s_j)^2$, or $|t(Y_{2,j}) - t(X_j)| \ge (\frac{1}{4}\gamma s_j)^2$, or the rescaled spatial vectors $\tilde y_{1,j}, \tilde y_{2,j} \in B^{\bR^3}(0, 1)$ satisfy $\dist_{\Eucl}(\tilde y_{2,j}, \bR \tilde y_{1,j}) \ge \frac{1}{5}\gamma$ (since geodesic normal coordinates on $B_g(x_j, 2s_j) \subset B_g(x_j, r_0)$ are $(1 \pm o(1))$-isometric to Euclidean distance as $s_j \to 0$).
\end{itemize}

Because $s_j \to 0$, Theorem~\ref{thm:compactness}(b) (Case~1) yields a subsequence along which $\cM_{X_j, s_j} \to \cN$ weakly to an almost-regular Euclidean flow $\cN = (\nu_s)_{s \in \bR}$ on $\bR^3 \times (-\infty, \infty)$ (with $g_{X_j, s_j} \to g_{\Eucl}$ smoothly). Since $\delta_j^{-1} s_j^2 \to 0$, the additive cutoff tail in $\Thhat$ vanishes super-exponentially, so the pinching condition at $X_j$ implies that $\cN$ has constant Euclidean Gaussian area about $(0, 0)$ on $(0, \infty)$---hence $\cN$ is backward self-similar about $(0, 0)$ on $(-\infty, 0)$.

Passing to a further subsequence, the rescaled point(s) $\tilde Y_j = (\tilde y_j, \tilde t_j) \in P(0, 1)$ converge to a point $\tilde Y = (\tilde y, \tilde t) \neq (0, 0)$ (with $d_P(\tilde Y, (0, 0)) \ge \frac{1}{4}\gamma$) about which $\cN$ is also backward self-similar on $(-\infty, \tilde t)$:
\begin{itemize}
\item If $\tilde t \neq 0$, set $a_0 := \min\{0, \tilde t, \frac{3}{4}\tilde t\} \le 0$ and $I_0 := (-\infty, a_0)$. For every $s \in I_0$, we have $s < \tilde t$ and $\tilde t + 4(s - \tilde t) = 4s - 3\tilde t < 0$, so both $D_2^{(\tilde y, \tilde t)}$ and $D_{1/2}^{(0, 0)}$ apply on their respective backward self-similarity half-spaces, and their composition $D_{1/2}^{(0, 0)} \circ D_2^{(\tilde y, \tilde t)}$ shows that $\nu_{s + h} = (\tau_v)_\# \nu_s$ whenever $s \in I_0$ and $s + h \in I_0$, where $(v, h) := (-\frac{1}{2}\tilde y, -\frac{3}{4}\tilde t)$ has $h \neq 0$. Replacing $(v, h)$ by $(-v, -h)$ if $h > 0$, we may assume $h < 0$. Conjugating by $D_\alpha^{(0, 0)}$ for $\alpha \in (0, 1]$ (whose inverse $D_\alpha^{-1}$ maps $I_0$ into $I_0$, since $a_0 \le 0$ and $\alpha^{-2} \ge 1$: whenever $s, s + \alpha^2 h \in I_0$, both $\alpha^{-2} s$ and $\alpha^{-2} s + h$ lie in $I_0$) yields $\nu_{s + \alpha^2 h} = (\tau_{\alpha v})_\# \nu_s$ whenever $s, s + \alpha^2 h \in I_0$. For any $s_0 \in I_0$ and any $\alpha \in (0, 1/2]$ (so $2\alpha \in (0, 1]$ as well, with $D_{2\alpha}^{-1}(I_0) \subset I_0$) small enough that $s_0 - 2\alpha^2 h = s_0 + 2\alpha^2 |h| < a_0$ (so all times $s_0 - 2\alpha^2 h, s_0, s_0 + \alpha^2 h, s_0 + 2\alpha^2 h$ lie strictly inside $I_0$), applying $(2\alpha v, 4\alpha^2 h)$ to $s_0 - 2\alpha^2 h$ and $(\alpha v, \alpha^2 h)$ twice to $s_0$ both land at $s_0 + 2\alpha^2 h \in I_0$, giving $\nu_{s_0 - 2\alpha^2 h} = \nu_{s_0}$. Hence $s \mapsto \nu_s$ is locally constant (therefore globally constant) on $I_0$. Finally, applying $D_\lambda^{(0, 0)}$ as $\lambda \downarrow 0$ maps $I_0 = (-\infty, a_0)$ onto $(-\infty, \lambda^2 a_0) \nearrow (-\infty, 0)$, proving that $\cN$ is a static cone on all of $(-\infty, 0)$---which is $2$-symmetric (and hence $1$-symmetric), contradicting non-$(k+1, \eta)$-symmetry for both $k = 0$ and $k = 1$.
\item If $\tilde t = 0$ (so $\tilde y \neq 0$), simultaneous backward self-similarity about $(0, 0)$ and $(\tilde y, 0)$ makes $\cN$ invariant under spatial translation along $\bR\tilde y \times \{0\}$ on $(-\infty, 0)$, which is $1$-symmetric, contradicting $k = 0$. For $k = 1$, if both $\tilde t_1 = \tilde t_2 = 0$, then $\tilde y_1, \tilde y_2$ are linearly independent and $\cN$ is invariant under the $2$-plane $\spanop(\tilde y_1, \tilde y_2) \times \{0\}$, which is $2$-symmetric, contradicting non-$(2, \eta)$-symmetry.
\end{itemize}

\smallskip
\noindent\textup{(2)} Because $2 s_j \le 2 s_2 \le r_0/2 \le \frac{1}{8} r_{\mathrm{inj}}$, each local segment $L_{X, s_j} = \exp_x([-2s_j, 2s_j]\, v) \times \{t\}$ is embedded inside the $(1 \pm 0.01)$-Euclidean normal ball $B_g(x, r_0)$; hence there is a universal constant $C_1$ (independent of $\gamma$: $C_1 = 1$ for $k = 0$, $C_1 \le 20$ for $k = 1$) such that any subset $E \subset P_g(X, s) \cap \{d_P(\cdot, L_{X, s}) < \frac{1}{4}\gamma s\}$ can be covered by at most $C_1 \gamma^{-k}$ parabolic balls of radius $\gamma s$ centered in $E$, and $C_{\mathrm{vol}} \gamma^{-5}$ bounds the number of $\gamma s$-balls needed to cover any subset of $P_g(X, s)$ by balls centered in that subset (using~\eqref{eq:bgeom}). Choose $\gamma = \gamma(\varepsilon) \in (0, 1/10)$ so small that $\frac{\log C_1}{\log(1/\gamma)} < \frac{\varepsilon}{2}$, and let $\delta_2, s_2$ be given by~\textup{(1)}.

For $r = s_2$, $N_0$ balls of radius $s_2$ suffice directly. For any $r \in (0, s_2)$, pick $m \ge 1$ with $\gamma^m s_2 \le r < \gamma^{m-1} s_2$. To each $Y \in \cS^k_{\eta, r}(\cM; s_2)$ assign the binary scale vector $E(Y) = (e_0, \dots, e_{m-1}) \in \{0, 1\}^m$ defined by $e_j = 0$ if $\Thhat_Y(\delta_2^{-1}(\gamma^j s_2)^2) - \Thhat_Y(\delta_2(\gamma^j s_2)^2) \le \delta_2$, and $e_j = 1$ otherwise. Setting $K_2 := \lceil \log(1/\delta_2)/\log(1/\gamma) \rceil$, the scale intervals $[\delta_2(\gamma^j s_2)^2, \delta_2^{-1}(\gamma^j s_2)^2]$ have pairwise disjoint interiors within each residue class modulo $K_2$ (meeting at most at shared endpoints); by monotonicity $0 \le \Thhat_Y \le A$ (Proposition~\ref{prop:mono}), at most $N := K_2 \lfloor A/\delta_2 \rfloor$ entries of $E(Y)$ equal~$1$, independently of $m$. Hence at most $\sum_{\ell=0}^N \binom{m}{\ell} \le (m + 1)^N$ distinct vectors $E$ occur.

For each fixed $E \in \{0, 1\}^m$ with $|E|_1 \le N$, set $\cS_E := \{Y \in \cS^k_{\eta, r}(\cM; s_2) : E(Y) = E\}$. If $\cS_E = \emptyset$, take $0$ balls; otherwise cover $\cS_E \subset K \times [T_1, T_2]$ initially by at most $N_0$ balls of radius $s_2$ centered in $\cS_E$, and refine inductively from $s_j = \gamma^j s_2$ to $s_{j+1} = \gamma^{j+1} s_2$:
\begin{itemize}
\item if $e_j = 1$ (at most $N$ steps), replace each ball by at most $C_{\mathrm{vol}} \gamma^{-5}$ balls of radius $s_{j+1}$ centered in $\cS_E$;
\item if $e_j = 0$, every $Y \in P_g(X, s_j) \cap \cS_E$ satisfies the pinching condition along with the center $X \in \cS_E$, so Assertion~\textup{(1)} places $P_g(X, s_j) \cap \cS_E \subset \{d_P(\cdot, L_{X, s_j}) < \frac{1}{4}\gamma s_j\}$, which is covered by at most $C_1 \gamma^{-k}$ balls of radius $\gamma s_j$ centered in $\cS_E$.
\end{itemize}
Summing over all $\le (m+1)^N$ vectors $E$ yields a covering of $\cS^k_{\eta, r}(\cM; s_2)$ by at most
\[
N_0 (m + 1)^N (C_{\mathrm{vol}} \gamma^{-5})^N (C_1 \gamma^{-k})^m
\le C(\cM, \varepsilon, K, T_1, T_2, A, \eta, N^3, g)\, r^{-(k + \varepsilon)}
\]
parabolic balls of radius $r$ (since $C_1^m \le C r^{-\varepsilon/2}$ and $(m + 1)^N \le C r^{-\varepsilon/2}$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sing-dim}]
Exhaust $N^3 \times (0, T)$ by compact slabs $K \times [T_1, T_2]$ (noting that $\cM_{[0, T']}$ is compact for every $T' < T$ by Lemma~\ref{lem:barriers}(2)).

\smallskip
\noindent\textup{(a)} By unit-regularity and White's density gap~\cite{Whi05,SW20,Whi21}, every singular point $X \in \cS$ obeys $\Theta_g(\cM, X) \ge 1 + \varepsilon_{\White} > 1$. We claim that there exist $\eta > 0$ and $s_* \in (0, \sqrt{\tau_0}]$ such that $\cS \cap (K \times [T_1, T_2]) \subset \cS^1_{\eta, r}(\cM; s_*)$ for all $r \in (0, s_*]$ (shrinking $s_2 \le s_*$ in Proposition~\ref{prop:qstrat} ensures $\cS^1_{\eta, r}(\cM; s_*) \subset \cS^1_{\eta, r}(\cM; s_2)$). Otherwise, there exist $X_j \in \cS \cap (K \times [T_1, T_2])$, $\eta_j \to 0$, $s_j \to 0$, and Euclidean $2$-symmetric ancient Brakke flows $\cN_j = (\nu^j_\tau)_{\tau < 0}$ on $\bR^3 \times (-\infty, 0)$ with $d_B(\cM_{X_j, s_j}, \cN_j) < \eta_j$. By Theorem~\ref{thm:compactness}(b) (Case~1), a subsequence $\cM_{X_j, s_j}$ converges weakly as unit-regular Brakke flows on $\bR^3 \times (-\infty, 0)$ to an almost-regular Euclidean flow $\cN = (\mu^{\cN}_\tau)_{\tau < 0}$. Hence $d_B(\cM_{X_j, s_j}, \cN) \to 0$, and by the triangle inequality $d_B(\cN_j, \cN) \to 0$, so $\nu^j_\tau \otimes d\tau \rightharpoonup \mu^{\cN}_\tau \otimes d\tau$ weakly as spacetime Radon measures on all of $\bR^3 \times (-\infty, 0)$. For every $\lambda > 0$ and every $\varphi \in C_c^0(\bR^3 \times (-\infty, 0))$, passing to the limit in the global backward self-similarity identity $\iint \varphi(y, \tau)\, d\nu^j_\tau(y)\, d\tau = \lambda^4 \iint \varphi(\lambda y, \lambda^2 \tau)\, d\nu^j_\tau(y)\, d\tau$ shows that $\mu^{\cN}_\tau \otimes d\tau$---and hence $\mu^{\cN}_\tau$ for every $\tau < 0$, by slice-wise weak continuity of $\tau \mapsto \mu^{\cN}_\tau$ (Lemma~\ref{lem:brakke-compact}(c))---is globally backward self-similar on all of $\bR^3 \times (-\infty, 0)$. Passing to a further subsequence, either infinitely many $\cN_j$ are static cones---in which case passing to the limit in $\iint \varphi(y, \tau - h)\, d\nu^j_\tau\, d\tau = \iint \varphi(y, \tau)\, d\nu^j_\tau\, d\tau$ (for all $\varphi \in C_c^0(\bR^3 \times (-\infty, 0))$ and $h \in \bR$ with $\supp(\varphi) + (0, h) \subset \bR^3 \times (-\infty, 0)$) shows that $\cN$ is a global static cone on $\bR^3 \times (-\infty, 0)$---or infinitely many $\cN_j$ are invariant under $2$-dimensional spatial planes $V_j \in \mathrm{Gr}(2, 3)$. In the latter case, by compactness of $\mathrm{Gr}(2, 3)$, pass to a subsequence with $V_j \to V_\infty \in \mathrm{Gr}(2, 3)$; for any $w \in V_\infty$, choosing $w_j \in V_j$ with $w_j \to w$ and noting that $\varphi(\cdot - w_j, \cdot) \to \varphi(\cdot - w, \cdot)$ uniformly on a fixed compact subset $K' \Subset \bR^3 \times (-\infty, 0)$ while $\sup_j (\nu^j_\tau \otimes d\tau)(K') < \infty$ (implied by $\nu^j_\tau \otimes d\tau \rightharpoonup \mu^{\cN}_\tau \otimes d\tau$) yields $\iint \varphi(y - w, \tau)\, d\mu^{\cN}_\tau\, d\tau = \lim_{j\to\infty} \iint \varphi(y - w_j, \tau)\, d\nu^j_\tau\, d\tau = \lim_{j\to\infty} \iint \varphi(y, \tau)\, d\nu^j_\tau\, d\tau = \iint \varphi(y, \tau)\, d\mu^{\cN}_\tau\, d\tau$, so $\cN$ is globally invariant under $V_\infty \times \{0\}$ on all of $\bR^3 \times (-\infty, 0)$. Because the uniform quadratic area-ratio bound~\eqref{eq:area-ratio} prevents Gaussian mass escape to $\infty$, monotonicity of $\Thhat$ (Proposition~\ref{prop:mono}) yields $\Theta_{(0,0)}(\cN, 1) = \lim_{j\to\infty} \Thhat_{X_j}(s_j^2) \ge 1 + \varepsilon_{\White} > 1$. On the other hand, by Theorem~\ref{thm:mult-one}(1)--(2), the only global static cone or $2$-plane-invariant blow-up limit is empty or a single multiplicity-one flat plane, which has $\Theta_{(0,0)}(\cN, 1) \le 1$, a contradiction. Applying Proposition~\ref{prop:qstrat}(2) with $k = 1$ (for arbitrary $\varepsilon > 0$) proves $\overline{\dim}_{\mathrm{M}, P}(\cS \cap (K \times [T_1, T_2])) \le 1$, and hence also $\dim_{\cH, P}(\cS) \le 1$.

\smallskip
\noindent\textup{(b)} By Theorem~\ref{thm:mult-one}(1) and the universal entropy-gap theorem of Choi--Haslhofer--Hershkovits~\cite[Corollary~1.4]{CHH22} (in flat $\bR^3$, together with the classification at $\Theta \le \lambda_1$ in~\cite[Corollary~1.2]{BW17}), there is a universal gap $\delta_0 > 0$ such that every smooth multiplicity-one self-shrinker other than a plane ($\Theta = 1$), round sphere ($\Theta = \lambda_2 = 4/e$), or round cylinder ($\Theta = \lambda_1 = \sqrt{2\pi/e}$) satisfies $\Theta(S) \ge \lambda_1 + \delta_0$. Hence
\begin{equation}
\label{eq:Sng-char}
\cS_{\ngsub} = \big\{X \in \cM_{(0, T)} : \Theta_g(\cM, X) \ge \lambda_1 + \delta_0\big\}.
\end{equation}
For every fixed $\tau > 0$, Lemma~\ref{lem:brakke-exact} (continuity of $t \mapsto \int u\, d\mu_t$) implies that $X \mapsto \Thhat_X(\tau)$ is continuous on $N^3 \times (\tau, T)$; hence $\Theta_g(\cM, X) = \inf_{0 < \tau \le \min\{t, r_0^2\}} \Thhat_X(\tau)$ is upper semicontinuous, so $\cS_{\ngsub}$ is closed in $N^3 \times (0, T)$.

Next, we claim $\cS_{\ngsub} \cap (K \times [T_1, T_2]) \subset \cS^0_{\eta, r}(\cM; s_*)$ for some $\eta > 0$ and $s_* \in (0, \sqrt{\tau_0}]$ and all $r \in (0, s_*]$. If not, choose $X_j \in \cS_{\ngsub} \cap (K \times [T_1, T_2])$, $\eta_j \to 0$, $s_j \to 0$, and Euclidean $1$-symmetric ancient Brakke flows $\cN_j$ on $\bR^3 \times (-\infty, 0)$ with $d_B(\cM_{X_j, s_j}, \cN_j) < \eta_j$. By Theorem~\ref{thm:compactness}(b),~\eqref{eq:area-ratio}, and the identical full-exhaustion compactness and symmetry-passing argument as in~\textup{(a)} (using compactness of $S^2$ when the symmetry spines are spatial lines $\bR v_j \to \bR v_\infty$), a subsequence converges to an almost-regular Euclidean flow $\cN$ with $\Theta_{(0,0)}(\cN, 1) = \lim_{j\to\infty} \Thhat_{X_j}(s_j^2) \ge \lambda_1 + \delta_0$ that is globally backward self-similar on all of $\bR^3 \times (-\infty, 0)$ and globally invariant either under $\{0\} \times \bR$ (a static cone, ruled out by Theorem~\ref{thm:mult-one}(1)--(2), giving $\Theta \le 1$) or under a spatial line $\bR v_\infty \times \{0\}$. By Theorem~\ref{thm:mult-one}(1) and the classification of complete embedded $1$-dimensional shrinkers in $\bR^2$ (the Abresch--Langer theorem~\cite[Theorem~A]{AL86} for closed curves, together with the elementary first integral $\kappa\, e^{-|\gamma|^2/4} \equiv c_0$ of the planar shrinker ODE $\kappa = -\frac{1}{2}\langle \gamma, \nu\rangle$ [where $\gamma'' = \kappa\nu$ and $\nu' = -\kappa\gamma'$, so $\kappa' = \frac{1}{2}\kappa\langle\gamma, \gamma'\rangle$], along which $|\kappa| \le \frac{1}{2}|\gamma|$ on any proper unbounded end forces $c_0 = 0$ and hence $\kappa \equiv 0$, a straight line), $\cN$ must be a multiplicity-one static plane ($\Theta = 1$) or round shrinking cylinder ($\Theta = \lambda_1$), contradicting $\Theta_{(0,0)}(\cN, 1) \ge \lambda_1 + \delta_0$. Applying Proposition~\ref{prop:qstrat}(2) with $k = 0$ (shrinking $s_2 \le s_*$) gives $\overline{\dim}_{\mathrm{M}, P}(\cS_{\ngsub} \cap (K \times [T_1, T_2])) = 0$ and $\dim_{\cH, P}(\cS_{\ngsub}) = 0$. Countability follows from backward isolation proved in~\textup{(c)} below: setting $A_q := \{X \in \cS_{\ngsub} : P_g^-(X, q) \cap \cS_{\ngsub} = \{X\}\}$ ($q \in \bQ_{>0}$), any two distinct $X_1, X_2 \in A_q$ with $t_1 \le t_2$ satisfy $X_1 \notin P_g^-(X_2, q)$ and hence $d_P(X_1, X_2) \ge q$, so each $A_q$ is discrete in the separable space $N^3 \times (0, T)$ and $\cS_{\ngsub} = \bigcup_{q \in \bQ_{>0}} A_q$ is countable.

\smallskip
\noindent\textup{(c)} Suppose by contradiction that $(x_j, t_j) \in \cS_{\ngsub} \setminus \{(x_\infty, t_\infty)\}$ satisfies $(x_j, t_j) \to (x_\infty, t_\infty) \in \cS_{\ngsub}$ with $t_j \le t_\infty$. Work in $g$-geodesic normal coordinates centered at $x_\infty$ (so $d_g(x_j, x_\infty) = |x_j|$).
\begin{itemize}
\item \emph{Case 1:} $\liminf_{j\to\infty} d_g(x_j, x_\infty)/\sqrt{t_\infty - t_j} < \infty$. Set $\lambda_j := (t_\infty - t_j)^{-1/2} \to \infty$. Passing to a subsequence, by Theorem~\ref{thm:mult-one}(1) the rescaled flows $\cM^{\lambda_j}$ around $(x_\infty, t_\infty)$ converge smoothly on compact subsets of $\bR^3 \times (-\infty, 0)$ to a smooth multiplicity-one shrinker $\cS$, while $\lambda_j((x_j, t_j) - (x_\infty, t_\infty)) \to (\bar x_\infty, -1) \in \cS_{-1}$. Since $\cS_{-1}$ is smooth of multiplicity one, unit-regularity forces $(x_j, t_j)$ to be regular for large $j$, contradicting $(x_j, t_j) \in \cS_{\ngsub}$.
\item \emph{Case 2:} $\sqrt{t_\infty - t_j}/d_g(x_j, x_\infty) \to 0$. Set $\lambda_j := d_g(x_j, x_\infty)^{-1} \to \infty$. Passing to a subsequence, by Theorem~\ref{thm:mult-one}(1) $\cM^{\lambda_j}$ converges smoothly on compact subsets of $\bR^3 \times (-\infty, 0)$ to a smooth multiplicity-one shrinker $\cS$, while $\lambda_j((x_j, t_j) - (x_\infty, t_\infty)) \to (\bar x_\infty, 0) \in S^2 \times \{0\}$. By~\eqref{eq:Sng-char} and global rescaled monotonicity Proposition~\ref{prop:mono}(1)--(2) applied to $\cM^{\lambda_j}$ at the rescaled points $\tilde{X}_j := \lambda_j((x_j, t_j) - (x_\infty, t_\infty)) \to (\bar x_\infty, 0)$ (fixing any earlier slice $s_* < 0$, passing $\lambda_1 + \delta_0 \le \Theta_{g_{\lambda_j}}(\cM^{\lambda_j}, \tilde{X}_j) \le \Thhat^{\cM^{\lambda_j}}_{\tilde{X}_j}(\tilde{t}_j - s_*)$ to $j \to \infty$ via Proposition~\ref{prop:mono}(2)---since the additive tail vanishes as $r_{0, j} = \lambda_j r_0 \to \infty$---to obtain $\Theta_{(\bar x_\infty, 0)}(\cS, |s_*|) \ge \lambda_1 + \delta_0$, and then sending $s_* \uparrow 0$), we have $\Theta(\cS, (\bar x_\infty, 0)) \ge \lambda_1 + \delta_0$. Yet since $\bar x_\infty \neq 0$ and $\cS$ is self-similar about $(0, 0)$, any tangent flow $\cS'$ of $\cS$ at $(\bar x_\infty, 0)$ is a smooth multiplicity-one shrinker (by diagonal extraction and Theorem~\ref{thm:mult-one}(1)) invariant under spatial translations along $\bR\bar x_\infty$---hence a multiplicity-one plane or round cylinder, contradicting $\Theta(\cS') = \Theta(\cS, (\bar x_\infty, 0)) \ge \lambda_1 + \delta_0$. \qedhere
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:uniqueness} (Unconditional tangent flow uniqueness in curved \texorpdfstring{$(N^3, g)$}{3-manifolds})}

\begin{proof}[Proof of Theorem~\ref{thm:uniqueness}]
Let $(N^3, g)$ satisfy~\eqref{eq:bgeom}, let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be a bounded almost-regular mean curvature flow starting from a smooth compact embedded surface $M_0 \subset N^3$, and fix any singular spacetime point $(x_0, t_0) \in \overline{\cM}$ with $t_0 \in (0, T]$ (i.e.\ $\Theta_g(\cM, (x_0, t_0)) > 1$; note that at any regular point $(x_0, t_0) \in \overline{\cM}$ with $\Theta_g(\cM, (x_0, t_0)) = 1$, curved and end-time local regularity~\cite{Whi05,SW20,Whi21,ST24} yields immediate smooth graphicality in a backward parabolic ball up to $t_0$, with unique multiplicity-one tangent plane $T_{x_0}\cM_{t_0}$). We verify every hypothesis of~\cite[Theorem~1.4]{Goe26}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Ambient bounded geometry)} $(N^3, g)$ is complete smooth with $\inj(N^3, g) \ge 2r_{\inj} > 0$ and $\sup_{N^3} |\nabla^k \Rm_g|_g \le K_k < \infty$ for all $k \ge 0$, matching~\eqref{eq:bgeom}.
\item \emph{(Unit-regular weak set Brakke flow on the closed interval $I = [0, T]$ with full-measure regular times)} By Definition~\ref{def:almost-reg} and Lemma~\ref{lem:brakke-exact}, $\cM$ is a weak set flow on $[0, T)$ whose associated unit-regular integral Brakke flow is uniquely $\mu_t = \cH^2_g \llcorner \cM_{\reg, t}$ with full-measure regular time set $\cT_{\reg} \subset [0, T)$. Moreover, by~\eqref{eq:area-mono} we have $\mu_t(N^3) \le \cH^2_g(M_0)$ and $\int_0^T \int_{\cM_{\reg, t}} |H_g|_g^2\, d\mu_t\, dt \le \cH^2_g(M_0)$, while $\cM_{[0, T)}$ stays in a fixed compact ball of $(N^3, g)$ (Lemma~\ref{lem:barriers}(2)); hence by exact Brakke equality~\eqref{eq:brakke-exact}, for every $u \in C_c^2(N^3)$ the function $t \mapsto \int u\, d\mu_t$ has finite total variation on $[0, T)$, so the weak Radon-measure limit $\mu_T := \lim_{t \uparrow T} \mu_t$ exists uniquely. Extending $(\mu_t)_{t \in [0, T)}$ to the closed interval $I := [0, T]$ by setting $\mu_T$ at $t = T$ yields a left-continuous unit-regular integral Brakke flow on $I = [0, T]$: the Brakke inequality on any $[t_1, T]$ passes from $[t_1, t_2]$ as $t_2 \uparrow T$ by continuity; $\{T\}$ has Lebesgue measure zero so $\cT_{\reg} \subset [0, T]$ still has full measure; and terminal unit-regularity at any $(x, T) \in \overline{\cM}_T$ with backward Gaussian density $\Theta_g(\mu, (x, T)) = 1$ holds non-circularly as follows. Letting $\varepsilon_{\mathrm{reg}} = \min\{\varepsilon_{\mathrm{SW}}, \bar{\varepsilon}_{\White}, \frac{1}{2}\} > 0$ be as in Lemma~\ref{lem:brakke-compact}, choose a small scale $\tau_* \in (0, \min\{T, r_0^2\}/4)$ with $\Thhat_{(x, T)}(\tau_*) < 1 + \frac{1}{4}\varepsilon_{\mathrm{reg}}$ (Proposition~\ref{prop:mono}(2)); by continuity of $(y, s) \mapsto \Thhat_{(y, s)}(s - (T - \tau_*))$ (Lemma~\ref{lem:brakke-exact}) and monotonicity~\eqref{eq:theta-mon}, there exists $\rho_0 \in (0, \min\{r_0/4, \sqrt{\tau_*/4}\})$ such that the positive-scale Gaussian density ratio satisfies $\Thhat_{(y, s)}(r^2) \le \Thhat_{(y, s)}(s - (T - \tau_*)) < 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}}$ for every $(y, s) \in P_g^-(x, T, \rho_0) \cap \{s < T\}$ and every $r \in (0, \sqrt{\tau_*/2}]$. At every $(y, s) \in \cM \cap P_g^-(x, T, \rho_0) \cap \{s < T\}$, every tangent flow is a dilation-invariant integral Brakke flow of density $< 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}} < 1 + \varepsilon_{\mathrm{SW}}$, hence a non-moving multiplicity-$1$ plane by Schulze--White~\cite[Lemma~4.1]{SW20}; by unit-regularity of $(\mu_t)$ on $[0, T)$, $\cM$ is classically smooth on $P_g^-(x, T, \rho_0) \cap \{s < T\}$. We deduce a uniform curvature bound $\sup_{\cM \cap (B_g(x, \rho_0/2) \times (T - \rho_0^2/4, T))} |A_g|_g < \infty$ directly by intrinsic backward point-picking modeled on Lemma~\ref{lem:brakke-compact} Step~(3) (requiring no extrinsic Nash embedding or separate end-time regularity citation, cf.~\cite[Theorem~1.2]{ST24}): suppose by contradiction that this supremum is $+\infty$. For each integer $k$ large enough that $T - k^{-1} > T - \frac{9}{16}\rho_0^2$, set $Q_k := B_g(x, \frac{3}{4}\rho_0) \times (T - \frac{9}{16}\rho_0^2,\, T - k^{-1}] \Subset P_g^-(x, T, \rho_0) \cap \{s < T\}$ and define the parabolic-boundary distance $d_*(y, s) := \min\{\frac{3}{4}\rho_0 - d_g(y, x),\, \sqrt{s - (T - \frac{9}{16}\rho_0^2)}\} \ge 0$ on $\overline{Q_k}$ (which vanishes on the spatial and bottom boundaries of $Q_k$ and stays $\ge \frac{1}{4}\rho_0$ on $B_g(x, \frac{1}{2}\rho_0) \times [T - \frac{1}{4}\rho_0^2, T - k^{-1}]$). Because $\cM$ is classically smooth on the compact set $\cM \cap \overline{Q_k}$, the continuous function $d_*(\cdot)|A_g|_g$ attains its finite maximum $M_k < \infty$ at some point $Y_k = (y_k, s_k) \in \cM \cap Q_k$, with $M_k \to +\infty$ as $k \to \infty$. Putting $d_k := d_*(Y_k) > 0$ and $\lambda_k := |A_g(Y_k)|_g$ (so $d_k \lambda_k = M_k$ and $\lambda_k \ge \frac{4}{3\rho_0} M_k \to \infty$), every $Y = (y, s) \in \cM \cap P_g^-(Y_k, \frac{1}{2} d_k)$ belongs to $Q_k$ and satisfies $d_*(Y) > \frac{1}{2} d_k$ (since $\frac{3}{4}\rho_0 - d_g(y, x) > d_k - \frac{1}{2} d_k = \frac{1}{2} d_k$ and $s - (T - \frac{9}{16}\rho_0^2) \ge d_k^2 - \frac{1}{4} d_k^2 > \frac{1}{4} d_k^2$), whence $|A_g(Y)|_g \le 2\lambda_k$. Parabolically rescaling $\cM$ around $Y_k$ by $\lambda_k$ in $g$-geodesic normal coordinates centered at $y_k$ produces smooth mean curvature flows $\widetilde{M}_k$ in rescaled metrics $\tilde{g}_k \to g_\Eucl$ in $C^\infty_\loc(\bR^3)$ on the expanding ancient cylinders $P^-(0, 0, \frac{1}{4} M_k) \nearrow \bR^3 \times (-\infty, 0]$ with $|A_{\tilde{g}_k}|_{\tilde{g}_k} \le 2$ everywhere and $|A_{\tilde{g}_k}(0, 0)|_{\tilde{g}_k} = 1$. By local parabolic Schauder estimates up to the top time $t = 0$, a subsequence converges smoothly on compact subsets of $\bR^3 \times (-\infty, 0]$ to a proper smooth ancient mean curvature flow $\widetilde{M}_\infty \subset \bR^3 \times (-\infty, 0]$ with $|A_{\widetilde{M}_\infty}(0, 0)| = 1$ (hence non-planar) and multiplicity~$1$ (as evaluating $\Thhat_{(y, s)}(r^2) < 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}}$ at a sufficiently small fixed rescaled radius under $|A_{\tilde{g}_k}|_{\tilde{g}_k} \le 2$ rules out merged sheets); since $\sup_{\widetilde{M}_\infty(\cdot, 0)} |A| \le 2$, classical short-time existence extends $\widetilde{M}_\infty$ smoothly slightly past $t = 0$, matching White's convention of proper smooth flows truncated at $t = 0$ verbatim. Passing $\Thhat_{Y_k}(\lambda_k^{-2} R^2) < 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}}$ to the limit for every fixed $R > 0$ (since $\lambda_k^{-1} R \le \sqrt{\tau_*/2}$ for large $k$) gives $\Theta(\widetilde{M}_\infty, \infty) \le 1 + \frac{1}{2}\varepsilon_{\mathrm{reg}} < 1 + \bar{\varepsilon}_{\White}$, while $|A_{\widetilde{M}_\infty}(0, 0)| = 1$ forces strict Huisken monotonicity $\Theta(\widetilde{M}_\infty, \infty) > 1$---contradicting White's smooth density-gap proposition for proper smooth flows in $\bR^{3, 1}$ truncated at $t = 0$~\cite[Proposition~3.2(1) and Remark~3.3, pp.~1500--1501]{Whi05}. From the resulting uniform curvature bound on $B_g(x, \rho_0/2) \times (T - \rho_0^2/4, T)$, local parabolic Schauder estimates and the positive-scale Gaussian ceiling yield uniform $C^k$ single-sheet graphical bounds on $B_g(x, \rho) \times (T - \rho^2, T)$ for a small $\rho \in (0, \rho_0/4)$, extending $\cM$ smoothly to $s = T$ on $P_g^-(x, T, \rho)$ with terminal slice agreeing with $\mu_T$ on $B_g(x, \rho)$ by left-continuity $\mu_s \rightharpoonup \mu_T$. Its closed spacetime support $\supp(\mu) := \cl_{N^3 \times [0, T]}\big(\bigcup_{t \in [0, T]} \supp(\mu_t) \times \{t\}\big)$ on $N^3 \times [0, T]$ coincides with $\overline{\cM}$: indeed, $\supp(\mu_t) \times \{t\} \subset \cM \subset \overline{\cM}$ for $t \in [0, T)$ and $\supp(\mu_T) \times \{T\} \subset \overline{\cM}$ by weak convergence $\mu_t \rightharpoonup \mu_T$ and closedness of $\overline{\cM}$, giving $\supp(\mu) \subset \overline{\cM}$; conversely, $\cM = \supp(\mu|_{[0, T)}) \subset \supp(\mu)$ (indeed, if $(x, t) \in \cM$ with $t \in (0, T)$ lay outside $\supp(\mu|_{[0, T)})$, then a small spacetime neighborhood of $(x, t)$ would contain an earlier regular time-slice ball $B_g(x, \varepsilon) \times \{t'\}$ disjoint from $\cM_{t'}$, violating the empty-ball barrier Lemma~\ref{lem:barriers}(1)), and taking the closure in $N^3 \times [0, T]$ gives $\overline{\cM} \subset \supp(\mu)$ (note explicitly that the terminal slice of the closed spacetime support, $\overline{\cM}_T = \supp(\mu) \cap (N^3 \times \{T\})$, may strictly contain $\supp(\mu_T) \times \{T\}$---for example, at a compact extinction point $(x, T) \in \overline{\cM}_T$, the terminal slice measure $\mu_T$ vanishes locally while $(x, T)$ remains in $\supp(\mu)$ with backward density $\Theta_g(\cM, (x, T)) \ge 1$ by Theorem~\ref{thm:mult-one}(1) and Lemma~\ref{lem:barriers}(1)). Moreover, $\overline{\cM} = \supp(\mu)$ is a weak set flow on $I = [0, T]$ (without assuming two-sidedness of comparison hypersurfaces, covering one-sided barriers such as $\mathbb{RP}^2 \subset \mathbb{RP}^3$): if $\{\Sigma_t\}_{t \in [t_1, T]}$ ($t_1 \in [0, T)$) is any smooth compact classical mean curvature flow disjoint from $\overline{\cM}_{t_1} = \cM_{t_1}$ at $t = t_1$, set $\delta_1 := \dist_g(\Sigma_{t_1}, \cM_{t_1}) > 0$. By the quantitative curved avoidance theorem of Hershkovits--White~\cite[Theorem~15]{HW23} applied on every truncated interval $[t_1, t_2] \subset [t_1, T)$ (noting $\Sigma_{[t_1, T]}$ and $\cM_{[t_1, T)}$ remain inside a compact ball by Lemma~\ref{lem:barriers}(2), where sectional curvature is bounded by $K_0$), there exists $c(K_0, T) > 0$ such that $\dist_g(\Sigma_t, \cM_t) \ge c(K_0, T)\delta_1 > 0$ for all $t \in [t_1, T)$. Passing to the closure $\overline{\cM}$ in $N^3 \times [0, T]$ gives $\dist_g(\Sigma_T, \overline{\cM}_T) \ge c(K_0, T)\delta_1 > 0$, hence $\overline{\cM}_T \cap \Sigma_T = \emptyset$. Thus every $(x_0, t_0) \in \overline{\cM}$ with $t_0 \in (0, T] = (\inf I, \sup I]$ belongs literally to the closed spacetime support of the unit-regular weak set Brakke flow $(\mu_t)_{t \in [0, T]}$.
\item \emph{(Uniform local area-ratio bound)} By Proposition~\ref{prop:mono}, equation~\eqref{eq:area-ratio}, for every $p \in N^3$, $t \in [0, T)$, and $\rho \in (0, r_0/2]$, we have $\mu_t(B_g(p, \rho)) \le \Lambda \rho^2$ with $\Lambda := 4\pi e^{1/4} A_0 < \infty$ and $\varrho_0 := r_0/2 > 0$; at $t = T$, lower semicontinuity on open balls under $\mu_t \rightharpoonup \mu_T$ yields $\mu_T(B_g(p, \rho)) \le \liminf_{t \uparrow T} \mu_t(B_g(p, \rho)) \le \Lambda \rho^2$ as well.
\item \emph{(Smooth finite-multiplicity Euclidean shrinker tangent flows at interior points near $(x_0, t_0)$)} By Theorem~\ref{thm:mult-one}(1), at every spacetime point $(x, t) \in \overline{\cM}$ with $t \in (0, T]$ (in particular, at every interior point near $(x_0, t_0)$), every backward tangent flow is a smooth properly embedded Euclidean self-shrinker of multiplicity~$1$.
\item \emph{(Multiplicity-one bounded-geometry separated-end shrinker tangents at $(x_0, t_0)$)} By Theorem~\ref{thm:mult-one}(1) and~\ref{thm:mult-one}(3), every backward tangent flow of $\cM$ at $(x_0, t_0)$ (formed in $g$-geodesic normal coordinates centered at $x_0$) is a multiplicity-one smooth connected properly embedded self-shrinker $S \subset T_{x_0} N^3 \cong \bR^3$ of bounded geometry with finitely many pairwise separated ends, each smoothly asymptotic to a regular cone or a round cylinder of radius $\sqrt{2}$.
\end{enumerate}
All hypotheses of~\cite[Theorem~1.4]{Goe26} are therefore satisfied unconditionally. Applying~\cite[Theorem~1.4(1)--(3)]{Goe26} directly yields Assertions~(1), (2), and~(3) of Theorem~\ref{thm:uniqueness}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}